\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d279b7d45e6f5519a4e702e95ca7e9cc8144b7f6f1f991dac667951172739044}
\newcommand{\revB}{90ae9f004631a40bc0b328beb8c0dc3fe9b83e831ab6e090af1812e21086f1e9}
\newcommand{\revC}{e36d6cde744863362e4fa30409dcaf6c8fa6214bb95d2e7a741ce84187f5af1b}
\newcommand{\revD}{1a809c26af1f5f237ac0805b078df6f717631f65007502f24e506a82fbf96317}
\newcommand{\revE}{ff8be9fccad852bbaf56380e5e03b673a7e53e1158e583df7355ca69a25e7b82}
\newcommand{\revF}{c90141fba959da417acb5f3cb2960239e50a268767941ab03dc064a3ba8700a5}
\newcommand{\revG}{5b328f8810f6f57ffa1ab307415db80f5b0e53e1c475553434ba09bb0490c8ab}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\Zm}[1]{\mathbb Z/#1\mathbb Z}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Ex}{\mathbb E}
\newcommand{\ee}{\mathrm e}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\cjp}[1]{\mathrm C^{#1}}
\newcommand{\gnorm}[2]{\lVert #1\rVert_{U^{#2}}}
\newcommand{\gavg}[1]{\mathcal A_{#1}}
\newcommand{\ginner}[2]{\langle #1\rangle_{#2}}
\newcommand{\cdiff}[1]{\partial_{#1}}
\newcommand{\mdiff}[2]{\Delta^{#1}_{#2}}
\newcommand{\fdiff}[1]{\Delta_{#1}}
\newcommand{\idiff}[1]{\partial_{#1}}
\newcommand{\tc}[1]{\iota_{#1}}
\newcommand{\cdv}[2]{\left[#1/#2\right]}
\newcommand{\cexp}[3]{\nu_{#1}(#2,#3)}
\newcommand{\uder}[1]{\partial^{(#1)}}
\newcommand{\dsub}[3]{#1^{(#3)}_{#2}}
\newcommand{\fsub}[3]{#1^{[#3]}_{#2}}
\newcommand{\restr}[2]{\rho_{#1,#2}}
\newcommand{\mcoef}[4]{\kappa^{#1,#2,#3}_{#4}}
\newcommand{\CP}[2]{\mathrm{CP}(#1,#2)}
\newcommand{\RT}[1]{\mathrm{RT}_{#1}}
\newcommand{\ph}[1]{\varphi_{#1}}
\newcommand{\cube}[1]{\{0,1\}^{#1}}
\newcommand{\onev}{\mathbf 1}
\newcommand{\indv}[1]{1_{#1}}
\newcommand{\cubes}[2]{\mathrm C^{#2}(#1)}
\newcommand{\Dg}[2]{\mathcal D_{#1}(#2)}
\newcommand{\Df}[1]{\mathcal D(#1)}
\newcommand{\degF}[2]{\mathrm{Deg}_{#2}(#1)}
\newcommand{\Cyc}[3]{\mathrm{Cyc}_{#1,#2}(#3)}
\newcommand{\fac}[2]{#1/{\sim_{#2}}}
\newcommand{\parr}[2]{\ulcorner #1,#2\urcorner}
\newcommand{\PD}[1]{\mathrm D_{#1}}
\newcommand{\bder}[1]{\nabla_{#1}}
\newcommand{\adiff}{\delta}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\dev}{dev}
\DeclareMathOperator{\vtx}{vert}
\DeclareMathOperator{\alt}{alt}
\DeclareMathOperator{\cdev}{cdev}
\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\dig}{dig}
\DeclareMathOperator{\eph}{ep}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ms}{ms}
\DeclareMathOperator{\ins}{ins}
\DeclareMathOperator{\ppd}{par}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\slab}{slab}
\DeclareMathOperator{\bx}{box}
\DeclareMathOperator{\arr}{arr}
\DeclareMathOperator{\fproj}{pr}
\DeclareMathOperator{\fmap}{fc}
\DeclareMathOperator{\rfl}{rf}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Par}{Par}
\DeclareMathOperator{\diff}{diff}
\DeclareMathOperator{\PDD}{PDD}
\DeclareMathOperator{\HPL}{Lift}
\DeclareMathOperator{\EFP}{EP}
\DeclareMathOperator{\EFS}{ES}
\DeclareMathOperator{\Lin}{L}
\DeclareMathOperator{\MLin}{ML}
\DeclareMathOperator{\bc}{bc}
\DeclareMathOperator{\coord}{co}
\DeclareMathOperator{\cst}{cst}
\DeclareMathOperator{\shift}{shift}
\DeclareMathOperator{\pat}{pat}
\DeclareMathOperator{\cpat}{cpat}
\DeclareMathOperator{\plaw}{PL}
\DeclareMathOperator{\claw}{CL}
\DeclareMathOperator{\CCB}{CCB}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\dsh}{sh}
\DeclareMathOperator{\dlf}{lf}
\newcommand{\twm}[1]{\tau_{#1}}
\newcommand{\Hsq}[1]{H^{(#1)}}
\newcommand{\Gtw}[2]{G^{#1,#2}}
\newcommand{\Tw}[2]{\mathcal T_{#1,#2}}
\newcommand{\Ntw}[2]{N_{#1,#2}}
\newcommand{\Prs}[1]{\mathcal P_{#1}}
\newcommand{\psum}[1]{\mathrm{ps}_{#1}}
\newcommand{\PSub}[2]{\Pi^{#1}_{#2}}
\newcommand{\Rfam}[1]{\mathcal R^{#1}}
\newcommand{\Trip}[2]{\mathrm{Tr}^{#1}_{#2}}
\newcommand{\tabl}[2]{\operatorname{tab}_{#1,#2}}
\newcommand{\TA}{\mathrm{TA}}
\newcommand{\TR}{\mathrm{TR}}
\newcommand{\wdif}[2]{\omega_{#1,#2}}
\newcommand{\pdif}[2]{\vartheta_{#1,#2}}
\newcommand{\trs}[2]{\gamma_{#1,#2}}
\newcommand{\Brec}[1]{\mathsf B_{#1}}
\newcommand{\Srec}{\mathsf S}
\newcommand{\Ccb}[2]{\mathsf C^{\mathrm{cube}}_{#1,#2}}
\newcommand{\Ccube}{C_{\mathrm{cube}}}
\newcommand{\Capp}{C_{\mathrm{app}}}
\newcommand{\cfl}[2]{\mathsf c_{#1,#2}}
\newcommand{\pexp}[1]{\Lambda_{#1}}
\newcommand{\Thr}[1]{\mathsf T_{#1}}

\title{The strong inverse conjecture for Gowers norms over prime fields and the structure of
$p$-homogeneous nilspaces}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{The strong inverse conjecture and $p$-homogeneous nilspaces}

\hypersetup{
  pdftitle={The strong inverse conjecture for Gowers norms over prime fields and the structure of p-homogeneous nilspaces},
  pdfauthor={Yifeng Li},
  pdfsubject={For every prime p and every k >= p+3, the strong inverse conjecture of Jamneshan, Shalom and Tao for U\textasciicircum(k+1)(F\_p\textasciicircum n), with approximation in L\textasciicircum 1, fails. For every M, every eta > 0 and all large n we construct functions of modulus one with Gowers norm and polynomial correlation at least 1/p for which, for all but a proportion eta of the tuples of M directions, every phase of degree at most k with correlation at least 1/m, 1 <= m <= M, stays at L\textasciicircum 1 distance at least c/m from every function of the table of translates, with an explicit c of order 4\textasciicircum(-k) for fixed p. The analogous conjecture over (Z/p\textasciicircum 2Z)\textasciicircum n fails for every k >= 2. We give an explicit dimension, polynomial in M. In the associated random families, for all large n, with probability at least 1-p\textasciicircum(-n/4), the correlation with every phase of degree at most k is at most a constant times its L\textasciicircum 1 distance from every function of the table plus p\textasciicircum(-n/4) when M <= c\_0 n\textasciicircum(1/(k-1)), and every phase is a function of the table when M >= C\_0 n\textasciicircum(1/(k-1)), for k >= p+3 over F\_p\textasciicircum n and for k >= 3 over (Z/p\textasciicircum 2Z)\textasciicircum n. We prove that weak p-homogeneity implies p-homogeneity, answering a question of Candela, Gonzalez-Sanchez and Szegedy, and that a k-step nilspace is p-homogeneous if and only if its k-cubes extend to morphisms from D\_1(F\_p\textasciicircum k). Finite non-empty p-homogeneous k-step nilspaces are always isomorphic to group nilspaces of p-homogeneous filtrations of degree at most k on abelian groups exactly for k <= p+1, and finite p-homogeneous k-step nilspaces always admit injective morphisms into D\_k(A) for an abelian group A exactly for k <= p+2; this answers their Question 5.18 in algebraic form. Explicit nilspaces on p\textasciicircum 3 points witness both negative ranges. The results are formalised in Lean 4.},
  pdfkeywords={Gowers norms, inverse theorems, non-classical polynomials, nilspaces, p-homogeneous nilspaces, higher-order Fourier analysis, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every prime $p$ and every $k\ge p+3$, the strong inverse conjecture of Jamneshan, Shalom and Tao for
$U^{k+1}(\F_p^n)$, with approximation in $L^1$, fails. For every $M$, every $\eta>0$ and all large $n$ we
construct functions of modulus one with Gowers norm and polynomial correlation at least $1/p$ for which,
for all but a proportion $\eta$ of the tuples of $M$ directions, every phase of degree at most $k$ with
correlation at least $1/m$, $1\le m\le M$, stays at $L^1$ distance at least $c/m$ from every function of
the table of translates, with an explicit $c$ of order $4^{-k}$ for fixed $p$. The analogous conjecture
over $(\Zm{p^2})^n$ fails for every $k\ge2$. We give an explicit dimension, polynomial in $M$. In the
associated random families, for all large $n$, with probability at least $1-p^{-n/4}$, the correlation
with every phase of degree at most $k$ is at most a constant times its $L^1$ distance from every function
of the table plus $p^{-n/4}$ when $M\le c_0n^{1/(k-1)}$, and every phase is a function of the table when
$M\ge C_0n^{1/(k-1)}$, for $k\ge p+3$ over $\F_p^n$ and for $k\ge3$ over $(\Zm{p^2})^n$.

We prove that weak $p$-homogeneity implies $p$-homogeneity, answering a question of Candela,
Gonz\'alez-S\'anchez and Szegedy, and that a $k$-step nilspace is $p$-homogeneous if and only if its
$k$-cubes extend to morphisms from $\Dg1{\F_p^k}$. Finite non-empty $p$-homogeneous $k$-step nilspaces are
always isomorphic to group nilspaces of $p$-homogeneous filtrations of degree at most $k$ on abelian groups
exactly for $k\le p+1$, and finite $p$-homogeneous $k$-step nilspaces always admit injective morphisms into
$\Dg kA$ for an abelian group $A$ exactly for $k\le p+2$; this answers their Question~5.18 in algebraic
form. Explicit nilspaces on $p^3$ points witness both negative ranges. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Gowers norms, non-classical polynomials and the strong inverse conjecture}\label{sec:intro-background}

For a finite abelian group $G$ and $f\colon G\to\C$, $\gnorm f{k+1}$ is the Gowers $U^{k+1}$ norm of
\cref{def:gowers}. Over a vector space $V$ over a finite field of characteristic $p$ the relevant phases
are $\ee(P)$ for non-classical polynomials $P\colon V\to\T$, the maps all of whose $(k+1)$-fold
differences vanish \cite[Definition~1.2, p.~2]{TaoZiegler2012} (\cref{def:ncpoly}). Bergelson, Tao and
Ziegler state the inverse theorem for the Gowers norm in high characteristic as
\cite[Theorem~1.24, p.~7]{BergelsonTaoZiegler2010} and attribute its proof to the companion paper, where
it is Theorem~1.9, with the partial result Theorem~1.10 in low characteristic
\cite[Theorems~1.9 and~1.10, p.~4]{TaoZiegler2010}. Tao and Ziegler prove the inverse conjecture
$\mathrm{GI}(s)$ over fields of prime order and every $s$, and note that this covers every finite field
\cite[Remark~1.12, pp.~4--5]{TaoZiegler2012}: for $\delta>0$ there is $\varepsilon>0$ such that every
$f\colon V\to\C$ with $\abs f\le1$ and $\gnorm f{s+1}\ge\delta$ satisfies
$\abs{\Ex_xf(x)\ee(-P(x))}\ge\varepsilon$ for some non-classical polynomial $P\colon V\to\T$ of degree at
most $s$ \cite[Conjecture~1.10 and Theorem~1.11, p.~4]{TaoZiegler2012}. On the same page they record
that the formulation with classical polynomials can fail in the low-characteristic regime $p\le s$, as
Green and Tao and, independently, Lovett, Meshulam and Samorodnitsky proved for $p=2$ and $s=3$
\cite[Theorem~1.4, p.~3]{GreenTao2009}, \cite[Theorems~1.2 and~1.3, p.~3]{LovettMeshulamSamorodnitsky2011}.

Jamneshan, Shalom and Tao write the inverse theorem for $G=\F_p^n$ as their Conjecture~1.1
\cite[p.~2]{JamneshanShalomTao2026} and formulate the following strengthening, the strong inverse
conjecture for the Gowers norm \cite[Conjecture~1.3, pp.~3--4]{JamneshanShalomTao2026}. Let $\eta>0$
and let $\varepsilon\colon\N\to\R_{>0}$ be decreasing. Then there is $M=M(k,p,\eta,\varepsilon)$ such
that for every $n$ and every $f\colon\F_p^n\to\C$ with $\abs f\le1$ and $\gnorm f{k+1}\ge\eta$, with
probability at least $1/2$ in a tuple $h=(h_i)_{i\in\nset M}$ drawn uniformly from $(\F_p^n)^M$ there
are $1\le m\le M$, a non-classical polynomial $P$ of degree at most $k$ and a function $F$ on the tuples
$(z_a)_{a\in\F_p^M}$ of points of the closed unit disc with Lipschitz constant at most $M$, such that
$\abs{\Ex_xf(x)\ee(-P(x))}\ge1/m$ and $F((f(x+a\cdot h))_{a\in\F_p^M})$ approximates $\ee(P)$ to within
$\varepsilon(m)$, where $a\cdot h=\sum_{i\in\nset M}a_ih_i$. They remark that the value $1/2$ may be
replaced by any constant in $(0,1)$ and that the Lipschitz condition is unimportant
\cite[p.~4]{JamneshanShalomTao2026}. We read the approximation condition as
$\Ex_x\abs{\ee(P(x))-F((f(x+a\cdot h))_{a\in\F_p^M})}\le\varepsilon(m)$, following the explanation after
the conjecture, Example~1.4 and Appendix~B of their paper, where the approximation is in
$L^1$.\footnote{In \cite[Conjecture~1.3, pp.~3--4]{JamneshanShalomTao2026}, and in (32), (33) and the
assumption for contradiction of Appendix~B (pp.~34, 35, 69), the modulus is placed outside the average;
Example~1.4, (68) and the final approximation of Appendix~B (pp.~4--5, 71, 72) use the mean absolute
error. Read with the modulus outside, the condition is satisfied by a constant $F$ for every $f$, also
with $\F_p$ replaced by $\Zm q$ for any $q\ge1$: for every $f\colon(\Zm q)^n\to\C$, every
$h\in((\Zm q)^n)^M$ and every map $P\colon(\Zm q)^n\to\T$ the constant map $F$ with value
$\Ex_x\ee(P(x))$ has Lipschitz constant $0$ and
$\Ex_x\bigl(\ee(P(x))-F((f(x+a\cdot h))_{a\in(\Zm q)^M})\bigr)=0$.
% Lean: cor_literal_display_constant (P0018/Corollaries.lean)
}
The ergodic counterpart is their Conjecture~1.2: every ergodic $\F_p^\omega$-system of order at most $k$
has its $\sigma$-algebra generated, modulo null sets, by its polynomials of degree at most $k$
\cite[Conjecture~1.2, p.~3]{JamneshanShalomTao2026}. They attribute it to Remark~1.25 of Bergelson, Tao
and Ziegler.\footnote{In version~2 of the arXiv text of that paper the belief that the characteristic
factors $Z^{<k}$ equal the Abramov factors $\mathrm{Abr}^{<k}$ for all $k$ is stated in Remark~1.21
\cite[Remark~1.21, p.~7]{BergelsonTaoZiegler2010}, and Remark~1.25 concerns the finitary inverse theorem
\cite[Remark~1.25, p.~7]{BergelsonTaoZiegler2010}.} They prove that, for given $k$ and $p$,
Conjecture~1.2 implies Conjecture~1.3 \cite[Theorem~1.5, p.~5]{JamneshanShalomTao2026}, state that by
the results of Candela, Gonz\'alez-S\'anchez and Szegedy Conjecture~1.3 holds for $k\le p+1$ and that
Conjecture~1.2 was established for $k\le p+1$ in Theorem~1.12 of
\cite{CandelaGonzalezSanchezSzegedy2023} \cite[pp.~3 and~5]{JamneshanShalomTao2026}, and prove that
Conjecture~1.3 fails for $p=2$ and $k=5$ \cite[Theorem~1.6, p.~5]{JamneshanShalomTao2026}. They add that
it would be interesting to determine the complete range of $(p,k)$ for which the two conjectures hold,
that the case $p=2$, $k=4$ is unresolved for both, and that they have not been able to establish that the
conjectures are monotone in $k$ \cite[p.~6]{JamneshanShalomTao2026}.

\subsection{Nilspaces and \texorpdfstring{$p$}{p}-homogeneity}\label{sec:intro-nilspaces}

Candela, Gonz\'alez-S\'anchez and Szegedy call a nilspace $X$ $p$-homogeneous if for every $n$ and every
morphism $f\colon\Dg1{\Z^n}\to X$ the restriction of $f$ to $[0,p-1]^n$, read as $(\Zm p)^n$, is a
morphism $\Dg1{(\Zm p)^n}\to X$ \cite[Definition~1.2, p.~4]{CandelaGonzalezSanchezSzegedy2023}, and
weakly $p$-homogeneous if every $n$-cube is the restriction to $\cube n$ of a morphism
$\Dg1{(\Zm p)^n}\to X$ \cite[Definition~3.1, p.~24]{CandelaGonzalezSanchezSzegedy2023}. They observe that
every $p$-homogeneous nilspace is weakly $p$-homogeneous, as a direct consequence of their Lemma~3.2, and
ask whether the converse holds \cite[the sentence before Lemma~3.2, and Question~3.4,
p.~24]{CandelaGonzalezSanchezSzegedy2023}. A compact nilspace is sub-abelian of order at most $k$ if it
has an injective continuous morphism into a compact second-countable abelian group nilspace of step at
most $k$ \cite[Definition~5.13, p.~48]{CandelaGonzalezSanchezSzegedy2023}, and they ask whether every
finite $p$-homogeneous $k$-step nilspace is sub-abelian of order at most $k$
\cite[Question~5.18, p.~51]{CandelaGonzalezSanchezSzegedy2023}, as a question about finite structures
through whose answer their Question~1.11, whether the $k$-th Host--Kra factor of an ergodic
$\F_p^\omega$-system is always an Abramov system of order at most $k$, might be answered for general $k$
\cite[Question~1.11, p.~8, and p.~51]{CandelaGonzalezSanchezSzegedy2023}. They answer Question~1.11
affirmatively for $k\le p+1$ \cite[Theorem~1.12, p.~9]{CandelaGonzalezSanchezSzegedy2023}. Jamneshan,
Shalom and Tao prove that a certain finite $2$-homogeneous $5$-step nilspace $X_{5,1}$ has no injective
nilspace morphism into a $5$-step compact filtered abelian group and call this a negative answer to
Question~5.18 for $p=2$, $k=5$; in the same place they state that Question~5.18 was answered
affirmatively for $k\le p+1$ and that, as noted by Candela, Gonz\'alez-S\'anchez and Szegedy, an
affirmative answer for given $p$ and $k$ would imply Conjecture~1.2, hence Conjectures~1.3 and~1.1, for
those $p$ and $k$ \cite[Proposition~4.5 and the text after it, p.~29]{JamneshanShalomTao2026}.

In this paper a nilspace on a set $X$ is a cube structure closed under composition with discrete cube
morphisms, ergodic, and with corner completion (\cref{def:nilspace}); uniqueness of the completion is not
part of the definition, and $X$ may be empty. A $k$-step nilspace, in the sense of \cref{def:nilspace}, is
one of step at most $k$. Homogeneity and weak homogeneity are those of
\cref{def:homogeneous}, filtrations and group nilspaces those of \cref{def:filtration}, and a
filtration $G$ of an abelian group with $G_{k+1}=0$ is said to have degree at most $k$.

\subsection{Main results}\label{sec:intro-results}

The main results fall into three groups: the failure of the strong inverse conjecture over $\F_p^n$ and
of its analogue over $(\Zm{p^2})^n$, with explicit constants and the random families behind them
(\cref{thm:field,thm:dimension,cor:strong-inverse,thm:recovery}); weak homogeneity
(\cref{thm:weak}); and the structure of finite $p$-homogeneous nilspaces
(\cref{thm:thresholds,thm:twisted}).

\paragraph{The strong inverse conjecture.} For a prime $p$ let $\Brec j$, for $j\in\N$ with $j\ge1$, be
defined by $\Brec j=p\,2^{j-p}$ if $j\ge p$ and $\Brec j=2^{j-1}+\sum_{m=2}^{p-1}\frac{\binom pm}p\,\Brec{m+j-1}$ if
$j<p$ (the indices $m+j-1$ exceed $j$), and put $\Srec=\sum_{i=1}^{p-1}\frac{\binom pi}p\,2^{i-1}$, where
$\binom pi/p\in\N$ for $0<i<p$. For $k,M\in\N$ put
\[
\Ccb pk=\frac p4\Bigl(2^{p+k+1}\bigl(1+\Brec1\Srec\bigr)+p(p-1)\,2^{k+2}\Bigr),\qquad
\cfl pk=\frac1{2\bigl(2+2^{k+2}\Ccb pk\bigr)},
\]
\[
r_M=M+2k+4,\qquad \pexp M=\sum_{d=0}^{k-1}(d+1)(2k+4)\,r_M^{\,d},\qquad
\Thr M=8\bigl(1+2\Ccb pk\bigr)^2(M+1)^2\,r_M\,p^{\,r_M+5\pexp M}.
\]
For $q,n,M\in\N$ with $q\ge1$, a tuple $h=(h_i)_{i\in\nset M}\in((\Zm q)^n)^M$ of $M$ directions and
$a\in(\Zm q)^M$ write $a\cdot h=\sum_{i\in\nset M}a_ih_i$.

\begin{theorem}\label{thm:field}
Let $p$ be a prime and $k\in\N$, and let either $q=p$ and $k\ge p+3$, or $q=p^2$ and $k\ge2$. For
$M,n\in\N$ and $c,\eta\in\R$ we say that $f\colon(\Zm q)^n\to\C$ has properties (1) to (4) if the
following hold.
\begin{enumerate}[label=(\arabic*)]
\item $\abs{f(x)}=1$ for every $x$.
\item There is a non-classical polynomial $P_0\colon(\Zm q)^n\to\T$ of degree at most $k$ with
  $1/p\le\bigl\lvert\Ex_xf(x)\,\cj{\ee(P_0(x))}\bigr\rvert$.
\item $1/p\le\gnorm f{k+1}$.
\item There is a finite set $H\subseteq((\Zm q)^n)^M$ with $(1-\eta)\,q^{nM}\le\card H$ such that for
  every $h\in H$, every $m\in\N$ with $1\le m\le M$, every non-classical polynomial
  $P\colon(\Zm q)^n\to\T$ of degree at most $k$ with $1/m\le\bigl\lvert\Ex_xf(x)\,\cj{\ee(P(x))}\bigr\rvert$
  and every map $F\colon\C^{(\Zm q)^M}\to\C$,
  \[
  \frac cm\le\Ex_{x\in(\Zm q)^n}\bigl\lvert\ee(P(x))-F\bigl((f(x+a\cdot h))_{a\in(\Zm q)^M}\bigr)\bigr\rvert.
  \]
\end{enumerate}
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item For every $M\in\N$ and every $\eta\in\R$ with $\eta>0$ there is $n_0\in\N$ such that for every
  $n\ge n_0$ there is $f\colon(\Zm q)^n\to\C$ with properties (1) to (4) for $c=\cfl pk$.
\item $2^{-(p^2+4p+2k+2)}\le\cfl pk\le2^{-(2k+5)}$, and for every $M\in\N$, every $\eta\in\R$ and every
  $n\in\N$ with $\Thr M\le\eta\,p^n$ there is $f\colon(\Zm q)^n\to\C$ with properties (1) to (4) for
  $c=\cfl pk$.
\end{enumerate}
\end{theorem}
% Lean: JointFailurePrimeField, JointFailurePrimeSquare, jointFailurePrimeField, jointFailurePrimeSquare (P0018Explicit/Joint.lean), thm_joint_field, thm_joint_square, cor_field_eventual, cor_square_eventual (P0018Explicit/Theorems.lean), binomialRecurrence, cubeCorrelationConstant, failureConstant, cubeParameterExponent (B0133/Statements/Main.lean), Statements.IsNonclassicalPoly, gowersNorm (B0057/Statements/Main.lean)

Here $\Zm p=\F_p$. In particular $\cfl pk>0$ and $2^{-(p^2+4p+2)}4^{-k}\le\cfl pk\le2^{-5}4^{-k}$, so that
(a) gives, for each such $p$ and $k$, a constant $c>0$ chosen before $M$ and $\eta$.
% Lean: failureConstant_pos (B0133/Main.lean), cor_failureConstant_four (P0018Explicit/Theorems.lean), Statements.StrongInverseFailsPrimeFieldInvPrime, Statements.StrongInverseFailsPrimeSquareInvPrime (B0131/Statements/Main.lean), R0321, R0322 (B0131/Verify.lean), thm_field, thm_square (P0018Translate/Theorems.lean)
For $\eta>0$ the condition $\Thr M\le\eta\,p^n$ holds if and only if
$r_M+5\pexp M+\log_p\bigl(8(1+2\Ccb pk)^2(M+1)^2r_M/\eta\bigr)\le n$, and if and only if $n_0\le n$ for
$n_0=\max\{0,\lceil\log_p(\Thr M/\eta)\rceil\}$; with this $n_0$, (b) gives (a).
% Lean: mul_pow_le_iff_logb, threshold_iff_logb, thresholdValue, cor_threshold_least (P0018Explicit/Joint.lean), eventually_threshold (P0018Explicit/Theorems.lean)
For $M=0$ and $\eta>0$, and for $\eta\ge1$, property (4) holds for every $f$, every $k$ and every $c$, also with $\Zm q$
for any $q\ge1$, since for $M=0$ no $m$ qualifies and the set whose only element is the empty tuple is
large enough, and for $\eta\ge1$ the empty set is allowed; in these ranges \cref{thm:field} says nothing
beyond properties (1) to (3) and the bounds on $\cfl pk$.
% Lean: cor_prime_field_zero, cor_prime_square_zero, cor_prime_field_large_eta, cor_prime_square_large_eta (P0018/Corollaries.lean)
Since $p^{-3/2}\le1/p$, (b) holds also with the bounds of (2) and (3) weakened to
\begin{equation}\label{eq:original-member}
p^{-3/2}\le\bigl\lvert\Ex_xf(x)\,\cj{\ee(P_0(x))}\bigr\rvert\quad\text{and}\quad p^{-3/2}\le\gnorm f{k+1},
\end{equation}
and \cref{sec:failure} gives a direct proof of this weaker form, without the constant translates used for (b).
% Lean: Statements.ExplicitFailurePrimeField, Statements.ExplicitFailurePrimeSquare (B0133/Statements/Main.lean), R0325, R0326 (B0133/Verify.lean), explicitFailure_of_admissible (B0133/ExplicitFailure.lean), thm_explicit_field, thm_explicit_square, cor_explicit_field_of_joint, cor_explicit_square_of_joint (P0018Explicit/Theorems.lean), rpow_neg_three_halves_le_inv (P0018Explicit/Joint.lean)

The threshold on $n$ can be replaced by a dimension polynomial in $M$.

\begin{corollary}\label{thm:dimension}
Let $p$, $k$ and $q$ be as in \cref{thm:field}, let $\gamma\in\N$ with $(1+2\Ccb pk)^2\le2^\gamma$ and put
$D=5k^2(2k+4)^k+4k+14+\gamma$. Then for every $M\in\N$, every $\eta\in\R$ and every $n\in\N$ with
$p^{D(M+1)^{k-1}}\le\eta\,p^n$ there is $f\colon(\Zm q)^n\to\C$ with properties (1) to (4) of
\cref{thm:field} for $c=\cfl pk$.
\end{corollary}
% Lean: DimensionPrimeField, DimensionPrimeSquare, dimensionPrimeField, dimensionPrimeSquare (P0018Explicit/Dimension.lean), thm_dimension_field, thm_dimension_square (P0018Explicit/Theorems.lean)

Such $\gamma$ exist, so there are $c>0$ and $D\in\N$, depending only on $p$ and $k$, with this conclusion
for every $\eta>0$; with $p^{-3/2}\le1/p$ the same holds with both bounds $1/p$ of properties (2) and (3) replaced by
$p^{-3/2}$.
% Lean: exists_gamma, dimensionPrimeField_exists, dimensionPrimeSquare_exists (P0018Explicit/Dimension.lean), rpow_neg_three_halves_le_inv (P0018Explicit/Joint.lean), cor_dimension_field_weak, cor_dimension_square_weak (P0018Explicit/Theorems.lean)
For all $p,X,n\in\N$ with $p>1$ and every $\eta>0$ with $X+\log_p(1/\eta)\le n$ we have $p^X\le\eta\,p^n$; so
for $\eta>0$ \cref{thm:dimension} holds also with the condition $D(M+1)^{k-1}+\log_p(1/\eta)\le n$.
% Lean: pow_le_of_logb_le (P0018Explicit/Joint.lean), cor_dimension_field_log, cor_dimension_square_log (P0018Explicit/Theorems.lean)

With $f$ valued in $\mathbb D=\{z\in\C:\abs z\le1\}$, as in the conjecture, \cref{thm:field}(b) gives the
following.

\begin{corollary}\label{cor:strong-inverse}
Let $p$, $k$ and $q$ be as in \cref{thm:field}, and let $\varepsilon(m)=\cfl pk/(2(m+1))$ for $m\in\N$. Then
$\varepsilon$ is positive and strictly decreasing, and for all $M,n\in\N$ with $\Thr M\le p^n/4$ there is
$f\colon(\Zm q)^n\to\mathbb D$ with $1/p\le\gnorm f{k+1}$ such that every finite set
$H\subseteq((\Zm q)^n)^M$ with the following property has $\card H\le q^{nM}/4<q^{nM}/2$: for every
$h\in H$ there are $m\in\N$ with $1\le m\le M$, a non-classical polynomial $P\colon(\Zm q)^n\to\T$ of
degree at most $k$ with $1/m\le\bigl\lvert\Ex_xf(x)\,\cj{\ee(P(x))}\bigr\rvert$, and a map
$F\colon\mathbb D^{(\Zm q)^M}\to\C$ with
$\Ex_x\bigl\lvert\ee(P(x))-F\bigl((f(x+a\cdot h))_{a\in(\Zm q)^M}\bigr)\bigr\rvert\le\varepsilon(m)$.
\end{corollary}
% Lean: cor_strong_inverse_field, cor_strong_inverse_square (P0018Explicit/Theorems.lean)

\begin{proof}
Since $\cfl pk>0$, $\varepsilon$ is positive and strictly decreasing. Take $f$ and the set $H_0$ of
property (4) from \cref{thm:field}(b) with $\eta=1/4$; then $1/p\le\gnorm f{k+1}$, and $\abs{f(x)}=1$ places
$f$ in $\mathbb D$. No $h\in H_0$ lies in $H$, since property (4) for the extension of $F$ by $0$ to
$\C^{(\Zm q)^M}$, which agrees with $F$ on the tables of $f$, would give $c/m\le\varepsilon(m)<c/m$ with
$c=\cfl pk$. Hence $\card H\le q^{nM}-\card{H_0}\le q^{nM}/4$.
\end{proof}

Since for every $M$ there is $n$ with $\Thr M\le p^n/4$, there are a positive strictly decreasing
$\varepsilon$ and, for every $M$, some $n$ and $f$ as in \cref{cor:strong-inverse}; for $q=p$, $\eta=1/p$
and this $\varepsilon$, Conjecture~1.3 of Jamneshan, Shalom and Tao in the $L^1$ reading therefore fails
for every $k\ge p+3$; the maps $F$ of the corollary are not required to be Lipschitz.
% Lean: cor_strong_inverse_field, cor_strong_inverse_square (P0018Translate/Theorems.lean), eventually_threshold (P0018Explicit/Theorems.lean)
For $M\ge p$ the polynomial $P_0$ of property (2) qualifies in property (4) with $m=p$; so in
\cref{thm:field}(b) there are $f$, $P_0$ and $H$ with properties (1) to (4) for $c=\cfl pk$ such that, if $p\le M$,
$\cfl pk/p\le\Ex_x\abs{\ee(P_0(x))-F((f(x+a\cdot h))_a)}$ for every $h\in H$ and every map $F$.
% Lean: cor_field_phase, cor_square_phase (P0018Explicit/Theorems.lean)

For a prime $p$ and $k,n\in\N$ let $\Trip{\F}{p,k,n}$ be the set of triples $T=(U,Y,W)$ of maps
$U,W\colon\F_p^n\to\Zm{p^2}$ and $Y\colon\F_p^n\to\F_p$ such that $\tc{p^2}\circ U$ is a non-classical
polynomial of degree at most $p+1$, $Y$ lies in the subgroup of the additive group of maps
$\F_p^n\to\F_p$ generated by the maps $x\mapsto\prod_{l\in\nset e}(A_l(x)+c_l)$ with $e\in\N$,
$e\le k\tm p\tm1$, additive maps $A_l\colon\F_p^n\to\F_p$ and $c_l\in\F_p$, and $\tc{p^2}\circ W$ is a
non-classical polynomial of degree at most $k$. Let $\Trip{\square}{p,k,n}$ be the set of triples
$T=(U,Y,W)$ of maps $U,W\colon(\Zm{p^2})^n\to\Zm{p^2}$ and $Y\colon(\Zm{p^2})^n\to\F_p$ such that $U$ is a
non-classical polynomial of degree at most $1$, $Y=\red\circ\ell$ for a non-classical polynomial
$\ell\colon(\Zm{p^2})^n\to\Zm{p^2}$ of degree at most $k\tm1$, and $W$ is a non-classical polynomial of
degree at most $k$. For such a triple let $V_T=(U,Y,W)$, a map into $\RT p=\Zm{p^2}\times\Zm p\times\Zm{p^2}$,
and $f_T(x)=\ee\bigl(\tc{p^2}(W(x))+\tc p(\dig(U(x))\,Y(x))\bigr)$, where $\dig(u)$ is the second base-$p$
digit of $\val u$ (\cref{def:phase}). For $q\ge1$, $f\colon(\Zm q)^n\to\C$ and a tuple $h\in((\Zm q)^n)^M$
of $M$ directions the table of translates is $\tabl fh(x)=(f(x+a\cdot h))_{a\in(\Zm q)^M}$; it has $q^M$
entries, possibly repeated. For $C,\varepsilon\in\R$ we write $\TA_k(C,\varepsilon;f,h)$ if every
non-classical polynomial $P\colon(\Zm q)^n\to\T$ of degree at most $k$ and every map
$F\colon\C^{(\Zm q)^M}\to\C$ satisfy
\[
\Bigl\lvert\Ex_xf(x)\,\cj{\ee(P(x))}\Bigr\rvert\le C\,\Ex_x\bigl\lvert\ee(P(x))-F(\tabl fh(x))\bigr\rvert+\varepsilon,
\]
and $\TR(f,h)$ if for every map $P\colon(\Zm q)^n\to\T$ there is a map $F\colon\C^{(\Zm q)^M}\to\C$ with
$F(\tabl fh(x))=\ee(P(x))$ for every $x$.

\begin{theorem}\label{thm:recovery}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $k\in\N$ with $k\ge p+3$. There are $\Capp,c_0,C_0\in\R$ with $\Capp>0$, $c_0>0$ and $C_0>0$ and
  $n_1\in\N$ such that for all $n,M\in\N$ with $n\ge n_1$ the following hold, where $(T,h)$ ranges over
  $\Trip{\F}{p,k,n}\times(\F_p^n)^M$.
  \begin{enumerate}[label=(\roman*)]
  \item If $M\le c_0\,n^{1/(k-1)}$, then $\TA_k(\Capp,p^{-n/4};f_T,h)$ fails for at most
    $p^{-n/4}\,\card{\Trip{\F}{p,k,n}}\,p^{nM}$ pairs $(T,h)$.
  \item If $C_0\,n^{1/(k-1)}\le M$, then $\TR(f_T,h)$ fails for at most
    $p^{-n/4}\,\card{\Trip{\F}{p,k,n}}\,p^{nM}$ pairs $(T,h)$.
  \end{enumerate}
\item Let $k\in\N$ with $k\ge3$. There are $\Capp,c_0,C_0\in\R$ with $\Capp>0$, $c_0>0$ and $C_0>0$ and
  $n_1\in\N$ such that for all $n,M\in\N$ with $n\ge n_1$ statements (i) and (ii) of (a) hold with
  $\F_p$ replaced by $\Zm{p^2}$, $\Trip{\F}{p,k,n}$ by $\Trip{\square}{p,k,n}$ and $p^{nM}$ by $p^{2nM}$.
\end{enumerate}
\end{theorem}
% Lean: Statements.primeFieldTriples, Statements.primeSquareTriples, Statements.tripleFunction, Statements.residueCircle, Statements.secondDigitModP, Statements.translateTable, Statements.TranslateApproximation, Statements.TranslateRecovery (B0115/Statements/Main.lean), translateThresholdPrimeField, translateThresholdPrimeSquare (B0115/Main.lean), thm_recovery_field, thm_recovery_square (P0018Dimension/Theorems.lean)

Since $(\F_p^n)^M$ has $p^{nM}$ elements and $((\Zm{p^2})^n)^M$ has $p^{2nM}$, \cref{thm:recovery} bounds by
$p^{-n/4}$ the probability of each failure, where the probability is taken over a uniformly chosen triple
$T$ of $\Trip{\F}{p,k,n}$ (of $\Trip{\square}{p,k,n}$ in (b)) and an independent uniform ordered tuple $h$ of
directions.
% Lean: card_fun_fun, card_fun_fun_sq (B0115/Transfer.lean)
In (ii) the map $F$ is an arbitrary map on the tables of translates, and every map $P$ of any degree is
recovered. Part (i) of (b) holds also for $k=2$ \eqref{eq:barrier-square}. \Cref{prop:random-field} gives
the approximation estimate for all $M,n$ and, for every $M_0$ with $1\le M_0\le M$, a recovery estimate
in terms of the first $M_0$ directions; the observation following it extends the latter to $M_0=0$.

\paragraph{Weak homogeneity.} The next theorem answers Question~3.4 of Candela, Gonz\'alez-S\'anchez and
Szegedy and gives a criterion for $k$-step nilspaces that uses only $k$-cubes.

\begin{theorem}\label{thm:weak}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Every weakly $p$-homogeneous nilspace is $p$-homogeneous.
\item Let $k\in\N$ and $N$ a $k$-step nilspace on a set $X$. Then $N$ is $p$-homogeneous if and only if
  $N$ is weakly $p$-homogeneous in dimension $k$, that is, if and only if every $k$-cube $c$ of $N$ has a
  morphism $f\colon\Dg1{\F_p^k}\to N$ with $f(v)=c(v)$ for every $v\in\cube k$.
\end{enumerate}
\end{theorem}
% Lean: Statements.WeaklyHomogeneousNilspaces, Statements.HomogeneousStepNilspaces (B0058/Statements/Main.lean), weaklyHomogeneousNilspaces, homogeneousStepNilspaces (B0058/Homogeneity/Main.lean), R0122, R0123 (B0058/Verify.lean), thm_weakly_homogeneous, thm_step_homogeneous (P0018Homogeneous/Theorems.lean), cor_homogeneity_forms (P0018Homogeneous/Corollaries.lean)

Part (a) has no hypothesis on the step and none of finiteness.

\paragraph{Finite \texorpdfstring{$p$}{p}-homogeneous nilspaces.} The next theorem gives the exact steps up
to which finite $p$-homogeneous nilspaces are isomorphic to group nilspaces of filtrations of abelian
groups and have injective morphisms into $\Dg kA$ for abelian groups $A$.

\begin{theorem}\label{thm:thresholds}
Let $p$ be a prime and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $k\le p+1$ if and only if for every finite non-empty set $X$ and every $k$-step $p$-homogeneous
  nilspace $N$ on $X$ there are an abelian group $A$, a $p$-homogeneous filtration $G$ of $A$ with
  $G_{k+1}=0$, and a bijection $e\colon X\to A$ that is a cube isomorphism $N\to\Df G$.
\item $k\le p+2$ if and only if for every finite set $X$ and every $k$-step $p$-homogeneous nilspace $N$
  on $X$ there are an abelian group $A$ and an injective map $f\colon X\to A$ that is a morphism
  $N\to\Dg kA$; for $k\le p+2$ the group $A$ can moreover be taken finite.
\end{enumerate}
\end{theorem}
% Lean: Statements.HomogeneousNilspaceStepThresholds (B0119/Statements/Main.lean), homogeneousNilspaceStepThresholds, isIsomorphism_filtered_iff_le_add_one, injective_isMorphism_degree_iff_le_add_two (B0119/Threshold/Main.lean), R0285 (B0119/Verify.lean), thm_thresholds (P0018Twisted/Theorems.lean), Statements.HomogeneousNilspacesOfStepAtMostPrimeSucc, Statements.SubabelianHomogeneousNilspaces, IsFiltration, IsHomogeneousFiltration, CubeStructure.filtered, CubeStructure.IsIsomorphism (B0063/Statements/Main.lean), CubeStructure.degree (B0058/Statements/Main.lean), homogeneousNilspacesOfStepAtMostPrimeSucc (B0063/Abelian/Main.lean), subabelianHomogeneousNilspaces (B0063/Subabelian/Main.lean), R0133, R0134 (B0063/Verify.lean), thm_abelian, thm_subabelian (P0018Structure/Theorems.lean), cor_subabelian_finite, addCircle_rat_nsmul_eq_zero, pi_addCircle_rat_nsmul_eq_zero, isMorphism_degree_comp (P0018Structure/Supplement.lean), cor_subabelian_circle, isMorphism_degree_restrict (P0018Structure/Corollaries.lean), eq_bot_of_isIsomorphism, isMorphism_degree_of_isIsomorphism (B0119/Threshold/Main.lean), transportNilspace, isIsomorphism_transportNilspace, isStep_transportNilspace, isIsomorphism_trans, isStep_of_le (B0119/Nilspace/Transport.lean), cor_not_abelian, cor_not_subabelian, cor_twisted_one_subabelian, thm_twisted (P0018Twisted/Theorems.lean)

In (a) the nilspace is not assumed to be a group nilspace; for $k\le p+1$, $A$, $G$ and $e$ can be chosen so that moreover $p^{\fl{(k+p-2)/(p-1)}}a=0$ for
every $a\in A$, since $p^{\cexp p1{k+1}}a\in G_{k+1}=0$ for $a\in A=G_1$ by \cref{prop:homog-filtration}(b)
and $\cexp p1{k+1}=\fl{(k+p-2)/(p-1)}$ \eqref{eq:ceilexp}.
% Lean: cor_abelian_exponent (P0018Structure/Corollaries.lean)
Unlike sub-abelianity of order at most $k$ in the sense of
\cite[Definition~5.13, p.~48]{CandelaGonzalezSanchezSzegedy2023}, recalled in \cref{sec:intro-nilspaces},
the injective morphism of (b) involves no topology on $A$. For $k\le p+2$ the finite group $A$
of (b), with the discrete topology, is a compact second-countable topological group, and $f$ is continuous
for the discrete topology on $X$.
% Lean: cor_subabelian_finite_topology (P0018Structure/Supplement.lean)
The converse implications of \cref{thm:thresholds} are witnessed by the following explicit nilspaces on
$\F_p^3$. Let $\Hsq p$ be the filtration of $\Zm{p^2}$ with $\Hsq p_i=\Zm{p^2}$ for $i\le2$,
$\Hsq p_i=p\,\Zm{p^2}$ for $3\le i\le p+1$ and $\Hsq p_i=0$ for $i\ge p+2$, let
$\Gtw pb=\degF{\F_p}b\times\Hsq p\times\degF{\F_p}{p+1+b}$ be the product family on
$\F_p\times\Zm{p^2}\times\F_p$ (\cref{def:degfilt,def:prodquot}), let
$\twm p(x,y,z)=\bigl(x,\ \val y\bmod p,\ z-x\fl{\val y/p}\bigr)$, both natural numbers read in $\F_p$, and
let $\Tw pb$ be the cube structure on $\F_p^3$ whose $n$-cubes are the maps $\twm p\circ q$ with
$q\in\cubes{\Df{\Gtw pb}}n$.

\begin{theorem}\label{thm:twisted}
Let $p$ be a prime and $b\in\N$ with $b\ge1$. There is a nilspace $N$ on $\F_p^3$ whose cube structure is
$\Tw pb$, with the following properties.
\begin{enumerate}[label=(\arabic*)]
\item $N$ is $(p+1+b)$-step and not $(p+b)$-step.
\item $N$ is $p$-homogeneous.
\item For every abelian group $A$, every filtration $G$ of $A$ and every bijection $e\colon\F_p^3\to A$,
  $e$ is not a cube isomorphism $\Tw pb\to\Df G$.
\item If $b\ge2$, then for every abelian group $A$ no map $f\colon\F_p^3\to A$ that is a morphism
  $\Tw pb\to\Dg{p+1+b}A$ is injective.
\end{enumerate}
\end{theorem}
% Lean: Statements.TwistedProductNilspaces, zmodSquareFiltration, twistFiltration, twistMap, imageCubeStructure, twistedCubes (B0119/Statements/Main.lean), twistedProductNilspaces (B0119/Threshold/Main.lean), R0284 (B0119/Verify.lean), thm_twisted (P0018Twisted/Theorems.lean)

Accordingly, for every $k\ge p+2$ there is a nilspace on $\F_p^3$ whose cube structure is $\Tw p{k-p-1}$, which is
$k$-step and not $(k-1)$-step and $p$-homogeneous, and for which no bijection $e$ onto an abelian group $A$ is a
cube isomorphism onto $\Df G$ for a filtration $G$ of $A$ (from (1) to (3) with $b=k-p-1$); for every $k\ge p+3$
there is such a nilspace that moreover has no injective morphism into $\Dg kA$ for any abelian group $A$ (from (1),
(2) and (4)). They witness the converse implications of \cref{thm:thresholds} on $p^3$ points, with step exactly $k$.
% Lean: cor_not_abelian_exact, cor_not_subabelian_exact (P0018Twisted/Corollaries.lean)
In (3) the filtration $G$ is not assumed to be $p$-homogeneous or of bounded degree. For $b=1$
the cube structure $\Tw p1$ has an injective morphism into $\Dg{p+2}A$ for some abelian group $A$ (by
\cref{thm:thresholds}(b), since $N$ is $(p+2)$-step and $p$-homogeneous by (1) and (2)), while by (3) it is
isomorphic to the group nilspace of no filtration of an abelian group.
% Lean: cor_twisted_one_subabelian (P0018Twisted/Theorems.lean)
For $p=2$ and $b=2$ the corresponding nilspace and its two properties are due to Jamneshan, Shalom and
Tao \cite[Propositions~4.3 and~4.5 and Remark~4.6, pp.~27--31]{JamneshanShalomTao2026}.

\subsection{Comparison with earlier work}\label{sec:intro-comparison}

\Cref{tab:earlier} lists, for each main result, the earlier work that bears on it most directly and what
that work states; for \cref{thm:twisted} it is given after the theorem.

\begin{table}[ht]
\centering\small
\caption{Main results and the earlier work on them}\label{tab:earlier}
\begin{tabular}{@{}p{0.15\textwidth}p{0.27\textwidth}p{0.52\textwidth}@{}}
\hline
Result & Earlier work & What it states\\
\hline
\Cref{thm:field}, $q=p$ & \cite[Theorem~1.6, p.~5, and p.~6]{JamneshanShalomTao2026} & Conjecture~1.3
fails for $p=2$, $k=5$; the complete range of $(p,k)$ is open, $p=2$, $k=4$ is unresolved, and
monotonicity in $k$ is not established.\\
\Cref{thm:field}, $q=p^2$ & \cite[Theorems~1.10 and~1.11, p.~9]{JamneshanShalomTao2026Towers},
\cite[Theorem~1.3, p.~5]{Milicevic2026} & On finite abelian groups of bounded exponent, among them
$(\Zm{p^2})^n$, an inverse theorem with polynomials of degree at most $k$, derived from the theorem that
for a discrete countably infinite abelian acting group of bounded exponent every ergodic system of order
at most $k$ is a factor of an Abramov system of order at most $k$; for $U^4$ on $(\Zm{2^d})^n$, $d$ fixed,
a quasipolynomial inverse theorem with a cubic polynomial into $\T$.\\
\Cref{thm:recovery} & \cite[Remark~5.1, p.~32]{JamneshanShalomTao2026} & The counterexample $\ee(S)$ for
a uniformly random cube $(Q,S)$ of their nilspace $X_{5,5}$ over $\F_2^n$.\\
\Cref{thm:weak}(a) & \cite[Remark~3.3, Question~3.4, p.~24, Theorem~3.8,
p.~28]{CandelaGonzalezSanchezSzegedy2023} & The converse question; the equivalence is readily seen for
$p=2$ and holds for $2$-step nilspaces, details omitted, and is proved for group nilspaces.\\
\Cref{thm:weak}(b) & \cite[the sentence before Lemma~3.2, p.~24, Propositions~2.12 and~3.12, pp.~15,
31]{CandelaGonzalezSanchezSzegedy2023} & Every $p$-homogeneous nilspace is weakly $p$-homogeneous;
criteria in a dimension $M(p,k)$: through the morphisms of their Definition~2.10, and through elementary
abelian structure groups with lifting of morphisms $\Dg1{(\Zm p)^M}\to X_i$ into the factors.\\
\Cref{thm:thresholds}(a) & \cite[Theorem~1.8, p.~7, Proposition~4.10, p.~40, Remark~4.12,
p.~42]{CandelaGonzalezSanchezSzegedy2023} & For $k\le p$ a compact $p$-homogeneous $k$-step nilspace is
a product $\prod_{\ell=1}^k\Dg\ell{(\Zm p)^{a_\ell}}$; for compact finite-rank $(p+1)$-step ones
$X\times\Dg p{(\Zm p)^m}$ is an abelian group nilspace for some $m$; for $k>p+1$ they cannot rule out that
all $p$-homogeneous nilspaces are abelian group nilspaces.\\
\Cref{thm:thresholds}(b) & \cite[Question~5.18, p.~51]{CandelaGonzalezSanchezSzegedy2023},
\cite[Proposition~4.5, p.~29]{JamneshanShalomTao2026} & The question for every $k$; for $p=2$, $k=5$ a
finite $2$-homogeneous $5$-step nilspace with no injective morphism into a $5$-step compact filtered
abelian group.\\
\hline
\end{tabular}
\end{table}

\paragraph{The phase and the strong inverse conjecture.} The function of \cref{thm:field} is
$f=\ee(\ph p\circ V)$ for a member $V$ of an admissible family (\cref{def:admissible}) with values in
$\RT p$, where $\ph p(u,v,w)=\tc{p^2}(w)+\tc p(\dig(u)\,v)$ (\cref{def:phase}). Over $\F_p$ the
coordinate $u$ is such that $\tc{p^2}\circ u$ is a non-classical polynomial of degree at most $p+1$, the
coordinate $v$ is the reduction of a map of $p$-adic degree $k-p-1$, and $\tc{p^2}\circ w$ is a
non-classical polynomial of degree at most $k$ (\cref{prop:field-family}). In Lemma~4.2 Jamneshan,
Shalom and Tao describe, under the hypotheses of their Lemma~4.1, for classical quadratic polynomials
$Q=(Q_1,Q_2)$ on $\F_2^n$ and a cubic polynomial $R$ into $\Zm4$ with $2R=Q_1/2$ modulo $1$, the coset of
$S$ in that lemma as $\bar R\,Q_2/2$, where $\bar a=1$ for $a\equiv2,3$ and $\bar a=0$ for $a\equiv0,1$
modulo $4$, plus the polynomials of degree at most $5$ with values in $2^{-r}\Z/\Z$
\cite[Lemma~4.2, p.~26]{JamneshanShalomTao2026}, and their Remark~5.1 samples a uniform cube $(Q,S)$ of
$X_{5,5}$ in this way and uses $\ee(S)$ as the counterexample \cite[Remark~5.1, p.~32]{JamneshanShalomTao2026};
the phase of their Remark~5.1 has the shape of the phase of this paper at $p=2$. Their Lemma~5.2 gives a
lower bound, independent of $n$ and without a numerical value, for $\gnorm{\ee(S)}6$, and they sketch why
$X_{5,1}$ in place of $X_{5,5}$ gives no counterexample \cite[Lemma~5.2, p.~32, and Remark~5.10,
pp.~51--52]{JamneshanShalomTao2026}. The construction of this paper works for every prime $p$, through the
admissible families (\cref{prop:field-family,prop:square-family}), the cube correlation bound under the two
conditions $k+1\le pa+b$ and $k+1\le a+pb$ (\cref{prop:ccb}) and the failure theorem for every admissible
family (\cref{thm:admissible}); it gives every $k\ge p+3$ over $\F_p^n$ and every $k\ge2$ over $(\Zm{p^2})^n$. The facts on
non-classical polynomials of the form $x\mapsto\cdv{R(x)}{p^{j+1}}$ that the construction uses in place
of Lemma~1.7 of Tao and Ziegler \cite[Lemma~1.7, p.~3]{TaoZiegler2012} are proved in \cref{sec:calculus}
(\cref{lem:padic-closure,prop:binomial-products}).

\paragraph{Weak homogeneity.} The criteria in a bounded dimension of Candela, Gonz\'alez-S\'anchez and
Szegedy, Propositions~2.12 and~3.12, have
$M(p,k)$ given as $p^{k+2}$ in the proofs \cite[proof of Proposition~2.12, p.~16, and Section~2.2,
p.~17]{CandelaGonzalezSanchezSzegedy2023}, Proposition~3.12 taking its backward implication from
Proposition~2.4 \cite[p.~32]{CandelaGonzalezSanchezSzegedy2023}; \cref{thm:weak}(b) takes the dimension $k$
and asks only that $k$-cubes extend to morphisms on $\F_p^k$.

\paragraph{Finite \texorpdfstring{$p$}{p}-homogeneous nilspaces.} For finite nilspaces,
\cref{thm:thresholds}(a) removes the factor $\Dg p{(\Zm p)^m}$ from Proposition~4.10 of Candela,
Gonz\'alez-S\'anchez and Szegedy at $k=p+1$; \cref{thm:twisted} rules out, for finite nilspaces, the possibility raised in
their Remark~4.12. The forward implication of \cref{thm:thresholds}(b) for step at most $p+1$ is due to them
\cite[Theorem~1.8, p.~7, and Proposition~4.10, p.~40]{CandelaGonzalezSanchezSzegedy2023}, and
\cref{thm:thresholds}(b) answers their Question~5.18 for every prime $p$ and every $k$ in algebraic form,
with injective morphisms into $\Dg kA$ for an abelian group $A$. Jamneshan, Shalom and Tao describe
Question~5.18 as asking whether every $k$-step compact $p$-homogeneous nilspace has an injective nilspace
morphism into a $k$-step compact filtered abelian group \cite[p.~29]{JamneshanShalomTao2026}. Candela,
Gonz\'alez-S\'anchez and Szegedy prove that every $k$-step compact finite-rank nilspace has a continuous
injective morphism into a $k$-step toral nilspace \cite[Theorem~1.1, p.~2]{CandelaGonzalezSanchezSzegedy2026Toral}.
The splitting theorem that the proof of \cref{thm:thresholds} uses (\cref{thm:splitting}) is the splitting
statement of their Proposition~4.3, with Lemma~4.4 and the proof after it
\cite[Proposition~4.3 and Lemma~4.4, p.~33]{CandelaGonzalezSanchezSzegedy2023}, in a formulation with
adapted bases. In the proof of their Theorem~1.12 the $k$-th Host--Kra factor is a $p$-homogeneous $k$-step
nilspace system (their Theorem~1.9), which for $k=p+1$ is an inverse limit of $p$-homogeneous $k$-step
nilspaces of finite rank, each sub-abelian by their Proposition~4.10; sub-abelianity passes to the inverse
limit (Lemma~5.17) and gives the Abramov property (Proposition~5.14) \cite[Theorem~1.9, Lemma~5.17,
Proposition~5.14 and the proof of Theorem~1.12, pp.~7--8 and 48--51]{CandelaGonzalezSanchezSzegedy2023}.

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions and the basic definitions; every other definition is given where it
is first used. Sections~\ref{sec:calculus} to~\ref{sec:recovery} prove
\cref{thm:field,thm:dimension,cor:strong-inverse,thm:recovery}, Sections~\ref{sec:nilspaces} to~\ref{sec:homogeneity} prove
\cref{thm:weak}, Sections~\ref{sec:filtered} to~\ref{sec:subabelian} prove the forward implications of
\cref{thm:thresholds}, \cref{sec:twisted} proves \cref{thm:twisted} and the converse implications, and
\cref{app:explicit} proves the estimates of the constants and the threshold.

\paragraph{Failure of the strong inverse conjecture.} The counterexample is $f=\ee(\ph p\circ V)$ for a
member $V$ of an admissible family. The cube correlation bound (\cref{prop:ccb}) bounds the correlation of
$\ee(\Theta)$, for any $\Theta$, with a function having the symmetries of the phase by a multiple of the
deviation of $\Theta$ on filtered cubes. In the exact case, every mixed difference with constant directions
of the indicated levels, length at most $k+1$ and total weight at least $k+1$, vanishes. The same holds for
the variable direction used below because all the corresponding changes of base point are bijections
(\cref{prop:filtered-diff}). The two weighted conditions $k+1\le pa+b$ and $k+1\le a+pb$ then force an
identity for the carry of the digit $\dig(u)$ that Newton's formula contradicts. Over $\F_p$ the proof takes
$a=2$ and $b=k-p-1$; for $p\ge2$ and $k\ge p+1$ the two conditions $k+1\le2p+(k-p-1)$ and
$k+1\le2+p(k-p-1)$ hold together if and only if $k\ge p+3$.
% Lean: cor_admissible_threshold (P0018/Corollaries.lean)
\Cref{sec:calculus} develops cube differences, the $p$-adic degree of integer-valued maps under products of
binomial coefficients (\cref{prop:binomial-products} and Section~\ref{sec:calculus-padic}) and the Gowers
norms with the Gowers--Cauchy--Schwarz inequality (\cref{prop:gcs}) and the invariance of the $U^{s+1}$ norm
under multiplication by a phase of degree at most $s$ (\cref{prop:phase-invariance}(c)). \Cref{sec:circle}
bounds alternating differences in prescribed filtration levels by the mean deviation on random filtered
cubes (\cref{prop:filtered-diff}). \Cref{sec:correlation} introduces the phase and proves, by averaging over
the $p^2$ constant translates $V+\trs rs$, that for every map $V$ into $\RT p$ one of them gives
$\ee(\ph p\circ(V+\trs rs))$ correlation at least $1/p$ with $\ee(\tc{p^2}\circ w\circ V)$
(\cref{prop:correlation}(a)), and proves the cube correlation bound. \Cref{sec:affine} shows that for an
affine-invariant family and a tuple with a left inverse the map sending a member to its restriction along
the tuple and to its Möbius coefficients along two cubes is surjective onto the filtered cube parameters
(\cref{prop:cube-map}). \Cref{sec:equidistribution} uses left inverses over $\Zm{p^e}$
(\cref{prop:no-left-inverse}(a)) and a second-moment argument to produce one member whose pattern law is
close to the filtered-cube law for most tuples of directions (\cref{prop:equidistribution}); adding a
constant to the member leaves the distance unchanged (\cref{lem:law-translation}). \Cref{sec:failure}
transfers the cube correlation bound to the samples (\cref{lem:pattern-transfer}), proves the failure
theorem for every admissible family with $f$ given by a constant translate of that member
(\cref{thm:admissible}), constructs the families over $\F_p$ for $k\ge p+3$ and over $\Zm{p^2}$ for $k\ge2$
(\cref{prop:field-family,prop:square-family}), and proves \cref{thm:field}; the constant of \cref{prop:ccb}
is $\Ccb pk$, from the explicit recurrence of \cref{lem:nsmul-deviation}(a).

\paragraph{The dimension and recovery.} In \cref{prop:equidistribution} the error involves twice the number
$L_s$ of cube parameters, which \cref{prop:derived-count} bounds by $p^{5\pexp M}$ for $s=k+1$ through
coordinate differences in two fresh blocks of directions; this gives the threshold $\Thr M\le\eta p^n$ of
\cref{thm:field}(b), and \cref{lem:threshold} makes it polynomial in $M$
(\cref{thm:admissible-dimension,thm:dimension}). In \cref{sec:recovery} the pair count of \cref{prop:equidistribution}(c), with a
tolerance of order $p^{-n/4}$, gives the barrier (\cref{prop:barrier-count}). Recovery holds when $x\mapsto\tabl fh(x)$ is injective; for directions
whose first $M_0$ reductions are linearly independent and for $x\ne y$, the collision equation
$\wdif xy(V)=\pdif xy(V)$ holds for a proportion of the members $V$ that product test functions of degree
$k$ bound by $p^{-\binom{M_0-1}{k-1}}$ (\cref{prop:collision,prop:recovery-count,lem:test-functions}). Both
exponents are of order $M^{k-1}$, so both regimes change at $M$ of order $n^{1/(k-1)}$
(\cref{thm:recovery}).

\paragraph{Weak homogeneity.} \Cref{sec:nilspaces} recalls the cube calculus of nilspaces, the relations
$\sim_s$ and the factors $\fac Ns$ (\cref{prop:factor}). \Cref{sec:polymaps} rewrites homogeneity in terms of
polynomial maps (\cref{prop:polymaps,lem:weak-factor}). \Cref{sec:lattice} studies maps $\Z^n\to A$ of
bounded degree into an abelian group, their periodisation, and their extension from slabs and boxes
(\cref{prop:slab-gluing,prop:box-extension}). \Cref{sec:structure} introduces the structure group of a
finite-step nilspace, whose action makes the fibres of the factor map torsors
(\cref{prop:structure-group,prop:torsor}), lifts polynomial maps from the factor (\cref{prop:lifting}),
extends cubes to morphisms on $\Z^n$ (\cref{thm:extension-cubes}), and shows that weak homogeneity in the top
dimension makes the structure group $p$-torsion (\cref{prop:torsion}). The period differences of a lift of a
homogeneous map are polynomial maps into the structure group, and \cref{sec:homogeneity} lowers their degree
step by step, correcting the lift by interpolation from three planes (\cref{prop:three-planes,prop:pdd-descent}), until the
lift is periodic (\cref{prop:periodic-lifts}); this gives homogeneity (\cref{prop:homog-of-lifts}), and an
induction on the step that carries two extension properties of the factor proves \cref{prop:homog-of-step},
hence \cref{thm:weak}.

\paragraph{Finite \texorpdfstring{$p$}{p}-homogeneous nilspaces.} The forward implication of
\cref{thm:thresholds}(a) is proved by induction on the step. For an $(m+1)$-step nilspace $N$ the factor
$\fac Nm$ is, by induction, a group nilspace $\Df H$; its group is parametrised by a filtered group $Q$, the
product of a degree-one part and a cyclic part, and the parametrisation lifts to a morphism $s$ from $Q$
into $N$. The kernel $K$ of the parametrisation lies in level $p+1$ of the cyclic filtration, and the failure
of $s$ to be constant along cosets of $K$ is a cocycle $\kappa_s$ on $K$ with values in the structure group.
Up to step $p+1$ it is constant, and $X$ is a quotient of $Q$ times the structure group, an abelian group
nilspace; at step $p+2$ it is affine once composed with a homomorphism from the structure group into
$\Q/\Z$, and an affine cocycle is a coboundary. \Cref{sec:filtered} treats group nilspaces of filtrations,
proves that a $p$-homogeneous group nilspace has a $p$-homogeneous filtration (\cref{prop:homog-converse}),
and constructs adapted bases (\cref{prop:cyclic,prop:adapted}). \Cref{sec:extensions} studies extensions of
a nilspace by an abelian group and the lifting of morphisms through them (\cref{prop:extension-lifting}), and
\cref{sec:translations} translations of prescribed height and their powers along cubes and polynomial maps
(\cref{prop:height-powers}). For finite $p$-homogeneous total spaces \cref{sec:splitting} proves the
splitting statement for degree-$k$ extensions of the group nilspaces with adapted bases by groups
annihilated by $p$ (\cref{thm:splitting}); this gives the lifted morphism $s$. \Cref{sec:abelian}
parametrises the factor (\cref{prop:parametrisation}), shows through an arithmetic property of
$\cexp p\ell j$ that holds up to step $p+1$ (\cref{lem:step-arith}) that the kernel cocycle is constant
(\cref{lem:kernel-cocycle}), and proves \cref{prop:abelian-step}. \Cref{sec:subabelian} treats step $p+2$,
where the composed cocycle is affine (\cref{lem:affine}) and a coboundary, which gives equivariant
coordinates $\Phi\colon X\to\Q/\Z$ of bounded degree (\cref{prop:character-coordinates}); they separate
points within each fibre of the factor map, and characters of the group of the factor separate distinct
fibres.

\paragraph{Nilspaces on \texorpdfstring{$p^3$}{p\textasciicircum 3} points.} The cube structure $\Tw pb$ is
the image of the cubes of $\Df{\Gtw pb}$ under $\twm p$, which forgets the carry of $y$ in the middle
coordinate and moves it, multiplied by $x$, into the last. The filtration $\Hsq p$ is $p$-homogeneous, its
cubes reduce modulo $p$ exactly to the cubes of degree less than $3$, and two of its cubes with the same
reduction differ by $\dsh$ of a map of degree less than $p+2$ (\cref{lem:twist-lifts}); this gives corner
completion and the step $p+1+b$ (\cref{prop:twisted-nilspace}), and homogeneity follows through
\cref{thm:weak}(b). For $b=1$ an isomorphism with a group nilspace would make translations act on twisted
cubes, and along the pair cube $\psum p$ on $2p$ coordinates the carry appears as a $p$-th difference equal
to $1$ where the degree bounds force $0$ (\cref{prop:twisted-not-group}). For $b\ge2$ a morphism into
$\Dg{p+1+b}A$, composed with $\twm p$, is affine in $z$, and its slope vanishes
(\cref{prop:twisted-not-subabelian}), so the morphism is not injective. With the forward implications this
gives \cref{thm:thresholds}.

The numbered results have Lean proofs in the batches of
\cite{clarelab2026math} and the Lake projects of \cite{li2026math} named in \cref{app:lean}; the
correspondence is the table of \cref{app:lean}.

\section{Notation and definitions}\label{sec:defs}

This section fixes the conventions of the paper and defines differences, non-classical polynomials,
the maps into the circle, Gowers norms and $p$-adic degree. The other objects are defined in the
sections that use them.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; tuples and
coordinates are indexed from $0$. For a set $V$ and $k\in\N$, $V^k$ is the set of maps $\nset k\to V$,
and for a finite set $\iota$, $V^\iota$ is the set of maps $\iota\to V$. For $a,b\in\N$ we write
$a\tm b=\max(a-b,0)$ for truncated subtraction and $\fl{a/b}$ for the quotient of $a$ by $b$ in $\N$,
with $\fl{a/0}=0$. For real $x$ we put $x/0=0$. The cardinality of a finite set $S$ is $\card S$,
and for a finite set $\iota$ we write $\mathcal P(\iota)$ for the set of subsets of $\iota$. For
$t\in\Z$ and $j\in\N$, $\binom tj=t(t-1)\cdots(t-j+1)/j!$.

For $N\in\N$, $\Zm N$ is the ring of integers modulo $N$, with $\Zm0=\Z$; we write $\F_p=\Zm p$ when
$p$ is prime. For $a\in\Zm N$, $\val a\in\N$ is the least natural number representing $a$ if
$N\ge1$, and $\val a=\abs a$ if $N=0$. For $n\in\Z$ we also write $n$ for its image in $\Zm N$.
The group $(\Zm q)^n$ of maps $\nset n\to\Zm q$ is a $\Zm q$-module under pointwise operations. For
an abelian group $V$, $v\in V$ and $P\colon V\to G$ with $G$ an abelian group,
$\fdiff vP(x)=P(x+v)-P(x)$, and $\fdiff v^n$ is the $n$-fold iterate of $\fdiff v$, with $\fdiff v^0P=P$.

We write $\T=\R/\Z$ and $\ee(\theta)=\exp(2\pi i\theta)$ for $\theta\in\T$, which is well defined.
For $z\in\C$, $\cj z$ is the complex conjugate, and $\cjp m(z)$ is $z$ conjugated $m$ times. For a
finite set $Y$ and a function $g$ on $Y$ with values in $\R$ or $\C$, the expectation is
$\Ex_{y\in Y}g(y)=\card Y^{-1}\sum_{y\in Y}g(y)$; it equals $0$ if $Y=\emptyset$, since
$0^{-1}=0$. Subgroups $0$ and $A$ of an abelian group $A$ are its least and greatest subgroups.

\subsection{Differences, the circle, Gowers norms and \texorpdfstring{$p$}{p}-adic degree}\label{sec:defs-differences}

\begin{definition}\label{def:cubediff}
Let $V$ and $G$ be abelian groups, $k\in\N$, $P\colon V\to G$ and $h\in V^k$, and put
$h_S=\sum_{i\in S}h_i$ for $S\subseteq\nset k$. The \emph{cube difference} of $P$ along $h$ and, for
$A\subseteq\nset k$, the \emph{mixed difference} of $P$ along $h$ on $A$ are the maps $V\to G$
\[
\cdiff hP(x)=\sum_{S\subseteq\nset k}(-1)^{k-\card S}P(x+h_S),\qquad
\mdiff hAP(x)=\sum_{S\subseteq A}(-1)^{\card A-\card S}P(x+h_S).
\]
\end{definition}
% Lean: Statements.cubeDiff (B0057/Statements/Main.lean), mixedDiff (B0057/Difference.lean)

\begin{definition}\label{def:ncpoly}
Let $V$ and $G$ be abelian groups and $d\in\N$. A map $P\colon V\to G$ is a \emph{non-classical
polynomial of degree at most $d$} if $\cdiff hP(x)=0$ for every $h\in V^{d+1}$ and every $x\in V$.
\end{definition}
% Lean: Statements.IsNonclassicalPoly (B0057/Statements/Main.lean)

\begin{definition}\label{def:circle}
For $N\in\N$ and $a\in\Zm N$, $\tc N(a)\in\T$ is the image of the real number $\val a/N$. For
$p,k\in\N$, $n\mapsto\cdv n{p^k}$ is the additive map $\Z\to\T$ that sends $n$ to the image of
$n\cdot(1/p^k)$. For a finite set $Y$ and $L\colon Y\to\T$, the \emph{deviation} of $L$ is
$\dev(L)=\Ex_{w\in Y}\abs{\ee(L(w))-1}$.
\end{definition}
% Lean: toCircle, circleDiv (B0057/Circle/Fractions.lean), deviation (B0057/Circle/Distance.lean)

\begin{definition}\label{def:gowers}
Let $G$ be a finite abelian group and $s\in\N$. For $\omega\in\cube s$ and $h\in G^s$ put
$\card\omega=\card{\{i:\omega_i=1\}}$ and $\omega\cdot h=\sum_{i:\omega_i=1}h_i$. The \emph{Gowers inner
product} of a family $F=(F_\omega)_{\omega\in\cube s}$ of maps $G\to\C$ is
\[
\ginner Fs=\Ex_{x\in G}\,\Ex_{h\in G^s}\prod_{\omega\in\cube s}\cjp{\card\omega}\bigl(F_\omega(x+\omega\cdot h)\bigr).
\]
For $f\colon G\to\C$ let $\gavg s(f)=\ginner Fs$ for the constant family $F_\omega=f$. The
\emph{Gowers $U^s$ norm} of $f$ is the real number $\gnorm fs=\abs{\gavg s(f)}^{1/2^s}$; we use this
name for every $s\in\N$, including $s=0$ and $s=1$.
\end{definition}
% Lean: gowersNorm (B0057/Statements/Main.lean), conjPow, cubeSum, cubeProduct, gowersInner, gowersAvg, gowersNorm_eq (B0057/Gowers/Cube.lean)

For $s\ge1$, every family $F$ satisfies $\abs{\ginner Fs}\le\prod_{\omega\in\cube s}\gnorm{F_\omega}s$, and for all
$f,g\colon G\to\C$ and $c\in\C$ we have $\gnorm{f+g}s\le\gnorm fs+\gnorm gs$ and $\gnorm{cf}s=\abs c\,\gnorm fs$. For
$s\ge2$ moreover $\gnorm fs=0$ if and only if $f=0$, so that $f\mapsto\gnorm fs$ is a norm on the maps $G\to\C$.
% Lean: norm_gowersInner_le_prod, gowersNorm_add_le, gowersNorm_smul, cor_gowersNorm_isNorm (P0018/Norm.lean)

\begin{definition}\label{def:padic}
Let $p,s\in\N$ and let $V$ be an abelian group. A map $R\colon V\to\Z$ has \emph{$p$-adic degree
$s$} if $p^{j+1}$ divides $\cdiff hR(x)$ for all $j,t\in\N$ with $s+j(p\tm1)<t$, every $h\in V^t$
and every $x\in V$.
\end{definition}
% Lean: HasPadicDegree (B0057/PadicDegree.lean)

\section{Differences, \texorpdfstring{$p$}{p}-adic degree and Gowers norms}\label{sec:calculus}

This section collects the tools that do not depend on the construction: identities of mixed differences and
non-classical polynomials (\cref{sec:calculus-differences}), the $p$-adic degree of integer-valued maps and of
products of their binomial coefficients, which gives the degrees of the components of the family of
\cref{prop:field-family} (\cref{sec:calculus-padic}), and the Gowers--Cauchy--Schwarz inequality and phase
invariance, which give the lower bound on $\gnorm f{k+1}$ in \cref{thm:admissible} (\cref{sec:calculus-gowers}).

Throughout, $V,V',G,G'$ denote abelian groups. For $a,b\in\N$, $u\in V^a$ and $w\in
V^b$, $(u,w)\in V^{a+b}$ is the concatenation $(u_0,\dots,u_{a-1},w_0,\dots,w_{b-1})$; in particular
$(v,h)\in V^{k+1}$ for $v\in V$ and $h\in V^k$, and $v^{(n)}=(v,\dots,v)\in V^n$. For an additive
map $L\colon V\to V'$ and $h\in V^k$ we write $Lh=(L(h_0),\dots,L(h_{k-1}))$.

\subsection{Differences and non-classical polynomials}\label{sec:calculus-differences}

We use the following standard identities. Let $k\in\N$, $P,Q\colon V\to G$, $h\in V^k$, $A\subseteq\nset k$ and
$x\in V$.
\begin{enumerate}[label=(D\arabic*),ref=D\arabic*,series=calc]
\item\label{id:mixed-a} $\mdiff h\emptyset P(x)=P(x)$; if $i\in\nset k\setminus A$, then
  $\mdiff h{A\cup\{i\}}P(x)=\mdiff hAP(x+h_i)-\mdiff hAP(x)$; and for $v\in V$ and the tuple
  $(v)\in V^1$, $\mdiff{(v)}{\nset1}P(x)=P(x+v)-P(x)$.
\item\label{id:mixed-b} For $n\in\Z$, a finite set $\Lambda$ with maps $P_a\colon V\to G$ ($a\in\Lambda$) and an
  additive map $\varphi\colon G\to G'$:
  $\mdiff hA(P-Q)(x)=\mdiff hAP(x)-\mdiff hAQ(x)$, $\mdiff hA(P+Q)(x)=\mdiff hAP(x)+\mdiff hAQ(x)$,
  $\mdiff hA(nP)(x)=n\,\mdiff hAP(x)$, $\mdiff hA\bigl(\sum_{a\in\Lambda}P_a\bigr)(x)=\sum_{a\in
  \Lambda}\mdiff hAP_a(x)$ and $\mdiff hA(\varphi\circ P)(x)=\varphi\bigl(\mdiff hAP(x)\bigr)$.
\item\label{id:mixed-c} If $A\ne\emptyset$ and $c\in G$, then $\mdiff hA$ of the constant map $c$ vanishes at $x$.
\item\label{id:mixed-d} For an additive map $L\colon V\to V'$, $c\in V'$ and $P'\colon V'\to G$,
  $\mdiff hA\bigl[y\mapsto P'(Ly+c)\bigr](x)=\mdiff{Lh}AP'(Lx+c)$; and for $c\in V$,
  $\mdiff hA\bigl[y\mapsto P(y+c)\bigr](x)=\mdiff hAP(x+c)$.
\item\label{id:mixed-e} For $k'\in\N$, an injective map $\varepsilon\colon\nset k\to\nset{k'}$ and $h'\in V^{k'}$,
  $\mdiff{h'\circ\varepsilon}AP(x)=\mdiff{h'}{\varepsilon(A)}P(x)$.
\item\label{id:mixed-g} For $S\subseteq\nset k$, $P(x+h_S)=\sum_{A'\subseteq S}\mdiff h{A'}P(x)$.
\item\label{id:mixed-h} $\cdiff hP(x)=\mdiff h{\nset k}P(x)$. For $a,b\in\N$, $u\in V^a$ and $w\in V^b$,
  $\cdiff{(u,w)}P(x)=\cdiff u\bigl[y\mapsto\cdiff wP(y)\bigr](x)$. For $v\in V$,
  $\cdiff h(\fdiff vP)(x)=\cdiff hP(x+v)-\cdiff hP(x)$ and
  $\cdiff{(v,h)}P(x)=\cdiff h(\fdiff vP)(x)$; for $n\in\N$, $\fdiff v^nP(x)=\cdiff{v^{(n)}}P(x)$.
  Finally $\cdiff h\bigl[y\mapsto P'(Ly+c)\bigr](x)=\cdiff{Lh}P'(Lx+c)$ for $L,c,P'$ as in (\ref{id:mixed-d}),
  $\cdiff h\bigl[y\mapsto P(y+c)\bigr](x)=\cdiff hP(x+c)$ for $c\in V$, and
  $\cdiff h(P+Q)(x)=\cdiff hP(x)+\cdiff hQ(x)$.
\end{enumerate}
Let $D,D'\in\N$ and $n\in\Z$.
\begin{enumerate}[resume*=calc]
\item\label{id:mixed-j} Let $P,Q$ be non-classical polynomials of degree at most $D$. If $D\le D'$, then $P$ is one
  of degree at most $D'$. The maps $P-Q$, $P+Q$, $nP$ and $\varphi\circ P$ (for every additive $\varphi\colon
  G\to G'$) are non-classical polynomials of degree at most $D$. If $P'\colon V'\to G$ is a non-classical
  polynomial of degree at most $D$, $L\colon V\to V'$ is additive and $c\in V'$, then $y\mapsto P'(Ly+c)$ is a
  non-classical polynomial of degree at most $D$.
\item\label{id:mixed-k} Every constant map $V\to G$ is a non-classical polynomial of degree at most $D$, and every
  additive map $V\to G$ is a non-classical polynomial of degree at most $1$.
\item\label{id:mixed-l} $P$ is a non-classical polynomial of degree at most $D+1$ if and only if $\fdiff vP$ is a
  non-classical polynomial of degree at most $D$ for every $v\in V$.
\item\label{id:mixed-m} If $P$ is a non-classical polynomial of degree at most $0$, then $P(y)=P(x)$ for every
  $y\in V$.
\end{enumerate}
Let $\mathcal R$ be a commutative ring.
\begin{enumerate}[resume*=calc]
\item\label{id:mixed-n} Let $d_1,d_2\in\N$ and let $f,g\colon V\to\mathcal R$ be non-classical polynomials of degree
  at most $d_1$ and $d_2$. Then $y\mapsto f(y)g(y)$ is a non-classical polynomial of degree at most
  $d_1+d_2$.
\item\label{id:mixed-o} Let $j\in\N$ and let $L_0,\dots,L_{j-1}\colon V\to\mathcal R$ be additive. Then
  $y\mapsto\prod_{i\in\nset j}L_i(y)$ is a non-classical polynomial of degree at most $j$.
\item\label{id:mixed-p} Let $q,j\in\N$, let $e_0,\dots,e_{j-1}$ be the unit vectors of $(\Zm q)^j$ and let
  $f_0,\dots,f_{j-1}\colon\Zm q\to\mathcal R$. Then
  $\cdiff{(e_0,\dots,e_{j-1})}\bigl[u\mapsto\prod_{i\in\nset j}f_i(u_i)\bigr](0)
  =\prod_{i\in\nset j}\bigl(f_i(1)-f_i(0)\bigr)$.
\end{enumerate}
Let $B$ be an abelian group and $s\in\N$.
\begin{enumerate}[resume*=calc]
\item\label{id:signs-a} For $m\le s$, $(-1)^{s-m}=(-1)^s(-1)^m$.
\item\label{id:signs-b} Let $\iota$ be a set, $J\subseteq\iota$ finite, $i\in J$, and let $F$ map the finite subsets
  of $\iota$ to $B$ with $F(L\cup\{i\})=F(L)$ whenever $i\notin L$. Then
  $\sum_{L\subseteq J}(-1)^{\card J-\card L}F(L)=0$.
\item\label{id:signs-c} For $H\colon\mathcal P(\nset s)\to B$ and $S\subseteq\nset s$,
  $H(S)=\sum_{K\subseteq S}\sum_{L\subseteq K}(-1)^{\card K-\card L}H(L)$.
\item\label{id:signs-d} For $T\subseteq\nset s$ and $b\in B$,
  $\sum_{S\subseteq\nset s}(-1)^{s-\card S}[T\subseteq S]\,b=[T=\nset s]\,b$, where $[\cdot]$ is $1$
  if the condition holds and $0$ otherwise.
\item\label{id:signs-e} For $G_0\colon\mathcal P(\nset s)\times\mathcal P(\nset s)\to B$,
  $\sum_{\eta\subseteq\nset s}(-1)^{\card\eta}\sum_{S\subseteq\nset s}(-1)^{s-\card S}G_0(\eta\setminus S,S)
  =\sum_{\eta\subseteq\nset s}(-1)^{s-\card\eta}G_0(\eta,\emptyset)$.
\item\label{id:signs-f} Let $\iota$ be a set, $I,J\subseteq\iota$ finite and $b\in B$. Then
  $\sum_{L\subseteq J}(-1)^{\card J-\card L}[I\subseteq L]\,b=[I=J]\,b$.
\item\label{id:signs-g} For $S,J\subseteq\nset s$, $\sum_{I\subseteq S,\ I\subseteq J}(-1)^{\card I}$ equals $1$ if
  $S\cap J=\emptyset$ and $0$ otherwise.
\end{enumerate}
For binomial coefficients $\binom tj$ ($t\in\Z$, $j\in\N$; \cref{sec:conventions}) of integer-valued maps, let
$\iota$ be a set, $s'\subseteq\iota$ finite, $n\colon\iota\to\Z$ and $m\in\N$, and let $L,D\in\N$,
$R=(R_i)_{i\in\nset L}$ with $R_i\colon V\to\Z$, $m'\in\N^L$, $h\in V^D$ and $x\in V$. Let $\mathcal M$ be the set
of families $l=(l_i)_{i\in\nset L}$ of maps $l_i\colon\mathcal P(\nset D)\to\N$ with
$\sum_{A'\subseteq\nset D}l_i(A')=m'_i$ for every $i$; for $l\in\mathcal M$ let $\supp l$ be the set of
$j\in\nset D$ such that $j\in A'$ for some $i$ and some $A'$ with $l_i(A')\ne0$, and put
$B_l(x)=\prod_{i\in\nset L}\prod_{A'\subseteq\nset D}\binom{\mdiff h{A'}R_i(x)}{l_i(A')}$.
\begin{enumerate}[resume*=calc]
\item\label{id:binexp-a} $\binom{\sum_{a\in s'}n_a}{m}=\sum_{l'}\prod_{a\in s'}\binom{n_a}{l'_a}$, the sum running
  over the maps $l'\colon\iota\to\N$ with $l'_a=0$ for $a\notin s'$ and $\sum_{a\in s'}l'_a=m$.
\item\label{id:binexp-b} For every $S\subseteq\nset D$,
  $\prod_{i\in\nset L}\binom{R_i(x+h_S)}{m'_i}=\sum_{l\in\mathcal M,\ \supp l\subseteq S}B_l(x)$.
\end{enumerate}
The support-union expansion is
\begin{equation}\label{eq:support-union}
\cdiff h\Bigl[y\mapsto\prod_{i\in\nset L}\binom{R_i(y)}{m'_i}\Bigr](x)=\sum_{l\in\mathcal M,\ \supp l=\nset D}B_l(x).
\end{equation}
% Lean: mixedDiff_empty, mixedDiff_insert, mixedDiff_single, mixedDiff_sub, mixedDiff_add_fun, mixedDiff_zsmul, mixedDiff_sum, mixedDiff_comp_hom, mixedDiff_const, mixedDiff_comp_add, mixedDiff_translate, mixedDiff_map, mixedDiff_union, add_sum_eq_sum_mixedDiff, cubeDiff_eq_mixedDiff, disjoint_castAdd_natAdd, map_castAdd_union_map_natAdd, cubeDiff_append, cubeDiff_fwdDiff, cubeDiff_cons, fwdDiff_iter_eq_cubeDiff, cubeDiff_comp_add, cubeDiff_translate, cubeDiff_add_fun, Statements.IsNonclassicalPoly.mono, Statements.IsNonclassicalPoly.sub, Statements.IsNonclassicalPoly.add, Statements.IsNonclassicalPoly.zsmul, Statements.IsNonclassicalPoly.comp_add, Statements.IsNonclassicalPoly.comp_hom, isNonclassicalPoly_const, isNonclassicalPoly_hom, isNonclassicalPoly_succ_iff, eq_of_isNonclassicalPoly_zero (B0057/Difference.lean), isNonclassicalPoly_mul, isNonclassicalPoly_prod_hom, cubeDiff_prod_unit (B0057/ProductDegree.lean), sum_single_one_apply, sum_powerset_ite_subset (B0057/AffineInvariant/Extension.lean), neg_one_pow_sub, sum_powerset_sign_smul_eq_zero, eq_sum_powerset_mobius, sum_superset_smul, sum_sum_sdiff (B0057/Cube/Mobius.lean), sum_powerset_filter_subset_neg_one (B0057/Cube/Filtered.lean), choose_sum_eq, multiIndices, supportUnion, binomialProduct, mem_multiIndices, subset_of_mem_supportUnion, prod_choose_add_sum, sum_neg_one_pow_superset, cubeDiff_prod_choose (B0057/CubeExpansion.lean)

The recursion in (\ref{id:mixed-a}) is the defining sum of \cref{def:cubediff} split according to whether $i\in S$,
since $x+h_{S\cup\{i\}}=(x+h_i)+h_S$; (\ref{id:mixed-b}) and (\ref{id:mixed-d}) hold term by term, and
(\ref{id:mixed-c}) is (\ref{id:mixed-a}) for some $i\in A$. Induction through (\ref{id:mixed-a}) gives
(\ref{id:mixed-e}) (injectivity of $\varepsilon$ keeps the new index outside the set), (\ref{id:mixed-g}) and the
splitting $\mdiff h{A\cup A''}P=\mdiff h{A''}(\mdiff hAP)$ for disjoint $A,A''$; (\ref{id:mixed-h}) is (\ref{id:mixed-a}), (\ref{id:mixed-b}), (\ref{id:mixed-d}), (\ref{id:mixed-e}) and this splitting
for $A=\nset k$, the concatenation $(u,w)$ corresponding to the disjoint sets $\nset a$ and $a+\nset b$ (the formula for $\fdiff v^n$ by induction on $n$). Parts
(\ref{id:mixed-j}) to (\ref{id:mixed-m}) follow from (\ref{id:mixed-b}), (\ref{id:mixed-c}) and
(\ref{id:mixed-h}), an additive map having constant first differences and $P(y)-P(x)$ being $\cdiff{(y-x)}P(x)$.
Part (\ref{id:mixed-n}) holds by strong induction on $d_1+d_2$ through (\ref{id:mixed-l}) and the Leibniz rule
$\fdiff v(fg)(y)=\fdiff vf(y)\,g(y+v)+f(y)\,\fdiff vg(y)$; a factor of degree $0$ is constant by
(\ref{id:mixed-m}), and multiplication by it is additive, so (\ref{id:mixed-j}) applies. Part (\ref{id:mixed-o}) follows from (\ref{id:mixed-n}) and (\ref{id:mixed-k}) by induction on $j$, and (\ref{id:mixed-p}) is the expansion of
$\prod_i\bigl(f_i(1)-f_i(0)\bigr)$, the vertex $\sum_{i\in S}e_i$ having coordinates $1$ on $S$ and $0$ elsewhere.

Part (\ref{id:signs-a}) is elementary; in (\ref{id:signs-b}) the terms of $L$ and $L\cup\{i\}$ cancel; (\ref{id:signs-f}) is (\ref{id:signs-b}) for some
$i\in J\setminus I$ if $J\not\subseteq I$ and is immediate otherwise, and in (\ref{id:signs-g}) the sets $I$ are the subsets of $S\cap J$. In
(\ref{id:signs-d}) the substitution $S\mapsto S\setminus T$ turns the sum into a mixed difference on
$\nset s\setminus T$ of a constant map, which vanishes for $T\ne\nset s$ by (\ref{id:mixed-c}). Part (\ref{id:signs-c}) is M\"obius
inversion on $\mathcal P(\nset s)$, that is (\ref{id:mixed-g}) at $0$ for $y\mapsto H(\{i:y_i=1\})$ on $\Z^s$ with
the unit vectors as steps. In (\ref{id:signs-e}) exchange the two sums: by (\ref{id:signs-a}) the term $S=\emptyset$
is the right side, and for $S\ne\emptyset$ the inner sum over $\eta$ vanishes by (\ref{id:signs-b}) with $J=\nset s$
and some $i\in S$, since $(\eta\cup\{i\})\setminus S=\eta\setminus S$.

Part (\ref{id:binexp-a}) is Vandermonde's identity, valid for all integers, and induction on $s'$. For
(\ref{id:binexp-b}), $R_i(x+h_S)=\sum_{A'\subseteq S}\mdiff h{A'}R_i(x)$ by (\ref{id:mixed-g}); expand each factor by
(\ref{id:binexp-a}) over the subsets of $S$ (a factor with $l_i(A')=0$ equals $1$) and distribute the product over $i$; the families that occur are those with
$\supp l\subseteq S$. For \eqref{eq:support-union}, insert
(\ref{id:binexp-b}) into the defining sum of the cube difference and exchange the sums; by (\ref{id:signs-d}) with
$T=\supp l$ the coefficient of $B_l(x)$ is $1$ if $\supp l=\nset D$ and $0$ otherwise.

\subsection{\texorpdfstring{$p$}{p}-adic degree}\label{sec:calculus-padic}

\begin{lemma}\label{lem:prime-multiple}
Let $p$ be a prime, $V$ a $\Zm p$-module and $G$ an abelian group. Let $v\in V$, $j\in\N$ and $g\colon V\to G$ with
$p^jg(y)=0$ for every $y\in V$. Then $\fdiff v^{j(p-1)+1}g(y)=0$ for every $y\in V$.
\end{lemma}
% Lean: nsmul_prime_eq_zero (B0057/Circle/Fractions.lean), sum_choose_fwdDiff_iter, fwdDiff_iter_eq_zero_of_pow_nsmul (B0057/PrimeMultiple.lean)

\begin{proof}
Since $pv=0$, Newton's forward difference formula gives
$\sum_{k=1}^{p}\binom pk\,\fdiff v^kf=0$ for every $f\colon V\to G$ ($\ast$). Induct on $j$, for all
$g$ at once; for $j=0$, $g=0$. Let $p^{j+1}g=0$ and $h=\fdiff v^{j(p-1)}g$. The induction hypothesis
for $pg$ gives $\fdiff v(ph)=0$, so $p\,\fdiff v^kh=0$ for $k\ge1$; in ($\ast$) for $f=h$ the terms
with $1\le k\le p-1$ therefore vanish, as $p\mid\binom pk$, so $\fdiff v^ph=\fdiff
v^{(j+1)(p-1)+1}g=0$.
\end{proof}

\begin{lemma}\label{lem:padic-closure}
Let $p,s\in\N$ and $R\colon V\to\Z$.
\begin{enumerate}[label=(\alph*)]
\item If $R$ and $R'\colon V\to\Z$ have $p$-adic degree $s$, then so have $x\mapsto cR(x)$ for every
  $c\in\Z$, $x\mapsto R(x)+R'(x)$, and $x\mapsto R(Lx+c')$ for every additive $L\colon V'\to V$ and
  $c'\in V$. Every constant map $V\to\Z$ has $p$-adic degree $s$.
\item If $R$ has $p$-adic degree $s$ and $p>0$, then for every $j\in\N$ the map
  $x\mapsto\cdv{R(x)}{p^{j+1}}$, $V\to\T$, is a non-classical polynomial of degree at most
  $s+j(p-1)$.
\item For $n,k\in\N$, $h\in V^k$ and $x\in V$, the image of $\cdiff hR(x)$ in $\Zm n$ equals
  $\cdiff h\bigl[y\mapsto R(y)\bmod n\bigr](x)$, where $R(y)\bmod n$ is the image of $R(y)$ in $\Zm n$.
\end{enumerate}
\end{lemma}
% Lean: HasPadicDegree.const_mul, HasPadicDegree.add, HasPadicDegree.comp_add, HasPadicDegree.isNonclassicalPoly, hasPadicDegree_const, cubeDiff_intCast (B0057/PadicDegree.lean)

\begin{proof}
All three parts follow from (\ref{id:mixed-b}), (\ref{id:mixed-c}), (\ref{id:mixed-d}) and (\ref{id:mixed-h}): cube
differences commute with the additive maps $n\mapsto cn$, $n\mapsto\cdv n{p^{j+1}}$ and $\Z\to\Zm n$, add up,
transform along $y\mapsto Ly+c'$, and vanish for constant maps in positive length. In (b) the cube difference
of length $s+j(p-1)+1$ is $\cdv{\cdiff hR(x)}{p^{j+1}}$ with $p^{j+1}\mid\cdiff hR(x)$, which is $0$ by
\cref{lem:circle}(f), as $p>0$.
\end{proof}

\begin{lemma}\label{lem:padic-val}
Let $p$ be a prime. The map $\Zm p\to\Z$, $a\mapsto\val a$, has $p$-adic degree $1$. Consequently,
for every additive map $\ell\colon V\to\Zm p$, the map $x\mapsto\val(\ell(x))$ has $p$-adic degree
$1$.
\end{lemma}
% Lean: fwdDiff_eq_sum_range, cubeDiff_eq_zero_of_iterate, hasPadicDegree_val, hasPadicDegree_val_comp (B0057/PadicDegree.lean)

\begin{proof}
For $f\colon\Zm p\to G$, telescoping gives $\fdiff cf(y)=\sum_{i<\val c}\fdiff1f(y+i)$, so by induction on $n$
through (\ref{id:mixed-b}), (\ref{id:mixed-d}) and (\ref{id:mixed-h}), if $\fdiff1^nf=0$, then $\cdiff hf=0$ for
every $h\in(\Zm p)^t$ with $t\ge n$. Let $1+j(p-1)<t$, $N=p^{j+1}$ and $g\colon\Zm p\to\Zm N$,
$a\mapsto\val a\bmod N$. Since $\val(a+1)\equiv\val a+1\pmod p$, the values of $\fdiff1g-1$ lie in
the image of $p\Z$ and are annihilated by $p^j$, so \cref{lem:prime-multiple} gives
$\fdiff1^{j(p-1)+1}(\fdiff1g-1)=0$, that is $\fdiff1^{j(p-1)+2}g=0$. Hence $\cdiff hg=0$ for
$h\in(\Zm p)^t$, and by \cref{lem:padic-closure}(c) $p^{j+1}$ divides $\cdiff h[a\mapsto\val a](x)$. The second
statement is \cref{lem:padic-closure}(a) with $L=\ell$ and $c'=0$.
\end{proof}

\begin{lemma}\label{lem:valuation}
Let $p$ be a prime, $s\ge1$, $R\colon V\to\Z$ of $p$-adic degree $s$, $D\in\N$, $h\in V^D$,
$A\subseteq\nset D$, $x\in V$ and $l\ge1$. There is $k\in\N$ such that $p^k$ divides
$\binom{\mdiff hAR(x)}{l}$ and $\card A\le(p-1)k+ls$.
\end{lemma}
% Lean: sub_one_mul_add_one_le_pow, choose_bound_of_le, choose_bound_of_lt, exists_pow_dvd_choose (B0057/BinomialValuation.lean)

\begin{proof}
Put $n=\mdiff hAR(x)$ and let $j_0$ be the least $j$ with $\card A\le s+j(p-1)$ ($j=\card A$
qualifies). Then $p^{j_0}\mid n$: if $j_0>0$, minimality gives $s+(j_0-1)(p-1)<\card A$, and $n$ is a
cube difference of $R$ of length $\card A$ by (\ref{id:mixed-e}) and (\ref{id:mixed-h}), so the $p$-adic degree
with $j=j_0-1$ applies. Write $l=p^vu$ with $p\nmid u$; then $(p-1)v+1\le p^v\le l$ by Bernoulli's
inequality. If $v\le j_0$, put $k=j_0-v$: by the absorption identity $l\binom nl=n\binom{n-1}{l-1}$,
$p^k$ divides $u\binom nl$ and hence $\binom nl$, and $\card A\le s+(v+k)(p-1)\le s+(l-1)+k(p-1)\le
(p-1)k+ls$. If $v>j_0$, put $k=0$: then $\card A\le s+j_0(p-1)<s+v(p-1)\le s+l-1\le ls$.
\end{proof}

\begin{proposition}\label{prop:binomial-products}
Let $p$ be a prime, $L\in\N$, and for $i\in\nset L$ let $R_i\colon V\to\Z$ have $p$-adic degree $s_i\ge1$; let
$m\in\N^L$. Then the map $y\mapsto\prod_{i\in\nset L}\binom{R_i(y)}{m_i}$ has $p$-adic degree
$\sum_{i\in\nset L}m_is_i$.
\end{proposition}
% Lean: hasPadicDegree_prod_choose, exists_pow_dvd_binomialProduct (B0057/BinomialValuation.lean)

\begin{proof}
Let $\sum_im_is_i+j(p-1)<t$, $h\in V^t$ and $x\in V$. By \eqref{eq:support-union} with $D=t$ and $m'=m$ the cube
difference is the sum of the $B_l(x)$ with $\supp l=\nset t$. Fix such an $l$. For every pair $(i,A)$ with
$l_i(A)\ne0$, \cref{lem:valuation} gives $k_{i,A}$ with $p^{k_{i,A}}\mid\binom{\mdiff hAR_i(x)}{l_i(A)}$ and
$\card A\le(p-1)k_{i,A}+l_i(A)s_i$; put $k_{i,A}=0$ if $l_i(A)=0$, the factor then being $1$, and
$K=\sum_{i,A}k_{i,A}$. Then $p^K\mid B_l(x)$, and since $\nset t=\supp l$ is the union of the sets $A$ with
$l_i(A)\ne0$, the union bound and $\sum_Al_i(A)=m_i$ give $t\le\sum_{l_i(A)\ne0}\card A\le(p-1)K+\sum_im_is_i$. So
$K\ge j+1$ and $p^{j+1}\mid B_l(x)$.
\end{proof}

For $p,\ell,j\in\N$ we put
\begin{equation}\label{eq:ceilexp}
\cexp p\ell j=\fl{\bigl((j\tm\ell)+(p\tm2)\bigr)/(p\tm1)}.
\end{equation}
% Lean: ceilExponent (B0063/Filtered/Exponent.lean)
This exponent and products of the integers $\val x_j$ satisfy the following.
\begin{enumerate}[resume*=calc]
\item\label{id:prodval-a} Let $p$ be a prime. For $n\in\N$ and $S\subseteq\nset n$, the map $(\Zm p)^n\to\Z$,
  $x\mapsto\prod_{j\in S}\val x_j$, has $p$-adic degree $\card S$. For $M,j\in\N$, the map
  $(\Zm p)^{M+j}\to\Z$, $w\mapsto\prod_{i\in\nset j}\val w_{M+i}$, has $p$-adic degree $j$.
\item\label{id:prodval-b} Let $p$ be a prime. If $R\colon V\to\Z$ has $p$-adic degree $s$, then $p^{\cexp pst}$
  divides $\cdiff hR(x)$ for every $t\in\N$, $h\in V^t$ and $x\in V$.
\item\label{id:prodval-c} Let $p\ge2$ be a natural number and $\ell,j,j',d\in\N$. Then $\cexp p\ell j\le d$ if and
  only if $j\le\ell+d(p-1)$; $\cexp p\ell j=0$ if $j\le\ell$; $j\le\ell+\cexp p\ell j(p-1)$;
  $\cexp p\ell j\le\cexp p\ell{j'}$ if $j\le j'$; and $\ell+d(p-1)<j$ if $d<\cexp p\ell j$.
\end{enumerate}
% Lean: hasPadicDegree_prod_val, pow_ceilExponent_dvd, ceilExponent_le_iff, ceilExponent_eq_zero, le_add_ceilExponent_mul, ceilExponent_mono, lt_of_lt_ceilExponent (B0063/Filtered/Exponent.lean), hasPadicDegree_prod_val (B0057/PrimeField.lean)
% The first map of (D-prodval-a) is hasPadicDegree_prod_val of B0063/Filtered/Exponent.lean; the second is hasPadicDegree_prod_val of B0057/PrimeField.lean.
In (\ref{id:prodval-c}), by definition $\cexp p\ell j\le d$ means $(j\tm\ell)+p-2<(d+1)(p-1)$, that is
$j\le\ell+d(p-1)$, and the other four statements follow from this one. In (\ref{id:prodval-a}), for each index
$\sigma$ in question the evaluation $\mathrm{ev}_\sigma$ is additive, so $\val\circ\mathrm{ev}_\sigma$ has $p$-adic
degree $1$ by \cref{lem:padic-val}; apply \cref{prop:binomial-products} with $s_i=m_i=1$. In (\ref{id:prodval-b}),
if $\cexp pst=j+1$, then $s+j(p-1)<t$ by (\ref{id:prodval-c}), and the definition of $p$-adic degree applies.

\subsection{Gowers norms}\label{sec:calculus-gowers}

For a finite abelian group $G$, $s\in\N$, a family $F=(F_\omega)_{\omega\in\cube s}$ of maps $G\to\C$, $x\in G$ and
$h\in G^s$ put
\[
\Pi_F(x,h)=\prod_{\omega\in\cube s}\cjp{\card\omega}\bigl(F_\omega(x+\omega\cdot h)\bigr),
\]
so that $\ginner Fs=\Ex_{x\in G}\Ex_{h\in G^s}\Pi_F(x,h)$ (\cref{def:gowers}); for $f\colon G\to\C$, $\Pi_f$ is
$\Pi_F$ for the constant family $F_\omega=f$.

\begin{proposition}\label{prop:gcs}
Let $G$ be a finite abelian group, $t\in\N$, $\omega_0\in\cube{t+1}$ and
$F=(F_\omega)_{\omega\in\cube{t+1}}$ a family of maps $G\to\C$ with $\abs{F_\omega(x)}\le1$ for every
$\omega\ne\omega_0$ and every $x\in G$. Then
\[
\abs{\ginner F{t+1}}^{2^{t+1}}\le\abs{\gavg{t+1}(F_{\omega_0})}.
\]
\end{proposition}
% Lean: norm_gowersInner_pow_le, norm_gowersInner_sq_le, expect_norm_sq_eq_expect_gowersInner (B0057/Gowers/CauchySchwarz.lean), pow_expect_le_expect_pow, sq_expect_le_expect_sq, norm_expect_le_one, norm_prod_le_one, conj_expect, expect_prod_type, expect_fin_cons, expect_add_right (B0057/Gowers/Average.lean), conjPow_zero, conjPow_succ, conjPow_conj, conjPow_one_add, conjPow_mul, norm_conjPow, mulDeriv, card_cons_filter, cubeSum_cons, prod_cube_succ, cubeProduct_cons, cubeProduct_mul_conj, gowersInner_succ, gowersInner_succ_eq_expect, gowersAvg_succ, cubeProduct_fin_zero, gowersAvg_succ_eq, gowersAvg_eq_re, re_gowersAvg_nonneg, norm_gowersAvg, norm_cubeProduct_le_one (B0057/Gowers/Cube.lean)

This is the Gowers--Cauchy--Schwarz inequality \cite[Lemma~B.1(iv), p.~51]{TaoZiegler2012} with all members but one
bounded by $1$, proved by induction on $t$ for all families and vertices at once: splitting $\cube{t+1}$ by the first coordinate, the Cauchy--Schwarz inequality in $h$ bounds
$\abs{\ginner F{t+1}}^2$ by an average over $a\in G$ of inner products of order $t$ of the families
$\omega\mapsto F_{(e,\omega)}(\cdot)\cj{F_{(e,\omega)}(\cdot+a)}$, $e$ the first coordinate of $\omega_0$, and the
induction hypothesis and the power mean inequality give the claim.

\begin{proposition}\label{prop:phase-invariance}
Let $G$ be a finite abelian group, $s\in\N$, $f\colon G\to\C$ and $P\colon G\to\T$ a non-classical
polynomial of degree at most $s$, and put $g(x)=f(x)\cj{\ee(P(x))}$.
\begin{enumerate}[label=(\alph*)]
\item $\gavg{s+1}(g)=\gavg{s+1}(f)$.
\item $\abs{\Ex_{x\in G}g(x)}\le\gnorm f{s+1}$.
\item $\gnorm g{s+1}=\gnorm f{s+1}$.
\end{enumerate}
\end{proposition}
% Lean: conjPow_toCircle, coe_toCircle_sum, sum_bool_cube_eq, sum_cube_neg_one_pow_eq_zero, gowersAvg_mul_conj_toCircle, norm_expect_mul_conj_le_gowersNorm (B0057/Gowers/Phase.lean), cor_gowersNorm_mul_conj (P0018/Corollaries.lean)

\begin{proof}
Since $\cjp n(\ee(\theta))=\ee((-1)^n\theta)$ (by \cref{lem:circle}(a) and induction on $n$) and $\omega\cdot h=h_S$
for the set $S$ of coordinates of $\omega$ equal to $1$, the phases contribute
$\ee\bigl(-\sum_\omega(-1)^{\card\omega}P(x+\omega\cdot h)\bigr)=\ee\bigl((-1)^s\cdiff hP(x)\bigr)=1$
to $\Pi_g(x,h)$ for $h\in G^{s+1}$, by (\ref{id:signs-a}), as $P$ has degree at most $s$; so $\Pi_g=\Pi_f$ and (a)
follows by averaging. For (b), the family with $F_0=g$ and $F_\omega=1$ otherwise has $\ginner F{s+1}=\Ex_xg(x)$, so
\cref{prop:gcs} with $\omega_0=0$ and (a) give
$\abs{\Ex_xg(x)}^{2^{s+1}}\le\abs{\gavg{s+1}(f)}=\gnorm f{s+1}^{2^{s+1}}$ (\cref{def:gowers}), and taking
$2^{s+1}$-th roots gives (b); (c) follows from (a) by the same formula.
\end{proof}

\section{Circle estimates and filtered cubes}\label{sec:circle}

This section collects the estimates on the circle $\T$ used in Sections~\ref{sec:calculus}
to~\ref{sec:failure} and compares alternating sums over parallelepipeds whose steps lie in prescribed
levels of a family of subgroups with the cube deviation. The comparison (\cref{prop:filtered-diff}(e))
loses a factor $2^s$; \cref{prop:filtered-diff}(a),(f) carry it over to iterated differences, and
\cref{prop:filtered-diff}(f) is the input of the cube correlation bound (\cref{prop:ccb}).

\subsection{Circle estimates}\label{sec:circle-estimates}

\begin{lemma}\label{lem:circle}
Let $\theta,\theta'\in\T$.
\begin{enumerate}[label=(\alph*)]
\item $\abs{\ee(\theta)}=1$, $\ee(\theta+\theta')=\ee(\theta)\ee(\theta')$,
  $\ee(-\theta)=\cj{\ee(\theta)}$, $\ee(0)=1$, $\ee(\theta-\theta')=\ee(\theta)\cj{\ee(\theta')}$ and
  $\ee(\theta)\cj{\ee(\theta)}=1$. For $x\in\R$ with image $\bar x\in\T$,
  $\ee(\bar x)=\exp(2\pi ix)$.
\item For $u,v\in\C$ with $\abs v=1$, $\abs{u-v}=\abs{u\cj v-1}$; and
  $\abs{\ee(\theta)-\ee(\theta')}=\abs{\ee(\theta-\theta')-1}$.
\item For $n\in\N$ and $m\in\Z$:
  $\abs{\ee(\theta+\theta')-1}\le\abs{\ee(\theta)-1}+\abs{\ee(\theta')-1}$,
  $\abs{\ee(-\theta)-1}=\abs{\ee(\theta)-1}$,
  $\abs{\ee(\theta-\theta')-1}\le\abs{\ee(\theta)-1}+\abs{\ee(\theta')-1}$,
  $\abs{\ee(n\theta)-1}\le n\abs{\ee(\theta)-1}$, $\abs{\ee(m\theta)-1}\le\abs m\abs{\ee(\theta)-1}$
  and $\abs{\ee(\theta)-1}\le2$.
\item Let $\Lambda$ be a finite set, $\theta_i\in\T$, $m_i\in\Z$ and $n_i\in\N$ for $i\in\Lambda$. Then
  $\abs{\ee(\sum_{i\in\Lambda}m_i\theta_i)-1}\le\sum_{i\in\Lambda}\abs{m_i}\abs{\ee(\theta_i)-1}$ and
  $\abs{\ee(\sum_{i\in\Lambda}(-1)^{n_i}\theta_i)-1}\le\sum_{i\in\Lambda}\abs{\ee(\theta_i)-1}$.
\item For $p,k\in\N$ and $n\in\Z$, $\cdv n{p^k}$ is the image in $\T$ of the real number $n/p^k$.
\item Let $p,k,j\in\N$ with $p>0$ and $m,n\in\Z$. Then $\cdv n{p^k}=0$ if and only if $p^k$ divides
  $n$; $\cdv m{p^k}=\cdv n{p^k}$ if and only if $p^k$ divides $m-n$; and
  $\cdv{p^jn}{p^{k+j}}=\cdv n{p^k}$.
\item For $p\in\N$ and $a\in\Zm p$, $\tc p(a)=\cdv{\val a}{p^1}$ and $\tc p(0)=0$.
\item Let $p\in\N$ with $p\ne0$, $n\in\Z$ and $a,b,c\in\Zm p$. Then $\cdv n{p}=\tc p(n)$, where on
  the right $n$ stands for its image in $\Zm p$; the map $\tc p\colon\Zm p\to\T$ is additive; and
  $\tc p(ca)=\val c\cdot\tc p(a)$, $\tc p(-a)=-\tc p(a)$, $\tc p(a-b)=\tc p(a)-\tc p(b)$.
\end{enumerate}
\end{lemma}
% Lean: norm_toCircle, coe_toCircle_add, coe_toCircle_neg, coe_toCircle_zero, coe_toCircle_sub, mul_conj_toCircle, coe_toCircle_coe, norm_sub_eq_norm_mul_conj_sub_one, norm_toCircle_sub, norm_toCircle_add_sub_one_le, norm_toCircle_neg_sub_one, norm_toCircle_sub_sub_one_le, norm_toCircle_nsmul_sub_one_le, norm_toCircle_zsmul_sub_one_le, norm_toCircle_sub_one_le_two, norm_toCircle_sum_sub_one_le, norm_toCircle_sum_sign_sub_one_le (B0057/Circle/Distance.lean), circleDiv_apply, circleDiv_eq_zero_iff, circleDiv_eq_iff, circleDiv_pow_mul, toCircle_eq_circleDiv, toCircle_zero, circleDiv_one_eq, toCircle_add, toCircleHom, toCircleHom_apply, toCircle_mul, toCircle_neg, toCircle_sub (B0057/Circle/Fractions.lean)

\begin{proof}
Parts (a) to (d) follow from $\ee$ being a homomorphism onto the unit circle with $\ee(\bar x)=\exp(2\pi ix)$, from
$\cj v=v^{-1}$ for $\abs v=1$, and from $\ee(\theta+\theta')-1=\ee(\theta)(\ee(\theta')-1)+(\ee(\theta)-1)$ with the
triangle inequality and induction. Parts (e) and (g) are definitions; (f) holds because a real number has image $0$
in $\T$ exactly when it is an integer, $p^k\ne0$, $n\mapsto\cdv n{p^k}$ is additive and $p^jn/p^{k+j}=n/p^k$; and (h) follows from (f), (g) and the congruences $n\equiv\val(n\bmod p)$,
$\val a+\val b\equiv\val(a+b)$ modulo $p$, the remaining identities holding for every additive map.
\end{proof}

\begin{lemma}\label{lem:circle-near}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $z\in\C$ there is $\theta\in\T$ such that $\abs{u-\ee(\theta)}\le2\abs{u-z}$ for every
  $u\in\C$ with $\abs u=1$.
\item Let $p\ge2$ be a natural number and let $\theta\in\T$ be the image of $1/p$. Then
  $4/p\le\abs{\ee(\theta)-1}$.
\end{enumerate}
\end{lemma}
% Lean: exists_toCircle_eq_of_norm_eq_one, exists_toCircle_near, four_div_le_norm_toCircle_sub_one (B0057/Circle/Distance.lean)

\begin{proof}
(a) For $z=0$ take $\theta=0$, as $\abs{u-1}\le2=2\abs u$. For $z\ne0$ take $\theta$ the image of
$\arg(z)/(2\pi)$, so that $\ee(\theta)=z/\abs z$; then $\abs{z-z/\abs z}=\bigl\lvert\abs u-\abs z\bigr\rvert\le
\abs{u-z}$, and the triangle inequality gives the claim. (b) $\abs{\ee(\theta)-1}=2\sin(\pi/p)\ge4/p$ by Jordan's
inequality $\sin y\ge2y/\pi$ on $[0,\pi/2]$, at $y=\pi/p$ as $p\ge2$.
\end{proof}

For a finite set $Y$, maps $L,L'\colon Y\to\T$, a finite family $(L_i)_{i\in\Lambda}$ of maps $Y\to\T$, $n\in\N$
and a bijection $C$ of $Y$, the deviation of \cref{def:circle} satisfies
\begin{equation}\label{eq:deviation}
\begin{gathered}
\dev(L)\ge0,\quad\dev(L+L')\le\dev(L)+\dev(L'),\quad\dev(L-L')\le\dev(L)+\dev(L'),\quad\dev(-L)=\dev(L),\\
\dev(nL)\le n\dev(L),\quad\dev(L\circ C)=\dev(L),\quad
\dev\Bigl(\sum_{i\in\Lambda}L_i\Bigr)\le\sum_{i\in\Lambda}\dev(L_i),
\end{gathered}
\end{equation}
and $\dev(c)=\abs{\ee(c)-1}$ for the constant map $c\in\T$ on $Y\ne\emptyset$: a deviation is an average of
moduli, the other inequalities hold pointwise by \cref{lem:circle}(c) and pass to the linear and monotone average,
a bijection of $Y$ does not change an average over $Y$, and a constant is its own average over $Y\ne\emptyset$.
% Lean: deviation_nonneg, deviation_add_le, deviation_sub_le, deviation_neg, deviation_nsmul_le, deviation_comp_bijective, deviation_sum_le (B0057/Circle/Distance.lean), deviation_const (B0057/CorrelationBound.lean)

\subsection{Filtered cubes}\label{sec:circle-cubes}

\begin{definition}\label{def:cubeparam}
Let $X$ be an abelian group, $F=(F(i))_{i\in\N}$ a family of subgroups of $X$, and $s\in\N$. A
\emph{cube parameter} is a family $\kappa=(\kappa_I)_{I\subseteq\nset s}$ with $\kappa_I\in F(\card I)$
for every $I$; the set of cube parameters is $\CP Fs$. For $\kappa\colon\mathcal P(\nset s)\to X$ and
$S\subseteq\nset s$ put $\vtx_\kappa(S)=\sum_{I\subseteq S}\kappa_I$. For $\Theta\colon X\to\T$ and
$c\colon\mathcal P(\nset s)\to X$ put
\[
\alt_\Theta(c)=\sum_{S\subseteq\nset s}(-1)^{s-\card S}\,\Theta(c(S)).
\]
If $X$ is finite, the \emph{cube deviation} of $\Theta$ is
\[
\cdev_F^s(\Theta)=\Ex_{\kappa\in\CP Fs}\abs{\ee\bigl(\alt_\Theta(\vtx_\kappa)\bigr)-1}.
\]
\end{definition}
% Lean: CubeParameter, cubeVertex, alternatingSum, cubeDeviation (B0057/Cube/Filtered.lean)

In the following proposition, ``$X$ and $F$ as above'' means that $X$ is a finite abelian group and
$F=(F(i))_{i\in\N}$ a family of subgroups of $X$ that is antitone ($F(j)\subseteq F(i)$ for $i\le j$) with $F(0)=X$.

\begin{proposition}\label{prop:filtered-diff}
Let $s,v\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $X$ and $F$ be as above and $j\colon\nset v\to\N$ with $j(i)\ge1$ for every $i$, $v\le s$
  and $s\le\sum_{i\in\nset v}j(i)$. Let $\Theta\colon X\to\T$ and $d\colon X\to X^v$, $w\mapsto d_w$,
  with $d_w(i)\in F(j(i))$ for every $w$ and $i$, and suppose that for every $E\subseteq\nset v$ the
  map $w\mapsto w+\sum_{i\in E}d_w(i)$ is injective. Then
  \[
  \Ex_{w\in X}\bigl\lvert\ee\bigl(\cdiff{d_w}\Theta(w)\bigr)-1\bigr\rvert\le2^s\cdev_F^s(\Theta).
  \]
\item Let $j\colon\nset v\to\N$ with $j(i)\ge1$ for every $i$, $v\le s$ and
  $s\le\sum_{i\in\nset v}j(i)$. There is a surjective map $g\colon\nset s\to\nset v$ with
  $\card{g^{-1}(i)}\le j(i)$ for every $i\in\nset v$.
\item Let $A$ be an abelian group, $g\colon\nset s\to\nset v$ surjective and
  $H\colon\mathcal P(\nset v)\to A$. Then
  \[
  \sum_{S\subseteq\nset s}(-1)^{s-\card S}\,H\bigl(\{i\in\nset v:g^{-1}(i)\subseteq S\}\bigr)
  =\sum_{E\subseteq\nset v}(-1)^{v-\card E}H(E).
  \]
\item Let $X$ be a finite abelian group, $F$ a family of subgroups of $X$ and $\Theta\colon X\to\T$. Then
  $\cdev_F^s(\Theta)\ge0$.
\item Let $X$ and $F$ be as above and $\Theta\colon X\to\T$. Let $u\colon X\to\bigl(\mathcal P(\nset s)\to X\bigr)$,
  $w\mapsto u_w$, satisfy $u_w(I)\in F(\card I)$ for every $w\in X$ and $I\subseteq\nset s$, and suppose that for
  every $\eta\subseteq\nset s$ the map $X\to X$, $w\mapsto w+\sum_{J\subseteq\eta}u_w(J)$, is injective. Then
  \[
  \Ex_{w\in X}\Bigl\lvert\ee\Bigl(\alt_\Theta\bigl(S\mapsto
  w+\textstyle\sum_{J\subseteq S}u_w(J)\bigr)\Bigr)-1\Bigr\rvert\le2^s\cdev_F^s(\Theta).
  \]
\item Let $X$ and $F$ be as above and $i,j,j_a,j_b\in\N$ with $j_a\ge1$, $j_b\ge1$, $i+j\le s$ and
  $s\le ij_a+jj_b$. Let $\Theta\colon X\to\T$, $D\colon X\to X$ with $D(w)\in F(j_a)$ for every $w$, and
  $v'\in F(j_b)$, and suppose that $w\mapsto w+(mD(w)+nv')$ is injective for all $m,n\in\N$. Then
  \[
  \dev\Bigl(w\mapsto\bigl(\fdiff{D(w)}^i\fdiff{v'}^j\Theta\bigr)(w)\Bigr)\le2^s\cdev_F^s(\Theta),
  \]
  where for each $w$ the step $D(w)$ is fixed and the function $\fdiff{D(w)}^i\fdiff{v'}^j\Theta$ is evaluated
  at $w$.
\end{enumerate}
\end{proposition}
% Lean: expect_norm_cubeDiff_le_cubeDeviation, exists_surjective_card_fiber_le, sum_alternating_blocks (B0057/Cube/Grouping.lean), cubeDeviation_nonneg, expect_pi_apply, expect_cubeParameter_empty, cubeVertex_add_correction, expect_norm_le_cubeDeviation (B0057/Cube/Filtered.lean), fin_append_const_apply, sum_fin_append_const, cubeDiff_fin_append_const, deviation_fwdDiff_iter_le (B0057/CorrelationBound.lean)

\begin{proof}
(d) The cube deviation is an average of moduli.

(e) Let $c_w\colon S\mapsto w+\sum_{J\subseteq S}u_w(J)$. Its steps depend on the base point $w$, so $c_w$ is not
the vertex map of a uniformly random cube parameter; its alternating sum is a signed sum of $2^s$ alternating sums
over vertex maps of cube parameters $T_\eta(\kappa)$, each uniformly distributed.

Step 1. $\CP Fs$ is the product of the finite non-empty sets $F(\card I)$, with factor $F(0)=X$ at
$I=\emptyset$, so $\kappa_\emptyset$ is uniform on $X$ and the left side of (e) equals
$\Ex_{\kappa}\abs{\ee(\alt_\Theta(c_{\kappa_\emptyset}))-1}$.

Step 2. For $\eta\subseteq\nset s$ and $\kappa\in\CP Fs$ define $T_\eta(\kappa)$ by
\[
T_\eta(\kappa)_I=\kappa_I+(-1)^{\card I}\sum_{J\subseteq\eta,\ I\subseteq J}u_{\kappa_\emptyset}(J).
\]
For $I\subseteq J$ we have $\card I\le\card J$, so $u_{\kappa_\emptyset}(J)\in F(\card J)\subseteq
F(\card I)$ by antitonicity, and $T_\eta(\kappa)\in\CP Fs$.

Step 3. $T_\eta(\kappa)_\emptyset=\kappa_\emptyset+\sum_{J\subseteq\eta}u_{\kappa_\emptyset}(J)
=c_{\kappa_\emptyset}(\eta)$. If $T_\eta(\kappa)=T_\eta(\kappa')$, the injectivity hypothesis for
$\eta$ gives $\kappa_\emptyset=\kappa'_\emptyset$; then the corrections in the definition of
$T_\eta$ agree, and $\kappa_I=\kappa'_I$ for every $I$. So $T_\eta$ is injective, hence bijective, as
$\CP Fs$ is finite.

Step 4. For maps $\kappa,u\colon\mathcal P(\nset s)\to X$ and $\eta,S\subseteq\nset s$,
\[
\sum_{I\subseteq S}\Bigl(\kappa_I+(-1)^{\card I}\sum_{J\subseteq\eta,\ I\subseteq J}u(J)\Bigr)
=\vtx_\kappa(S)+\sum_{J\subseteq\eta\setminus S}u(J).
\]
Indeed, after exchanging the sums the coefficient of $u(J)$, $J\subseteq\eta$, is $\sum_{I\subseteq
S,\ I\subseteq J}(-1)^{\card I}$, which is $1$ if $S\cap J=\emptyset$ and $0$ otherwise
(\ref{id:signs-g}), and the sets $J\subseteq\eta$ with $S\cap J=\emptyset$ are the subsets of
$\eta\setminus S$. Applied to $u=u_{\kappa_\emptyset}$, this gives
\[
\vtx_{T_\eta(\kappa)}(S)=c_{\kappa_\emptyset}(\eta\setminus S)+\vtx_\kappa(S)-\kappa_\emptyset.
\]

Step 5. Apply (\ref{id:signs-e}) to
$G_0(A,S)=\Theta\bigl(c_{\kappa_\emptyset}(A)+\vtx_\kappa(S)-\kappa_\emptyset\bigr)$. Since
$\vtx_\kappa(\emptyset)=\kappa_\emptyset$, $G_0(\eta,\emptyset)=\Theta(c_{\kappa_\emptyset}(\eta))$, and
by Step 4 the inner sum on the left of (\ref{id:signs-e}) is $\alt_\Theta(\vtx_{T_\eta(\kappa)})$. Hence
\[
\alt_\Theta(c_{\kappa_\emptyset})=\sum_{\eta\subseteq\nset s}(-1)^{\card\eta}\,
\alt_\Theta\bigl(\vtx_{T_\eta(\kappa)}\bigr).
\]

Step 6. By \cref{lem:circle}(d),
$\abs{\ee(\alt_\Theta(c_{\kappa_\emptyset}))-1}\le\sum_\eta\abs{\ee(\alt_\Theta(\vtx_{T_\eta(\kappa)}))-1}$.
Average over $\kappa$. For each of the $2^s$ sets $\eta$, the change of variables
$\kappa\mapsto T_\eta(\kappa)$, a bijection by Step 3, turns
$\Ex_\kappa\abs{\ee(\alt_\Theta(\vtx_{T_\eta(\kappa)}))-1}$ into $\cdev_F^s(\Theta)$.

(b) By induction on $v$, the case $v=0$ forcing $s=0$: for $v+1$, send the first $n_0=\min(j(0),s-v)$ elements of
$\nset s$ to $0$ and the remaining $s-n_0$ onto $1,\dots,v$ by the induction hypothesis, which applies since,
as every $j(i)\ge1$, $1\le n_0\le j(0)$ and $v\le s-n_0\le\sum_{i=1}^{v}j(i)$.

(c) With $m(K)=\sum_{L\subseteq K}(-1)^{\card K-\card L}H(L)$ for $K\subseteq\nset v$,
(\ref{id:signs-c}) gives $H(E)=\sum_{K\subseteq E}m(K)$. Since $K\subseteq\{i:g^{-1}(i)\subseteq
S\}$ if and only if $g^{-1}(K)\subseteq S$, and $g^{-1}(K)=\nset s$ if and only if $K=\nset v$ by
surjectivity, (\ref{id:signs-d}) shows that the left side is $m(\nset v)$; so is the right side, by
the same computation with the identity map in place of $g$.

(a) Let $g\colon\nset s\to\nset v$ be the surjection of (b) and put
$u_w(I)=\sum_{i:\,g^{-1}(i)=I}d_w(i)$ for $I\subseteq\nset s$. Each $i$ in this sum has
$\card I=\card{g^{-1}(i)}\le j(i)$, so $d_w(i)\in F(j(i))\subseteq F(\card I)$ and $u_w(I)\in
F(\card I)$. Grouping the indices $i$ by their fibres, $\sum_{J\subseteq S}u_w(J)=\sum_{i:\,
g^{-1}(i)\subseteq S}d_w(i)$ for every $S\subseteq\nset s$. Hence the injectivity hypothesis of
(e) for $\eta$ is the hypothesis here for $E=\{i:g^{-1}(i)\subseteq\eta\}$, and (c) with
$H(E)=\Theta(w+\sum_{i\in E}d_w(i))$ gives
\[
\cdiff{d_w}\Theta(w)=\alt_\Theta\Bigl(S\mapsto w+\sum_{J\subseteq S}u_w(J)\Bigr).
\]
Now apply (e).

(f) Apply (a) with $i+j$ steps, levels $j_a$ for the first $i$ and $j_b$ for the last $j$, and
$d_w=(D(w)^{(i)},v'^{(j)})$ (notation of \cref{sec:calculus}). The level and counting hypotheses are those of (f);
injectivity holds since $\sum_{l\in E}d_w(l)=mD(w)+nv'$ for $E\subseteq\nset{i+j}$, with $m$ and $n$ the numbers of
elements of $E$ below $i$ and from $i$ on; and by (\ref{id:mixed-h})
$\cdiff{d_w}\Theta(w)=\bigl(\fdiff{D(w)}^i\fdiff{v'}^j\Theta\bigr)(w)$.
\end{proof}

\section{The phase and the cube correlation bound}\label{sec:correlation}

This section introduces the phase $\ph p$ and the admissible families and proves the two facts specific
to the phase: for every map $V$ from a non-empty finite set into $\RT p$, some constant translate $V+\trs rs$ by $\trs rs=(\val(r)\cdot p,\,s,\,0)$ with $r,s\in\Zm p$ makes $\ee(\ph p\circ(V+\trs rs))$
correlate at least $1/p$ with $\ee(\tc{p^2}\circ w\circ V)$ (\cref{prop:correlation}(a)), and adding $p$ times the
shift changes $\eph$ as adding a constant multiple of $(0,0,p)$ to the third coordinate does (\cref{lem:shift}). For a
member $V$ of an admissible family over $\Zm q$ with $q\ne0$, \cref{prop:correlation}(b),(c) give the phase of a non-classical polynomial of
degree at most $k$ with correlation at least $p^{-3/2}$ with $\ee(\ph p\circ V)$ itself, which is the
original-member form \eqref{eq:original-member}. A correlation of the kind the shift produces is bounded by
$\Ccb pk$ times the cube deviation of order $k+1$ (\cref{def:ccb,prop:ccb}), and \cref{lem:pattern-transfer}(f)
combines the shift with this bound.

\begin{definition}\label{def:phase}
Let $p\in\N$. Put $\RT p=\Zm{p^2}\times\Zm p\times\Zm{p^2}$ and write its elements as $(u,v,w)$.
Let $\red\colon\Zm{p^2}\to\Zm p$ be the reduction homomorphism of rings, and for $u\in\Zm{p^2}$ let
$\dig(u)\in\Zm p$ be the image of $\fl{\val u/p}$. The \emph{phase} is
\[
\ph p(u,v,w)=\tc{p^2}(w)+\tc p\bigl(\dig(u)\,v\bigr)\in\T.
\]
For $q,M\in\N$ and $W\colon(\Zm q)^M\to\RT p$, $\eph(W)\colon(\Zm q)^M\to\C$ is the map
$t\mapsto\ee(\ph p(W(t)))$.
\end{definition}
% Lean: ResidueTriple, reduction, secondDigit, phase, expPhase (B0057/Construction.lean)

\begin{definition}\label{def:aif}
Let $q\in\N$ and let $E$ be an abelian group. An \emph{affine-invariant family} over $\Zm q$ with
values in $E$ is a family $R=(R_r)_{r\in\N}$, where $R_r$ is a subgroup of the group of all maps
$(\Zm q)^r\to E$, such that for all $r,r'\in\N$, every additive map
$\varphi\colon(\Zm q)^r\to(\Zm q)^{r'}$, every $c\in(\Zm q)^{r'}$ and every $Q\in R_{r'}$, the map
$t\mapsto Q(\varphi(t)+c)$ lies in $R_r$.
\end{definition}
% Lean: AffineInvariantFamily (B0057/AffineInvariant/Basic.lean)

\begin{definition}\label{def:unitder}
Let $R$ be an affine-invariant family over $\Zm q$ with values in $E$, and $M,j\in\N$. For
$t\in(\Zm q)^M$ and $u\in(\Zm q)^j$ let $(t,u)\in(\Zm q)^{M+j}$ be the concatenation, and let
$e_0,\dots,e_{j-1}$ be the unit vectors of $(\Zm q)^j$. The \emph{unit derivative} of
$Q\colon(\Zm q)^{M+j}\to E$ is the map $\uder jQ\colon(\Zm q)^M\to E$,
\[
\uder jQ(t)=\cdiff{(e_0,\dots,e_{j-1})}\bigl[u\mapsto Q(t,u)\bigr](0).
\]
The map $Q\mapsto\uder jQ$ is additive. The \emph{derived subgroup} $\dsub RMj$ is the image of
$R_{M+j}$ under it, a subgroup of the group of maps $(\Zm q)^M\to E$, and $\fsub RMj$ is the subgroup
$\dsub RMj\cap\dsub RM1$ of the group $\dsub RM1$.
\end{definition}
% Lean: AffineInvariantFamily.unitDerivative, AffineInvariantFamily.unitDerivativeHom, AffineInvariantFamily.derivSubgroup (B0057/AffineInvariant/Basic.lean), AffineInvariantFamily.filtration (B0057/AffineInvariant/Extension.lean)

Below $u(\cdot),v(\cdot),w(\cdot)$ denote the three coordinates of $\RT p$.

\begin{definition}\label{def:admissible}
Let $p$ be a prime and $q,a,b,k\in\N$. An \emph{admissible family} with parameters $(p,q,a,b,k)$ is
an affine-invariant family $R$ over $\Zm q$ with values in $\RT p$ such that for every $M\in\N$,
where elements of $\RT p$ stand for the constant maps $(\Zm q)^M\to\RT p$:
\begin{enumerate}[label=(\alph*)]
\item $(1,0,0)\in\dsub RMa$;
\item $(0,1,0)\in\dsub RMb$;
\item $(0,0,p)\in\dsub RMk$;
\item for every $W\in R_M$ there is $\ell\colon(\Zm q)^M\to\Zm{p^2}$ with
  $\bigl(t\mapsto(0,0,\ell(t))\bigr)\in\dsub RMa$ and $\red(\ell(t))=v(W(t))-v(W(0))$ for every $t$;
\end{enumerate}
and such that
\begin{enumerate}[label=(\alph*),resume]
\item for every $n\in\N$ and every $V\in R_n$, the three maps $x\mapsto\tc{p^2}(u(V(x)))$,
  $x\mapsto\tc p(v(V(x)))$ and $x\mapsto\tc{p^2}(w(V(x)))$ on $(\Zm q)^n$ are non-classical
  polynomials of degree at most $k$.
\end{enumerate}
\end{definition}
% Lean: AdmissibleFamily (B0057/Construction.lean)

\subsection{The shift and the correlation}\label{sec:correlation-phase}

\begin{definition}\label{def:shift}
Let $p$ be a prime, $q,a,b,k,M\in\N$ and $R$ an admissible family with parameters $(p,q,a,b,k)$.
\begin{enumerate}[label=(\alph*)]
\item $K(M)$ is the subgroup of maps $\kappa\colon(\Zm q)^M\to\RT p$ with
  $v(\kappa(t))=v(\kappa(0))$ for every $t$.
\item For $g\colon(\Zm q)^M\to\Zm p$, the \emph{chosen lift} $\ell_g\colon(\Zm q)^M\to\Zm{p^2}$ is
  an element, fixed by a choice operator, of the set of maps $\ell$ with
  $\bigl(t\mapsto(0,0,\ell(t))\bigr)\in\dsub RMa$ and $\red(\ell(t))=g(t)$ for every $t$, if this set
  is non-empty, and $\ell_g=0$ otherwise.
\item For $W\colon(\Zm q)^M\to\RT p$ let $g_W(t)=v(W(t))-v(W(0))$. The \emph{shift} of $W$ is the map
  $\shift(W)\colon(\Zm q)^M\to\RT p$, $t\mapsto\bigl(1,0,-\ell_{g_W}(t)\bigr)$.
\end{enumerate}
\end{definition}
% Lean: AdmissibleFamily.sndConstSubgroup, AdmissibleFamily.chosenLift, AdmissibleFamily.shift (B0057/Construction.lean)

\begin{lemma}\label{lem:shift}
Let $p$ be a prime, $q,M\in\N$ and $W\colon(\Zm q)^M\to\RT p$.
\begin{enumerate}[label=(\alph*)]
\item For every $j\in\N$ and every $t$,
  $\eph\bigl(W+j\cdot(0,0,p)\bigr)(t)=\ee\bigl(j\cdot\tc p(1)\bigr)\cdot\eph(W)(t)$, where $(0,0,p)$
  stands for the constant map.
\end{enumerate}
Let moreover $a,b,k\in\N$ and let $R$ be an admissible family with parameters $(p,q,a,b,k)$.
\begin{enumerate}[label=(\alph*),resume]
\item If $W\in R_M$, then $\bigl(t\mapsto(0,0,\ell_{g_W}(t))\bigr)\in\dsub RMa$ and
  $\red(\ell_{g_W}(t))=v(W(t))-v(W(0))$ for every $t$.
\item If $W\in R_M$, then $\shift(W)\in\dsub RMa$.
\item If $W\in R_M$, then $\red\bigl(w(\shift(W)(t))\bigr)=-\bigl(v(W(t))-v(W(0))\bigr)$ for every $t$.
\item $\shift(W)\in K(M)$, and $\shift(W+\kappa)=\shift(W)$ for every $\kappa\in K(M)$.
\item If $W\in R_M$, then
  $\eph\bigl(W+p\cdot\shift(W)\bigr)=\eph\bigl(W+\val(v(W(0)))\cdot(0,0,p)\bigr)$.
\end{enumerate}
The remaining parts concern only the prime $p$.
\begin{enumerate}[label=(\alph*),resume]
\item For $m\in\N$, $\dig(m)$ is the image of $\fl{m/p}$ in $\Zm p$, where on the left $m$ stands for
  its image in $\Zm{p^2}$.
\item For $r\in\Zm{p^2}$, $\dig(r+p)=\dig(r)+1$.
\item For $m\in\Z$, $\tc{p^2}(m)=\cdv m{p^2}$, where on the left $m$ stands for its image in
  $\Zm{p^2}$.
\item For $\ell\in\Zm{p^2}$, $\tc{p^2}(p\ell)=\tc p(\red\ell)$.
\item $\tc{p^2}(p)=\tc p(1)$.
\end{enumerate}
\end{lemma}
% Lean: AdmissibleFamily.expPhase_add_const_thd, AdmissibleFamily.chosenLift_spec, AdmissibleFamily.shift_mem, AdmissibleFamily.shift_lift, AdmissibleFamily.shift_mem_sndConstSubgroup, AdmissibleFamily.shift_add, AdmissibleFamily.expPhase_add_shift, secondDigit_natCast, secondDigit_add, toCircle_sq_intCast, toCircle_sq_mul, toCircle_sq_self (B0057/Construction.lean)

\begin{proof}
(g) and (h) follow from $m=p^2\fl{m/p^2}+(m\bmod p^2)$ and $\fl{(\val r+p)/p}=\fl{\val r/p}+1$. In (i) both
sides are images of fractions with denominator $p^2$ and numerators congruent modulo $p^2$, and (j), (k) follow
from (i) and $\cdv{p\val\ell}{p^2}=\tc p(\val\ell)$ (\cref{lem:circle}(f),(g),(h)). (a) holds because $\ph p$
depends on the third coordinate through the additive map $\tc{p^2}$, by (k) and since $\ee$ is a homomorphism
(\cref{lem:circle}(a),(h)). (b) is \cref{def:admissible}(d) with the choice of \cref{def:shift}(b); (c) holds as
$\shift(W)=(1,0,0)-(t\mapsto(0,0,\ell_{g_W}(t)))$, with \cref{def:admissible}(a) and part (b); (d) follows from (b) as
$\red$ is additive; (e) holds as the second coordinate of $\shift(W)$ is $0$ and $g_{W+\kappa}=g_W$.

(f) With $W(t)=(u,v,w)$ and $\ell=\ell_{g_W}$, $(W+p\,\shift(W))(t)=(u+p,\,v,\,w-p\ell(t))$, and by the additivity
of $\tc{p^2}$ and $\tc p$, (h), (j) and (b),
\[
\ph p\bigl((W+p\,\shift(W))(t)\bigr)
=\tc{p^2}(w)-\bigl(\tc p(v)-\tc p(v(W(0)))\bigr)+\tc p(\dig(u)v)+\tc p(v)
=\ph p(W(t))+\tc p(v(W(0))).
\]
As $\tc p(v(W(0)))=\val(v(W(0)))\,\tc p(1)$, (a) with $j=\val(v(W(0)))$ gives (f).
\end{proof}

\begin{proposition}\label{prop:correlation}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime, $X$ a non-empty finite set and $V\colon X\to\RT p$, and write
  $V(x)=(u_x,v_x,w_x)$. For $r,s\in\Zm p$ let $\trs rs=(\val(r)\cdot p,\,s,\,0)\in\RT p$, where
  $\val(r)\cdot p$ is the $\val(r)$-fold sum of $p$ in $\Zm{p^2}$. There are $r,s\in\Zm p$ with
  \[
  \frac1p\le\Bigl\lvert\Ex_{x\in X}\ee\bigl(\ph p(V(x)+\trs rs)\bigr)\cdot\cj{\ee\bigl(\tc{p^2}(w_x)\bigr)}\Bigr\rvert.
  \]
\item Let $p$ be a prime and $q,n\in\N$ with $q\ne0$, and let $V\colon(\Zm q)^n\to\RT p$. Write
  $V(x)=(u_x,v_x,w_x)$. There are $\xi\in\Zm{p^2}$ and $\eta\in\Zm p$ with
  \[
  p^{-3/2}\le\Bigl\lvert\Ex_{x\in(\Zm q)^n}\ee\bigl(\ph p(V(x))\bigr)\cdot
  \cj{\ee\bigl(\tc{p^2}(w_x)+\tc{p^2}(\xi u_x)+\tc p(\eta v_x)\bigr)}\Bigr\rvert.
  \]
\item Let $p$ be a prime, $q,a,b,k,n\in\N$, $R$ an admissible family with parameters $(p,q,a,b,k)$,
  $V\in R_n$, $\xi\in\Zm{p^2}$ and $\eta\in\Zm p$. Then the map
  \[
  x\mapsto\tc{p^2}(w(V(x)))+\tc{p^2}(\xi\,u(V(x)))+\tc p(\eta\,v(V(x)))
  \]
  on $(\Zm q)^n$ is a non-classical polynomial of degree at most $k$.
\end{enumerate}
\end{proposition}
% Lean: secondDigit_add_nsmul, translate, phase_add_translate, sum_sum_toCircle_mul_add, exists_inv_le_norm_of_sum_eq, exists_translate_correlation (B0131/Translate.lean), coe_toCircle_toCircle, sum_toCircle_mul, sum_conj_mul_toCircle, one_le_card_mul_expect_eq, exists_correlation (B0057/Correlation.lean), AdmissibleFamily.isNonclassicalPoly_correlation (B0057/Failure.lean)

\begin{proof}
For $N\ne0$ the maps $a\mapsto\ee(\tc N(\xi a))$, $\xi\in\Zm N$, are the additive characters of $\Zm N$
(\cref{lem:circle}(a),(h)), and orthogonality gives, for $d,r,r'\in\Zm N$,
\[
\sum_{\xi\in\Zm N}\ee(\tc N(\xi d))=N\cdot\mathbf 1[d=0],\qquad
\sum_{\xi\in\Zm N}\cj{\ee(\tc N(\xi r))}\,\ee(\tc N(\xi r'))=N\cdot\mathbf 1[r=r'].\tag{$\ast$}
\]

(a) By induction with \cref{lem:shift}(h), $\dig(u+\val(r)\cdot p)=\dig(u)+r$, so
$\ph p(V(x)+\trs rs)=\tc{p^2}(w_x)+\tc p((\dig(u_x)+r)(v_x+s))$, the factor $\ee(\tc{p^2}(w_x))$ cancels, and the
average is $A_{r,s}=\Ex_{x\in X}\ee(\tc p((\dig(u_x)+r)(v_x+s)))$. For fixed $d,t\in\Zm p$ the substitutions
$r'=d+r$, $s'=t+s$ and ($\ast$) for $N=p$ give $\sum_{r,s}\ee(\tc p((d+r)(t+s)))=\sum_{r'}p\cdot\mathbf 1[r'=0]=p$;
with $d=\dig(u_x)$, $t=v_x$ this gives $\sum_{r,s}A_{r,s}=p$, as $X$ is non-empty, and by the triangle inequality
one of the $p^2$ numbers $A_{r,s}$ has modulus at least $1/p$.

(b) After the cancellation of $\tc{p^2}(w_x)$ the average is
$a(\xi,\eta)=\Ex_xA(x)\,\cj{\ee(\tc{p^2}(\xi u_x)+\tc p(\eta v_x))}$, where $A(x)=\ee(\tc p(\dig(u_x)v_x))$ has
modulus $1$ and depends only on $(u_x,v_x)$. Expanding $\abs{a}^2$ over pairs $x,x'$ and summing over the $p^3$
pairs $(\xi,\eta)$ with ($\ast$) for $N=p^2$ and $N=p$ gives Parseval's identity
$\sum_{\xi,\eta}\abs{a(\xi,\eta)}^2=p^3\sum_b\omega(b)^2$, where $\omega(b)$ is the proportion of $x$ with
$(u_x,v_x)=b\in\Zm{p^2}\times\Zm p$; the Cauchy--Schwarz inequality over the $p^3$ values $b$ bounds the right
side below by $(\sum_b\omega(b))^2=1$, so $\abs{a(\xi,\eta)}^2\ge p^{-3}$ for some $(\xi,\eta)$.

(c) As $\tc{p^2}(\xi u)=\val(\xi)\,\tc{p^2}(u)$ and $\tc p(\eta v)=\val(\eta)\,\tc p(v)$ (\cref{lem:circle}(h)),
the map is an integer combination of the three maps of \cref{def:admissible}(e), so it has degree at most $k$
(\ref{id:mixed-j}).
\end{proof}

\subsection{The cube correlation bound}\label{sec:correlation-ccb}

\begin{lemma}\label{lem:nsmul-deviation}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $Y$ be a finite set and $g\colon\N\to(Y\to\T)$ such that
  \begin{enumerate}[label=(\roman*)]
  \item $\dev(g_{l+1})\le2\dev(g_l)$ for every $l\in\N$, and
  \item $\sum_{m=0}^{p}\binom pm\,g_{m+l}(w)=g_l(w)$ for every $l\in\N$ and $w\in Y$.
  \end{enumerate}
  Then $\dev(w\mapsto p\cdot g_j(w))\le\Brec j\cdot\dev(g_p)$ for every $j\in\N$ with $j\ge1$, with $\Brec j$ as in
  \cref{sec:intro-results}.
\item Let $X$ be an abelian group, $u,v\in X$ and $H\colon X\to\T$. Then
  $\fdiff u\fdiff vH=\fdiff v\fdiff uH$, and $\fdiff u^a\fdiff v^bH=\fdiff v^b\fdiff u^aH$ for all
  $a,b\in\N$.
\item Let $Y$ be a finite set and $g\colon\N\to(Y\to\T)$ with $\dev(g_{l+1})\le2\dev(g_l)$ for every
  $l\in\N$. Then $\dev(g_{l+t})\le2^t\dev(g_l)$ for all $l,t\in\N$.
\end{enumerate}
\end{lemma}
% Lean: binomialRecurrence (B0133/Statements/Main.lean), binomialRecurrence_of_le, binomialRecurrence_of_lt, deviation_nsmul_le_binomialRecurrence (B0133/Recurrence.lean), fwdDiff_fwdDiff_comm, fwdDiff_iter_comm, deviation_iterate_le (B0057/CorrelationBound.lean)

\begin{proof}
(b) Both sides of the first identity at $w$ equal $H(w+u+v)-H(w+u)-H(w+v)+H(w)$, and iterates of
commuting maps commute. (c) Induction on $t$. (a) is proved in \cref{app:explicit}.
\end{proof}

\begin{definition}\label{def:ccb}
Let $p,k,a,b\in\N$ and $\Ccube\in\R$. The \emph{cube correlation bound} $\CCB(p,k,a,b,\Ccube)$ is the
following statement. Let $X$ be a finite abelian group,
$F=(F(i))_{i\in\N}$ an antitone family of subgroups of $X$ with $F(1)=X$, $\Theta\colon X\to\T$,
$f_0\colon X\to\C$, $z,\beta\in X$, $K$ a subgroup of $X$, $\delta\colon X\to X$ and $y\colon X\to\Zm p$,
such that for all $w\in X$ and $\kappa\in K$:
\begin{enumerate}[label=(\arabic*)]
\item $\abs{f_0(w)}=1$;
\item $z\in F(k)$, $\beta\in F(b)$, $p\beta=0$ and $\beta\in K$;
\item $\delta(w)\in F(a)$, $\delta(w)\in K$ and $\delta(w+\kappa)=\delta(w)$;
\item $y(w+\beta)=y(w)+1$;
\item $f_0(w+z)=\ee(\tc p(1))\,f_0(w)$;
\item $\Theta(w+p\,\delta(w))=\Theta(w+\val(y(w))\,z)$.
\end{enumerate}
Then
\[
\Bigl\lvert\Ex_{w\in X}f_0(w)\,\cj{\ee(\Theta(w))}\Bigr\rvert\le\Ccube\cdot\cdev_F^{k+1}(\Theta).
\]
\end{definition}
% Lean: CubeCorrelationBound (B0057/CorrelationBound.lean)

\begin{proposition}\label{prop:ccb}
Let $p$ be a prime and $k\in\N$. Then $\Ccb pk\ge0$, and if $a,b\in\N$ with $k,a,b\ge1$, $k+1\le pa+b$ and
$k+1\le a+pb$, then $\CCB(p,k,a,b,\Ccb pk)$ holds, with $\Ccb pk$ as in \cref{sec:intro-results}.
\end{proposition}
% Lean: cubeCorrelationConstant (B0133/Statements/Main.lean), cubeCorrelationConstant_nonneg, cubeCorrelationBound_cubeCorrelationConstant (B0133/CorrelationExplicit.lean), CubeCorrelationBound (B0057/CorrelationBound.lean)

In particular, under these conditions there is $\Ccube\in\R$ with $\Ccube\ge0$ such that $\CCB(p,k,a,b,\Ccube)$ holds.
% Lean: exists_cubeCorrelationBound (B0057/CorrelationBound.lean)

When $\cdev_F^{k+1}(\Theta)=0$, every difference of $\Theta$ of the form of \cref{prop:filtered-diff}(f) with at
most $k+1$ steps in $F(j_1),\dots,F(j_r)$ and weight $j_1+\dots+j_r\ge k+1$ vanishes, so $\varphi=\fdiff z\Theta$ is
constant, and if $A=\Ex_wf_0(w)\cj{\ee(\Theta(w))}\ne0$ then (5) forces $\varphi=\tc p(1)$, whence (2) to (4) and
(6) give $\Phi(w)=\fdiff\beta\Theta(w+p\delta(w))-\fdiff\beta\Theta(w)=\tc p(1)$. On the other hand Newton's
formula along $\delta(w)$ writes $\Phi(w)$ as $G_{p,1}(w)+\sum_{0<i<p}\frac{\binom pi}p\,p\,G_{i,1}(w)$ with
$G_{i,j}=\fdiff{\delta(w)}^i\fdiff\beta^j\Theta$; here $G_{p,1}$ is a difference of $G_{m_0,1}$, $m_0=\min(p,k)$, of
weight $m_0a+b\ge k+1$, and, as $p\beta=0$, Newton's formula along $\beta$ expresses $p\,G_{i,1}$ through
differences of $G_{1,m_0}$, of weight $a+m_0b\ge k+1$, so $\Phi=0$ and $\ee(\tc p(1))=1$, which is false; so $A=0$. The proof
replaces each identity by a bound in terms of $\cdev_F^{k+1}(\Theta)$, the recurrence by
\cref{lem:nsmul-deviation}(a) and the contradiction by $\abs{\ee(\tc p(1))-1}\ge4/p$.

\begin{proof}
In the formula for $\Ccb pk$ every factor is non-negative, as $p\ge2$ and $\Brec1,\Srec\in\N$; so $\Ccb pk\ge0$. Now let
$k,a,b$ be as in the second assertion, put $\theta=\tc p(1)$, and let $X,F,\Theta,f_0,z,\beta,K,\delta,y$ satisfy (1)
to (6) of \cref{def:ccb}. Since $F$ is antitone and $F(1)=X$, also $F(0)=X$. Write
$\mathcal D=\cdev_F^{k+1}(\Theta)\ge0$ (\cref{prop:filtered-diff}(d)), $\varepsilon_1=2^{k+1}\mathcal D\ge0$ and
$A=\Ex_wf_0(w)\cj{\ee(\Theta(w))}$. All deviations are over $X$. For all $m,l\in\N$,
\begin{equation}\label{eq:ccb-inject}
\text{the map }w\mapsto w+m\delta(w)+l\beta\text{ of }X\text{ is injective.}
\end{equation}
Indeed, if $w+m\delta(w)+l\beta=w'+m\delta(w')+l\beta$, then $w'-w=m\delta(w)-m\delta(w')\in K$ by (3), so
$\delta(w')=\delta(w+(w'-w))=\delta(w)$ by (3), and cancelling gives $w=w'$.

The first difference along $z$. Let $\varphi(w)=\Theta(w+z)-\Theta(w)$. For every
$v\in X$, $\dev(w\mapsto\varphi(w+v)-\varphi(w))\le\varepsilon_1$ by \cref{prop:filtered-diff}(f) with $s=k+1$,
$i=j=1$, $j_a=1$, $j_b=k$, $D$ the constant map $v\in F(1)$ and $v'=z\in F(k)$; its conditions hold as $k\ge1$ and
the maps $w\mapsto w+mv+lz$ are translations. Averaging over $v$ and substituting $w'=w+v$ (with
\cref{lem:circle}(c) for the sign) gives
$\Ex_{w'}\Ex_w\abs{\ee(\varphi(w)-\varphi(w'))-1}\le\varepsilon_1$, so there is $w'\in X$ with
$\dev(w\mapsto\varphi(w)-\varphi(w'))\le\varepsilon_1$. Fix it and put
$r'=\abs{\ee(\varphi(w')-\theta)-1}\ge0$. Then
\begin{equation}\label{eq:ccb-r}
\abs A\,r'\le\varepsilon_1.
\end{equation}
Indeed, translating by $z$ and using (5) and
$\Theta(w+z)=\Theta(w)+\varphi(w)$ gives $\cj{\ee(\theta)}A=A'$ with
$A'=\Ex_wf_0(w)\cj{\ee(\Theta(w))}\,\cj{\ee(\varphi(w))}$. Since the summands of $A$ have modulus $1$
and $\abs{\ee(\vartheta)-\ee(\vartheta')}=\abs{\ee(\vartheta-\vartheta')-1}$ (\cref{lem:circle}(b)), the choice of
$w'$ gives $\abs{A'-\cj{\ee(\varphi(w'))}A}\le\varepsilon_1$, and the left side equals
$\abs{\cj{\ee(\theta)}-\cj{\ee(\varphi(w'))}}\,\abs A=\abs A\,r'$ by the same identity.

Multiples of $z$. For every $m\in\N$,
$\dev\bigl(w\mapsto\Theta(w+mz)-\Theta(w)-m\theta\bigr)\le m(\varepsilon_1+r')$, by induction on $m$
from the splitting
\[
\Theta(w+(m+1)z)-\Theta(w)-(m+1)\theta=\bigl[\Theta((w+z)+mz)-\Theta(w+z)-m\theta\bigr]
+\bigl[(\varphi(w)-\varphi(w'))+(\varphi(w')-\theta)\bigr].
\]
The first bracket is the case $m$ translated by $z$; the second has deviation at most
$\varepsilon_1+r'$ by the choice of $w'$ and \eqref{eq:deviation}.

The defect $\gamma$. Let $\gamma(w)=\Theta(w+p\delta(w))-\Theta(w)-\tc p(y(w))$. By
(6) and $\tc p(y(w))=\val(y(w))\cdot\theta$ (\cref{lem:circle}(h)),
$\gamma(w)=\Theta(w+mz)-\Theta(w)-m\theta$ with $m=\val(y(w))<p$. As $m$ depends on $w$,
$\abs{\ee(\gamma(w))-1}$ is bounded by the sum of the non-negative terms $\abs{\ee(\Theta(w+mz)-\Theta(w)-m\theta)-1}$ over
$m=0,\dots,p-1$; averaging over $w$ and applying the bound for multiples of $z$ gives
\[
2\dev(\gamma)\le2\sum_{m=0}^{p-1}m(\varepsilon_1+r')=p(p-1)(\varepsilon_1+r').
\]

The second difference $\Phi$. Let
$\Phi(w)=\Theta(w+\beta+p\delta(w))-\Theta(w+\beta)-\Theta(w+p\delta(w))+\Theta(w)$. Since
$\delta(w+\beta)=\delta(w)$ by (2) and (3), $y(w+\beta)=y(w)+1$ by (4) and $\tc p$ is additive,
$\Phi(w)-\theta=\gamma(w+\beta)-\gamma(w)$, and \eqref{eq:deviation} with the translation $w\mapsto w+\beta$ gives
\begin{equation}\label{eq:ccb-phi-theta}
\dev\bigl(w\mapsto\Phi(w)-\theta\bigr)\le2\dev(\gamma)\le p(p-1)(\varepsilon_1+r').
\end{equation}

The array $G_{i,j}$. For $i,j\in\N$ let
$G_{i,j}(w)=\bigl(\fdiff{\delta(w)}^i\fdiff\beta^j\Theta\bigr)(w)$, the direction $\delta(w)$ being
frozen at the evaluation point. Since $\delta(w)\in K$ and $\beta\in K$, (3) gives
$\delta(w+\delta(w))=\delta(w+\beta)=\delta(w)$, and with \cref{lem:nsmul-deviation}(b),
\[
G_{i+1,j}(w)=G_{i,j}(w+\delta(w))-G_{i,j}(w),\qquad G_{i,j+1}(w)=G_{i,j}(w+\beta)-G_{i,j}(w).
\]
As $w\mapsto w+\delta(w)$ is a bijection of the finite set $X$ by \eqref{eq:ccb-inject}, \eqref{eq:deviation}
gives $\dev(G_{i+1,j})\le2\dev(G_{i,j})$ and $\dev(G_{i,j+1})\le2\dev(G_{i,j})$. Newton's formula
$H(x+nv)=\sum_{m=0}^n\binom nm\fdiff v^mH(x)$ (Mathlib, \texttt{shift\_eq\_sum\_fwdDiff\_iter}) with $v=\beta$,
$n=p$, $H=\fdiff\beta^l\fdiff{\delta(w)}^i\Theta$ and $x=w$, together with $p\beta=0$ and
\cref{lem:nsmul-deviation}(b), gives
$\sum_{m=0}^{p}\binom pmG_{i,m+l}(w)=G_{i,l}(w)$. So for each $i$ the sequence $j\mapsto G_{i,j}$ satisfies (i) and
(ii) of \cref{lem:nsmul-deviation}(a), and that lemma at $j=1$ gives
\[
\dev(w\mapsto p\cdot G_{i,1}(w))\le\Brec1\dev(G_{i,p}).
\]

Bounds from the cube deviation. Let $m_0=\min(p,k)$; then $k+1\le m_0a+b$ and $k+1\le a+m_0b$, by the hypotheses
if $p\le k$ and by $a,b\ge1$ if $k<p$. The cut at $m_0$ keeps the number $m_0+1$ of steps at most $k+1$ when $k<p$.
\Cref{prop:filtered-diff}(f) with $s=k+1$, $(i,j)=(m_0,1)$, $j_a=a$, $j_b=b$, $D=\delta$ and $v'=\beta$ (its
conditions hold by (2), (3) and \eqref{eq:ccb-inject}) gives $\dev(G_{m_0,1})\le\varepsilon_1$, and with
$(i,j)=(1,m_0)$ it gives $\dev(G_{1,m_0})\le\varepsilon_1$. The doubling bounds and \cref{lem:nsmul-deviation}(c)
then give $\dev(G_{p,1})\le2^{p-m_0}\varepsilon_1\le2^p\varepsilon_1$ and, for $i\ge1$,
$\dev(G_{i,p})\le2^{i-1}\dev(G_{1,p})\le2^{i-1}2^p\varepsilon_1$.

The deviation of $\Phi$. As $\Phi(w)=\fdiff\beta\Theta(w+p\delta(w))-\fdiff\beta\Theta(w)$, Newton's formula
with $v=\delta(w)$, $n=p$ and $H=\fdiff\beta\Theta$, and $p\mid\binom pi$ for $0<i<p$ give
\[
\Phi(w)=G_{p,1}(w)+\sum_{i=1}^{p-1}\frac{\binom pi}{p}\bigl(p\cdot G_{i,1}(w)\bigr).
\]
By \eqref{eq:deviation} for sums and natural multiples and the bounds above,
\begin{equation}\label{eq:ccb-phi}
\dev(\Phi)\le2^p\varepsilon_1+\sum_{i=1}^{p-1}\frac{\binom pi}{p}\Brec1\,2^{i-1}2^p\varepsilon_1
=2^p\varepsilon_1\bigl(1+\Brec1\Srec\bigr)=2^{p+k+1}\bigl(1+\Brec1\Srec\bigr)\mathcal D.
\end{equation}

Conclusion. By \cref{lem:circle-near}(b), $\theta$ being the image of $1/p$,
\[
\frac4p\le\abs{\ee(\theta)-1}=\Ex_w\abs{\ee(\theta)-1}
\le\Ex_w\bigl(\abs{\ee(\Phi(w))-1}+\abs{\ee(\Phi(w)-\theta)-1}\bigr)
=\dev(\Phi)+\dev\bigl(w\mapsto\Phi(w)-\theta\bigr),
\]
by the triangle inequality of \cref{lem:circle}(c). Multiplying by $\abs A\le1$ and using \eqref{eq:ccb-phi},
\eqref{eq:ccb-phi-theta} and \eqref{eq:ccb-r},
\[
\frac4p\abs A\le2^{p+k+1}\bigl(1+\Brec1\Srec\bigr)\mathcal D+p(p-1)\varepsilon_1+p(p-1)\abs A\,r'
\le2^{p+k+1}\bigl(1+\Brec1\Srec\bigr)\mathcal D+2p(p-1)\varepsilon_1,
\]
and $2p(p-1)\varepsilon_1=p(p-1)2^{k+2}\mathcal D$; multiplying by $p/4$ gives $\abs A\le\Ccb pk\,\mathcal D$.
\end{proof}

\section{Affine-invariant families}\label{sec:affine}

This section studies an affine-invariant family $R$ over $\Zm q$ with values in an abelian group $E$
(\cref{def:aif,def:unitder}); throughout, $q\in\N$ and $R$ is such a family. Its derived subgroups
decrease and contain the cube differences of members of $R$, and the restriction of a member to a
parallelepiped is a base point plus Möbius coefficients in the filtration $\fsub RM\cdot$
(\cref{lem:derived}). When the directions have a left inverse, every choice of base point and of Möbius
coefficients along two parallelepipeds is attained (\cref{prop:cube-map}); this is the algebraic input of
\cref{prop:equidistribution}.

\begin{definition}\label{def:restriction}
Let $q,M,n,s\in\N$, let $E$ be an abelian group, $h\in((\Zm q)^n)^M$ and $V\colon(\Zm q)^n\to E$.
For $t\in(\Zm q)^M$ put $t\cdot h=\sum_{i\in\nset M}t_ih_i$. The \emph{restriction} of $V$ along $h$
at $x\in(\Zm q)^n$ is the map $\restr hV(x)\colon(\Zm q)^M\to E$, $t\mapsto V(x+t\cdot h)$. For
$c\in((\Zm q)^n)^{s+1}$ and $I\subseteq\nset s$, the \emph{Möbius coefficient} $\mcoef hcVI$ is the
map $(\Zm q)^M\to E$,
\[
\mcoef hcVI(t)=\mdiff{c'}I\bigl[y\mapsto V(y+t\cdot h)-V(t\cdot h)\bigr](c_0),
\qquad c'\in((\Zm q)^n)^s,\ c'_i=c_{i+1}.
\]
\end{definition}
% Lean: AffineInvariantFamily.combination, AffineInvariantFamily.restriction, AffineInvariantFamily.mobiusCoefficient (B0057/AffineInvariant/Basic.lean)

\begin{definition}\label{def:leftinv}
Let $q,r,n\in\N$. A tuple $y\in((\Zm q)^n)^r$ \emph{has a left inverse} if there is a
$\Zm q$-linear map $L\colon(\Zm q)^n\to(\Zm q)^r$ with $L(y_i)=e_i$ for every $i\in\nset r$, where
$e_i$ is the $i$-th unit vector of $(\Zm q)^r$.
\end{definition}
% Lean: HasLeftInverse (B0057/AffineInvariant/Extension.lean)

The concatenation $(t,u)\in(\Zm q)^{M+j}$ of $t\in(\Zm q)^M$ and $u\in(\Zm q)^j$ equals $(t,0)+(0,u)$,
and for $y\in((\Zm q)^n)^r$ the map $w\mapsto w\cdot y$ is additive with $e_i\cdot y=y_i$. For $s\in\N$ and $S\subseteq\nset s$ let $(1,\indv S)\in(\Zm q)^{s+1}$
have coordinate $0$ equal to $1$ and coordinate $i+1$ equal to $1$ for $i\in S$ and to $0$ for
$i\notin S$, so that $(1,\indv S)\cdot c=c_0+\sum_{i\in S}c_{i+1}$ for $c\in((\Zm q)^n)^{s+1}$. We
write $\fsub RM\cdot$ for the family $j\mapsto\fsub RMj$ of subgroups of $\dsub RM1$.

\begin{lemma}\label{lem:derived}
Let $M,n,j,s\in\N$, $h\in((\Zm q)^n)^M$ and $c\in((\Zm q)^n)^{s+1}$.
\begin{enumerate}[label=(\alph*)]
\item Let $V\in R_n$, $\varphi\colon(\Zm q)^M\to(\Zm q)^n$ additive, $x\in(\Zm q)^n$ and
  $d\in((\Zm q)^n)^j$. Then the map $t\mapsto\cdiff d\bigl[y\mapsto V(y+\varphi(t))\bigr](x)$ lies
  in $\dsub RMj$. For $v\in(\Zm q)^n$, the map
  $t\mapsto\cdiff{(v,d)}\bigl[y\mapsto V(y+\varphi(t))\bigr](x)$ also lies in $\dsub RMj$.
\item $\dsub RM{j+1}\subseteq\dsub RMj$; hence $j\mapsto\dsub RMj$ is antitone.
\item $\dsub RMj\subseteq R_M$.
\item For $V\in R_n$, $\restr hV(0)\in R_M$.
\item The family $j\mapsto\fsub RMj$ is antitone, $\fsub RM1=\dsub RM1$ and $\fsub RM0=\dsub RM1$.
\item For $V\colon(\Zm q)^n\to E$ and $S\subseteq\nset s$,
  $\restr hV\bigl(c_0+\sum_{i\in S}c_{i+1}\bigr)=\restr hV(0)+\sum_{I\subseteq S}\mcoef hcVI$.
\item For $V,V'\colon(\Zm q)^n\to E$ and $I\subseteq\nset s$,
  $\mcoef hc{V+V'}I=\mcoef hcVI+\mcoef hc{V'}I$.
\item For $V\colon(\Zm q)^n\to E$, $I\subseteq\nset s$ and $t\in(\Zm q)^M$,
  $\mcoef hcVI(t)=\sum_{L\subseteq I}(-1)^{\card I-\card L}\bigl(V((1,\indv L)\cdot c+t\cdot
  h)-V(t\cdot h)\bigr)$.
\item If $V\in R_n$, then $\mcoef hcVI\in\dsub RM{\max(\card I,1)}$ for every $I\subseteq\nset s$;
  hence $\mcoef hcVI\in\dsub RM1$ and $\mcoef hcVI\in\dsub RM{\card I}$, that is,
  $\mcoef hcVI\in\fsub RM{\card I}$. Consequently $V\mapsto(\mcoef hcVI)_{I\subseteq\nset s}$ is an
  additive map $R_n\to\CP{\fsub RM\cdot}s$, and $V\mapsto\restr hV(0)$ is an additive map
  $R_n\to R_M$.
\end{enumerate}
\end{lemma}
% Lean: AffineInvariantFamily.projLeft, AffineInvariantFamily.projRight, AffineInvariantFamily.injLeft, AffineInvariantFamily.injRight, AffineInvariantFamily.fin_append_eq_add, AffineInvariantFamily.combination, AffineInvariantFamily.combination_apply, AffineInvariantFamily.combination_single, AffineInvariantFamily.mem_derivSubgroup, AffineInvariantFamily.mem_derivSubgroup_cons, AffineInvariantFamily.unitDerivative_eq, AffineInvariantFamily.derivSubgroup_succ_le, AffineInvariantFamily.derivSubgroup_antitone, AffineInvariantFamily.derivSubgroup_le_carrier, AffineInvariantFamily.restriction_zero_mem, AffineInvariantFamily.restriction_vertex, AffineInvariantFamily.mobiusCoefficient_add, AffineInvariantFamily.mobiusCoefficient_mem (B0057/AffineInvariant/Basic.lean), AffineInvariantFamily.filtration_antitone, AffineInvariantFamily.filtration_one, AffineInvariantFamily.unitCube, AffineInvariantFamily.combination_unitCube, AffineInvariantFamily.mobiusCoefficient_apply, AffineInvariantFamily.mobiusCoefficient_mem_one, AffineInvariantFamily.mobiusCoefficient_mem_card, AffineInvariantFamily.mobiusHom, AffineInvariantFamily.restrictionHom, AffineInvariantFamily.cubeMap (B0057/AffineInvariant/Extension.lean), cor_filtration_zero (P0018/Corollaries.lean)

\begin{proof}
(a) By affine invariance $Q(t,u)=V(u\cdot d+\varphi(t)+x)$ lies in $R_{M+j}$, so
$\uder jQ\in\dsub RMj$, and $\uder jQ(t)=\cdiff d\bigl[y\mapsto V(y+\varphi(t))\bigr](x)$ by transport
along $u\mapsto u\cdot d$ (\ref{id:mixed-h}). For the second statement apply the first to
$V'(z)=V(z+v)-V(z)$, which lies in the subgroup $R_n$ by affine invariance, using
$\cdiff{(v,d)}[y\mapsto V(y+\varphi(t))](x)=\cdiff d[y\mapsto V'(y+\varphi(t))](x)$.

(b) For $Q\in R_{M+j+1}$, (\ref{id:mixed-h}) writes $\uder{j+1}Q(t)$ as the cube difference at $0$
of $y\mapsto Q(y+(t,0))$ along $((0,e_0),\dots,(0,e_j))$. This is the second form of (a) with
$\varphi(t)=(t,0)$, $x=0$, $v=(0,e_0)$ and $d=((0,e_1),\dots,(0,e_j))$.

(c) $\uder jQ$ is a signed sum of the maps $t\mapsto Q\bigl((t,0)+(0,\sum_{i\in S}e_i)\bigr)$,
$S\subseteq\nset j$, each in $R_M$ by affine invariance. (d) $\restr hV(0)(t)=V(t\cdot h)$ with
$t\mapsto t\cdot h$ additive. (e) $\fsub RMj=\dsub RMj\cap\dsub RM1$; apply (b), and for $j=0$ use
$\dsub RM1\subseteq\dsub RM0$.

(f) For fixed $t$ this is (\ref{id:mixed-g}) for $y\mapsto V(y+t\cdot h)-V(t\cdot h)$ along $c'$ at
$c_0$, plus $V(t\cdot h)$. (g) is (\ref{id:mixed-b}), and (h) is \cref{def:restriction} with
$c_0+\sum_{i\in L}c_{i+1}=(1,\indv L)\cdot c$.

(i) Apply (a) with $\varphi(t)=t\cdot h$. If $I=\emptyset$, then
$\mcoef hcV\emptyset(t)=\cdiff{(c_0)}\bigl[y\mapsto V(y+t\cdot h)\bigr](0)$ by
(\ref{id:mixed-a}) and (\ref{id:mixed-h}). If $I\ne\emptyset$, the constant $V(t\cdot h)$ contributes nothing
((\ref{id:mixed-b}), (\ref{id:mixed-c})), and (\ref{id:mixed-e}), (\ref{id:mixed-h}) give
$\mcoef hcVI(t)=\cdiff{c'\circ\varepsilon}\bigl[y\mapsto V(y+t\cdot h)\bigr](c_0)$ for the increasing
enumeration $\varepsilon\colon\nset{\card I}\to\nset s$ of $I$. The further memberships follow from (b),
the additivity from (g) and (d).
\end{proof}

\begin{proposition}\label{prop:cube-map}
Let $M,n,s\in\N$, $h\in((\Zm q)^n)^M$ and $c,c'\in((\Zm q)^n)^{s+1}$, and suppose that the
concatenated tuple $(h,c,c')\in((\Zm q)^n)^{M+(s+1)+(s+1)}$ has a left inverse
(\cref{def:leftinv}). Then the additive map
\[
R_n\to R_M\times\CP{\fsub RM\cdot}s\times\CP{\fsub RM\cdot}s,\qquad
V\mapsto\Bigl(\restr hV(0),\bigl(\mcoef hcVI\bigr)_{I\subseteq\nset s},\bigl(\mcoef
h{c'}VI\bigr)_{I\subseteq\nset s}\Bigr),
\]
of \cref{lem:derived}(i) is surjective.
\end{proposition}
% Lean: AffineInvariantFamily.combination_append, AffineInvariantFamily.apply_combination_of_left_inverse, AffineInvariantFamily.cubeParameter_ext, AffineInvariantFamily.cubeMap_surjective, AffineInvariantFamily.exists_mem_carrier_of_mem_derivSubgroup (B0057/AffineInvariant/Extension.lean)

\begin{proof}
Let $\Lambda$ be a left inverse of $(h,c,c')$. By linearity
$\Lambda(t\cdot h+u\cdot c+u'\cdot c')=(t,u,u')$ for $t\in(\Zm q)^M$ and $u,u'\in(\Zm q)^{s+1}$. Let
$P_0,P_1,P_2$ be the three blocks of $\Lambda$, with values in $(\Zm q)^M$, $(\Zm q)^{s+1}$ and
$(\Zm q)^{s+1}$. For every $t$ and $S\subseteq\nset s$,
\[
\begin{aligned}
(P_0,P_1,P_2)(t\cdot h)&=(t,0,0),\\
(P_0,P_1,P_2)((1,\indv S)\cdot c+t\cdot h)&=(t,(1,\indv S),0),\\
(P_0,P_1,P_2)((1,\indv S)\cdot c'+t\cdot h)&=(t,0,(1,\indv S)).
\end{aligned}
\]
We use the following consequence of \cref{lem:derived}(h): ($\ast$) if $d\in((\Zm q)^n)^{s+1}$
and $V((1,\indv S)\cdot d+t\cdot h)=V(t\cdot h)$ for all $t$ and $S$, then $\mcoef hdVI=0$ for all
$I$.

The image of the map is a subgroup, and every element $(\rho,\kappa,\kappa')$ of the target is
$(\rho,0,0)+(0,\kappa,0)+(0,0,\kappa')$, where $\kappa$ is the sum over $I\subseteq\nset s$ of the
cube parameters $\kappa^{[I]}$ with $\kappa^{[I]}_I=\kappa_I$ and $\kappa^{[I]}_J=0$ for $J\ne I$, and
likewise $\kappa'$. It therefore suffices to show that $(\rho,0,0)$, $(0,\kappa^{[I]},0)$ and
$(0,0,\kappa'^{[I]})$ lie in the image for every $\rho\in R_M$, $I\subseteq\nset s$ and
$\kappa_I\in\fsub RM{\card I}$.

For $(\rho,0,0)$ take $V=\rho\circ P_0$, which lies in $R_n$ by affine invariance. Then
$\restr hV(0)(t)=\rho(P_0(t\cdot h))=\rho(t)$, and $V((1,\indv S)\cdot c+t\cdot h)=\rho(t)=V(t\cdot h)$,
and the same along $c'$; by ($\ast$) all Möbius coefficients vanish.

For $(0,\kappa^{[I]},0)$, let $\alpha=\kappa_I$. It lies in $\dsub RM1$ and in $\dsub RM{\card I}$,
hence in $\dsub RM{\max(\card I,1)}$. We construct $V\in R_n$ with $V(y)=0$ when $P_1(y)=0$ and
$V(y)=[I\subseteq S]\,\alpha(P_0(y))$ when $P_1(y)=(1,\indv S)$, for every $y\in(\Zm q)^n$ and $S\subseteq\nset s$.
If $I=\emptyset$, then $\alpha=\uder1Q$ for some $Q\in R_{M+1}$; put $P'_1(y)=P_1(y)_0\in(\Zm q)^1$ and
$V(y)=Q(P_0(y),P'_1(y))-Q(P_0(y),0)$, which lies in $R_n$ by affine invariance, with the additive maps
$y\mapsto(P_0(y),0)+(0,P'_1(y))$ and $y\mapsto(P_0(y),0)$. If $P_1(y)=0$, then $P'_1(y)=0$ and $V(y)=0$; if
$P_1(y)=(1,\indv S)$, then $P'_1(y)=(1)$ and $V(y)=Q(P_0(y),1)-Q(P_0(y),0)=\uder1Q(P_0(y))=\alpha(P_0(y))$ by
(\ref{id:mixed-a}) and (\ref{id:mixed-h}). If $I\ne\emptyset$, then $\alpha=\uder{\card I}Q$ for some
$Q\in R_{M+\card I}$. Let $\varepsilon\colon\nset{\card I}\to\nset s$ be the increasing enumeration of $I$, and for
$K\subseteq\nset s$ let $\sigma_K\colon(\Zm q)^n\to(\Zm q)^{\card I}$ be the additive map with
$\sigma_K(y)_l=P_1(y)_{\varepsilon(l)+1}$ if $\varepsilon(l)\in K$ and $\sigma_K(y)_l=0$ otherwise. Put
$V(y)=\sum_{K\subseteq I}(-1)^{\card I-\card K}Q\bigl(P_0(y),\sigma_K(y)\bigr)$, which lies in $R_n$ by affine
invariance. If $P_1(y)=0$, then $\sigma_K(y)=0$ for every $K$, so for $i\in I$ the map
$K\mapsto Q(P_0(y),\sigma_K(y))$ is unchanged when $i$ is added, and (\ref{id:signs-b}) gives $V(y)=0$. Let
$P_1(y)=(1,\indv S)$; then $\sigma_K(y)_l=1$ if $\varepsilon(l)\in K\cap S$ and $0$ otherwise. If $I\subseteq S$,
then $\sigma_K(y)=\sum_{l\in\varepsilon^{-1}(K)}e_l$, and since $T\mapsto\varepsilon(T)$ is a bijection from the
subsets of $\nset{\card I}$ onto the subsets of $I$ preserving cardinality, $V(y)$ is the sum defining
$\uder{\card I}Q(P_0(y))=\alpha(P_0(y))$. If $I\not\subseteq S$, then for $i\in I\setminus S$,
$\sigma_{K\cup\{i\}}(y)=\sigma_K(y)$ for every $K$, and (\ref{id:signs-b}) gives $V(y)=0$.

For this $V$, $V(t\cdot h)=0$ for every $t$, so $\restr hV(0)=0$. Along $c$,
$V((1,\indv S)\cdot c+t\cdot h)=[I\subseteq S]\,\alpha(t)$, so by \cref{lem:derived}(h) and
(\ref{id:signs-f}), for every $J\subseteq\nset s$,
\[
\mcoef hcVJ(t)=\sum_{L\subseteq J}(-1)^{\card J-\card L}[I\subseteq L]\,\alpha(t)=[I=J]\,\alpha(t),
\]
which is the entry of $\kappa^{[I]}$ at $J$. Along $c'$, $P_1((1,\indv S)\cdot c'+t\cdot h)=0$, so
$V((1,\indv S)\cdot c'+t\cdot h)=0=V(t\cdot h)$ and ($\ast$) gives $0$. The element $(0,0,\kappa'^{[I]})$ is
obtained in the same way with $P_2$ in place of $P_1$ and the roles of $c$ and $c'$ exchanged.
\end{proof}

\section{Linear independence and equidistribution}\label{sec:equidistribution}

This section proves the equidistribution statement on which the failure theorems rest:
\cref{prop:equidistribution}(a) gives a member $V\in R_n$ whose pattern law, the law of the values of
$\restr hV$ on a random parallelepiped, is close to the cube law for most $h$, and it enters the proof of
\cref{thm:admissible} through \cref{lem:pattern-transfer}. The inputs are the bound of
\cref{prop:no-left-inverse}(a) on tuples without a left inverse, the identity \eqref{eq:centred}, the surjectivity of
the cube map (\cref{prop:cube-map}) through the vanishing \eqref{eq:left-vanish}, and the bounds of
\cref{prop:equidistribution}(b) to (d). Since $D_V(h)$ does not change when a constant is added to $V$
(\cref{lem:law-translation}), the proof of \cref{thm:admissible} may pass from the member chosen here to a constant
translate of it.

\begin{definition}\label{def:pattern}
Let $q,M,n,s\in\N$ with $q\ne0$, let $E$ be a finite abelian group, and
let $R$ be an affine-invariant family over $\Zm q$ with values in $E$. A \emph{pattern} is a map
$\pi\colon\mathcal P(\nset s)\to\bigl((\Zm q)^M\to E\bigr)$.
\begin{enumerate}[label=(\alph*)]
\item For $h\in((\Zm q)^n)^M$, $V\colon(\Zm q)^n\to E$ and $c\in((\Zm q)^n)^{s+1}$, the pattern
  $\pat_{h,V}(c)$ is
  \[
  \pat_{h,V}(c)(S)=\restr hV\Bigl(c_0+\sum_{i\in S}c_{i+1}\Bigr)\qquad(S\subseteq\nset s).
  \]
\item For $\rho\colon(\Zm q)^M\to E$ and $\kappa\in\CP{\fsub RM\cdot}s$ (\cref{def:unitder,def:cubeparam}), the
  pattern $\cpat(\rho,\kappa)$ is
  \[
  \cpat(\rho,\kappa)(S)=\rho+\vtx_\kappa(S)\qquad(S\subseteq\nset s),
  \]
  where $\vtx_\kappa(S)=\sum_{I\subseteq S}\kappa_I$ is computed in $\dsub RM1$ and then read as a
  map $(\Zm q)^M\to E$.
\end{enumerate}
For a pattern
$\pi$, $h$ and $V$ as in (a) and $\rho$ as in (b), the \emph{pattern law} and the \emph{cube law} are
\[
\plaw_{h,V}(\pi)=\Ex_{c\in((\Zm q)^n)^{s+1}}\mathbf 1[\pat_{h,V}(c)=\pi],\qquad
\claw(\rho,\pi)=\Ex_{\kappa\in\CP{\fsub RM\cdot}s}\mathbf 1[\cpat(\rho,\kappa)=\pi],
\]
the \emph{centred indicator} is
$\chi_\pi(\rho,\kappa)=\mathbf 1[\cpat(\rho,\kappa)=\pi]-\claw(\rho,\pi)$, and we write
\[
D_V(h)=\sum_\pi\bigl\lvert\plaw_{h,V}(\pi)-\claw(\restr hV(0),\pi)\bigr\rvert,
\]
the sum running over all patterns.
\end{definition}
% Lean: AffineInvariantFamily.pattern, AffineInvariantFamily.cubePattern, AffineInvariantFamily.patternLaw, AffineInvariantFamily.cubeLaw, AffineInvariantFamily.centeredIndicator (B0057/Equidistribution.lean)

Here $\mathbf 1[\cdot]$ is $1$ if the condition holds and $0$ otherwise.

\begin{lemma}\label{lem:law-translation}
Let $q,M,n,s\in\N$ with $q\ne0$, let $E$ be a finite abelian group, let $R$ be an affine-invariant family
over $\Zm q$ with values in $E$, let $V\colon(\Zm q)^n\to E$, $h\in((\Zm q)^n)^M$ and $\gamma\in E$, and let
$V+\gamma$ be the map $x\mapsto V(x)+\gamma$. Then $D_{V+\gamma}(h)=D_V(h)$, both taken with the parameter $s$.
\end{lemma}
% Lean: restriction_add_const, pattern_add_const, cubePattern_add_const, patternLaw_add_const, cubeLaw_add_const, sum_abs_patternLaw_sub_add_const (B0131/LawInvariance.lean)

\begin{proof}
Since $\restr h{V+\gamma}=\restr hV+\gamma$ and $\cpat(\rho+\gamma,\kappa)=\cpat(\rho,\kappa)+\gamma$, both laws
for $V+\gamma$ at a pattern $\pi$ are those for $V$ at the pattern $S\mapsto\pi(S)-\gamma$. The sum defining $D$ is
invariant under this bijection of the finite set of patterns.
\end{proof}

\subsection{Tuples without a left inverse}\label{sec:equidistribution-left}

\begin{proposition}\label{prop:no-left-inverse}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime and $q,e,n,r\in\N$ with $q\ne0$, $q=p^e$ and $e\ge1$. Then
  \[
  \Ex_{y\in((\Zm q)^n)^r}\mathbf 1[y\text{ has no left inverse}]\le\frac{r\,p^r}{p^n}.
  \]
\item Let $p$ be a prime and $n,r\in\N$. Then
  \[
  \Ex_{v\in((\Zm p)^n)^r}\mathbf 1[v_0,\dots,v_{r-1}\text{ are not linearly independent over }\Zm p]
  \le\frac{r\,p^r}{p^n}.
  \]
\item Let $p,q\in\N$ with $q\ne0$ and $p\mid q$, and let $x\in\Zm q$ have image $0$ under the
  reduction homomorphism $\Zm q\to\Zm p$. Then $x=py$ for some $y\in\Zm q$.
\item Let $p$ be a prime and $q,e,n,r\in\N$ with $q\ne0$, $q=p^e$ and $p\mid q$. Let
  $y\in((\Zm q)^n)^r$ be such that the tuple of its reductions modulo $p$ (taken entrywise) is
  linearly independent over $\Zm p$. Then $y$ has a left inverse (\cref{def:leftinv}).
\item Let $A$ and $B$ be finite abelian groups, $\varphi\colon A\to B$ a surjective homomorphism and
  $F\colon B\to\R$. Then $\Ex_{a\in A}F(\varphi(a))=\Ex_{b\in B}F(b)$.
\item Let $p$ be a prime and $q,n,r\in\N$ with $q\ne0$, $p\mid q$ and $r\le n$. Then the probability that the
  reductions modulo $p$ of $y_0,\dots,y_{r-1}$ are linearly independent over $\Zm p$, for uniform
  $y\in((\Zm q)^n)^r$, is $\prod_{i\in\nset r}(1-p^i/p^n)$.
\item Let $p,n,r\in\N$ with $p>1$ and $r\le n$. Then
  $1-\prod_{i\in\nset r}(1-p^i/p^n)\le(p^r-1)/((p-1)p^n)$.
\item Let $p$ be a prime and $q,e,n,r\in\N$ with $q\ne0$, $q=p^e$, $p\mid q$ and $r\le n$. Then
  $\Ex_{y\in((\Zm q)^n)^r}\mathbf 1[y\text{ has no left inverse}]\le(p^r-1)/((p-1)p^n)$.
\end{enumerate}
\end{proposition}
% Lean: expect_not_hasLeftInverse_le, expect_not_linearIndependent_le, eq_mul_of_castHom_eq_zero, hasLeftInverse_of_linearIndependent, expect_comp_surjective, one_sub_prod_le_sum, expect_ite_not_le_card_div, exists_left_inverse_of_linearIndependent, eq_sum_single_smul (B0057/Configuration.lean), cor_prob_linearIndependent, cor_beta_le, cor_expect_not_hasLeftInverse_le_beta (P0018/Corollaries.lean)

\begin{proof}
(b) For $r>n$ the left side is at most $1$ and the right side at least $1$. For $r\le n$, counting tuples in which $v_i$ avoids the span of
$v_0,\dots,v_{i-1}$ gives the left side $1-\prod_{i\in\nset r}(1-p^i/p^n)$, and $1-\prod_i(1-a_i)\le\sum_ia_i$ for
$a_i\in[0,1]$ (induction on the number of factors) bounds it by $\sum_ip^i/p^n\le rp^r/p^n$.

(c) The reduction of $x$ is that of the natural number $\val x$, so $\val x=pm$ and $x=p\cdot m$. (e) Since $\varphi$ is
surjective, its fibres are the cosets of its kernel, so each has $\card A/\card B$ elements, and summing $F$ fibre by
fibre gives the claim.

(d) Write $\red$ for entrywise reduction modulo $p$. The map $t\mapsto\sum_it_i\red(y_i)$ from $(\Zm p)^r$ is
linear and injective, so there is a linear $g\colon(\Zm p)^n\to(\Zm p)^r$ with $g(\red(y_i))=e_i$. Let
$B\colon(\Zm q)^n\to(\Zm q)^r$ be multiplication by the entrywise lift of its matrix through $\val$, let
$f(t)=\sum_it_iy_i$ and $N=B\circ f$. Expanding vectors in the unit vectors gives $\red\circ B=g\circ\red$, hence
$\red(N(t))=\red(t)$, so by (c) $(N-1)t\in p(\Zm q)^r$ for every $t$; then $(N-1)^e=0$ since $p^e=q$, so $N$ is
invertible, with inverse the finite geometric series in $1-N$, and $L=N^{-1}\circ B$ satisfies
$L(y_i)=N^{-1}(N(e_i))=e_i$.

(a) As $e\ge1$, $p\mid q$, and entrywise reduction $\red\colon((\Zm q)^n)^r\to((\Zm p)^n)^r$ is a surjective
homomorphism (lift entries through $\val$). By (d) the indicator that $y$ has no left inverse is at most that of
$\red(y)$ being dependent, whose average is bounded by (e) and (b).

(f) By (e) the reductions are a uniform tuple in $((\Zm p)^n)^r$; count as in (b). (g) The inequality in (b) gives
the bound $\sum_{i\in\nset r}p^i/p^n=(p^r-1)/((p-1)p^n)$. (h) Combine (d), (f) and (g) as in (a).
\end{proof}

\subsection{Equidistribution of patterns}\label{sec:equidistribution-patterns}

Let $q,M,n,s\in\N$ with $q\ne0$, let $E$ be a finite abelian group, let $R$ be an affine-invariant family over $\Zm q$
with values in $E$, and fix $h\in((\Zm q)^n)^M$. All averages over $V$ are over the finite group $R_n$, which is
non-empty. For $V\in R_n$ and $c\in((\Zm q)^n)^{s+1}$ write $\rho_V=\restr hV(0)\in R_M$ (\cref{lem:derived}(d)) and
$\kappa(c,V)=(\mcoef hcVI)_{I\subseteq\nset s}\in\CP{\fsub RM\cdot}s$ (\cref{lem:derived}(i)); both depend additively on
$V$, and for $c'\in((\Zm q)^n)^{s+1}$ the map $V\mapsto(\rho_V,\kappa(c,V),\kappa(c',V))$ is the map of
\cref{prop:cube-map}. By \cref{lem:derived}(f),(i), $\pat_{h,V}(c)=\cpat(\rho_V,\kappa(c,V))$, so that
$\mathbf 1[\pat_{h,V}(c)=\pi]-\claw(\rho_V,\pi)=\chi_\pi(\rho_V,\kappa(c,V))$ for every pattern $\pi$; averaging over $c$,
the empirical law satisfies
\begin{equation}\label{eq:centred}
\plaw_{h,V}(\pi)-\claw(\rho_V,\pi)=\Ex_{c\in((\Zm q)^n)^{s+1}}\chi_\pi\bigl(\rho_V,\kappa(c,V)\bigr).
\end{equation}
If the concatenated tuple $(h,c,c')\in((\Zm q)^n)^{M+2(s+1)}$ has a left inverse, then
\begin{equation}\label{eq:left-vanish}
\Ex_{V\in R_n}\chi_\pi\bigl(\rho_V,\kappa(c,V)\bigr)\,\chi_\pi\bigl(\rho_V,\kappa(c',V)\bigr)=0.
\end{equation}
Indeed, the map of \cref{prop:cube-map} is then a surjective homomorphism, so by \cref{prop:no-left-inverse}(e) the
average in \eqref{eq:left-vanish} equals the average of $\chi_\pi(\rho,\kappa)\chi_\pi(\rho,\kappa')$ over uniform
$(\rho,\kappa,\kappa')\in R_M\times\CP{\fsub RM\cdot}s\times\CP{\fsub RM\cdot}s$. For fixed $\rho$ the averages over
$\kappa$ and $\kappa'$ factor, and each factor $\Ex_\kappa\chi_\pi(\rho,\kappa)=\claw(\rho,\pi)-\claw(\rho,\pi)$ is $0$,
so the centred products cancel. We write
\[
Z(V,h)=\sum_\pi\bigl(\plaw_{h,V}(\pi)-\claw(\rho_V,\pi)\bigr)^2,
\]
the sum running over all patterns.
% Lean: AffineInvariantFamily.indicator_pattern_sub_eq, AffineInvariantFamily.expect_mul_indicator_eq_zero, AffineInvariantFamily.expect_mul_centeredIndicator, AffineInvariantFamily.expect_centeredIndicator, AffineInvariantFamily.cubeMap_apply, AffineInvariantFamily.pattern_eq_cubePattern (B0057/Equidistribution.lean)

\begin{proposition}\label{prop:equidistribution}
Let $q\in\N$ with $q\ne0$, let $E$ be a finite abelian group, let $R$ be an affine-invariant family over $\Zm q$ with
values in $E$, let $M,n,s\in\N$, put $L_s=\card{\CP{\fsub RM\cdot}s}$, and take $D_V(h)$ and $Z(V,h)$ with the
parameter $s$; sums over $\pi$ run over all patterns $\pi\colon\mathcal P(\nset s)\to((\Zm q)^M\to E)$.
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime and $e\in\N$ with $q=p^e$ and $e\ge1$, let $\tau\in\R$ with $\tau>0$, and put $r=M+2(s+1)$.
  Then there is $V\in R_n$ with
  \[
  \Bigl(1-\frac{2L_s\,(r\,p^r/p^n)}{\tau^2}\Bigr)\cdot\card{((\Zm q)^n)^M}
  \le\card{\bigl\{h\in((\Zm q)^n)^M:D_V(h)\le\tau\bigr\}}.
  \]
\item For $\rho\colon(\Zm q)^M\to E$ and $\kappa,\kappa'\in\CP{\fsub RM\cdot}s$, $\sum_\pi\claw(\rho,\pi)=1$ and
  $\sum_\pi\chi_\pi(\rho,\kappa)\,\chi_\pi(\rho,\kappa')\le2$.
\item For every $h\in((\Zm q)^n)^M$,
  \[
  \Ex_{V\in R_n}Z(V,h)\le2\,\Ex_{c,c'\in((\Zm q)^n)^{s+1}}\mathbf 1\bigl[(h,c,c')\text{ has no left inverse}\bigr].
  \]
  Under the hypotheses of (a), the number of pairs $(V,h)\in R_n\times((\Zm q)^n)^M$ with $D_V(h)>\tau$ is at most
  $2L_s\,(rp^r/p^n)\,\tau^{-2}\,\card{R_n}\,\card{((\Zm q)^n)^M}$.
\item For $V\in R_n$ and $h\in((\Zm q)^n)^M$, $D_V(h)^2\le L_s\,Z(V,h)$.
\end{enumerate}
\end{proposition}
% Lean: exists_card_filter_ge, sum_cubeLaw, sum_centeredIndicator_mul_le_two, expect_sum_sq_le (B0133/SecondMoment.lean), AffineInvariantFamily.expect_append_eq, AffineInvariantFamily.indicator_pattern_sub_eq, AffineInvariantFamily.expect_mul_indicator_eq_zero (B0057/Equidistribution.lean), expect_not_hasLeftInverse_le (B0057/Configuration.lean), sq_sum_abs_le_card_mul, card_pair_filter_le (P0018Explicit/Pairs.lean)

\begin{proof}
(b) Each element of the non-empty set $\CP{\fsub RM\cdot}s$ has exactly one pattern $\cpat(\rho,\kappa'')$, so
$\sum_\pi\claw(\rho,\pi)=1$. With $I$ and
$I'$ the indicators of $\cpat(\rho,\kappa)=\pi$ and $\cpat(\rho,\kappa')=\pi$ and $t=\claw(\rho,\pi)\in[0,1]$,
$(I-t)(I'-t)\le II'+t^2\le I+t$, and summing over $\pi$ gives at most $2$.

(c) Squaring \eqref{eq:centred} with two independent tuples $c,c'$ and summing over $\pi$ gives
$\Ex_VZ(V,h)=\Ex_c\Ex_{c'}\Ex_V\sum_\pi\chi_\pi(\rho_V,\kappa(c,V))\,\chi_\pi(\rho_V,\kappa(c',V))$. For fixed $c,c'$,
the inner average is $0$ by \eqref{eq:left-vanish} if $(h,c,c')$ has a left inverse, and at most $2$ by (b)
otherwise. For the count, put $\beta=rp^r/p^n$: concatenation identifies $(h,c,c')$ for uniform $h,c,c'$ with a
uniform tuple in $((\Zm q)^n)^r$, so averaging the first inequality over $h$ and applying
\cref{prop:no-left-inverse}(a) gives
\begin{equation}\label{eq:sum-Z}
\sum_{V\in R_n}\sum_hZ(V,h)\le2\beta\,\card{R_n}\,\card{((\Zm q)^n)^M}.
\end{equation}
By (d), $\tau^2<L_sZ(V,h)$ for every pair with $D_V(h)>\tau$, and Markov's inequality applied to \eqref{eq:sum-Z},
using $Z\ge0$, gives the bound.

(d) Both laws vanish off the set $S_h=\{\cpat(\rho_V,\kappa):\kappa\in\CP{\fsub RM\cdot}s\}$ of at most $L_s$
patterns, the empirical one because $\pat_{h,V}(c)=\cpat(\rho_V,\kappa(c,V))$; the Cauchy--Schwarz inequality on
$S_h$ gives the claim.

(a) By \eqref{eq:sum-Z} some $V\in R_n$ has $\sum_hZ(V,h)\le2\beta\,\card{((\Zm q)^n)^M}$, and for this $V$ the
argument that ends (c) bounds the number of $h$ with $D_V(h)>\tau$ by $2L_s\beta\tau^{-2}\card{((\Zm q)^n)^M}$, and the remaining $h$ satisfy $D_V(h)\le\tau$.
\end{proof}

For a uniformly random $n$-cube $(Q,S)$ of the nilspace $X_{5,5}$ at $p=2$, Jamneshan, Shalom and Tao prove that,
for fixed $M$ and $d$ and with probability tending to one as $n\to\infty$, the law of the $(M+d)$-cube obtained by sampling
$(Q,S)$ along the first $M$ coordinate directions and $d$ further independent uniform directions is $o(1)$-close in
total variation to the uniform law on the $(M+d)$-cubes of $X_{5,5}$ that agree with $(Q,S)$ on
$\F_2^M\times\{0\}^d$ \cite[Theorem~5.4, p.~36]{JamneshanShalomTao2026}.

Statement (a) holds also with $N^2$ in place of $2L_s$, where $N$ is the number of all
patterns $\mathcal P(\nset s)\to((\Zm q)^M\to E)$.
% Lean: AffineInvariantFamily.exists_sum_abs_patternLaw_sub_le (B0057/Equidistribution.lean)

\section{Proofs of the failure theorems}\label{sec:failure}

This section proves \cref{thm:field}, the failure of the conjecture over $\F_p^n$ and of its analogue over
$(\Zm{p^2})^n$. A member $V$ of an admissible family is chosen by \cref{prop:equidistribution}(a) and then a constant
translate $V+\trs rs$ by \cref{prop:correlation}(a), so that $f=\ee(\ph p\circ(V+\trs rs))$ correlates at least $1/p$
with the phase $\ee(\tc{p^2}\circ w\circ V)$ of degree at most $k$; since $D_{V+\trs rs}(h)=D_V(h)$
(\cref{lem:law-translation}), an approximation of $\ee(P)$ by a function of the samples $f(x+\sum_ia_ih_i)$ would
contradict the cube correlation bound transferred by \cref{lem:pattern-transfer}(e), which gives \cref{thm:admissible}
and \cref{thm:admissible-dimension}. The admissible families over $\F_p$ for $k\ge p+3$ and over $\Zm{p^2}$ for $k\ge2$
are constructed in \cref{prop:field-family,prop:square-family}.

\subsection{Transfer to the derived subgroup}\label{sec:failure-transfer}

\begin{lemma}\label{lem:pattern-transfer}
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha$ and $\beta$ be finite sets, $f\colon\alpha\to\beta$ and $g\colon\beta\to\C$. Then
  $\Ex_{x\in\alpha}g(f(x))=\sum_{b\in\beta}\bigl(\Ex_{x\in\alpha}\mathbf 1[f(x)=b]\bigr)g(b)$.
\item Let $q\in\N$ with $q\ne0$, let $E$ be a finite abelian group,
  $R$ an affine-invariant family over $\Zm q$ with values in $E$, $M,n,s\in\N$,
  $h\in((\Zm q)^n)^M$ and $V\colon(\Zm q)^n\to E$. Let $G$ be a map from the set of patterns
  $\mathcal P(\nset s)\to((\Zm q)^M\to E)$ to $\C$ and $B\in\R$ with $\abs{G(\pi)}\le B$ for every
  pattern $\pi$. Then
  \[
  \Bigl\lvert\Ex_{c\in((\Zm q)^n)^{s+1}}G(\pat_{h,V}(c))-\Ex_{\kappa\in\CP{\fsub RM\cdot}s}
  G\bigl(\cpat(\restr hV(0),\kappa)\bigr)\Bigr\rvert\le B\cdot D_V(h).
  \]
\item Let $\alpha$ be a finite abelian group, $s\in\N$, $S\subseteq\nset s$, $\mathcal M$ an additive
  commutative monoid equipped with a $\Q_{\ge0}$-module structure, and $g\colon\alpha\to\mathcal M$.
  Then
  \[
  \Ex_{c\in\alpha^{s+1}}g\Bigl(c_0+\sum_{i\in S}c_{i+1}\Bigr)=\Ex_{x\in\alpha}g(x),
  \]
  where for a finite set $Y$ and $\psi\colon Y\to\mathcal M$ we put
  $\Ex_{y\in Y}\psi(y)=\card Y^{-1}\cdot\sum_{y\in Y}\psi(y)$, with $\card Y^{-1}\in\Q_{\ge0}$ and
  $0^{-1}=0$; for $\mathcal M=\R$ or $\C$ this is the expectation of \cref{sec:conventions}.
\item Let $q\in\N$ with $q\ne0$, let $E$ be an abelian group, $M,n,k\in\N$, $h\in((\Zm q)^n)^M$,
  $V\colon(\Zm q)^n\to E$, $\Theta\colon((\Zm q)^M\to E)\to\T$, and let $P\colon(\Zm q)^n\to\T$ be a
  non-classical polynomial of degree at most $k$. Then, with patterns taken for $s=k+1$,
  \[
  \Ex_{c\in((\Zm q)^n)^{k+2}}\bigl\lvert\ee\bigl(\alt_\Theta(\pat_{h,V}(c))\bigr)-1\bigr\rvert
  \le2^{k+1}\,\Ex_{x\in(\Zm q)^n}\bigl\lvert\ee(P(x))-\ee\bigl(\Theta(\restr hV(x))\bigr)\bigr\rvert.
  \]
\end{enumerate}
Let moreover $p$ be a prime and $q,a,b,k\in\N$ with $q\ne0$ and $k,a,b\ge1$, let $R$ be an admissible family with
parameters $(p,q,a,b,k)$, and let $\Ccube\in\R$ satisfy $\CCB(p,k,a,b,\Ccube)$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $\Ccube\ge0$, $M,n\in\N$, $V\in R_n$, $h\in((\Zm q)^n)^M$ and $\tau\in\R$ with $D_V(h)\le\tau$,
  where $D_V(h)$ is taken for $s=k+1$. Let $P\colon(\Zm q)^n\to\T$ be a non-classical polynomial of
  degree at most $k$ and $F\colon\C^{(\Zm q)^M}\to\C$. Then
  \begin{multline*}
  \Bigl\lvert\Ex_{x\in(\Zm q)^n}\ee\bigl(\ph p(V(x))\bigr)\cdot\cj{\ee(P(x))}\Bigr\rvert-\tau(1+2\Ccube)\\
  \le(2+\Ccube\,2^{k+2})\cdot\Ex_{x\in(\Zm q)^n}\Bigl\lvert\ee(P(x))-
  F\Bigl(\Bigl(\ee\Bigl(\ph p\Bigl(V\Bigl(x+\sum_{i\in\nset M}a_ih_i\Bigr)\Bigr)\Bigr)\Bigr)_{a\in(\Zm q)^M}\Bigr)\Bigr\rvert.
  \end{multline*}
\item Let $M\in\N$, $\rho_0\in R_M$ and $\theta\colon((\Zm q)^M\to\C)\to\T$. Then
  \[
  \Bigl\lvert\Ex_{x\in\dsub RM1}\eph(\rho_0+x)(0)\cdot\cj{\ee\bigl(\theta(\eph(\rho_0+x))\bigr)}\Bigr\rvert
  \le\Ccube\cdot\Ex_{\kappa\in\CP{\fsub RM\cdot}{k+1}}
  \bigl\lvert\ee\bigl(\alt_{\theta\circ\eph}(\cpat(\rho_0,\kappa))\bigr)-1\bigr\rvert,
  \]
  where $\theta\circ\eph$ is the map $W\mapsto\theta(\eph(W))$ on maps $(\Zm q)^M\to\RT p$.
\end{enumerate}
\end{lemma}
% Lean: expect_comp_eq_sum_law (B0057/Equidistribution.lean), AffineInvariantFamily.norm_expect_pattern_sub_le, expect_vertex_eq, expect_alternatingSum_pattern_le, AdmissibleFamily.norm_expect_sub_le_mul_expect_norm, AdmissibleFamily.norm_expect_le_of_cubeCorrelationBound (B0057/Failure.lean)

\begin{proof}
(a) Insert $g(f(x))=\sum_b\mathbf 1[f(x)=b]g(b)$ and exchange the average and the sum.

(b) By (a), applied to both averages, the difference is
$\sum_\pi\bigl(\plaw_{h,V}(\pi)-\claw(\restr hV(0),\pi)\bigr)G(\pi)$; the triangle inequality and
$\abs{G(\pi)}\le B$ bound its modulus by $B\cdot D_V(h)$.

(c) Write $c=(c_0,c')$ with $c'\in\alpha^s$, $c'_i=c_{i+1}$, and exchange the averages over $c_0$ and $c'$; for fixed
$c'$ the translation $c_0\mapsto c_0+\sum_{i\in S}c'_i$ is a bijection of $\alpha$.

(d) Fix $c$ and put $x_S=c_0+\sum_{i\in S}c_{i+1}$ for $S\subseteq\nset{k+1}$, so that
$\pat_{h,V}(c)(S)=\restr hV(x_S)$. Since $P$ has degree at most $k$,
$\cdiff{c'}P(c_0)=\sum_S(-1)^{k+1-\card S}P(x_S)=0$ for $c'_i=c_{i+1}$, so
$\alt_\Theta(\pat_{h,V}(c))=\sum_S(-1)^{k+1-\card S}\bigl(\Theta(\restr hV(x_S))-P(x_S)\bigr)$, and
\cref{lem:circle}(d),(b) bound $\abs{\ee(\alt_\Theta(\pat_{h,V}(c)))-1}$ by
$\sum_S\abs{\ee(P(x_S))-\ee(\Theta(\restr hV(x_S)))}$. Average over $c$; by (c) each of the $2^{k+1}$
terms has average $\Ex_x\abs{\ee(P(x))-\ee(\Theta(\restr hV(x)))}$.

(f) Apply $\CCB(p,k,a,b,\Ccube)$ (\cref{def:ccb}) to $X=\dsub RM1$, the family $F(j)=\fsub RMj$, which is
antitone with $F(1)=X$ (\cref{lem:derived}(e)), the subgroup $K=K(M)\cap X$, the constant maps
$z=(0,0,p)$ and $\beta=(0,1,0)$, and, for $x\in X$,
\[
\Theta(x)=\theta(\eph(\rho_0+x)),\quad f_0(x)=\eph(\rho_0+x)(0),\quad
\delta(x)=\shift(\rho_0+x),\quad y(x)=v\bigl((\rho_0+x)(0)\bigr);
\]
here $\rho_0+x\in R_M$ by \cref{lem:derived}(c). The memberships in $F(k)$, $F(b)$, $F(a)$ and $K$
and the invariance of $\delta$ under $K$ come from \cref{def:admissible}(b),(c), \cref{lem:shift}(c),(e) and
\cref{lem:derived}(b); the second coordinate of $\beta$ is the constant $1\in\Zm p$, which gives $\beta\in K$,
$p\beta=0$ and $y(x+\beta)=y(x)+1$; and $\abs{f_0}=1$, the rule for $f_0(x+z)$ and the condition on $\Theta$ are
respectively $\abs{\ee(\theta)}=1$, \cref{lem:shift}(a) with $j=1$, and \cref{lem:shift}(f) with $W=\rho_0+x$. Since
$\Theta(\vtx_\kappa(S))=\theta(\eph(\cpat(\rho_0,\kappa)(S)))$, the conclusion of \cref{def:ccb} is the
claim.

(e) Write $\rho=\restr hV$, so that $\ee(\ph p(V(x+\sum_ia_ih_i)))=\eph(\rho(x))(a)$ for every $a$, and
let $\varepsilon$ be the average on the right. For every $o\in\C^{(\Zm q)^M}$ choose, by
\cref{lem:circle-near}(a) with $z=F(o)$, an element $\theta(o)\in\T$ with
$\abs{u-\ee(\theta(o))}\le2\abs{u-F(o)}$ for every $u\in\C$ with $\abs u=1$, and put
$U(x)=\ee(\theta(\eph(\rho(x))))$. With $u=\ee(P(x))$ this gives
\[
\Ex_x\abs{\ee(P(x))-U(x)}\le2\varepsilon.\tag{0}
\]
Let $\rho_0=\rho(0)\in R_M$ (\cref{lem:derived}(d)), and let $\gamma$ and $\xi$ be the left side and the
average on the right of (f) for $\rho_0$ and $\theta$.
\begin{enumerate}[label=(\roman*)]
\item $\abs{\Ex_x\eph(\rho(x))(0)\,\cj{\ee(P(x))}}\le\abs{\Ex_x\eph(\rho(x))(0)\,\cj{U(x)}}+2\varepsilon$,
  by (0) and $\abs{\eph(\rho(x))(0)}=1$.
\item $\abs{\Ex_x\eph(\rho(x))(0)\,\cj{U(x)}}\le\gamma+D_V(h)$. Apply (b) with $B=1$ and
  $\abs{\abs\zeta-\abs{\zeta'}}\le\abs{\zeta-\zeta'}$ to
  $G_1(\pi)=\eph(\pi(\emptyset))(0)\cdot\cj{\ee(\theta(\eph(\pi(\emptyset))))}$. Since
  $\pat_{h,V}(c)(\emptyset)=\rho(c_0)$, (c) with $S=\emptyset$ turns the average of $G_1$ over patterns into
  $\Ex_x\eph(\rho(x))(0)\cj{U(x)}$; since $\cpat(\rho_0,\kappa)(\emptyset)=\rho_0+\kappa_\emptyset$ and the factor
  at $I=\emptyset$ of the product $\CP{\fsub RM\cdot}{k+1}$ of the finite non-empty sets $\fsub RM{\card I}$ is
  $\fsub RM0=\dsub RM1$ (\cref{lem:derived}(e)), the average of $G_1$ over $\kappa$ is the average in (f).
\item $\gamma\le\Ccube\,\xi$, by (f).
\item $\xi\le\xi_G+2D_V(h)$ for $\xi_G=\Ex_c\abs{\ee(\alt_{\theta\circ\eph}(\pat_{h,V}(c)))-1}$, by (b) applied to
  $G_2(\pi)=\abs{\ee(\alt_{\theta\circ\eph}(\pi))-1}$, for which $\abs{G_2}\le2$ (\cref{lem:circle}(c)).
\item $\xi_G\le2^{k+1}\cdot2\varepsilon$, by (d) with $\Theta=\theta\circ\eph$, since $\ee(\Theta(\rho(x)))=U(x)$,
  and (0).
\end{enumerate}
By (i) to (v), $\Ccube\ge0$ and $D_V(h)\le\tau$, the modulus on the left of (e) is at most
$2\varepsilon+D_V(h)+\Ccube(\xi_G+2D_V(h))\le(2+\Ccube\,2^{k+2})\varepsilon+\tau(1+2\Ccube)$.
\end{proof}

\begin{theorem}\label{thm:admissible}
Let $p$ be a prime and $q,e,a,b,k\in\N$ with $q=p^e$ (so $q\ne0$), $e\ge1$, $k\ge1$, $a\ge1$,
$b\ge1$, $k+1\le pa+b$ and $k+1\le a+pb$, and suppose that there is an admissible family with
parameters $(p,q,a,b,k)$. Then for every $M\in\N$, every $\eta\in\R$ and every $n\in\N$ with
$\Thr M\le\eta\,p^n$ there is $f\colon(\Zm q)^n\to\C$ with the following properties.
\begin{enumerate}[label=(\arabic*)]
\item $\abs{f(x)}=1$ for every $x$.
\item There is a non-classical polynomial $P_0\colon(\Zm q)^n\to\T$ of degree at most $k$ with
  $1/p\le\bigl\lvert\Ex_xf(x)\,\cj{\ee(P_0(x))}\bigr\rvert$.
\item $1/p\le\gnorm f{k+1}$.
\item There is a finite set $H\subseteq((\Zm q)^n)^M$ with $(1-\eta)\,q^{nM}\le\card H$ such that for
  every $h\in H$, every $m\in\N$ with $1\le m\le M$, every non-classical polynomial
  $P\colon(\Zm q)^n\to\T$ of degree at most $k$ with
  $1/m\le\bigl\lvert\Ex_xf(x)\,\cj{\ee(P(x))}\bigr\rvert$ and every map $F\colon\C^{(\Zm q)^M}\to\C$,
  \[
  \frac{\cfl pk}m\le\Ex_{x\in(\Zm q)^n}\Bigl\lvert\ee(P(x))-F\Bigl(\Bigl(f\Bigl(x+\sum_{i\in\nset M}a_ih_i\Bigr)\Bigr)_{a\in(\Zm q)^M}\Bigr)\Bigr\rvert.
  \]
\end{enumerate}
\end{theorem}
% Lean: jointFailure_of_admissible (P0018Explicit/Joint.lean), translate, exists_translate_correlation, translate_mem_carrier (P0018Explicit/Translate.lean), sum_abs_patternLaw_sub_add_const (P0018Explicit/LawInvariance.lean)

\begin{proof}
Let $R$ be an admissible family with parameters $(p,q,a,b,k)$ and put $C=\Ccb pk$; by \cref{prop:ccb},
$C\ge0$ and $\CCB(p,k,a,b,C)$ holds. Let $M,n\in\N$ and $\eta\in\R$ with $\Thr M\le\eta\,p^n$, and put
\[
\tau=\frac1{2(1+2C)(M+1)}>0.
\]
By \cref{prop:equidistribution}(a) with $s=k+1$ and $E=\RT p$, for which $r=M+2(k+2)=r_M$, there is $V\in R_n$ with
$(1-X)\,q^{nM}\le\card H$, where
\[
H=\bigl\{h\in((\Zm q)^n)^M:D_V(h)\le\tau\bigr\},\qquad X=\frac{2L_{k+1}\,(r_M\,p^{r_M}/p^n)}{\tau^2},
\]
and by \cref{prop:derived-count}(l), $L_{k+1}\le p^{5\pexp M}$, so
\[
X\le\frac{8(1+2C)^2(M+1)^2\,r_M\,p^{r_M+5\pexp M}}{p^n}=\frac{\Thr M}{p^n}\le\eta,
\]
whence $(1-\eta)\,q^{nM}\le\card H$.

By \cref{prop:correlation}(a), applied to $V$, there are $r_0,s_0\in\Zm p$, fixed before any $h$, $m$, $P$ or $F$
of (4) is considered, with
\[
\frac1p\le\Bigl\lvert\Ex_{x\in(\Zm q)^n}\ee\bigl(\ph p(V(x)+\trs{r_0}{s_0})\bigr)\cdot
\cj{\ee\bigl(\tc{p^2}(w(V(x)))\bigr)}\Bigr\rvert.
\]
Put $V'=V+\trs{r_0}{s_0}$, $f(x)=\ee(\ph p(V'(x)))$ and $P_0(x)=\tc{p^2}(w(V(x)))$. The map $V'$ lies in $R_n$, since
$\trs{r_0}{s_0}=(\val(r_0)\,p)\cdot(1,0,0)+\val(s_0)\cdot(0,1,0)$ and the constants $(1,0,0)$ and $(0,1,0)$ lie in
$\dsub Rna$ and $\dsub Rnb$ (\cref{def:admissible}(a),(b)), hence in $R_n$ (\cref{lem:derived}(c)). Property (1) holds
by \cref{lem:circle}(a); $P_0$ has degree at most $k$ by \cref{def:admissible}(e) for $V$, so the displayed inequality is
(2), and \cref{prop:phase-invariance}(b) gives (3).

For (4), let $h\in H$, $1\le m\le M$, $P$ of degree at most $k$ with $1/m\le\abs{\Ex_xf(x)\cj{\ee(P(x))}}$, and $F$
arbitrary. By \cref{lem:law-translation} with $\gamma=\trs{r_0}{s_0}$, $D_{V'}(h)=D_V(h)\le\tau$, so
\cref{lem:pattern-transfer}(e) applied to $V'\in R_n$ and $\Ccube=C$ gives
\[
\frac1m-\tau(1+2C)\le(2+C\,2^{k+2})\,\Ex_x\Bigl\lvert\ee(P(x))-F\bigl((f(x+\textstyle\sum_ia_ih_i))_a\bigr)\Bigr\rvert.
\]
Since $\tau(1+2C)=1/(2(M+1))\le1/(2m)$ and $\cfl pk=1/(2(2+2^{k+2}C))$, division by $2+C\,2^{k+2}$ gives (4).
\end{proof}

Under the hypotheses of \cref{thm:admissible}, for every $M\in\N$ and every $\eta\in\R$ with $\eta>0$ there is
$n_0\in\N$ such that for every $n\in\N$ with $n\ge n_0$ there is $f\colon(\Zm q)^n\to\C$ with properties (1) to (4)
of \cref{thm:admissible}, with the same constant $\cfl pk$, which is positive
(\cref{lem:failure-constant}(b)): by the logarithmic form of the condition $\Thr M\le\eta\,p^n$ stated after
\cref{thm:field}, one may take for $n_0$ the least natural number at least
$r_M+5\pexp M+\log_p\bigl(8(1+2\Ccb pk)^2(M+1)^2r_M/\eta\bigr)$.
% Lean: cor_admissible_eventual, eventually_threshold (P0018Explicit/Theorems.lean), threshold_iff_logb (P0018Explicit/Joint.lean), failureConstant_pos (B0133/Main.lean)

\begin{corollary}\label{thm:admissible-dimension}
Let $p$ be a prime and $q,e,a,b,k\in\N$ with $q=p^e$ (so $q\ne0$), $e\ge1$, $k\ge2$, $a\ge1$, $b\ge1$,
$k+1\le pa+b$ and $k+1\le a+pb$, and suppose that there is an admissible family with parameters $(p,q,a,b,k)$.
Let $\gamma\in\N$ with $(1+2\Ccb pk)^2\le2^\gamma$ and $D=5k^2(2k+4)^k+4k+14+\gamma$. Then for every $M\in\N$, every
$\eta\in\R$ and every $n\in\N$ with $p^{D(M+1)^{k-1}}\le\eta\,p^n$ there is $f\colon(\Zm q)^n\to\C$ with properties
(1) to (4) of \cref{thm:admissible}.
\end{corollary}
% Lean: jointDimension_of_admissible (P0018Explicit/Dimension.lean), threshold_pow (P0018Explicit/Joint.lean), threshold_condition (B0133/Threshold.lean), cubeParameterExponent_le (B0133/ParameterCount.lean)

\begin{proof}
Put $Y=(M+1)^{k-1}$. \Cref{lem:threshold} with $C'=\Ccb pk$, the given $\gamma$, $1$ in place of $\eta$ and $DY$ in
place of $n$, whose hypothesis $D\,(Y+\max(0,\log1))\le DY$ holds with equality, gives $\Thr M\le p^{DY}\le\eta\,p^n$,
and \cref{thm:admissible} applies.
\end{proof}

Such $\gamma$ exist, since $2^\gamma$ is unbounded.
% Lean: exists_gamma (P0018Explicit/Dimension.lean)

\subsection{The two admissible families}\label{sec:failure-families}

\begin{proposition}\label{prop:field-family}
\begin{enumerate}[label=(\alph*)]
\item Let $p,b,r\in\N$. The set $L^b_r$ of maps $g\colon(\Zm p)^r\to\Zm p$ for which there is
  $\Psi\colon(\Zm p)^r\to\Z$ of $p$-adic degree $b$ with $\Psi(t)\equiv g(t)$ in $\Zm p$ for every $t$
  is a subgroup, and for every $r'\in\N$, every additive $\varphi\colon(\Zm p)^r\to(\Zm p)^{r'}$, every
  $c\in(\Zm p)^{r'}$ and every $g\in L^b_{r'}$, the map $t\mapsto g(\varphi(t)+c)$ lies in $L^b_r$.
\item Let $p$ be a prime and $k\in\N$ with $k\ge p+3$. For $r\in\N$ let $R^1_r$ be the subgroup of maps
  $Q\colon(\Zm p)^r\to\Zm{p^2}$ such that $\tc{p^2}\circ Q$ has degree at most $2+(p-1)$, let
  $R^2_r=L^{k-p-1}_r$, and let $R^3_r$ be the subgroup of maps $Q\colon(\Zm p)^r\to\Zm{p^2}$ such that
  $\tc{p^2}\circ Q$ has degree at most $k$. The triple family of $(R^1,R^2,R^3)$ (part (d)) is an
  admissible family with parameters $(p,p,2,k-p-1,k)$.
\item Let $V$ and $G$ be abelian groups, $\iota\colon G\to\T$ an additive map and $d\in\N$. The set of
  maps $Q\colon V\to G$ for which $x\mapsto\iota(Q(x))$ is a non-classical polynomial of degree at most
  $d$ is a subgroup of the group of maps $V\to G$. If $V'$ is an abelian group, $Q\colon V'\to G$ lies in
  the corresponding subgroup for $V'$, $L\colon V\to V'$ is additive and $c\in V'$, then
  $x\mapsto Q(L(x)+c)$ lies in the subgroup for $V$.
\item Let $p,q\in\N$, and for every $r\in\N$ let $R^1_r$ and $R^3_r$ be subgroups of the group of
  maps $(\Zm q)^r\to\Zm{p^2}$ and $R^2_r$ a subgroup of the group of maps $(\Zm q)^r\to\Zm p$, such that
  for $i=1,2,3$, all $r,r'\in\N$, every additive $\varphi\colon(\Zm q)^r\to(\Zm q)^{r'}$, every
  $c\in(\Zm q)^{r'}$ and every $Q\in R^i_{r'}$, the map $t\mapsto Q(\varphi(t)+c)$ lies in $R^i_r$. Then
  the subgroups
  \[
  R_r=\bigl\{V\colon(\Zm q)^r\to\RT p:\ u\circ V\in R^1_r,\ v\circ V\in R^2_r,\ w\circ V\in R^3_r\bigr\}
  \]
  form an affine-invariant family $R$ over $\Zm q$ with values in $\RT p$, the \emph{triple family}
  of $(R^1,R^2,R^3)$.
\item Let $q,M,j\in\N$, $E,E'$ abelian groups, $\varphi\colon E\to E'$ additive and
  $Q\colon(\Zm q)^{M+j}\to E$. Then $\uder j(\varphi\circ Q)=\varphi\circ\uder jQ$. In the situation of
  (d), if $Q\in R^1_{M+j}$ then $\bigl(t\mapsto(\uder jQ(t),0,0)\bigr)\in\dsub RMj$; if
  $Q\in R^2_{M+j}$ then $\bigl(t\mapsto(0,\uder jQ(t),0)\bigr)\in\dsub RMj$; and if $Q\in R^3_{M+j}$
  then $\bigl(t\mapsto(0,0,\uder jQ(t))\bigr)\in\dsub RMj$.
\item Let $q,M,j\in\N$, $A$ a commutative ring and $f_i\colon\Zm q\to A$ for $i\in\nset j$. Then for
  every $t\in(\Zm q)^M$,
  \[
  \uder j\Bigl[w\mapsto\prod_{i\in\nset j}f_i(w_{M+i})\Bigr](t)=\prod_{i\in\nset j}\bigl(f_i(1)-f_i(0)\bigr).
  \]
\end{enumerate}
\end{proposition}
% Lean: liftSubgroup, mem_liftSubgroup, liftSubgroup_comp, PrimeField.fstSubgroup, PrimeField.sndSubgroup, PrimeField.thdSubgroup, PrimeField.fstSubgroup_comp, PrimeField.sndSubgroup_comp, PrimeField.thdSubgroup_comp, PrimeField.family, PrimeField.unitDerivative_prod_val, PrimeField.prod_val_mem_degree, PrimeField.unitDerivative_prod_id, PrimeField.prod_mem_lift, PrimeField.admissible (B0057/PrimeField.lean), degreeSubgroup, mem_degreeSubgroup, degreeSubgroup_comp, tripleFamily, unitDerivative_comp_hom, mem_tripleFamily, fst_mem_derivSubgroup, snd_mem_derivSubgroup, thd_mem_derivSubgroup, unitDerivative_prod (B0057/TripleFamily.lean)

\begin{proof}
(c) Constants, sums, integer multiples and affine precompositions of non-classical polynomials of
degree at most $d$ have degree at most $d$ by (\ref{id:mixed-j}) and (\ref{id:mixed-k}), and $\iota\circ(Q+Q')=
\iota\circ Q+\iota\circ Q'$ and $\iota\circ(-Q)=-\iota\circ Q$ since $\iota$ is additive.

(d) $R_r$ is a subgroup because the three conditions define subgroups and the coordinate maps are
additive; closure under $t\mapsto V(\varphi(t)+c)$ holds coordinatewise by the hypothesis.

(e) $\uder jQ(t)$ is a cube difference of $u\mapsto Q(t,u)$ (\cref{def:unitder}), and cube differences commute
with additive maps by (\ref{id:mixed-b}) and (\ref{id:mixed-h}); for $Q\in R^1_{M+j}$ the map $w\mapsto(Q(w),0,0)$
lies in $R_{M+j}$, and by the first part with $x\mapsto(x,0,0)$ its unit derivative is $t\mapsto(\uder jQ(t),0,0)$,
which therefore lies in $\dsub RMj$ (\cref{def:unitder}); likewise for the other two coordinates.

(f) For fixed $t$, $u\mapsto Q(t,u)$ is $u\mapsto\prod_if_i(u_i)$, whose cube difference along the unit vectors at $0$
is given by (\ref{id:mixed-p}).

(a) Lifts of $0$, $g+g'$, $-g$ and $t\mapsto g(\varphi(t)+c)$ are $0$, $\Psi+\Psi'$, $-\Psi$ and
$t\mapsto\Psi(\varphi(t)+c)$, which have $p$-adic degree $b$ by \cref{lem:padic-closure}(a).

(b) By (c), $R^1$ and $R^3$ are subgroups closed under affine precomposition, and so is $R^2$ by (a);
let $R$ be the triple family (d). We use four facts, for $M,j\in\N$ and $t\in(\Zm p)^M$, where
$w_{M+i}$ are the last $j$ coordinates of $w\in(\Zm p)^{M+j}$ and the integer $\prod_i\val(w_{M+i})$
has $p$-adic degree $j$ by (\ref{id:prodval-a}):
\begin{enumerate}[label=(\roman*)]
\item $\uder j\bigl[w\mapsto\prod_{i\in\nset j}\val(w_{M+i})\bmod p^2\bigr](t)=1$, by (f) with
  $f_i(x)=\val x\bmod p^2$ and $\val1-\val0=1$;
\item $w\mapsto\prod_{i\in\nset j}\val(w_{M+i})\bmod p^2$ composed with $\tc{p^2}$ has degree at most
  $j+1\cdot(p-1)$: by \cref{lem:shift}(i) the composite is $w\mapsto\cdv{\prod_i\val(w_{M+i})}{p^2}$,
  and \cref{lem:padic-closure}(b) applies with $s=j$ and with $1$ in place of the $j$ of that lemma;
\item $\uder j\bigl[w\mapsto\prod_{i\in\nset j}w_{M+i}\bigr](t)=1$ in $\Zm p$, by (f);
\item $w\mapsto\prod_{i\in\nset j}w_{M+i}$ lies in $L^j_{M+j}$, with the lift
  $\prod_i\val(w_{M+i})$.
\end{enumerate}
Condition (a) of \cref{def:admissible}. By (ii) with $j=2$, $Q(w)=\val(w_M)\val(w_{M+1})\bmod p^2$ lies in $R^1_{M+2}$; by (i)
its unit derivative is $1$, so the constant $(1,0,0)$ lies in $\dsub RM2$ by (e).

Condition (b). By (iv) with $j=k-p-1$, $Q(w)=\prod_{i<k-p-1}w_{M+i}$ lies in $R^2_{M+k-p-1}$; by (iii)
its unit derivative is $1$, so $(0,1,0)\in\dsub RM{k-p-1}$ by (e).

Condition (c). Let $Q(w)=p\cdot\bigl(\prod_{i<k}\val(w_{M+i})\bmod p^2\bigr)$. By \cref{lem:shift}(j),
the reduction of the image of an integer $m$ in $\Zm{p^2}$ to $\Zm p$, and \cref{lem:circle}(h),
$\tc{p^2}(Q(w))=\tc p\bigl(\prod_i\val(w_{M+i})\bmod p\bigr)=\cdv{\prod_i\val(w_{M+i})}{p^{0+1}}$, which
has degree at most $k+0\cdot(p-1)=k$ by (\ref{id:prodval-a}) and \cref{lem:padic-closure}(b) with
$j=0$. So $Q\in R^3_{M+k}$, and by (i) and the first part of (e) applied to multiplication by $p$,
$\uder kQ(t)=p$. Hence $(0,0,p)\in\dsub RMk$.

Condition (d). Let $W\in R_M$. The subgroup $L^{k-p-1}_M$ contains $v\circ W$ and the constants (constant lifts
have every $p$-adic degree, \cref{lem:padic-closure}(a)), so
$g(t)=v(W(t))-v(W(0))$ has a lift $\Psi\colon(\Zm p)^M\to\Z$ of $p$-adic degree $k-p-1$. Let
$\pi_M\colon(\Zm p)^{M+2}\to(\Zm p)^M$ be the projection to the first $M$ coordinates and
\[
Q(w')=\Bigl(\prod_{i\in\nset2}\val(w'_{M+i})\Bigr)\cdot\Psi(\pi_M(w'))\bmod p^2.
\]
The integer-valued map $w'\mapsto\prod_{i<2}\val(w'_{M+i})\cdot\Psi(\pi_M(w'))$ has $p$-adic degree
$2+(k-p-1)$ by \cref{prop:binomial-products}, applied to the two factors with $p$-adic degrees $2$
(by (\ref{id:prodval-a})) and $k-p-1$ (\cref{lem:padic-closure}(a)), both at least $1$ since $k\ge p+3$,
with exponents $m_0=m_1=1$ and $\binom x1=x$. By \cref{lem:shift}(i) and \cref{lem:padic-closure}(b)
with $j=1$, $\tc{p^2}\circ Q$ has degree at most $2+(k-p-1)+(p-1)=k$, so $Q\in R^3_{M+2}$. For fixed
$t$, $u\mapsto Q(t,u)$ is the image of $u\mapsto\prod_{i<2}(\val u_i\bmod p^2)$ under the additive map
$x\mapsto(\Psi(t)\bmod p^2)\,x$ of $\Zm{p^2}$, so \cref{def:unitder}, (\ref{id:mixed-b}) and
(\ref{id:mixed-p}) give $\uder2Q(t)=\ell(t)$ for $\ell(t)=\Psi(t)\bmod p^2$. Hence
$\bigl(t\mapsto(0,0,\ell(t))\bigr)\in\dsub RM2$ by (e), and $\red(\ell(t))=\Psi(t)\bmod p=g(t)$.

Condition (e). Let $V\in R_n$. The maps $\tc{p^2}\circ u\circ V$ and $\tc{p^2}\circ w\circ V$ have
degree at most $2+(p-1)\le k$ and $k$ by definition. A lift $\Psi$ of $v\circ V$ of $p$-adic degree $k-p-1$ gives
$\tc p(v(V(x)))=\cdv{\Psi(x)}{p^{0+1}}$ (\cref{lem:circle}(h)), of degree at most $k-p-1$ by
\cref{lem:padic-closure}(b) with $j=0$; a degree at most $d\le k$ is a degree at most $k$ by (\ref{id:mixed-j}).
\end{proof}

\begin{proposition}\label{prop:square-family}
\begin{enumerate}[label=(\alph*)]
\item Let $p,d,r\in\N$. The set $L'^d_r$ of maps $g\colon(\Zm{p^2})^r\to\Zm p$ for which there is a
  non-classical polynomial $\ell\colon(\Zm{p^2})^r\to\Zm{p^2}$ of degree at most $d$ with
  $\red(\ell(t))=g(t)$ for every $t$ is a subgroup, and for every $r'\in\N$, every additive
  $\varphi\colon(\Zm{p^2})^r\to(\Zm{p^2})^{r'}$, every $c\in(\Zm{p^2})^{r'}$ and every
  $g\in L'^d_{r'}$, the map $t\mapsto g(\varphi(t)+c)$ lies in $L'^d_r$.
\item Let $p,M,j\in\N$. The map $w\mapsto\prod_{i\in\nset j}w_{M+i}$ from $(\Zm{p^2})^{M+j}$ to
  $\Zm{p^2}$ is a non-classical polynomial of degree at most $j$, and its unit derivative
  $\uder j$ is the constant $1$.
\item Let $p$ be a prime and $k\in\N$ with $k\ge2$. For $r\in\N$ let $R^1_r$ be the subgroup of maps
  $Q\colon(\Zm{p^2})^r\to\Zm{p^2}$ such that $\tc{p^2}\circ Q$ has degree at most $1$, let
  $R^2_r=L'^{k\tm1}_r$, and let $R^3_r$ be the subgroup of maps $Q\colon(\Zm{p^2})^r\to\Zm{p^2}$ such
  that $\tc{p^2}\circ Q$ has degree at most $k$. The triple family of $(R^1,R^2,R^3)$ is an admissible
  family with parameters $(p,p^2,1,k-1,k)$.
\end{enumerate}
\end{proposition}
% Lean: PrimeSquare.liftSubgroup, PrimeSquare.mem_liftSubgroup, PrimeSquare.fstSubgroup, PrimeSquare.sndSubgroup, PrimeSquare.thdSubgroup, PrimeSquare.fstSubgroup_comp, PrimeSquare.sndSubgroup_comp, PrimeSquare.thdSubgroup_comp, PrimeSquare.family, PrimeSquare.isNonclassicalPoly_coord_prod, PrimeSquare.unitDerivative_coord_prod, PrimeSquare.admissible (B0057/PrimeSquare.lean)

\begin{proof}
(a) As in \cref{prop:field-family}(a), with (\ref{id:mixed-j}) and (\ref{id:mixed-k}) in place of
\cref{lem:padic-closure}(a) and the additivity of $\red$.

(b) A product of $j$ additive coordinate projections has degree at most $j$ by (\ref{id:mixed-o}), and its unit
derivative is $\prod_i(1-0)=1$ by \cref{prop:field-family}(f).

(c) By \cref{prop:field-family}(c),(d) and part (a), the triple family $R$ is defined; in the conditions of
\cref{def:admissible} below, the memberships in $\dsub RMj$ follow from \cref{prop:field-family}(e).

Condition (a). $Q(w)=\prod_{i<1}w_{M+i}=w_M$ has degree at most $1$ by part (b), hence so has
$\tc{p^2}\circ Q$ by (\ref{id:mixed-j}); its unit derivative is $1$, so $(1,0,0)\in\dsub RM1$.

Condition (b). $Q(w)=\red\bigl(\prod_{i<k-1}w_{M+i}\bigr)$ lies in $R^2_{M+k-1}$ with the lift
$\prod_{i<k-1}w_{M+i}$ of degree at most $k-1$ (part (b)); by the first part of
\cref{prop:field-family}(e) and part (b) its unit derivative is $\red1=1$, so
$(0,1,0)\in\dsub RM{k-1}$.

Condition (c). $Q(w)=p\cdot\prod_{i<k}w_{M+i}$: $\tc{p^2}\circ Q$ is the product of part (b) followed
by the additive map $x\mapsto\tc{p^2}(px)$, so it has degree at most $k$ by (\ref{id:mixed-j}),
and $\uder kQ=p$ by the first part of \cref{prop:field-family}(e) and part (b). So
$(0,0,p)\in\dsub RMk$.

Condition (d). Let $W\in R_M$. The subgroup $L'^{k\tm1}_M$ contains $v\circ W$ and the constant $v(W(0))$ (with
the constant lift $\val(v(W(0)))\bmod p^2$), so $g(t)=v(W(t))-v(W(0))$ has a lift $\ell$ of degree at most $k-1$. Let
$\pi_M\colon(\Zm{p^2})^{M+1}\to(\Zm{p^2})^M$ be the projection to the first $M$ coordinates and
$Q(w')=\bigl(\prod_{i<1}w'_{M+i}\bigr)\cdot\ell(\pi_M(w'))$. The factors have degree at most $1$
(part (b)) and $k-1$ (by (\ref{id:mixed-j})), so $Q$ and $\tc{p^2}\circ Q$ have degree at most $k$
by (\ref{id:mixed-n}) and (\ref{id:mixed-j}), and $Q\in R^3_{M+1}$. For fixed $t$, $u\mapsto Q(t,u)=\ell(t)\,u_0$, so
\cref{def:unitder}, (\ref{id:mixed-b}) and (\ref{id:mixed-p}) give $\uder1Q(t)=\ell(t)$. Hence
$\bigl(t\mapsto(0,0,\ell(t))\bigr)\in\dsub RM1$, and $\red(\ell(t))=g(t)$.

Condition (e). Let $V\in R_n$. The maps $\tc{p^2}\circ u\circ V$ and $\tc{p^2}\circ w\circ V$ have
degree at most $1\le k$ and $k$. A lift $\ell$ of $v\circ V$ of degree at most $k-1$ gives
$\tc p(v(V(x)))=\tc{p^2}(p\,\ell(x))$ (\cref{lem:shift}(j)), the composite of $\ell$ with the additive
map $x\mapsto\tc{p^2}(px)$, of degree at most $k-1\le k$ by (\ref{id:mixed-j}).
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:field}}{the failure theorem}}\label{sec:failure-proofs}

\begin{proof}[Proof of \cref{thm:field}(b)]
The bounds on $\cfl pk$ are \cref{lem:failure-constant}(b). Apply \cref{thm:admissible} with $e=1$, $a=2$, $b=k-p-1$
and the family of \cref{prop:field-family}(b) for $q=p$, and with $e=2$, $a=1$, $b=k-1$ and the family of
\cref{prop:square-family}(c) for $q=p^2$; in both cases $pa+b=k+p-1\ge k+1$, and $a+pb-(k+1)$ is $(p-1)(k-p-2)-1\ge0$
for $k\ge p+3$, respectively $(p-1)(k-1)-1\ge0$ for $k\ge2$, while $q^{nM}$ is $p^{nM}$, respectively $p^{2nM}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:field}(a)]
Take $c=\cfl pk$, which is positive (\cref{lem:failure-constant}(b)). For $M\in\N$ and $\eta>0$ let $n_0$ be the least
natural number at least $r_M+5\pexp M+\log_p\bigl(8(1+2\Ccb pk)^2(M+1)^2r_M/\eta\bigr)$; by the logarithmic form of
the condition stated after \cref{thm:field}, $\Thr M\le\eta\,p^n$ for $n\ge n_0$, and \cref{thm:field}(b) applies.
\end{proof}

The same construction without the translate, with the polynomial $P_0$ of \cref{prop:correlation}(b),(c) for the
member $V$ itself, gives the original-member form \eqref{eq:original-member}, with $p^{-3/2}$ in place of $1/p$ in
(2) and (3).
% Lean: explicitFailure_of_admissible (B0133/ExplicitFailure.lean), explicitFailurePrimeField, explicitFailurePrimeSquare (B0133/Main.lean)

\section{The dimension in the failure theorems}\label{sec:dimension}

% The dimension in the failure theorems (sec:dimension).
This section proves \cref{thm:dimension} from \cref{thm:admissible-dimension}, applied over $\F_p$ to the family
$\Rfam{\F}$ of \cref{def:poly-family}, which \cref{sec:recovery} also uses and which by \cref{prop:poly-family}(b) is
the family of \cref{prop:field-family}(b). It also proves the counts of \cref{prop:derived-count} used in
\cref{sec:failure,sec:recovery}: the maps in $\dsub RM1$ are determined by their values at the sums $e_s$ of at most
$k\tm1$ unit vectors, and coordinate differences in two fresh blocks of directions give $L_{k+1}\le p^{5\pexp M}$.
The notation is that of \cref{sec:correlation,sec:affine,sec:equidistribution,sec:failure}, and $r_M$ is as in
\cref{sec:intro-results}.

\subsection{The prime-field family by polynomials}\label{sec:dimension-family}

\begin{definition}\label{def:poly-family}
\begin{enumerate}[label=(\alph*)]
\item For $p,b,r\in\N$, $\PSub br$ is the subgroup of the additive group of maps $(\Zm p)^r\to\Zm p$ generated
  by the maps $x\mapsto\prod_{l\in\nset e}(A_l(x)+c_l)$ with $e\in\N$, $e\le b$, additive maps
  $A_l\colon(\Zm p)^r\to\Zm p$ and $c_l\in\Zm p$ (for $e=0$ the product is $1$).
\item Let $p$ be a prime and $k\in\N$. For $r\in\N$ let $R^1_r$ be the subgroup of maps
  $Q\colon(\Zm p)^r\to\Zm{p^2}$ such that $\tc{p^2}\circ Q$ is a non-classical polynomial of degree at most
  $2+(p-1)$, and $R^3_r$ the subgroup of maps $Q\colon(\Zm p)^r\to\Zm{p^2}$ such that $\tc{p^2}\circ Q$ is a
  non-classical polynomial of degree at most $k$. Then $\Rfam{\F}$ is the triple family
  (\cref{prop:field-family}(d)) of $(R^1,\PSub{k\tm p\tm1}{\cdot},R^3)$ over $q=p$; thus $V\in\Rfam{\F}_r$ if and
  only if $u\circ V\in R^1_r$, $v\circ V\in\PSub{k\tm p\tm1}r$ and $w\circ V\in R^3_r$.
\item $\Rfam{\square}$ denotes the triple family of \cref{prop:square-family}(c).
\end{enumerate}
\end{definition}
% Lean: PrimeField.affineProductSet, PrimeField.polynomialSubgroup, PrimeField.polynomialFamily, PrimeField.mem_polynomialFamily (B0115/PrimeFieldPolynomial.lean), PrimeSquare.family, PrimeSquare.sndSubgroup (B0057/PrimeSquare.lean)

\begin{proposition}\label{prop:poly-family}
\begin{enumerate}[label=(\alph*)]
\item Let $p,b,r,r'\in\N$, let $\varphi\colon(\Zm p)^r\to(\Zm p)^{r'}$ be additive, $c\in(\Zm p)^{r'}$ and
  $Q\in\PSub b{r'}$. Then the map $t\mapsto Q(\varphi(t)+c)$ lies in $\PSub br$.
\item Let $p$ be a prime and $b,r\in\N$. Then $\PSub br=L^b_r$ (\cref{prop:field-family}(a)). Hence for every
  $k\in\N$, $\Rfam{\F}$ is the triple family of $(R^1,L^{k\tm p\tm1},R^3)$, with $R^1,R^3$ as in
  \cref{def:poly-family}(b).
\item Let $p$ be a prime and $M,j\in\N$. The map $w\mapsto\prod_{i\in\nset j}w_{M+i}$ on $(\Zm p)^{M+j}$ lies in
  $\PSub j{M+j}$.
\item Let $p,s,s'\in\N$ with $s\le s'$ and let $V$ be an abelian group. A map $V\to\Z$ of $p$-adic degree $s$
  has $p$-adic degree $s'$.
\item Let $p$ be a prime and $k\in\N$ with $k\ge p+3$. Then $\Rfam{\F}$ is an admissible family with parameters
  $(p,p,2,k-p-1,k)$.
\item Let $p,b,r\in\N$ and $g\colon(\Zm p)^r\to\Zm p$. Then $g\in\PSub br$ if and only if there is a polynomial
  $P\in(\Zm p)[X_0,\dots,X_{r-1}]$ of total degree at most $b$ with $g(x)=P(x)$ for every $x\in(\Zm p)^r$.
\end{enumerate}
\end{proposition}
% Lean: PrimeField.polynomialSubgroup_comp, PrimeField.polynomialSubgroup_le_liftSubgroup, PrimeField.prod_mem_polynomialSubgroup, PrimeField.polynomialAdmissible, hasPadicDegree_mono, toCircle_sq_intCast_eq (B0115/PrimeFieldPolynomial.lean), cor_polynomialSubgroup_iff (P0018Dimension/Corollaries.lean), PrimeField.mem_polynomialSubgroup_of_isNonclassicalPoly, PrimeField.polynomialSubgroup_eq_liftSubgroup, PrimeField.cor_polynomialFamily_eq_family (P0018Explicit/PolynomialFamily.lean)

\begin{proof}
(d) is immediate from \cref{def:padic}. (a) The map $Q\mapsto Q\circ(\varphi+c)$ is additive and sends the generator
$\prod_l(A_l+c_l)$ to the generator $\prod_l(A_l\circ\varphi+(A_l(c)+c_l))$. (c) The map is the generator with
$A_i$ the coordinate $M+i$ and $c_i=0$.

(b) For $\subseteq$, as $L^b_r$ is a subgroup, it suffices to treat a generator $g=\prod_{l\in\nset e}(A_l+c_l)$, $e\le b$: each
$x\mapsto\val(A_l(x)+c_l)$ has $p$-adic degree $1$ (\cref{lem:padic-val}, \cref{lem:padic-closure}(a)), so their
product, a lift of $g$, has $p$-adic degree $e$ by \cref{prop:binomial-products}, hence $b$ by (d).
For $\supseteq$, a lift of $g\in L^b_r$ has all differences of order $b+1$ divisible by $p$ (\cref{def:padic} with
$j=0$), so $g$ is a non-classical polynomial of degree at most $b$ with values in $\Zm p$, and we show by induction on
$r$ that such a $g$ of degree at most $D$ lies in $\PSub Dr$; for $r=0$, $g$ is constant. For $x=(x_0,x')$, Newton's
formula in the first coordinate gives $g(x)=\sum_j\binom{\val x_0}jG_j(x')$ with $G_j(x')=(\fdiff{e_0}^{\,j}g)(0,x')$
of degree at most $D-j$ and $0$ for $j>D$, so $G_j\in\PSub{D-j}r$ by induction. Here $G_j=0$ for $j\ge p$, since
$\fdiff{e_0}^{\,p}=(T-1)^p=T^p-1=0$ modulo $p$ for the shift $T$ by $e_0$, and for $j<p$ the factor
$\binom{\val x_0}j=(j!)^{-1}\prod_{l\in\nset j}(x_0-l)$ is a multiple of a generator of $\PSub j{r+1}$; as a product of
generators is a generator, (a) gives $g\in\PSub D{r+1}$; this is the multivariate Newton expansion on the representatives $0,\dots,p-1$,
whose denominators are invertible modulo $p$. The second assertion follows, the outer factors $R^1,R^3$ being the same.

(e) By (b) and the admissibility of the family of \cref{prop:field-family}(b).

(f) An additive map $A\colon(\Zm p)^r\to\Zm p$ satisfies $A(x)=\sum_ix_iA(e_i)$ by integer linearity, also for $p=0$,
so each $A_l+c_l$ is a polynomial function of degree at most $1$ and every member of $\PSub br$ is one of degree at most
$b$. Conversely a monomial of degree $e\le b$ evaluates to a product of $e$ coordinate maps, a generator.
\end{proof}

\subsection{The first derived subgroup}\label{sec:dimension-derived}

For $q,M\in\N$ let $\{\ast\}\sqcup\nset M$ be $\nset M$ with one further element $\ast$, put $e_\ast=0$ and let
$e_i$ be the $i$-th unit vector of $(\Zm q)^M$ for $i\in\nset M$. For $d\in\N$ and
$s\colon\nset d\to\{\ast\}\sqcup\nset M$ put $e_s=\sum_{l\in\nset d}e_{s(l)}$. For $o\in\{\ast\}\sqcup\nset M$ let
$(o,s)\colon\nset{d+1}\to\{\ast\}\sqcup\nset M$ send $0$ to $o$ and $l+1$ to $s(l)$; then $e_{(o,s)}=e_o+e_s$.

\begin{proposition}\label{prop:derived-count}
\begin{enumerate}[label=(\alph*)]
\item Let $V,G$ be abelian groups, $D\in\N$, $P\colon V\to G$ a non-classical polynomial of degree at most $D$
  and $v\in V$. Then $\fdiff vP$ is a non-classical polynomial of degree at most $D\tm1$.
\item Let $q,M,k\in\N$, $G$ an abelian group and $P\colon(\Zm q)^{M+1}\to G$ a non-classical polynomial of
  degree at most $k$. Then $\uder1P\colon(\Zm q)^M\to G$ is a non-classical polynomial of degree at most $k\tm1$.
\item Let $N\in\N$ with $N\ne0$. For $a\in\Zm N$, $\tc N(a)=0$ if and only if $a=0$, and $\tc N\colon\Zm N\to\T$
  is injective.
\item Let $q,M,d\in\N$ with $q\ne0$, $B$ an abelian group and $g\colon(\Zm q)^M\to B$ a non-classical polynomial
  of degree at most $d$ with $g(e_s)=0$ for every $s\colon\nset d\to\{\ast\}\sqcup\nset M$. Then $g=0$.
\end{enumerate}
Let moreover $p$ be a prime, $q,a,b,k\in\N$ and $R$ an admissible family with parameters $(p,q,a,b,k)$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $M\in\N$ and $W\in\dsub RM1$. The maps $t\mapsto\tc{p^2}(u(W(t)))$, $t\mapsto\tc p(v(W(t)))$ and
  $t\mapsto\tc{p^2}(w(W(t)))$ on $(\Zm q)^M$ are non-classical polynomials of degree at most $k\tm1$.
\item Let $q\ne0$, $M\in\N$ and $W\in\dsub RM1$ with $W(e_s)=0$ for every
  $s\colon\nset{k\tm1}\to\{\ast\}\sqcup\nset M$. Then $W=0$.
\item Let $q\ne0$. For every $M\in\N$, $\card{\dsub RM1}\le p^{5(M+1)^{k\tm1}}$.
\item Let $q,r,d\in\N$ with $q\ne0$, $G$ an abelian group and $P\colon(\Zm q)^r\to G$ a non-classical polynomial of
  degree at most $d$, and for $l\in\N$ and $\sigma\colon\nset l\to\nset r$ let
  $e^{(\sigma)}=(e_{\sigma(0)},\dots,e_{\sigma(l-1)})\in((\Zm q)^r)^l$, with $e_0,\dots,e_{r-1}$ the unit vectors of
  $(\Zm q)^r$ (repetitions allowed; for $l=0$ the empty tuple). If $\cdiff{e^{(\sigma)}}P(0)=0$ for every $l\le d$ and
  every $\sigma\colon\nset l\to\nset r$, then $P=0$.
\item Let $N\in\N$ with $N\ne0$ and $x\in\Zm N$ with $\tc N(x)=0$. Then $x=0$.
\item For $r\in\N$, every $V\in R_r$, as a map $(\Zm q)^r\to\RT p$, is a non-classical polynomial of degree at most
  $k$.
\end{enumerate}
Let moreover $q\ne0$ and $M,s\in\N$, put $t_s=2(s+1)$ and $L_j=\card{\CP{\fsub RM\cdot}j}$ for $j\in\N$.
\begin{enumerate}[label=(\alph*),resume]
\item $L_s\le p^{5\sum_{d=0}^{k-1}(d+1)\,t_s\,(M+t_s)^d}$.
\item $L_{k+1}\le p^{5\pexp M}$.
\item If $k\ge1$, then $\pexp M\le k^2(2k+4)^k(M+1)^{k-1}$.
\end{enumerate}
\end{proposition}
% Lean: basisVectorOrZero, basisSum, basisSum_cons, isNonclassicalPoly_fwdDiff, isNonclassicalPoly_unitDerivative_one, toCircle_eq_zero_iff, toCircle_injective, eq_of_fwdDiff_eq_zero, eq_zero_of_isNonclassicalPoly_of_basisSum, AdmissibleFamily.isNonclassicalPoly_of_mem_derivSubgroup_one, AdmissibleFamily.eq_zero_of_mem_derivSubgroup_one, AdmissibleFamily.card_derivSubgroup_one_le (B0115/DegreeCount.lean), cubeDiff_fin_zero, cubeDiff_sub_fun, eq_zero_of_cubeDiff_single (B0133/DifferenceUniqueness.lean), eq_zero_of_toCircle_eq_zero, isNonclassicalPoly_of_mem_carrier, card_cubeParameter_le, card_cubeParameter_le_cubeParameterExponent, cubeParameterExponent_le (B0133/ParameterCount.lean), cubeParameterExponent (B0133/Statements/Main.lean), AffineInvariantFamily.cubeMap_surjective (B0057/AffineInvariant/Extension.lean)

\begin{proof}
(a) For $D=0$, $P$ is constant by (\ref{id:mixed-m}) and $\fdiff vP=0$; otherwise this is (\ref{id:mixed-l}).
(b) With $v$ the last unit vector, $\uder1P(t)=\fdiff vP((t,0))$ by \cref{def:unitder}; apply (a) and
(\ref{id:mixed-j}). (c) By \cref{lem:circle}(f)--(h), $\tc N(a)=\cdv{\val a}{N^1}$ vanishes if and only if $N$ divides
$\val a$, that is, $a=0$ as $\val a<N$; injectivity follows as $\tc N$ is additive.

(d) A map on $(\Zm q)^M$ invariant under every shift by $e_i$ is constant, since every $x$ is a sum of multiples
of the $e_i$. We induct on $d$; for $d=0$, $g$ is constant and vanishes at $e_s=0$ for the empty $s$. If $g$ has
degree at most $d+1$ and $i\in\nset M$, then $\fdiff{e_i}g$ has degree at most $d$ by (\ref{id:mixed-l}), and for
$s\colon\nset d\to\{\ast\}\sqcup\nset M$,
\[
\fdiff{e_i}g(e_s)=g(e_{(i,s)})-g(e_{(\ast,s)})=0 .
\]
By induction $\fdiff{e_i}g=0$ for every $i$, so $g$ is constant, equal to $g(e_s)=0$ for $s$ constant $\ast$.

(e) Write $W=\uder1Q$ with $Q\in R_{M+1}$ (\cref{def:unitder}). By \cref{def:admissible}(e) the three maps
$\tc{p^2}\circ u\circ Q$, $\tc p\circ v\circ Q$, $\tc{p^2}\circ w\circ Q$ have degree at most $k$, and $\uder1$
commutes with these additive maps (\cref{prop:field-family}(e)); apply (b).

(f) The three maps of (e) have degree at most $k\tm1$ and vanish at every $e_s$, since $\tc N(0)=0$; by (d) with
$d=k\tm1$ they vanish, and by (c) the three coordinates of $W$ vanish.

(g) By (f) applied to $W-W'$, the map $W\mapsto(s\mapsto W(e_s))$ on $\dsub RM1$ is injective; there are
$(M+1)^{k\tm1}$ maps $s$ and $\card{\RT p}=p^5$.
(h) The same induction as in (d): $P(0)=0$ is the case $l=0$; for $d\ge1$, $\fdiff{e_i}P$ has degree at most $d-1$
and satisfies the hypothesis, since $\cdiff{e^{(\sigma)}}(\fdiff{e_i}P)=\cdiff{e^{(\sigma')}}P$ for $\sigma'$ the map
$\sigma$ with $i$ put in front (\ref{id:mixed-h}); so $\fdiff{e_i}P=0$ for every $i$ and $P$ is constant, equal to $P(0)=0$.

(i) is part of (c). (j) For each coordinate projection $\pi$ of $\RT p$, onto $\Zm N$, the map $\tc N\circ\pi$ is
additive, so $\tc N(\pi(\cdiff hV(x)))=\cdiff h(\tc N\circ\pi\circ V)(x)=0$ for $h$ of length $k+1$ by
\cref{def:admissible}(e), and (i) gives $\cdiff hV(x)=0$.

(k) Put $r=M+t_s$ and split the unit vectors of $(\Zm q)^r$ into three consecutive blocks
$h=(e_0,\dots,e_{M-1})$, $c=(e_M,\dots,e_{M+s})$ and $c'=(e_{M+s+1},\dots,e_{r-1})$, of lengths $M$, $s+1$ and $s+1$,
so that the identity of $(\Zm q)^r$ is a left inverse of $(h,c,c')$ (\cref{def:leftinv}). By \cref{prop:cube-map} with
$n=r$ we choose for every $\kappa\in\CP{\fsub RM\cdot}s$ a member
$V_\kappa\in R_r$ with
\[
\restr h{V_\kappa}(0)=0,\qquad\bigl(\mcoef hc{V_\kappa}I\bigr)_{I\subseteq\nset s}=\kappa,\qquad
\bigl(\mcoef h{c'}{V_\kappa}I\bigr)_{I\subseteq\nset s}=0.
\]
The first condition says that $V_\kappa$ vanishes on the subgroup $\Sigma$ of the vectors of $(\Zm q)^r$ whose
coordinates of index at least $M$ are $0$. Let $T$ be the set of quadruples $(d,j,v,\sigma)$ with $d\in\nset k$,
$j\in\nset{d+1}$, $v\in\nset{t_s}$ and $\sigma\colon\nset d\to\nset r$, and for such a quadruple let
$\sigma^{j,v}\colon\nset{d+1}\to\nset r$ insert the new coordinate $M+v$ at position $j$ into $\sigma$. The record of
$\kappa$ is the family $\Psi(\kappa)=\bigl(\cdiff{e^{(\sigma^{j,v})}}V_\kappa(0)\bigr)_{(d,j,v,\sigma)\in T}\in
\RT p^{\,T}$. The map $\kappa\mapsto\Psi(\kappa)$ is injective: let $\Psi(\kappa)=\Psi(\kappa')$ and $W=V_\kappa-V_{\kappa'}$. Then $W\in R_r$ has degree at most $k$ by (j) and vanishes on $\Sigma$. Let $l\le k$ and
$\sigma\colon\nset l\to\nset r$. If $\sigma(i)<M$ for every $i$, every vertex of $\cdiff{e^{(\sigma)}}W(0)$ lies in
$\Sigma$, so $\cdiff{e^{(\sigma)}}W(0)=0$; this includes $l=0$. Otherwise mark a position $j$ with $\sigma(j)=M+v\ge
M$; then $l=d+1$ with $d\in\nset k$ and $\sigma=\tilde\sigma^{j,v}$ for the map $\tilde\sigma$ obtained by deleting
position $j$, and since $\cdiff{e^{(\sigma)}}$ is additive in the function, the agreement of the records in the slot
$(d,j,v,\tilde\sigma)$ gives $\cdiff{e^{(\sigma)}}W(0)=0$. By (h) with $d=k$, $W=0$, and taking Möbius coefficients
along $c$ gives $\kappa=\kappa'$. Since $\card{\RT p}=p^5$ and $\card T=\sum_{d=0}^{k-1}(d+1)\,t_s\,r^d$, the
injection gives $L_s\le(p^5)^{\card T}$.

(l) For $s=k+1$, $t_s=2k+4$ and $M+t_s=r_M$. (m) Each of the $k$ terms is at most
$k(2k+4)\bigl((2k+4)(M+1)\bigr)^{k-1}$, since $d+1\le k$ and $r_M\le(2k+4)(M+1)$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:dimension}}{the dimension theorem}}\label{sec:dimension-proof}

\begin{lemma}\label{lem:exponent}
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$ with $p\ge2$. Then $M+1\le p^M$ and $M\le p^M$ for every $M\in\N$.
\item Let $p,n\in\N$ with $p>0$ and put $u=p^{n/4}$. Then $p^{-n/4}=u^{-1}$, $p^{-n/2}=(u^2)^{-1}$ and $p^n=u^4$.
\item Let $p,k\in\N$ with $p\ge2$ and $k\ge p+3$. Then $k+1\le2+p(k-p-1)$.
\item Let $p,k\in\N$ with $p\ge2$ and $k\ge2$. Then $k+1\le1+p(k-1)$.
\end{enumerate}
\end{lemma}
% Lean: succ_le_pow_self, le_pow_self_of_two_le, rpow_neg_div_four_eq, rpow_neg_div_two_eq, pow_eq_rpow_div_four_pow (B0115/TranslateBound.lean), primeField_degree_bound, primeSquare_degree_bound (B0115/Main.lean)

\begin{proof}
(a) Induction on $M$, as $p^{M+1}\ge p^M+1$. (b) The rules for real powers. (c), (d) Write $k=p+3+t$, resp.\
$k=t+2$, and use $p\ge2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:dimension}]
The constants $\gamma$ and $D$ are those of \cref{thm:admissible-dimension}, whose property (4) has the constant
$\cfl pk$. For $q=p$ and $k\ge p+3$ apply it with $e=1$, $a=2$, $b=k-p-1\ge2$ and the admissible family
$\Rfam{\F}$ (\cref{prop:poly-family}(e)); here $k\ge p+3\ge2$, and the inequality $k+1\le2+p(k-p-1)$ is
\cref{lem:exponent}(c). For $q=p^2$ and
$k\ge2$ apply it with $e=2$, $a=1$, $b=k-1\ge1$ and $\Rfam{\square}$ (\cref{prop:square-family}(c)), using
\cref{lem:exponent}(d). The other inequality is $k+1\le pa+b$, immediate from $p\ge2$.
\end{proof}

\section{Recovery from many translates}\label{sec:recovery}

% Recovery from many translates (sec:recovery).
This section uses the notation of \cref{sec:dimension} and the objects defined before \cref{thm:recovery}, with $M$
the number of directions, and proves \cref{prop:random-field}, from which \cref{thm:recovery} and
\eqref{eq:barrier-square} follow. The barrier is the pair count of \cref{prop:equidistribution}(c) with tolerance of
order $p^{-n/4}$. Recovery holds when distinct points have distinct tables of translates, and a collision of two points
is an equation between an additive function of the third coordinate of $V$ and a function that does not see it, which
product test functions make rare.

\subsection{The correlation barrier}\label{sec:recovery-barrier}

\begin{proposition}\label{prop:barrier-count}
Let $p$ be a prime and $q,a,b,k,e\in\N$ with $q=p^e$, $e\ge1$, $k\ge2$, $a\ge1$, $b\ge1$, $k+1\le pa+b$ and
$k+1\le a+pb$, and let $R$ be an admissible family with parameters $(p,q,a,b,k)$. There are $\Capp\in\R$ with
$\Capp>0$ and $D\in\N$ such that for all $M,n\in\N$
\[
\card{\bigl\{(V,h)\in R_n\times((\Zm q)^n)^M:\ \TA_k\bigl(\Capp,p^{-n/4};\eph(V),h\bigr)\text{ fails}\bigr\}}
\le p^{D(M+1)^{k-1}}\,p^{-n/2}\,\card{R_n}\,\card{((\Zm q)^n)^M}.
\]
\end{proposition}
% Lean: cor_barrier_count, card_not_translateApproximation_le (P0018Explicit/Barrier.lean)

\begin{proof}
Put $\Ccube=\Ccb pk$, so that $\Ccube\ge0$ and $\CCB(p,k,a,b,\Ccube)$ hold (\cref{prop:ccb}), let $\gamma\in\N$ with
$(1+2\Ccube)^2\le2^\gamma$, and take $\Capp=2+\Ccube\,2^{k+2}$ and $D=5k^2(2k+4)^k+4k+14+\gamma$. Let $M,n\in\N$,
$u=p^{n/4}$ and $\tau=u^{-1}/(1+2\Ccube)>0$, so that $\tau(1+2\Ccube)=p^{-n/4}$ by \cref{lem:exponent}(b). If
$D_V(h)\le\tau$ for $s=k+1$, then \cref{lem:pattern-transfer}(e), whose samples $\ee(\ph p(V(x+a\cdot h)))$ are the
entries of $\tabl{\eph(V)}h(x)$, gives $\TA_k(\Capp,p^{-n/4};\eph(V),h)$. By \cref{prop:equidistribution}(c) with
$s=k+1$ and \cref{prop:derived-count}(l), the other pairs are at most
$2p^{5\pexp M}(r_Mp^{r_M}/p^n)\,\tau^{-2}\,\card{R_n}\,\card{((\Zm q)^n)^M}$. Since $p^n=u^4$ and
$\tau^{-2}=(1+2\Ccube)^2u^2$, the factor is at most $\Thr M\,p^{-n/2}$, and $\Thr M\le p^{D(M+1)^{k-1}}$ by
\cref{lem:threshold} with $C'=\Ccube$, $\eta=1$ and $n=D(M+1)^{k-1}$.
\end{proof}

\subsection{Collisions}\label{sec:recovery-collisions}

\begin{definition}\label{def:collision}
Let $p$ be a prime and $q,n,M\in\N$ with $q\ne0$ and $p\mid q$.
\begin{enumerate}[label=(\alph*)]
\item For $d\in(\Zm q)^n$, $\red d\in\F_p^n$ is its entrywise reduction $\Zm q\to\Zm p$; for
  $h\in((\Zm q)^n)^M$, $\red h=(\red h_i)_{i\in\nset M}$.
\item Let $R$ be an affine-invariant family over $\Zm q$ with values in $\RT p$, $h\in((\Zm q)^n)^M$ and
  $x,y\in(\Zm q)^n$. A map $V\colon(\Zm q)^n\to\RT p$ \emph{collides on the translates of $x,y$} if
  $\ph p(V(x+a\cdot h))=\ph p(V(y+a\cdot h))$ for every $a\in(\Zm q)^M$. For $V\in R_n$ the maps
  $\wdif xy(V),\pdif xy(V)\colon(\Zm q)^M\to\T$ are
  \begin{align*}
  \wdif xy(V)(a)&=\tc{p^2}\bigl(w(V(y+a\cdot h))\bigr)-\tc{p^2}\bigl(w(V(x+a\cdot h))\bigr),\\
  \pdif xy(V)(a)&=\tc p\bigl(\dig(u(V(x+a\cdot h)))\,v(V(x+a\cdot h))\bigr)-\tc p\bigl(\dig(u(V(y+a\cdot h)))\,v(V(y+a\cdot h))\bigr);
  \end{align*}
  $\wdif xy\colon R_n\to\T^{(\Zm q)^M}$ is additive. The additive map $\Phi$ sends $V\in R_n$ to
  $z\mapsto(u(V(z)),v(V(z)))$, and $K=\{V\in R_n:u\circ V=0,\ v\circ V=0\}$ is its kernel.
\item For $N\in\N$ and $T\subseteq\nset N$, $\indv T\in(\Zm q)^N$ is the vector with coordinate $1$ at $j\in T$ and
  $0$ elsewhere, and $e_\sigma$ is the unit vector at $\sigma\in\nset N$. Let $R$ be as in (b), $k\in\N$ and
  $\Lambda\subseteq\Zm q$. Condition $(\mathrm N_n)$ for $\Lambda$: every
  $d\in(\Zm q)^n$ with $d\ne0$ is $d=c\,d'$ for some $c\in\Lambda$ and $d'\in(\Zm q)^n$ with $\red{d'}\ne0$.
  Condition $(\mathrm G)$ for $(R,k,\Lambda)$: for every $N\in\N$, every $\sigma\in\nset N$, every
  $S\subseteq\nset N$ with $\sigma\notin S$ and $\card S+1=k$, and every $c\in\Lambda$ there is
  $G\colon(\Zm q)^N\to\Zm{p^2}$ with $\bigl(t\mapsto(0,0,G(t))\bigr)\in R_N$ and, for every
  $T\subseteq\nset N$ with $\sigma\notin T$,
  \[
  G(c\,e_\sigma+\indv T)-G(\indv T)=\begin{cases}p&\text{if }S\subseteq T,\\0&\text{otherwise}.\end{cases}
  \]
\end{enumerate}
\end{definition}
% Lean: reduceVector, EqOnTranslates, thirdComponentDifference, productDifference, firstComponents, card_phase_eq_mul_le (B0115/Collision.lean), card_not_translateRecovery_le (B0115/TranslateRecovery.lean)

\begin{proposition}\label{prop:collision}
Let $p$ be a prime, $q,e,k,n\in\N$ with $q\ne0$, $q=p^e$, $p\mid q$ and $k\ge1$, $R$ an affine-invariant family
over $\Zm q$ with values in $\RT p$ and $\Lambda\subseteq\Zm q$, and assume $(\mathrm N_n)$ for $\Lambda$ and
$(\mathrm G)$ for $(R,k,\Lambda)$. Then for every $M\in\N$, every $h\in((\Zm q)^n)^M$ such that
$(\red h_i)_{i<M}$ is linearly independent over $\F_p$ and all $x,y\in(\Zm q)^n$ with $x\ne y$,
\[
\card{\{V\in R_n:V\text{ collides on the translates of }x,y\}}\cdot p^{\binom{M\tm1}{k-1}}\le\card{R_n}.
\]
\end{proposition}
% Lean: card_filter_eq_mul_card_image_le, pow_card_le_card_image, linearIndependent_update_of_mem_span, nsmul_toCircle_sq_injective (B0115/Counting.lean), exists_coordinates, productDifference_add, image_subset_image_iff_of_injOn, card_phase_eq_mul_le (B0115/Collision.lean)

\begin{proof}
Coordinates. By $(\mathrm N_n)$, $y-x=c\,d'$ with $c\in\Lambda$ and $\red{d'}\ne0$. We choose $N\in\N$, a
$\Zm q$-linear map $L\colon(\Zm q)^n\to(\Zm q)^N$, $\iota\colon\nset M\to\nset N$, $\sigma\in\nset N$ and
$I\subseteq\nset M$ with $M\le\card I+1$, $\iota$ injective on $I$, $\iota(i)\ne\sigma$ and $L(h_i)=e_{\iota(i)}$ for
$i\in I$, and $L(d')=e_\sigma$. If $\red{d'}=\sum_i\mu_i\red h_i$ with $\mu_{i_0}\ne0$, then replacing $\red h_{i_0}$
by $\red{d'}$ keeps the family independent (the exchange lemma), and a left inverse of $h$ with $h_{i_0}$ replaced by
$d'$ (\cref{prop:no-left-inverse}(d)) gives $N=M$, $\iota=\mathrm{id}$, $\sigma=i_0$ and $I=\nset M\setminus\{i_0\}$;
this lost direction is the reason for $M\tm1$ in the exponent. Otherwise the reductions of $(h_i)_{i<M}$ and $d'$ are
independent, which includes the case $M=0$, and a left inverse gives $N=M+1$, $\iota(i)=i$, $\sigma=M$ and $I=\nset M$.

Counting. If $V$ collides on the translates of $x,y$, then $\wdif xy(V)=\pdif xy(V)$: this is the equality of the
two phases $\ph p=\tc{p^2}(w)+\tc p(\dig(u)v)$ at $x+a\cdot h$ and $y+a\cdot h$, rearranged. Let $S$ be the set of
$V\in R_n$ with $\wdif xy(V)=\pdif xy(V)$ and $f_0=\card{K\cap\ker\wdif xy}$, so that $\card K=\card{\wdif xy(K)}\,f_0$.
Since $\pdif xy(V+\kappa)=\pdif xy(V)$ for $\kappa\in K$, for fixed $V$ the condition $V+\kappa\in S$ reads
$\wdif xy(\kappa)=\pdif xy(V)-\wdif xy(V)$ and holds for at most $f_0$ elements $\kappa\in K$; counting the pairs
$(V,\kappa)$ with $V+\kappa\in S$ in both ways gives $\card K\card S\le\card{R_n}f_0$, so it remains to show
$\card{\wdif xy(K)}\ge p^{\binom{M\tm1}{k-1}}$.

Rank. Let $\mathcal J$ be the set of subsets $J\subseteq I$ with $\card J=k-1$. For $J\in\mathcal J$ the set
$\iota(J)$ has $k-1$ elements and avoids $\sigma$, so $(\mathrm G)$ with $N$, $\sigma$, $S=\iota(J)$ and $c$ gives
$G_J$, and by affine invariance (\cref{def:aif}) the map $Q_J(z)=(0,0,G_J(L(z)-L(x)))$ lies in $R_n$, and in $K$. Let
$J_0\in\mathcal J$ and $a=\indv{J_0}\in(\Zm q)^M$. By linearity $L(x+a\cdot h)-L(x)=\indv{\iota(J_0)}$ and, as
$y=x+c\,d'$, $L(y+a\cdot h)-L(x)=c\,e_\sigma+\indv{\iota(J_0)}$ with $\sigma\notin\iota(J_0)$. Hence, by additivity of
$\tc{p^2}$ and the property of $G_J$,
\[
\wdif xy(Q_J)(\indv{J_0})=\tc{p^2}\bigl(G_J(c\,e_\sigma+\indv{\iota(J_0)})-G_J(\indv{\iota(J_0)})\bigr)
=\begin{cases}\tc{p^2}(p)&\text{if }J=J_0,\\0&\text{otherwise},\end{cases}
\]
since $\iota$ is injective on $I$ and both sets have $k-1$ elements. For $(c_J)\in(\Zm p)^{\mathcal J}$ the element
$\sum_J\val(c_J)Q_J$ of $K$ has value $\val(c_{J_0})\,\tc{p^2}(p)=\tc{p^2}(\val(c_{J_0})p)$ at $\indv{J_0}$, and as
$\val(c_{J_0})p<p^2$ and $\tc{p^2}$ is injective (\cref{prop:derived-count}(c)), these elements have distinct images
under $\wdif xy$. So $\card{\wdif xy(K)}\ge p^{\binom{\card I}{k-1}}\ge p^{\binom{M\tm1}{k-1}}$, as $\card I\ge M\tm1$.
\end{proof}

\begin{proposition}\label{prop:recovery-count}
Let $p$ be a prime, $q,e,k,M_0,M,n\in\N$ with $q\ne0$, $q=p^e$, $p\mid q$, $k\ge1$ and $M_0\le M$, $R$ an
affine-invariant family over $\Zm q$ with values in $\RT p$ and $\Lambda\subseteq\Zm q$, and assume
$(\mathrm N_n)$ for $\Lambda$ and $(\mathrm G)$ for $(R,k,\Lambda)$. Then
\[
\card{\bigl\{(V,h)\in R_n\times((\Zm q)^n)^M:\ \TR(\eph(V),h)\text{ fails}\bigr\}}\le
\Bigl(\frac{M_0\,p^{M_0}}{p^n}+\frac{q^{2n}}{p^{\binom{M_0\tm1}{k-1}}}\Bigr)\card{R_n}\,\card{((\Zm q)^n)^M}.
\]
\end{proposition}
% Lean: eq_of_coe_toCircle_eq, translateRecovery_of_injective, sum_extend_smul, injective_translateTable_of_prefix (B0115/Collision.lean), card_filter_not_eq_mul_expect, expect_not_linearIndependent_prefix_le, card_not_translateRecovery_le (B0115/TranslateRecovery.lean)

\begin{proof}
Write $h'=(h_i)_{i<M_0}$. If $x\mapsto\tabl fh(x)$ is injective, then $\TR(f,h)$ (put $F(o)=\ee(P(x_o))$ for the
preimage $x_o$ of $o$, and arbitrarily off the image), and injectivity of $\tabl f{h'}$ implies that of $\tabl fh$, since extending
$a\in(\Zm q)^{M_0}$ by zeros to $\hat a$ gives $\hat a\cdot h=a\cdot h'$. So if $\TR(\eph(V),h)$ fails, there are
$x\ne y$ with equal tables along $h'$, and as $\ee$ is injective on $\T$, $V$ collides on the translates of $x,y$
along $h'$. Either $(\red h_i)_{i<M_0}$ is dependent, which happens for a proportion at most $M_0p^{M_0}/p^n$ of all $h$
by \cref{prop:no-left-inverse}(e),(b) applied to the surjective additive map $h\mapsto(\red h_i)_{i<M_0}$ onto
$(\F_p^n)^{M_0}$; or it is independent, and then by \cref{prop:collision} for the directions $h'$, summed over the at
most $q^{2n}$ ordered pairs $x\ne y$, at most $q^{2n}\card{R_n}/p^{\binom{M_0\tm1}{k-1}}$ members $V$ collide. Summing
over $h$ gives the claim.
\end{proof}

\subsection{The two random families}\label{sec:recovery-families}

For every $k\in\N$, let $\Rfam{\square}$ be the triple family (\cref{prop:field-family}(d)) with first and third
coordinates of degrees at most $1$ and $k$, respectively, and middle subgroup $L'^{k\tm1}_r$, the subgroups being
defined for every $k$ by \cref{prop:field-family}(c) and \cref{prop:square-family}(a); for $k\ge2$ it is the family of
\cref{def:poly-family}(c).
% Lean: PrimeSquare.family, PrimeSquare.sndSubgroup (B0057/PrimeSquare.lean)

\begin{lemma}\label{lem:test-functions}
Let $p$ be a prime and $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $q=p$, $\red d=d$ for every $d\in\F_p^n$, and $(\mathrm N_n)$ holds for $\Lambda=\{1\}$.
\item For every $k\in\N$, $(\mathrm G)$ holds for $(\Rfam{\F},k,\{1\})$ (\cref{def:poly-family}(b), $q=p$).
\item For $q=p^2$, $(\mathrm N_n)$ holds for $\Lambda=\{1,p\}$.
\item For every $k\in\N$, $(\mathrm G)$ holds for $(\Rfam{\square},k,\{1,p\})$ ($q=p^2$).
\end{enumerate}
\end{lemma}
% Lean: isNonclassicalPoly_finset_prod_hom, prod_ite_mem_eq, smul_single_add_sum_single_apply, prod_insert_smul_single_add_sum, sum_single_eq_zero_smul_add, reduceVector_self, PrimeField.exists_smul_reduceVector_ne_zero, PrimeField.exists_productFunction, PrimeSquare.exists_smul_reduceVector_ne_zero, PrimeSquare.exists_productFunction (B0115/ProductFunction.lean)

\begin{proof}
Two facts serve (b) and (d): a product of $\card s$ additive maps into a commutative ring has degree at most
$\card s$ (induction on $s$ by (\ref{id:mixed-n}) and (\ref{id:mixed-k})); and for $\sigma\notin S\cup T$,
$\prod_{j\in\{\sigma\}\cup S}(c\,e_\sigma+\indv T)_j$ is $c$ if $S\subseteq T$ and $0$ otherwise, and $0$ at
$\indv T=0\cdot e_\sigma+\indv T$.

(a) Take $c=1$ and $d'=d$. (c) If $\red d\ne0$, take $c=1$, $d'=d$. If $\red d=0$, then $d=p\,y$
(\cref{prop:no-left-inverse}(c)); if also $\red y=0$, then $y=p\,z$ and $d=p^2z=0$; so $c=p$, $d'=y$.

(b) Here $c=1$; take $G(t)=p\cdot\val\bigl(\prod_{j\in\{\sigma\}\cup S}t_j\bigr)\in\Zm{p^2}$. The coordinates $u$ and
$v$ of $t\mapsto(0,0,G(t))$ are $0$, and by \cref{lem:shift}(j) $\tc{p^2}\circ G=\tc p\circ\prod_{j\in\{\sigma\}\cup
S}t_j$, the product of the $k$ coordinate maps followed by the additive $\tc p$, has degree at most $k$ by the first fact, so $t\mapsto(0,0,G(t))\in\Rfam{\F}_N$; the second fact gives the
difference $p\,\mathbf 1[S\subseteq T]$.

(d) Take $G(t)=\lambda\prod_{j\in\{\sigma\}\cup S}t_j$ with $\lambda=p$ if $c=1$ and $\lambda=1$ if $c=p$, so that
$\lambda c=p$; $\tc{p^2}\circ G$, the product of the $k$ coordinate maps followed by the additive maps $x\mapsto\lambda x$ and $\tc{p^2}$, has degree at most $k$ by the first fact, and the difference is
$\lambda c\,\mathbf 1[S\subseteq T]=p\,\mathbf 1[S\subseteq T]$ by the second.
\end{proof}

Let $p$ be a prime, $e\in\{1,2\}$, $q=p^e$ and $k\in\N$, let $\mathcal T_n$ be $\Trip{\F}{p,k,n}$ and $R=\Rfam{\F}$ if
$e=1$, and $\mathcal T_n$ be $\Trip{\square}{p,k,n}$ and $R=\Rfam{\square}$ if $e=2$. A triple $T=(U,Y,W)$ of maps on
$(\Zm q)^n$ lies in $\mathcal T_n$ if and only if $V_T\in R_n$: the conditions agree term by term ($2+(p-1)=p+1$ for
$U$ if $e=1$), for $e=2$ because $\varphi\circ P$ has degree at most $d$ if and only if $P$ has, for the injective
additive $\varphi=\tc{p^2}$ (\cref{prop:derived-count}(c)), as $\varphi$ commutes with $\cdiff h$ ((\ref{id:mixed-b}),
(\ref{id:mixed-h}), (\ref{id:mixed-j})). So $T\mapsto V_T$ is a bijection from $\mathcal T_n$ onto $R_n$, with inverse
$V\mapsto(u\circ V,v\circ V,w\circ V)$ and $f_T=\eph(V_T)$. Hence every count of pairs
$(T,h)\in\mathcal T_n\times((\Zm q)^n)^M$ with a property of $(f_T,h)$ equals the count of pairs
$(V,h)\in R_n\times((\Zm q)^n)^M$ with the same property of $(\eph(V),h)$, and
\begin{equation}\label{eq:triple-count}
\card{R_n}\,\card{((\Zm q)^n)^M}=\card{\mathcal T_n}\,q^{nM}=\card{\mathcal T_n}\,p^{enM}.
\end{equation}
% Lean: tripleEquiv, card_eq_card_of_mem_iff, card_filter_eq_card_filter_of_mem_iff, isNonclassicalPoly_comp_iff, mem_primeFieldTriples_iff, mem_primeSquareTriples_iff, card_fun_fun, card_fun_fun_sq (B0115/Transfer.lean)

\begin{proposition}\label{prop:random-field}
Let $p$ be a prime, $e\in\{1,2\}$ and $q=p^e$, and let $k\in\N$ with $k\ge p+3$ if $e=1$ and $k\ge2$ if $e=2$; let
$\mathcal T_n$ be as above, and for $n,M\in\N$ let $(T,h)$ range over $\mathcal T_n\times((\Zm q)^n)^M$.
\begin{enumerate}[label=(\alph*)]
\item There are $\Capp\in\R$ with $\Capp>0$ and $D\in\N$ such that for all $M,n\in\N$ the number of pairs $(T,h)$
  for which $\TA_k(\Capp,p^{-n/4};f_T,h)$ fails is at most
  $p^{D(M+1)^{k-1}}\,p^{-n/2}\,\card{\mathcal T_n}\,p^{enM}$.
\item For all $M_0,M,n\in\N$ with $1\le M_0\le M$ the number of pairs $(T,h)$ for which $\TR(f_T,h)$ fails is
  at most
  \[
  \Bigl(\frac{M_0\,p^{M_0}}{p^n}+\frac{p^{2en}}{p^{\binom{M_0-1}{k-1}}}\Bigr)\card{\mathcal T_n}\,p^{enM}.
  \]
\end{enumerate}
\end{proposition}
% Lean: Statements.RandomTranslatesPrimeField, Statements.RandomTranslatesPrimeSquare (B0115/Statements/Main.lean), translateBoundPrimeField, translateRecoveryPrimeField, translateBoundPrimeSquare, translateRecoveryPrimeSquare (B0115/Main.lean), R0273, R0274 (B0115/Verify.lean), thm_random_field, thm_random_square (P0018Dimension/Theorems.lean), cor_barrier_field_of_equidistribution, cor_barrier_square_of_equidistribution (P0018Explicit/Barrier.lean)

\begin{proof}
By the paragraph before the proposition each count equals the same count over $R_n\times((\Zm q)^n)^M$, and
\eqref{eq:triple-count} converts the bounds. (a) is \cref{prop:barrier-count} for $R$: for $e=1$ with $a=2$,
$b=k-p-1$ and the admissible family $\Rfam{\F}$ (\cref{prop:poly-family}(e)), where $k\ge2$, $a,b\ge1$,
$k+1\le2+p(k-p-1)$ by \cref{lem:exponent}(c) and $k+1\le2p+(k-p-1)$; for $e=2$ with $a=1$, $b=k-1$ and $\Rfam{\square}$
(\cref{prop:square-family}(c)), where $k+1\le p+(k-1)$ and $k+1\le1+p(k-1)$ by \cref{lem:exponent}(d). (b) is
\cref{prop:recovery-count} with $\Lambda=\{1\}$ for $e=1$ and $\Lambda=\{1,p\}$ for $e=2$, whose hypotheses are
\cref{lem:test-functions}(a),(b), respectively (c),(d), and $q^{2n}=p^{2en}$.
\end{proof}

The bounds (b) of \cref{prop:random-field} hold, with the same proofs, for every prime $p$, every $k\in\N$ with
$k\ge1$ and all $M_0,M,n\in\N$ with $M_0\le M$, with $\binom{M_0\tm1}{k-1}$ in the exponent.
% Lean: cor_recovery_field, cor_recovery_square (P0018Dimension/Theorems.lean)

\subsection{Thresholds}\label{sec:recovery-thresholds}

\begin{lemma}\label{lem:asymptotics}
\begin{enumerate}[label=(\alph*)]
\item Let $p,E,n\in\N$ with $p\ge1$ and $4E\le n$. Then $p^E\,p^{-n/2}\le p^{-n/4}$.
\item Let $k,D\in\N$ with $k\ge2$. There are $c_0\in\R$ with $c_0>0$ and $n_1\in\N$ such that
  $4D(M+1)^{k-1}\le n$ for all $n,M\in\N$ with $n\ge n_1$ and $M\le c_0\,n^{1/(k-1)}$.
\item Let $p,k,A\in\N$ with $p\ge2$ and $k\ge3$. There are $C_0\in\R$ with $C_0>0$ and $n_2\in\N$ such that for
  all $n,M\in\N$ with $n\ge n_2$ and $C_0\,n^{1/(k-1)}\le M$ there is $M_0\in\N$ with $1\le M_0\le M$ and
  \[
  \frac{M_0\,p^{M_0}}{p^n}+\frac{p^{An}}{p^{\binom{M_0-1}{k-1}}}\le p^{-n/4}.
  \]
\end{enumerate}
\end{lemma}
% Lean: pow_mul_rpow_neg_le, exists_lower_threshold, cast_le_choose_add, exists_upper_threshold (B0115/Asymptotic.lean)

\begin{proof}
Let $j=k-1$. (a) $E-n/2\le-n/4$. (b) Take $c_0=1/(8(D+1))$ and $n_1=4(D+1)$; for $M=0$ the claim is $4D\le n$, and for $M\ge1$,
$(M+1)^j\le(2M)^j\le(2c_0)^jn\le2c_0n=n/(4(D+1))$. (c) Put $B=j!\,(A+1)$, $C_0=B^{1/j}+j+2$,
$n_2=\max(1,\lceil(4C_0+2)^2\rceil)$ and $M_0=\lceil(Bn)^{1/j}\rceil+j+1$; then $1\le M_0\le C_0n^{1/j}\le M$.
By $x^j\le j!\binom{m+j}j$ for real $0\le x\le m$ (from $(m+1)^j/j!\le\binom{m+j}j$) with $x=(Bn)^{1/j}$ and
$m=\lceil x\rceil$, $\binom{M_0-1}j\ge(A+1)n$, so the second term is at most $p^{-n}$; by $M_0\le p^{M_0}$
(\cref{lem:exponent}(a)) the sum is at most $p^{2M_0+1-n}$, and since $j\ge2$ gives $n^{1/j}\le n^{1/2}$ and
$n^{1/2}\ge4C_0+2$, $2M_0+1\le\frac34n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:recovery}]
(a) Let $\Capp$ and $D$ be given by \cref{prop:random-field}(a) for $e=1$, $c_0$ and $n'$ by \cref{lem:asymptotics}(b)
for this $D$ (as $k\ge p+3\ge2$), and $C_0$ and $n''$ by \cref{lem:asymptotics}(c) with $A=2$ (as $k\ge3$); the $n_1$
of the theorem is $\max(n',n'')$. If $M\le c_0n^{1/(k-1)}$, then $4D(M+1)^{k-1}\le n$, and \cref{prop:random-field}(a)
together with \cref{lem:asymptotics}(a) for $E=D(M+1)^{k-1}$ gives (i). If $C_0n^{1/(k-1)}\le M$, then
\cref{prop:random-field}(b) at the $M_0$ of \cref{lem:asymptotics}(c) gives (ii). (b) The same with $e=2$ in
\cref{prop:random-field} and $A=4$ in \cref{lem:asymptotics}(c).
\end{proof}

For the square family the lower half of \cref{thm:recovery}(b) holds for every $k\ge2$: for every prime $p$ and every
$k\in\N$ with $k\ge2$ there are $\Capp,c_0\in\R$ with $\Capp>0$ and $c_0>0$ and $n_1\in\N$ such that for all $n,M\in\N$
with $n\ge n_1$ and $M\le c_0\,n^{1/(k-1)}$
\begin{equation}\label{eq:barrier-square}
\card{\bigl\{(T,h)\in\Trip{\square}{p,k,n}\times((\Zm{p^2})^n)^M:\TA_k(\Capp,p^{-n/4};f_T,h)\text{ fails}\bigr\}}
\le p^{-n/4}\,\card{\Trip{\square}{p,k,n}}\,p^{2nM},
\end{equation}
by \cref{prop:random-field}(a) with $e=2$ and \cref{lem:asymptotics}(b) for its $D$, which needs only $k\ge2$, and
\cref{lem:asymptotics}(a) with $E=D(M+1)^{k-1}$.
% Lean: cor_barrier_square (P0018Dimension/Theorems.lean)

Below the lower threshold recovery fails for almost all pairs.

\begin{corollary}\label{cor:recovery-fails}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $k\in\N$ with $k\ge p+3$. There are $c_0\in\R$ with $c_0>0$ and $n_1\in\N$ such that for all $n,M\in\N$
  with $n\ge n_1$ and $M\le c_0\,n^{1/(k-1)}$, $\TR(f_T,h)$ holds for at most $p^{-n/4}\,\card{\Trip{\F}{p,k,n}}\,p^{nM}$
  pairs $(T,h)\in\Trip{\F}{p,k,n}\times(\F_p^n)^M$.
\item Let $k\in\N$ with $k\ge2$. There are $c_0\in\R$ with $c_0>0$ and $n_1\in\N$ such that for all $n,M\in\N$
  with $n\ge n_1$ and $M\le c_0\,n^{1/(k-1)}$, $\TR(f_T,h)$ holds for at most
  $p^{-n/4}\,\card{\Trip{\square}{p,k,n}}\,p^{2nM}$ pairs $(T,h)\in\Trip{\square}{p,k,n}\times((\Zm{p^2})^n)^M$.
\end{enumerate}
\end{corollary}
% Lean: cor_recovery_fails_field, cor_recovery_fails_square, le_of_translateRecovery, rpow_neg_div_four_lt (P0018Dimension/Barrier.lean)

\begin{proof}
Let $R$ be an admissible family with parameters $(p,q,a,b,k)$, $V\in R_n$, and suppose that $\TR(\eph(V),h)$ and
$\TA_k(C,\varepsilon;\eph(V),h)$ hold. By \cref{prop:correlation}(b),(c) there is a non-classical polynomial $P$ of
degree at most $k$ with $p^{-3/2}\le\abs{\Ex_x\eph(V)(x)\,\cj{\ee(P(x))}}$; $\TR$ gives $F$ with
$F(\tabl{\eph(V)}h(x))=\ee(P(x))$ for every $x$, and $\TA_k$ for $P$ and $F$ gives $p^{-3/2}\le\varepsilon$, which
fails for $\varepsilon=p^{-n/4}$ and $n\ge7$. Take $c_0$ and $n_1'$ of \cref{thm:recovery}(a) for (a), of
\eqref{eq:barrier-square} for (b), and $n_1=\max(n_1',7)$. As $f_T=\eph(V_T)$ with $V_T$ in the admissible family
$\Rfam{\F}$, respectively $\Rfam{\square}$ (\cref{prop:poly-family}(e), \cref{prop:square-family}(c)), every pair
counted fails $\TA_k(\Capp,p^{-n/4};f_T,h)$, and \cref{thm:recovery}(a)(i), respectively \eqref{eq:barrier-square},
bounds their number.
\end{proof}

\section{Cubes and nilspaces}\label{sec:nilspaces}

This section fixes the conventions on nilspaces, polynomials on $\Z^n$ and filtered abelian groups,
and collects the standard cube calculus used later: corner completion, arrows, the relations $\sim_s$,
the factors $\fac Ns$ on which the induction on the step in \cref{sec:structure,sec:homogeneity} runs,
and the detection of cubes of a $k$-step nilspace on faces of dimension at most $k+1$
(\cref{prop:factor}). The bundle decomposition of a $k$-step nilspace is proved by Antol\'in Camarena and
Szegedy \cite[Theorem~1, p.~15]{AntolinCamarenaSzegedy2010} and in detail by Candela
\cite[Theorem~3.2.19, p.~35]{Candela2017}.

\subsection{Cube structures and nilspaces}

For a finite set $\iota$, the elements of $\cube\iota$ are the \emph{vertices}; we read $0,1$ as
integers where needed, $\onev\in\cube\iota$ is the vertex with all coordinates $1$, $\supp
v=\{i:v_i=1\}$, and for $T\subseteq\iota$ the vertex $\indv T$ has $(\indv T)_i=1$ exactly for $i\in
T$. We write $\cube n$ for $\cube{\nset n}$.

\label{def:discrete}Let $\iota$ be a finite set and $\kappa$ a set. A map
$\varphi\colon\cube\iota\to\cube\kappa$ is a \emph{discrete cube morphism} if there are integers
$A_{ij}$ and $t_i$ ($i\in\kappa$, $j\in\iota$) with $\varphi(v)_i=t_i+\sum_{j\in\iota}A_{ij}v_j$ for every
$v\in\cube\iota$ and every $i\in\kappa$.
% Lean: IsDiscreteCubeMorphism (B0058/Statements/Main.lean)
For maps on discrete cubes and on $\Z^n$ degrees are strict: such a map has degree $<r$; for a
filtration, degree at most $k$ means $G_{k+1}=0$.

\label{def:mobius}Let $\iota$ be a finite set and $A$ an abelian group. The \emph{Möbius coefficients} of
$f\colon\cube\iota\to A$ are $\mu f(S)=\sum_{T\subseteq S}(-1)^{\card S-\card T}f(\indv T)$
($S\subseteq\iota$). For $a\colon\mathcal P(\iota)\to A$ the \emph{monomial sum} is
$\ms_a(v)=\sum_{S\subseteq\supp v}a(S)$. For $r\in\N$, $f$ \emph{has degree $<r$} if $f=\ms_a$ for some
$a\colon\mathcal P(\iota)\to A$ with $a(S)=0$ whenever $\card S\ge r$.
% Lean: indicatorVertex, mobius, monomialSum, IsDegreeLT (B0058/Cube/Degree.lean), support (B0058/Cube/Basic.lean)

\label{def:cubestructure}A \emph{cube structure} $\mathcal S$ on a set $X$ is a family
$(\cubes{\mathcal S}n)_{n\in\N}$ of sets of maps $\cube n\to X$, the \emph{$n$-cubes} of $\mathcal S$.
For cube structures $\mathcal S$ on $X$ and $\mathcal S'$ on $Y$, a map $f\colon X\to Y$ is a
\emph{morphism} $\mathcal S\to\mathcal S'$ if $f\circ c\in\cubes{\mathcal S'}n$ for every $n\in\N$ and
every $c\in\cubes{\mathcal S}n$. For $k\in\N$ and an abelian group $A$, $\Dg kA$ is the cube structure on
$A$ whose $n$-cubes are the maps $c=\ms_a$ with $a\colon\mathcal P(\nset n)\to A$ and $a(S)=0$ whenever
$k<\card S$.
% Lean: CubeStructure, CubeStructure.IsMorphism, CubeStructure.degree (B0058/Statements/Main.lean)
For $k=0$, each of the following holds if and only if $A$ has at most one element: every map $\cube1\to A$
is a $1$-cube of $\Dg0A$; there is a nilspace on $A$ whose cube structure is $\Dg0A$.
% Lean: cor_degree_zero_ergodic_iff (P0018Homogeneous/Corollaries.lean)

\label{def:nilspace}A \emph{nilspace} $N$ on a set $X$ is a cube structure on $X$ with the following
properties: (i) (composition) for $m,n\in\N$, every discrete cube morphism $\varphi\colon\cube m\to\cube
n$ and every $c\in\cubes Nn$, $c\circ\varphi\in\cubes Nm$; (ii) (ergodicity) every map $\cube1\to X$ lies
in $\cubes N1$; (iii) (corner completion) for $n\in\N$ and $c\colon\cube{n+1}\to X$, if for every
$i\in\nset{n+1}$ the map $w\mapsto c(\ins_i(w))$ lies in $\cubes Nn$, where $\ins_i(w)\in\cube{n+1}$ is
obtained from $w\in\cube n$ by inserting the coordinate $0$ at position $i$, then there is
$c'\in\cubes N{n+1}$ with $c'(v)=c(v)$ for every $v\ne\onev$. For $k\in\N$, $N$ is \emph{$k$-step} if any
$c,c'\in\cubes N{k+1}$ with $c(v)=c'(v)$ for every $v\ne\onev$ are equal. For a finite set $\iota$,
$\cubes N\iota$ is the set of maps $c\colon\cube\iota\to X$ for which there are $n\in\N$ and a bijection
$e\colon\nset n\to\iota$ with $(v\mapsto c(v\circ e^{-1}))\in\cubes Nn$.
% Lean: Nilspace, Nilspace.IsStep (B0058/Statements/Main.lean), Nilspace.cubeOn (B0058/Nilspace/Basic.lean)

\label{def:polymap}Let $G$ be an abelian group and $\iota$ a finite set. For $x\in G$ and $h\in G^\iota$,
the \emph{parallelepiped} $\ppd(x,h)\colon\cube\iota\to G$ is $v\mapsto x+\sum_{i\in\iota}v_ih_i$. Let $N$
be a nilspace on $X$. A map $g\colon G\to X$ is a \emph{polynomial map} into $N$ if
$g\circ\ppd(x,h)\in\cubes Nm$ for every $m\in\N$, $x\in G$ and $h\in G^m$.
% Lean: parallelepiped, Nilspace.IsPolynomialMap (B0058/Lattice/Morphism.lean)

\label{def:homogeneous}Let $N$ be a nilspace on $X$ and $p,n\in\N$. Then $N$ is \emph{$p$-homogeneous} if
for every $m\in\N$ and every morphism $f\colon\Dg1{\Z^m}\to N$, the map $(\Zm p)^m\to X$,
$x\mapsto f(\val x_0,\dots,\val x_{m-1})$, is a morphism $\Dg1{(\Zm p)^m}\to N$; it is \emph{weakly
$p$-homogeneous in dimension $n$} if for every $c\in\cubes Nn$ there is a morphism
$f\colon\Dg1{(\Zm p)^n}\to N$ with $f(v)=c(v)$ for every $v\in\cube n$, where on the left $v$ stands for
the element of $(\Zm p)^n$ with coordinates $v_i\in\{0,1\}$; and it is \emph{weakly $p$-homogeneous} if
it is weakly $p$-homogeneous in dimension $n$ for every $n\in\N$.
% Lean: Nilspace.IsHomogeneous, Nilspace.IsWeaklyHomogeneousInDimension, Nilspace.IsWeaklyHomogeneous (B0058/Statements/Main.lean)

\begin{lemma}\label{lem:zero-step}
\begin{enumerate}[label=(\alph*)]
\item Let $N$ be a $0$-step nilspace on a set $X$. Then $x=y$ for all $x,y\in X$, and $N$ is
  $p$-homogeneous for every prime $p$.
\item There is a nilspace on the empty set, and every nilspace $N$ on the empty set is $k$-step,
  $p$-homogeneous and weakly $p$-homogeneous for all $p,k\in\N$.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.eq_of_isStep_zero (B0058/Structure/Extension.lean), cor_step_zero, cor_empty (P0018Homogeneous/Corollaries.lean)

\label{def:lattice}Let $n\in\N$ and let $A$ be an abelian group. For $i\in\nset n$, $e_i\in\Z^n$ is the
$i$-th unit vector. For $r\in\N$, $h\in(\Z^n)^r$, $F\colon\Z^n\to A$ and $x\in\Z^n$, the \emph{iterated
difference} is $\idiff hF(x)=\mu\bigl(F\circ\ppd(x,h)\bigr)(\nset r)$, so that
$\idiff hF(x)=\sum_{S\subseteq\nset r}(-1)^{r-\card S}F(x+h_S)$ is the cube difference of
\cref{def:cubediff} on $\Z^n$. The map $F$ \emph{has degree $<r$} if $F\circ\ppd(x,h)$ has degree $<r$
for every $m\in\N$, $x\in\Z^n$ and $h\in(\Z^n)^m$; for $U\subseteq\Z^n$, $F$ \emph{has degree $<r$ on
$U$} if this holds for those $m$, $x$, $h$ with $\ppd(x,h)(v)\in U$ for every $v\in\cube m$.
% Lean: unitVector (B0058/Lattice/Antidifference.lean), iteratedDiff, mobius_univ_eq_sum, vertexSign (B0058/Lattice/Difference.lean), IsPolynomialLT, IsPolynomialLTOn (B0058/Lattice/Polynomial.lean)

\label{def:periodic}Let $n,p\in\N$ and let $\alpha$ be a set. A map $F\colon\Z^n\to\alpha$ is
\emph{$p$-periodic} if $F(x+pe_i)=F(x)$ for every $x\in\Z^n$ and $i\in\nset n$. Its \emph{periodisation}
is $\per_pF(x)=F(\val x_0,\dots,\val x_{n-1})$, where $\val x_i$ is taken of the image of $x_i$ in
$\Zm p$. For a list $l$ of elements of $\nset n$,
$\slab(l)=\{x\in\Z^n: x_a\in\{0,1\}\text{ for every }a\in l\}$ and
$\bx_p(l)=\{x\in\Z^n:0\le x_a<p\text{ for every }a\in l\}$.
% Lean: IsPeriodic, periodize (B0058/Lattice/Periodic.lean), slab, box (B0058/Lattice/Interpolation.lean)

\begin{lemma}\label{lem:periodicity}
Let $p\in\N$, $\alpha$ a set and $F\colon\Z^n\to\alpha$.
\begin{enumerate}[label=(\alph*)]
\item $\per_pF$ is $p$-periodic.
\item If $F$ is $p$-periodic, then $F(x+(pz)e_i)=F(x)$ and $F(x+pw)=F(x)$ for all $x,w\in\Z^n$, $i\in\nset
  n$ and $z\in\Z$; and if $p\ne0$, then $\per_pF=F$.
\item If $F$ is $p$-periodic, then so are $y\mapsto F(\Lambda y+c)$ on $\Z^m$ for every additive
  $\Lambda\colon\Z^m\to\Z^n$ and $c\in\Z^n$, $x\mapsto F(x[i{:=}t])$, with the $i$-th coordinate replaced
  by $t$, for $i\in\nset n$ and $t\in\Z$, $x\mapsto F(x+c)$ for $c\in\Z^n$, and $y\mapsto
  F(\mathrm{init}(y))$ on $\Z^{n+1}$, where $\mathrm{init}(y)\in\Z^n$ consists of the first $n$
  coordinates of $y$. If $\alpha=A$ is an abelian group and $F$ is $p$-periodic, then $\fdiff u^jF$ is
  $p$-periodic for every $u\in\Z^n$ and $j\in\N$.
\item Let $A$ be an abelian group with $pz=0$ for every $z\in A$, $y\in\Z^n$, $j,k\in\nset n$ and $z\in
  A$. Then $(y+pe_j)_kz=y_kz$. If moreover $p$ is prime, $c\in\Z$ and $m<p$, then
  $\binom{(y+pe_j)_k-c}mz=\binom{y_k-c}mz$.
\end{enumerate}
\end{lemma}
% Lean: IsPeriodic, periodize, periodize_isPeriodic, IsPeriodic.add_zsmul, IsPeriodic.add_smul, IsPeriodic.periodize_eq (B0058/Lattice/Periodic.lean), IsPeriodic.comp_affine, IsPeriodic.comp_update (B0058/Lattice/Region.lean), IsPeriodic.comp_add_const, IsPeriodic.comp_init, IsPeriodic.fwdDiff_iterate, add_prime_smul_unitVector_apply_smul, choose_add_prime_smul_unitVector_apply_smul (B0058/Lattice/Planes.lean)

\label{def:filtration}Let $A$ be an abelian group and $G=(G_i)_{i\in\N}$ a family of subgroups of $A$. It
is a \emph{filtration} if $G_0=G_1=A$ and $G_{i+1}\subseteq G_i$ for every $i$. For $p\in\N$, $G$ is
\emph{$p$-homogeneous} if $pa\in G_{(i+p)\tm1}$ for every $i\in\N$ and every $a\in G_i$.
% Lean: IsFiltration, IsHomogeneousFiltration (B0063/Statements/Main.lean)

\label{def:hostkra}Let $A$ be an abelian group, $G=(G_i)_{i\in\N}$ a family of subgroups of $A$, and
$\iota$ a finite set. A map $c\colon\cube\iota\to A$ is a \emph{Host--Kra cube} of $G$ if $c=\ms_a$ for
some $a\colon\mathcal P(\iota)\to A$ with $a(S)\in G_{\card S}$ for every $S\subseteq\iota$. The cube
structure $\Df G$ on $A$ has as $n$-cubes the Host--Kra cubes of $G$ on $\nset n$. If $G$ is a
filtration, $\Df G$ is a nilspace (\cref{prop:group-nilspace}), the \emph{group nilspace} of $G$. For
cube structures $\mathcal S$ on $X$ and $\mathcal S'$ on $Y$, a bijection $e\colon X\to Y$ is a
\emph{cube isomorphism} $\mathcal S\to\mathcal S'$ if $e$ is a morphism $\mathcal S\to\mathcal S'$ and
$e^{-1}$ is a morphism $\mathcal S'\to\mathcal S$.
% Lean: IsHostKraCube, Nilspace.ofFiltration (B0063/Filtered/Basic.lean), CubeStructure.filtered, CubeStructure.IsIsomorphism (B0063/Statements/Main.lean)

\label{def:degfilt}Let $A$ be an abelian group and $t\in\N$. The family $\degF At$ has $\degF At_i=A$ for
$i\le t$ and $\degF At_i=0$ for $i>t$. For $t\ge1$ it is a filtration (\cref{lem:degree-nilspace}), and
its group nilspace is the \emph{degree-$t$ nilspace} $\Df{\degF At}$ of $A$.
% Lean: degreeFiltration, degreeNilspace (B0063/Extension/Basic.lean)

\subsection{Discrete cubes}\label{sec:nilspaces-cubes}

\label{def:faces}Let $\iota$ be a set and $T$ a finite subset of $\iota$. For $v\in\cube\iota$ the
\emph{face projection} $\fproj_T(v)\in\cube\iota$ has coordinate $v_i$ for $i\in T$ and $0$ for $i\notin
T$. For $b\in\cube\iota$ and $w\in\cube T$ the \emph{face map} $\fmap_{T,b}(w)\in\cube\iota$ has
coordinate $w_i$ for $i\in T$ and $b_i$ for $i\notin T$. For $w,v\in\cube\iota$ the \emph{reflection}
$\rfl_w(v)\in\cube\iota$ has coordinate $v_i$ if $w_i=1$ and $1-v_i$ if $w_i=0$. If $\iota$ is finite,
the \emph{sign} of $v\in\cube\iota$ is $\sgn(v)=\prod_{i\in\iota}\epsilon_i$ with $\epsilon_i=1$ if
$v_i=1$ and $\epsilon_i=-1$ if $v_i=0$.
% Lean: faceProj, faceMap (B0058/Cube/Basic.lean), reflect (B0058/Nilspace/Relation.lean), vertexSign (B0058/Lattice/Difference.lean)

We use the following notation throughout. For a map $u$ defined on a set containing a point $i$
and a value $b$, $u[i{:=}b]$ is the map equal to $b$ at $i$ and to $u$ elsewhere; this applies to
vertices, to points of $\Z^n$ and to maps $\cube\iota\to X$. For $n\in\N$, $i\in\nset{n+1}$,
$b\in\{0,1\}$ and $w\in\cube n$, $\ins_i^b(w)\in\cube{n+1}$ is obtained from $w$ by inserting the
coordinate $b$ at position $i$, and $\ins_i=\ins_i^0$. For an injective map
$j\colon\kappa\to\iota$, $v\in\cube\kappa$ and $w\in\cube\iota$, $\mathrm{ext}_j(v,w)\in\cube\iota$
has coordinate $v_a$ at $j(a)$ and $w_i$ at every $i\notin j(\kappa)$. For a disjoint union
$\alpha\sqcup\beta$ we write $v=(v_\alpha,v_\beta)$ for $v\in\cube{\alpha\sqcup\beta}$, with
$v_\alpha\in\cube\alpha$ and $v_\beta\in\cube\beta$ the restrictions, and $\onev_\alpha$, $0_\alpha$ for
the constant vertices of $\cube\alpha$. For a tuple $h=(h_0,\dots,h_{r-1})$ and an element $a$,
$(h,a)=(h_0,\dots,h_{r-1},a)$; in particular $(w,s)\in\cube{r+1}$ for $w\in\cube r$ and
$s\in\{0,1\}$, and $(y,t)\in\Z^{n+1}$ for $y\in\Z^n$ and $t\in\Z$.

\begin{lemma}\label{lem:discrete}
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be a finite set, $\kappa$ a set and $\varphi\colon\cube\iota\to\cube\kappa$. If
  for every $i\in\kappa$ there are $a\in\Z^\iota$ and $t\in\Z$ with
  $\varphi(v)_i=t+\sum_{j\in\iota}a_jv_j$ for every $v$, then $\varphi$ is a discrete cube
  morphism. If for every $i\in\kappa$ either $v\mapsto\varphi(v)_i$ is constant, or there are
  $j\in\iota$ and $g\colon\{0,1\}\to\{0,1\}$ with $\varphi(v)_i=g(v_j)$ for every $v$, then
  $\varphi$ is a discrete cube morphism.
\item Let $\iota,\kappa$ be finite sets and $\mu$ a set. If $\psi\colon\cube\iota\to\cube\kappa$ and
  $\varphi\colon\cube\kappa\to\cube\mu$ are discrete cube morphisms, so is $\varphi\circ\psi$.
\item Let $\iota$ be a finite set and $\kappa$ a set. For every map $\sigma\colon\kappa\to\iota$ the
  map $v\mapsto v\circ\sigma$ is a discrete cube morphism $\cube\iota\to\cube\kappa$, and every
  constant map $\cube\iota\to\cube\kappa$ is a discrete cube morphism.
\item Let $\kappa$ be a finite set, $\iota$ a set, $j\colon\kappa\to\iota$ injective and
  $w\in\cube\iota$. Then $v\mapsto\mathrm{ext}_j(v,w)$ is a discrete cube morphism
  $\cube\kappa\to\cube\iota$. For arbitrary sets $\kappa,\iota$, every injective
  $j\colon\kappa\to\iota$ and every $v\in\cube\kappa$, $\mathrm{ext}_j(v,\onev)=\onev$ if and only if
  $v=\onev$.
\item Let $\iota$ be a set, $T$ a finite subset of $\iota$ and $b\in\cube\iota$. The map
  $w\mapsto\fmap_{T,b}(w)$ is an injective discrete cube morphism $\cube T\to\cube\iota$,
  $\fmap_{T,b}(w)_j=w_j$ for $j\in T$, and $\fproj_T(v)=\fmap_{T,0}(v|_T)$ for $v\in\cube\iota$. If
  $\iota$ is finite, then $\fproj_T$ is a discrete cube morphism $\cube\iota\to\cube\iota$,
  $\fproj_\iota(v)=v$ for every $v$, and $\supp\fmap_{T,0}(\onev)=T$.
\item Let $\iota$ be a set and $w\in\cube\iota$. Then $\rfl_w(\rfl_w(v))=v$ for every $v$,
  $\rfl_w(\onev)=w$, and $\rfl_w(v)=\onev$ if and only if $v=w$. If $\iota$ is finite, $\rfl_w$ is
  a discrete cube morphism $\cube\iota\to\cube\iota$.
\item For $n\in\N$, $i\in\nset{n+1}$ and $b\in\{0,1\}$ the map $w\mapsto\ins_i^b(w)$ is a discrete
  cube morphism $\cube n\to\cube{n+1}$. For a finite set $\iota$, $i\in\iota$ and $b\in\{0,1\}$ the
  map $v\mapsto v[i{:=}b]$ is a discrete cube morphism $\cube\iota\to\cube\iota$.
\item Let $\alpha,\beta$ be finite sets and $(g_a)_{a\in\alpha}$ a family of maps
  $\{0,1\}\to\{0,1\}$. Then $v\mapsto((g_a(v_a))_{a\in\alpha},v_\beta)$ is a discrete cube morphism
  $\cube{\alpha\sqcup\beta}\to\cube{\alpha\sqcup\beta}$. Let $\alpha$ be a finite set, $\beta$ a set
  and $S$ a finite subset of $\beta$; then $u\mapsto(u_\alpha,\fmap_{S,0}(u_S))$ is a discrete cube
  morphism $\cube{\alpha\sqcup S}\to\cube{\alpha\sqcup\beta}$. Let $\alpha,\kappa$ be finite sets,
  $\mu$ a set and $\varphi\colon\cube\kappa\to\cube\mu$ a discrete cube morphism; then
  $v\mapsto(v_\alpha,\varphi(v_\kappa))$ is a discrete cube morphism
  $\cube{\alpha\sqcup\kappa}\to\cube{\alpha\sqcup\mu}$.
\item Let $\iota$ be a set. For $u,v\in\cube\iota$ with $\iota$ finite, $\supp u=\supp v$ implies
  $u=v$, $\supp v[j{:=}0]=\supp v\setminus\{j\}$ for $j\in\iota$, and $\fmap_{\supp v,0}(\onev)=v$.
  For a finite $T\subseteq\iota$ and $w\in\cube T$, $\fproj_T(\fmap_{T,0}(w))=\fmap_{T,0}(w)$. For
  finite $T'\subseteq T\subseteq\iota$, $b\in\cube\iota$, $w\in\cube T$, $w'\in\cube{T'}$ and
  $j\in T$,
  \[
  \fmap_{T,b}(w[j{:=}0])=\fmap_{T\setminus\{j\},\,b[j{:=}0]}\bigl(w|_{T\setminus\{j\}}\bigr),\qquad
  \fmap_{T,b}(\tilde w')=\fmap_{T',\,\fmap_{T,b}(\onev)}(w'),
  \]
  where $\tilde w'\in\cube T$ equals $w'$ on $T'$ and $1$ on $T\setminus T'$.
\end{enumerate}
\end{lemma}
% Lean: IsDiscreteCubeMorphism.of_coord, IsDiscreteCubeMorphism.of_forall, IsDiscreteCubeMorphism.comp, IsDiscreteCubeMorphism.reindex, IsDiscreteCubeMorphism.const, IsDiscreteCubeMorphism.extend, extend_one_eq_one_iff, mem_support, faceProj_univ, faceProj_eq_faceMap, faceMap_apply_val, faceMap_injective, support_faceMap_one, IsDiscreteCubeMorphism.faceProj, IsDiscreteCubeMorphism.faceMap, ite_eq_ite_of_iff, fin_two_cases (B0058/Cube/Basic.lean), reflect_reflect, reflect_one, reflect_eq_one_iff, IsDiscreteCubeMorphism.reflect (B0058/Nilspace/Relation.lean), IsDiscreteCubeMorphism.sumElim (B0058/Nilspace/Arrow.lean), eq_of_support_eq, support_update_zero, faceMap_support_one, faceProj_faceMap (B0058/Nilspace/Factor.lean), Nilspace.faceMap_update_zero, Nilspace.faceMap_upper (B0058/Nilspace/Criterion.lean), IsDiscreteCubeMorphism.insertNth, IsDiscreteCubeMorphism.update (B0063/Extension/Basic.lean), IsDiscreteCubeMorphism.sumElimFaceMap (B0063/Extension/Block.lean), IsDiscreteCubeMorphism.sumElim_comp (B0063/Translation/ArrowSpace.lean)

\needspace{8\baselineskip}
\begin{lemma}\label{lem:mobius-degree}
Let $\iota$ be a finite set and $A$ an abelian group.
\begin{enumerate}[label=(\alph*)]
\item Let $\iota'$ be a set and $T\subseteq U$ finite subsets of $\iota'$. Then
  \[
  \sum_{T\subseteq S\subseteq U}(-1)^{\card S-\card T}=\sum_{T\subseteq S\subseteq
  U}(-1)^{\card U-\card S}=\begin{cases}1&\text{if }T=U,\\0&\text{otherwise.}\end{cases}
  \]
\item For $v\in\cube\iota$ and $S,T\subseteq\iota$: $\indv{\supp v}=v$, $\supp\indv T=T$,
  $S\subseteq\supp v$ if and only if $v_i=1$ for every $i\in S$, and $\supp\fproj_T(v)=\supp v\cap T$.
  For $a,b\colon\mathcal P(\iota)\to A$, $\ms_{a+b}=\ms_a+\ms_b$, and for $S\subseteq\iota$ and $z\in A$
  the family equal to $z$ at $S$ and to $0$ elsewhere has monomial sum
  $v\mapsto z$ if $S\subseteq\supp v$ and $v\mapsto0$ otherwise.
\item For every $f\colon\cube\iota\to A$, $f=\ms_{\mu f}$, that is,
  $f(v)=\sum_{S\subseteq\supp v}\mu f(S)$ for every $v$; and if $f=\ms_a$ for some
  $a\colon\mathcal P(\iota)\to A$, then $\mu f=a$. Hence $f$ has degree $<r$ if and only if
  $\mu f(S)=0$ for every $S$ with $\card S\ge r$. For $n,k\in\N$ and $c\colon\cube n\to A$,
  $c\in\cubes{\Dg kA}n$ if and only if $c$ has degree $<k+1$. In particular, $f$ has degree $<0$ if
  and only if $f=0$.
\item Let $r,r'\in\N$ and $f,g\colon\cube\iota\to A$.
  \begin{enumerate}[label=(\roman*)]
  \item The zero map has degree $<r$. If $f$ and $g$ have degree $<r$, so do $f+g$, $-f$, $f-g$
    and $mf$ for $m\in\Z$, and every finite sum of maps of degree $<r$ has degree $<r$. If $f$ has
    degree $<r$ and $r\le r'$, then $f$ has degree $<r'$. If $\card\iota<r$, every map
    $\cube\iota\to A$ has degree $<r$. Constant maps have degree $<1$, and for $j\in\iota$ the map
    $v\mapsto v_j\in\Z$ has degree $<2$.
  \item If $S\subseteq\iota$ and $g$ has degree $<r$, the map equal to $g(v)$ if
    $S\subseteq\supp v$ and to $0$ otherwise has degree $<\card S+r$.
  \item If $u\colon\cube\iota\to\Z$ has degree $<r$ and $g\colon\cube\iota\to A$ has degree $<r'$,
    then $v\mapsto u(v)g(v)$ has degree $<(r+r')\tm1$.
  \item If $s$ is a finite set and $g_a\colon\cube\iota\to\Z$ has degree $<2$ for every $a\in s$,
    then $v\mapsto\prod_{a\in s}g_a(v)$ has degree $<\card s+1$.
  \item Let $\kappa$ be a finite set, $\iota''$ a set, $\varphi\colon\cube\kappa\to\cube{\iota''}$
    a discrete cube morphism and $i\in\iota''$. Then $v\mapsto\varphi(v)_i\in\Z$ has degree $<2$.
    If $\varphi\colon\cube\kappa\to\cube\iota$ is a discrete cube morphism and $f$ has degree
    $<r$, then $f\circ\varphi$ has degree $<r$.
  \end{enumerate}
\item If $f$ has degree $<r$ and $r\le\card\iota$, then $\mu f(\iota)=0$. For $T,S\subseteq\iota$,
  $\mu(f\circ\fproj_T)(S)=\mu f(S)$ if $S\subseteq T$ and $\mu(f\circ\fproj_T)(S)=0$ otherwise.
\item For $f\colon\cube\iota\to A$, $\mu f(\iota)=\sum_{v\in\cube\iota}\sgn(v)f(v)$. For a finite
  set $\kappa$, a bijection $e\colon\iota\to\kappa$, $v\in\cube\iota$ and $f\colon\cube\kappa\to A$:
  $\sgn(v\circ e^{-1})=\sgn(v)$ and $\mu\bigl(v\mapsto f(v\circ e^{-1})\bigr)(\iota)=\mu f(\kappa)$.
  For $r\in\N$, $w\in\cube r$, $s\in\{0,1\}$ and $f\colon\cube{r+1}\to A$: $\sgn((w,s))=\sgn(w)$ if
  $s=1$ and $\sgn((w,s))=-\sgn(w)$ if $s=0$, and
  \[
  \mu f(\nset{r+1})=\mu\bigl(w\mapsto f(w,1)\bigr)(\nset r)-\mu\bigl(w\mapsto f(w,0)\bigr)(\nset r).
  \]
  For $f,g\colon\cube\iota\to A$ and $S\subseteq\iota$, $\mu(f+g)(S)=\mu f(S)+\mu g(S)$ and
  $\mu(-f)(S)=-\mu f(S)$.
\end{enumerate}
\end{lemma}
% Lean: forall_mem_iff_subset_support, indicatorVertex_support, sum_filter_subset_neg_one_pow, sum_filter_subset_neg_one_pow', sum_powerset_sum_powerset, monomialSum_eq_sum_powerset, monomialSum_add, monomialSum_single, support_indicatorVertex, sum_mobius, mobius_eq_of_sum, isDegreeLT_iff, mem_degree_iff, IsDegreeLT.zero, IsDegreeLT.add, IsDegreeLT.neg, IsDegreeLT.sub, IsDegreeLT.zsmul, IsDegreeLT.sum, IsDegreeLT.mono, IsDegreeLT.of_card_lt, IsDegreeLT.const, IsDegreeLT.coord, IsDegreeLT.monomial_mul, IsDegreeLT.smul, IsDegreeLT.prod, isDegreeLT_two_of_isDiscreteCubeMorphism, IsDegreeLT.comp, mobius_univ_eq_zero, support_faceProj, mobius_comp_faceProj (B0058/Cube/Degree.lean), mobius_univ_eq_sum, vertexSign_comp_equiv, mobius_univ_comp_equiv, vertexSign_snoc, mobius_univ_snoc, mobius_add, mobius_neg (B0058/Lattice/Difference.lean), isDegreeLT_zero_iff (P0018Homogeneous/Corollaries.lean)

\begin{lemma}\label{lem:parallelepipeds}
Let $G$ and $H$ be abelian groups, $\iota$ and $\kappa$ finite sets, $x\in G$ and $h\in G^\iota$.
\begin{enumerate}[label=(\alph*)]
\item For a bijection $e\colon\iota\to\kappa$, $h'\in G^\kappa$ and $v\in\cube\iota$,
  $\ppd(x,h')(v\circ e^{-1})=\ppd(x,h'\circ e)(v)$.
\item For $T\subseteq\iota$, $b\in\cube\iota$ and $w\in\cube T$,
  $\ppd(x,h)(\fmap_{T,b}(w))=\ppd\bigl(x+\sum_{i\in\iota\setminus T}b_ih_i,\,h|_T\bigr)(w)$.
\item For $r\in\N$, $h\in G^r$, $h_0\in G$, $w\in\cube r$ and $s\in\{0,1\}$,
  $\ppd(x,(h,h_0))((w,s))=\ppd(x+sh_0,h)(w)$. For $n,m\in\N$, $x\in\Z^n$, $h\in(\Z^n)^m$,
  $a\in\Z^n$ and $v\in\cube{m+1}$ with $v=(v',s)$, $\ppd(x,(h,a))(v)=\ppd(x,h)(v')+sa$.
\item For an additive map $\Lambda\colon G\to H$ and $v\in\cube\iota$,
  $\Lambda(\ppd(x,h)(v))=\ppd(\Lambda x,(\Lambda h_i)_{i\in\iota})(v)$.
\item The map $\ppd(x,h)\colon\cube\iota\to G$ has degree $<2$. For a set $\lambda$, $x\in\Z^\lambda$,
  $h\in(\Z^\lambda)^\iota$ and $j\in\lambda$, the map $v\mapsto\ppd(x,h)(v)_j\in\Z$ has degree $<2$.
\item For $m\in\N$ and $c\colon\cube m\to G$, $c\in\cubes{\Dg1G}m$ if and only if $c=\ppd(x',h')$ for
  some $x'\in G$ and $h'\in G^m$.
\end{enumerate}
\end{lemma}
% Lean: parallelepiped_comp_equiv, parallelepiped_faceMap, isDegreeLT_two_parallelepiped, isDegreeLT_two_parallelepiped_apply, parallelepiped_map, mem_degree_one_iff (B0058/Lattice/Morphism.lean), parallelepiped_snoc (B0058/Lattice/Difference.lean), parallelepiped_snoc_eq (B0058/Lattice/Region.lean), isDegreeLT_two_parallelepiped_apply_fintype (B0063/Translation/Power.lean)

\subsection{Cubes of a nilspace}\label{sec:nilspaces-basic}

From now on $N$ is a nilspace on a set $X$, and $\cubes N\iota$ is as in \cref{def:nilspace}. For
every finite set $\iota$ we fix a bijection $e_\iota\colon\iota\to\nset{\card\iota}$.

\begin{lemma}\label{lem:nilspace-basic}
Let $\iota$ and $\kappa$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item Every map $\cube0\to X$ lies in $\cubes N0$. Every constant map $\cube\iota\to X$ lies in
  $\cubes N\iota$. If $\card\iota\le1$, every map $\cube\iota\to X$ lies in $\cubes N\iota$.
\item If $c\in\cubes N\kappa$ and $\varphi\colon\cube\iota\to\cube\kappa$ is a discrete cube
  morphism, then $c\circ\varphi\in\cubes N\iota$. For $n\in\N$ and $c\colon\cube n\to X$,
  $c\in\cubes N{\nset n}$ if and only if $c\in\cubes Nn$. For a bijection $e\colon\iota\to\kappa$ and
  $c\colon\cube\kappa\to X$, $(v\mapsto c(v\circ e^{-1}))\in\cubes N\iota$ if and only if
  $c\in\cubes N\kappa$. For $c\colon\cube\iota\to X$, $c\in\cubes N\iota$ if and only if
  $(v\mapsto c(v\circ e_\iota))\in\cubes N{\card\iota}$.
\item Call $l\colon\cube\iota\to X$ a \emph{corner} if for every $i\in\iota$ the map
  $v\mapsto l(v[i{:=}0])$ lies in $\cubes N\iota$. For every corner $l$ there is $c\in\cubes N\iota$
  with $c(v)=l(v)$ for every $v\ne\onev$.
\item Let $k\in\N$ and let $N$ be $k$-step. If $k+1\le\card\iota$ and $c,c'\in\cubes N\iota$ satisfy
  $c(v)=c'(v)$ for every $v\ne\onev$, then $c=c'$.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.cube_zero, Nilspace.cubeOn, Nilspace.comp_mem_cubeOn, Nilspace.mem_cubeOn_fin, Nilspace.mem_cubeOn_equiv, Nilspace.const_mem_cubeOn, Nilspace.mem_cubeOn_of_card_le_one, Nilspace.IsCorner, Nilspace.exists_completion, Nilspace.IsStep.eq_of_card_eq, Nilspace.IsStep.eq (B0058/Nilspace/Basic.lean), Nilspace.mem_cubeOn_iff_equivFin (B0063/Extension/Basic.lean)

\begin{lemma}\label{lem:simplicial}
Let $\iota$ be a finite set, $H$ a family of subsets of $\iota$ such that $T\subseteq S$ and $S\in H$
imply $T\in H$, and $f\colon\cube\iota\to X$ such that $f\circ\fproj_T\in\cubes N\iota$ for every
$T\in H$. Then there is $c\in\cubes N\iota$ with $c(v)=f(v)$ for every $v$ with $\supp v\in H$.
\end{lemma}
% Lean: Nilspace.exists_cube_of_downward_closed (B0058/Nilspace/Simplicial.lean)

\subsection{Arrows and the relations \texorpdfstring{$\sim_s$}{\textasciitilde s}}\label{sec:nilspaces-arrows}

\label{def:translation}Let $\alpha$ be a finite set, $\beta$ a set, $X$ a set and
$f_0,f_1\colon\cube\beta\to X$. The \emph{arrow} $\arr_\alpha(f_0,f_1)\colon\cube{\alpha\sqcup\beta}\to
X$ sends $v$ to $f_1(v|_\beta)$ if $v_a=1$ for every $a\in\alpha$, and to $f_0(v|_\beta)$ otherwise. Let
$N$ be a nilspace on $X$ and $i\in\N$. A map $\sigma\colon X\to X$ is a \emph{translation of height
$i$} if $\arr_{\nset i}(c,\sigma\circ c)\in\cubes N{\nset i\sqcup\nset n}$ for every $n\in\N$ and every
$c\in\cubes Nn$.
% Lean: Nilspace.arrow (B0058/Nilspace/Arrow.lean), Nilspace.IsTranslationOfHeight (B0063/Translation/Basic.lean)

\begin{lemma}\label{lem:arrows}
Let $\alpha,\beta$ be finite sets and $f_0,f_1,f_2\colon\cube\beta\to X$.
\begin{enumerate}[label=(\alph*)]
\item If $\arr_\alpha(f_0,f_1)$ and $\arr_\alpha(f_1,f_2)$ lie in $\cubes N{\alpha\sqcup\beta}$, so
  does $\arr_\alpha(f_0,f_2)$.
\item If $c,c'\in\cubes N{\alpha\sqcup\beta}$ satisfy $c(v)=c'(v)$ for every $v$ with
  $v_\alpha\ne\onev_\alpha$, then
  $\arr_\alpha\bigl(y\mapsto c(\onev_\alpha,y),\,y\mapsto c'(\onev_\alpha,y)\bigr)\in\cubes
  N{\alpha\sqcup\beta}$.
\item If $c\in\cubes N{\alpha\sqcup\beta}$, $f\colon\cube\beta\to X$ and
  $\arr_\alpha(y\mapsto c(\onev_\alpha,y),f)\in\cubes N{\alpha\sqcup\beta}$, then the map equal to
  $f(v_\beta)$ if $v_\alpha=\onev_\alpha$ and to $c(v)$ otherwise lies in $\cubes N{\alpha\sqcup\beta}$.
\item If $\alpha\ne\emptyset$ and $\arr_\alpha(f_0,f_1)\in\cubes N{\alpha\sqcup\beta}$, then
  $\arr_\alpha(f_1,f_0)\in\cubes N{\alpha\sqcup\beta}$.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.arrow, Nilspace.arrow_of_forall, Nilspace.arrow_of_not, Nilspace.sumElim_eq_of_forall, Nilspace.arrow_trans, Nilspace.arrow_mem_of_eqOn, Nilspace.update_mem_of_arrow, Nilspace.arrow_symm (B0058/Nilspace/Arrow.lean)

The hypothesis $\alpha\ne\emptyset$ in (d) cannot be omitted: there are a set $X$, a nilspace $N$ on $X$
and maps $f_0,f_1\colon\cube{\nset2}\to X$ such that $\arr_\emptyset(f_0,f_1)$ is a cube of $N$ on
$\emptyset\sqcup\nset2$ and $\arr_\emptyset(f_1,f_0)$ is not. For $N=\Df{\degF\Z1}$, $f_1=0$ and $f_0$ the
indicator of $\onev$, the first arrow is constant and the second is $f_0$, with $\mu f_0(\nset2)=1$
(\cref{lem:mobius-degree}(c), \cref{lem:degree-nilspace}(c)).
% Lean: arrow_empty_not_symm (P0018Structure/Corollaries.lean), Nilspace.arrow_of_forall (B0058/Nilspace/Arrow.lean)

\label{def:relation}Let $\alpha$ be a finite set and $x,y\in X$. The \emph{point arrow}
$\parr xy\colon\cube\alpha\to X$ takes the value $y$ at $\onev$ and $x$ at every other vertex. For $s\in\N$
we write $x\sim_sy$ if $\parr xy\in\cubes N{\nset{s+1}}$ for the point arrow on $\cube{\nset{s+1}}$.
% Lean: Nilspace.pointArrow, Nilspace.Rel (B0058/Nilspace/Relation.lean)

\subsection{Factors}\label{sec:nilspaces-factors}

\label{def:factor}Let $s\in\N$. By \cref{prop:factor}(i), $\sim_s$ is an equivalence relation on $X$. The
quotient set is $X/{\sim_s}$, and $\pi_s\colon X\to X/{\sim_s}$ is the quotient map. The cube structure
$\fac Ns$ on $X/{\sim_s}$ has as $n$-cubes the maps $\pi_s\circ c'$ with $c'\in\cubes Nn$.
% Lean: Nilspace.relSetoid, Nilspace.Factor, Nilspace.factorMap, Nilspace.factor (B0058/Nilspace/Factor.lean)

\begin{proposition}\label{prop:factor}
Let $s\in\N$, $x,y,z\in X$, and let $\iota,\alpha,\beta,\gamma$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item $\pi_s(x)=\pi_s(y)$ if and only if $x\sim_sy$.
\item If $s+1\le\card\iota$ and $c_1,c_2\in\cubes N\iota$ satisfy $c_1(v)\sim_sc_2(v)$ for every
  $v\ne\onev$, then $c_1(\onev)\sim_sc_2(\onev)$.
\item If $l\colon\cube\iota\to X$ is a corner, $c\in\cubes N\iota$, and $l(v)\sim_sc(v)$ for every
  $v\ne\onev$, then there is $x'\in X$ with $x'\sim_sc(\onev)$ and $l[\onev{:=}x']\in\cubes N\iota$.
\item Let $D$ be a finite set of vertices of $\cube\iota$ such that $v\in D$ and $\supp
  u\subseteq\supp v$ imply $u\in D$, and let $b\colon\cube\iota\to X$ be such that for every $v\in D$
  there is $c\in\cubes N\iota$ with $b(\fproj_{\supp v}(u))\sim_sc(u)$ for every $u$. Then there is
  $a\colon\cube\iota\to X$ with $a(v)\sim_sb(v)$ and $a\circ\fproj_{\supp v}\in\cubes N\iota$ for
  every $v\in D$.
\item $\fac Ns$ is a nilspace, and it is $s$-step.
\item For $c\colon\cube\iota\to X/{\sim_s}$, $c\in\cubes{\fac Ns}\iota$ if and only if
  $c=\pi_s\circ c'$ for some $c'\in\cubes N\iota$. In particular $\pi_s\circ c\in\cubes{\fac
  Ns}\iota$ for every $c\in\cubes N\iota$.
\item If $\card\iota\le s+1$, $c\colon\cube\iota\to X$ and $\pi_s\circ c\in\cubes{\fac Ns}\iota$, then
  $c\in\cubes N\iota$. Consequently, for every $c\colon\cube\iota\to X$, $c\in\cubes N\iota$ if and
  only if $\pi_{\card\iota\tm1}\circ c\in\cubes{\fac N{\card\iota\tm1}}\iota$.
\item For a surjective map $\sigma\colon\gamma\to\alpha$ and $v\in\cube\alpha$, the point arrow on
  $\cube\gamma$ takes at $v\circ\sigma$ the value of the point arrow on $\cube\alpha$ at $v$. If
  $\card\alpha=s+1$, then $x\sim_sy$ if and only if $\parr xy\in\cubes N\alpha$. Moreover
  $\arr_\alpha(\text{const}\,x,\text{const}\,y)\in\cubes N{\alpha\sqcup\beta}$ if and only if
  $\parr xy\in\cubes N\alpha$; in particular $x\sim_sy$ if and only if
  $\arr_{\nset{s+1}}(\text{const}\,x,\text{const}\,y)\in\cubes N{\nset{s+1}\sqcup\emptyset}$.
\item $x\sim_sx$; $x\sim_sy$ implies $y\sim_sx$; $x\sim_sy$ and $y\sim_sz$ imply $x\sim_sz$;
  $x\sim_{s+1}y$ implies $x\sim_sy$; and $x\sim_sy$ implies $x\sim_ty$ for every $t\le s$.
\item If $\card\alpha=s+1$ and $c,c'\in\cubes N\alpha$ satisfy $c(v)=c'(v)$ for every $v\ne\onev$,
  then $c(\onev)\sim_sc'(\onev)$.
\item If $\card\alpha=s+1$, $c\in\cubes N\alpha$, $w\in\cube\alpha$ and $c(w)\sim_sy$, then
  $c[w{:=}y]\in\cubes N\alpha$.
\item If $\card\alpha\le s+1$, $c\in\cubes N\alpha$ and $c'\colon\cube\alpha\to X$ satisfies
  $c'(v)\sim_sc(v)$ for every $v$, then $c'\in\cubes N\alpha$.
\item Let $k\in\N$, let $N$ be $k$-step and $c\colon\cube\iota\to X$. If for every $T\subseteq\iota$
  with $\card T\le k+1$ and every $b\in\cube\iota$ the map $w\mapsto c(\fmap_{T,b}(w))$ lies in
  $\cubes NT$, then $c\in\cubes N\iota$.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.factorMap_eq_iff, Nilspace.factorMap_out, Nilspace.rel_one_of_rel_of_card, Nilspace.rel_one_of_rel, Nilspace.exists_update_mem, Nilspace.exists_lift_of_downward_closed, Nilspace.factor_corner_completion, Nilspace.factor, Nilspace.factor_isStep, Nilspace.mem_factor_cubeOn_iff, Nilspace.factorMap_comp_mem, Nilspace.mem_cubeOn_of_factor, Nilspace.mem_cubeOn_iff_factor (B0058/Nilspace/Factor.lean), Nilspace.pointArrow_comp, Nilspace.rel_iff_of_card, Nilspace.arrow_const_mem_iff, Nilspace.rel_iff_arrow, Nilspace.Rel.refl, Nilspace.Rel.symm, Nilspace.Rel.trans, Nilspace.Rel.of_succ, Nilspace.Rel.of_le, Nilspace.rel_of_eqOn, Nilspace.update_one_mem, Nilspace.update_mem, Nilspace.mem_of_rel (B0058/Nilspace/Relation.lean), Nilspace.faceMap_update_zero, Nilspace.faceMap_upper, Nilspace.mem_cubeOn_of_faces (B0058/Nilspace/Criterion.lean)

\begin{proof}
Part (h) holds because $v\circ\sigma=\onev$ only for $v=\onev$, by transport along a bijection
(\cref{lem:nilspace-basic}(b)), and because the arrow of constants and the point arrow are composites
of each other with discrete cube morphisms. In (i), $\parr xx$ is constant, symmetry and transitivity
are \cref{lem:arrows}(d),(a) for the arrows of constants on $\nset{s+1}\sqcup\emptyset$, and
$x\sim_{s+1}y$ restricts to $x\sim_sy$ on the face $w\mapsto(1,w)$. Parts (j) and (k) are
\cref{lem:arrows}(b),(c), for (k) after composing with $\rfl_w$. For (l), every map is a cube if
$\alpha=\emptyset$; otherwise $c(v)\sim_{\card\alpha-1}c'(v)$ by (i), and (k) changes $c$ into $c'$ one
vertex at a time.

For (b) with $\card\iota=s+1$ the map $c_1[\onev{:=}c_2(\onev)]$ is a cube by (l), and (j) compares it
with $c_1$; the general case restricts to a face through $\onev$ of dimension $s+1$. Part (c) is (l) if
$\card\iota\le s+1$ and otherwise (b) for a completion of $l$.

Part (d) is proved by induction on the number of elements of $D$; for $D=\emptyset$ take $a=b$.
Otherwise remove a vertex $\omega\in D$ of maximal support. Then $\supp\omega\not\subseteq\supp v$ for
$v\in D'=D\setminus\{\omega\}$, since maximality would give $\supp v=\supp\omega$, hence $v=\omega$
(\cref{lem:discrete}(i)); so $D'$ is again closed under passing to smaller supports, and the induction
hypothesis gives $a'$ with $a'(v)\sim_sb(v)$ and
$a'\circ\fproj_{\supp v}\in\cubes N\iota$ for $v\in D'$. On the face with free coordinates $T=\supp\omega$,
the map $l(w)=a'(\fmap_{T,0}(w))$, $w\in\cube T$, is a corner: its lower faces consist of vertices
with support strictly contained in $T$, which lie in $D'$, and they are restrictions of the cubes
$a'\circ\fproj_{\supp v}$ (\cref{lem:discrete}(e),(i), \cref{lem:nilspace-basic}(b)). Let $c$ be the cube
given for $\omega$ by the hypothesis; its restriction $w\mapsto c(\fmap_{T,0}(w))$ is a cube on $\cube T$
with $l(w)\sim_sb(\fmap_{T,0}(w))\sim_sc(\fmap_{T,0}(w))$ for $w\ne\onev$, by (i). By (c) there is
$x'\sim_sc(\fmap_{T,0}(\onev))=c(\omega)\sim_sb(\omega)$ with $l[\onev{:=}x']$ a cube, and
$a=a'[\omega{:=}x']$ works: $a\circ\fproj_T$ is this cube composed with $u\mapsto u|_T$, and for $v\in D'$
the new value does not alter the face $a\circ\fproj_{\supp v}=a'\circ\fproj_{\supp v}$, because $\omega$
is not in the image of $\fproj_{\supp v}$.

In (e), the composition and ergodicity axioms for $\fac Ns$ follow from those of $N$ and (a). For corner
completion, let $c$ be a corner of $\fac Ns$ on $\cube{n+1}$ and choose $b(v)\in X$ with
$\pi_s(b(v))=c(v)$ for every $v$. The set $D$ of vertices other than $\onev$ is closed under passing to
smaller supports, and for $v\in D$ with $v_i=0$ the lower face of $c$ at $i$ is $\pi_s\circ c'$ for a
cube $c'$ of $N$, so $u\mapsto c'$ evaluated at $\fproj_{\supp v}(u)$ with the coordinate $i$ removed is a
cube of $N$ whose values are $\sim_s$-related to $b(\fproj_{\supp v}(u))$ by (a). So (d) gives $a$ with
$a(v)\sim_sb(v)$ for $v\ne\onev$ whose lower faces are cubes; by \cref{lem:nilspace-basic}(c) it has a
completion $c''$, and $\pi_s\circ c''$ is a cube of $\fac Ns$ that agrees with $c$ off $\onev$. The
$s$-step property of $\fac Ns$ is (b). Parts (a) and (f) unfold \cref{def:factor,def:nilspace}, and
(g) follows from (f), (a) and (l).

Part (m) is proved by induction on $\card T$ for all faces $w\mapsto c(\fmap_{T,b}(w))$ at once. For
$\card T>k+1$ such a face is a corner whose lower faces are smaller faces (\cref{lem:discrete}(i)); its
completion agrees with it off $\onev$, and also at $\onev$ by \cref{lem:nilspace-basic}(d) applied on a
face of dimension $k+1$ through $\onev$, where both are cubes by hypothesis. For $T=\iota$ and $b=0$
the face is $c$.
\end{proof}

\section{Polynomial maps and homogeneity}\label{sec:polymaps}

Throughout, $N$ is a nilspace on a set $X$, and $G$, $H$ are abelian groups. The statements of
\cref{prop:polymaps} are the standard properties of polynomial maps. For $p\in\N$ and
$x\in\Z^n$ we write $\bar x\in(\Zm p)^n$ for the coordinatewise image.

\begin{proposition}\label{prop:polymaps}
\begin{enumerate}[label=(\alph*)]
\item A map $g\colon G\to X$ is a morphism $\Dg1G\to N$ if and only if it is a polynomial map into $N$.
\item Let $g\colon G\to X$ and let $\iota$ be a finite set. If $g\circ\ppd(x,h)\in\cubes N{\card\iota}$
  for every $x\in G$ and $h\in G^{\card\iota}$, then $g\circ\ppd(x,h)\in\cubes N\iota$ for every $x\in G$
  and $h\in G^\iota$. In particular this holds for every polynomial map $g$.
\item Let $F\colon H\to X$ be a polynomial map, $\Lambda\colon G\to H$ additive and $c\in H$. Then
  $y\mapsto F(\Lambda y)$, $y\mapsto F(y+c)$ on $H$, and $y\mapsto F(\Lambda y+c)$ are polynomial maps
  into $N$. For every $s\in\N$, $y\mapsto\pi_s(F(y))$ is a polynomial map into $\fac Ns$.
\item Let $k\in\N$, let $N$ be $k$-step, and let $g\colon G\to X$ satisfy $g\circ\ppd(x,h)\in\cubes Nm$
  for every $m\le k+1$, $x\in G$ and $h\in G^m$. Then $g$ is a polynomial map into $N$.
\item Let $p,n\in\N$, $\iota$ a finite set, $x\in\Z^n$, $h\in(\Z^n)^\iota$ and $v\in\cube\iota$. Then
  $\overline{\ppd(x,h)(v)}=\ppd(\bar x,(\bar h_j)_{j\in\iota})(v)$. If $p\ne0$, a map
  $F\colon(\Zm p)^n\to X$ is a polynomial map into $N$ if and only if $x\mapsto F(\bar x)$ is a
  polynomial map $\Z^n\to X$ into $N$.
\item Let $p\in\N$ with $p\ne0$. Then $N$ is $p$-homogeneous if and only if for every $n\in\N$ and every
  polynomial map $f\colon\Z^n\to X$ into $N$, the map $x\mapsto f(\val\bar x_0,\dots,\val\bar x_{n-1})$ is a
  polynomial map into $N$.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.IsPolynomialMap, Nilspace.isMorphism_degree_one_iff, Nilspace.mem_cubeOn_parallelepiped, Nilspace.IsPolynomialMap.mem_cubeOn, Nilspace.isPolynomialMap_of_le, Nilspace.reduction_parallelepiped, Nilspace.isPolynomialMap_zmod_iff, Nilspace.isHomogeneous_iff (B0058/Lattice/Morphism.lean), Nilspace.IsPolynomialMap.comp_addMonoidHom, Nilspace.IsPolynomialMap.comp_add, Nilspace.IsPolynomialMap.factorMap (B0058/Homogeneity/Weak.lean), Nilspace.IsPolynomialMap.comp_affine (B0058/Homogeneity/Tower.lean)

\begin{lemma}\label{lem:weak-factor}
Let $p,n,k,m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $N$ is weakly $p$-homogeneous in dimension $n$, then $\fac Ns$ is weakly $p$-homogeneous in
  dimension $n$ for every $s\in\N$.
\item If $N$ is weakly $p$-homogeneous in dimension $k$ and $m\le k$, then $N$ is weakly
  $p$-homogeneous in dimension $m$.
\item If $p\ne0$ and $\fac Ns$ is $p$-homogeneous for every $s\in\N$, then $N$ is $p$-homogeneous.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.IsWeaklyHomogeneousInDimension.factor, Nilspace.extendZero, Nilspace.IsWeaklyHomogeneousInDimension.mono, Nilspace.isHomogeneous_of_isHomogeneous_factor (B0058/Homogeneity/Weak.lean)

\begin{proof}
(a) An $n$-cube of $\fac Ns$ is $\pi_s\circ c$ with $c\in\cubes Nn$ (\cref{def:factor}). By hypothesis
there is a morphism $f\colon\Dg1{(\Zm p)^n}\to N$ that agrees with $c$ on $\cube n$. Since $\pi_s$ maps
cubes of $N$ to cubes of $\fac Ns$ (\cref{def:factor}), $\pi_s\circ f$ is a morphism into $\fac Ns$ that
agrees with $\pi_s\circ c$ on $\cube n$.

(b) For $c\in\cubes Nm$, $c'(w)=c(w_0,\dots,w_{m-1})$ lies in $\cubes Nk$
(\cref{lem:discrete}(c), \cref{lem:nilspace-basic}(b)), so by hypothesis a morphism
$f\colon\Dg1{(\Zm p)^k}\to N$ agrees with $c'$ on $\cube k$. Padding with zeros is an additive map
$\Theta\colon(\Zm p)^m\to(\Zm p)^k$, so $f\circ\Theta$ is a morphism (\cref{prop:polymaps}(a),(c)), and it
agrees with $c$ on $\cube m$ because $\Theta$ sends $v\in\cube m$ to the vertex of $\cube k$ that extends
$v$ by $0$.

(c) By \cref{prop:polymaps}(f) we must show, for all $n,m\in\N$, that $f'\circ\ppd(x,h)\in\cubes Nm$ for
every polynomial map $f\colon\Z^n\to X$ into $N$, where $f'(x)=f(\val\bar x_0,\dots,\val\bar x_{n-1})$, and
every $x\in\Z^n$ and $h\in(\Z^n)^m$. For
$m=0$ this is \cref{lem:nilspace-basic}(a). For $m=m'+1$, by \cref{prop:factor}(g) it suffices that
$\pi_{m'}\circ f'\circ\ppd(x,h)$ is a cube of $\fac N{m'}$ (cubes indexed by $\nset m$ and by $m$
coincide, \cref{lem:nilspace-basic}(b) for $N$ and for the nilspace $\fac N{m'}$ of
\cref{prop:factor}(e)). Now $\pi_{m'}\circ f$ is polynomial into $\fac N{m'}$
(\cref{prop:polymaps}(c)), and $\fac N{m'}$ is $p$-homogeneous, so by \cref{prop:polymaps}(f) the map
$x\mapsto\pi_{m'}(f'(x))$ is polynomial into $\fac N{m'}$, which gives the claim.
\end{proof}

\section{Polynomials on \texorpdfstring{$\Z^n$}{Z\textasciicircum n}}\label{sec:lattice}

This section studies maps $F\colon\Z^n\to A$ into an abelian group $A$ and their degree in the sense
of \cref{def:lattice}; in \cref{sec:structure,sec:homogeneity} they arise as differences of two lifts
of a polynomial map into a factor nilspace, with values in the structure group. Besides the calculus
of differences, with Newton's formula for integral arguments and the identity $\fdiff{pu}=\fdiff u^p$
on groups annihilated by a prime $p$ (\cref{lem:newton-torsion}), the section proves a division of
period differences by $p$ (\cref{prop:divide-period}) and two extension results for periodic maps
(\cref{prop:slab-gluing,prop:box-extension}). Throughout, $n\in\N$, $A$ is an
abelian group, $e_0,\dots,e_{n-1}$ are the unit vectors of $\Z^n$, and $\fdiff aF(x)=F(x+a)-F(x)$ for
$a\in\Z^n$. For a point $y\in\Z^{n+1}$ we write $\mathrm{init}(y)\in\Z^n$ for its first $n$
coordinates, so that $y=(\mathrm{init}(y),y_n)$. For an additive map $\Lambda\colon\Z^{n'}\to\Z^n$ and $h\in(\Z^{n'})^r$ we
write $\Lambda h=(\Lambda h_0,\dots,\Lambda h_{r-1})$. For $i\in\nset n$ the map $x\mapsto x[i{:=}0]$ is
additive, and $x[i{:=}t]=x[i{:=}0]+te_i$.

\subsection{Iterated differences and degree}\label{sec:lattice-degree}

\begin{lemma}\label{lem:iterated-diff}
Let $F,G\colon\Z^n\to A$, $r\in\N$, $h\in(\Z^n)^r$ and $x\in\Z^n$.
\begin{enumerate}[label=(\alph*)]
\item For the empty tuple, $\idiff{()}F(x)=F(x)$. For $b\in\Z^n$,
  $\idiff{(h,b)}F(x)=\idiff hF(x+b)-\idiff hF(x)$. For every permutation $\sigma$ of $\nset r$,
  $\idiff{h\circ\sigma}F(x)=\idiff hF(x)$. For $a\in\Z^n$, $\idiff h(\fdiff aF)(x)=\idiff{(h,a)}F(x)$.
\item $\idiff h(F+G)(x)=\idiff hF(x)+\idiff hG(x)$ and $\idiff h0(x)=0$. For $n'\in\N$, an additive map
  $\Lambda\colon\Z^{n'}\to\Z^n$, $c\in\Z^n$, $h'\in(\Z^{n'})^r$ and $y\in\Z^{n'}$,
  \[
  \idiff{h'}\bigl(z\mapsto F(\Lambda z+c)\bigr)(y)=\idiff{\Lambda h'}F(\Lambda y+c);
  \]
  in particular $\idiff h(z\mapsto F(z+c))(y)=\idiff hF(y+c)$ for $y\in\Z^n$.
\item For $a,b\in\Z^n$, $\fdiff a(F+G)=\fdiff aF+\fdiff aG$, $\fdiff a(F-G)=\fdiff aF-\fdiff aG$
  and $\fdiff a\fdiff bF=\fdiff b\fdiff aF$.
\end{enumerate}
\end{lemma}
% Lean: iteratedDiff, iteratedDiff_zero, iteratedDiff_snoc, iteratedDiff_comp_perm (B0058/Lattice/Difference.lean), iteratedDiff_fwdDiff (B0058/Lattice/Polynomial.lean), iteratedDiff_add_fun, iteratedDiff_zero_fun, iteratedDiff_comp_affine, iteratedDiff_comp_add (B0058/Homogeneity/Obstruction.lean), fwdDiff_add_fun, fwdDiff_sub_fun, fwdDiff_comm (B0058/Lattice/Newton.lean)

\begin{proof}
All claims follow from $\idiff hF(x)=\mu(F\circ\ppd(x,h))(\nset r)=\sum_v\sgn(v)F(\ppd(x,h)(v))$
(\cref{lem:mobius-degree}(f)), which is additive in $F$ and invariant under relabelling the coordinates
(\cref{lem:parallelepipeds}(a)). The recursion in (a) splits this sum along the last coordinate, using
$\ppd(x,(h,b))((w,s))=\ppd(x+sb,h)(w)$ (\cref{lem:parallelepipeds}(c)), and additivity with the last
claim of (b) gives $\idiff h(\fdiff aF)(x)=\idiff hF(x+a)-\idiff hF(x)$, which is the recursion. The composition rule in (b) is
$\Lambda(\ppd(y,h')(v))+c=\ppd(\Lambda y+c,\Lambda h')(v)$ (\cref{lem:parallelepipeds}(d)), and (c) is
a direct computation.
\end{proof}

\begin{lemma}\label{lem:lattice-degree}
Let $r\in\N$, $U\subseteq\Z^n$ and $F,G\colon\Z^n\to A$.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $\iota$, $f\colon\cube\iota\to A$ and $S\subseteq\iota$,
  $\mu f(S)=\mu\bigl(w\mapsto f(\fmap_{S,0}(w))\bigr)(S)$, the right side being the Möbius
  coefficient of a map on $\cube S$ at the whole of $S$.
\item If $F$ has degree $<r$ and $r\le r'$, then $\idiff hF(x)=0$ for every $h\in(\Z^n)^{r'}$ and
  $x\in\Z^n$. If $\idiff hF(x)=0$ for every $h\in(\Z^n)^r$ and $x$, then $\idiff hF(x)=0$ for every
  $r'\ge r$, $h\in(\Z^n)^{r'}$ and $x$. The map $F$ has degree $<r$ on $\Z^n$ if and only if it has
  degree $<r$. It has degree $<r$ on $U$ if and only if $\idiff hF(x)=0$ for every $r'\ge r$,
  $h\in(\Z^n)^{r'}$ and $x$ with $\ppd(x,h)(v)\in U$ for every $v\in\cube{r'}$. It has degree $<r$ if
  and only if $\idiff hF(x)=0$ for every $h\in(\Z^n)^r$ and $x$. It has degree $<r+1$ if and only if
  $\fdiff aF$ has degree $<r$ for every $a\in\Z^n$. If $F$ has degree $<0$, then $F=0$.
\item \begin{enumerate}[label=(\roman*)]
  \item If $F$ has degree $<r$ and $r\le r'$, then $F$ has degree $<r'$. If $F$ and $G$ have degree
    $<r$, so do $F+G$, $-F$, $F-G$ and $mF$ for $m\in\Z$; finite sums of maps of degree $<r$ have
    degree $<r$; constant maps have degree $<1$; the zero map has degree $<r$.
  \item If $f\colon\Z^n\to\Z$ has degree $<r$ and $G$ has degree $<r'$, then $x\mapsto f(x)G(x)$ has
    degree $<r+r'\tm1$. If $a,b,c\in\N$, $f\colon\Z^n\to\Z$ has degree $<a+1$, $G$ has degree $<b$,
    and $b\ne0$ implies $a+b\le c$, then $x\mapsto f(x)G(x)$ has degree $<c$.
  \item For $i\in\nset n$ the map $x\mapsto x_i\in\Z$ has degree $<2$.
  \item If $F$ has degree $<r$, then so do $y\mapsto F(\Lambda y+c)$ on $\Z^{n'}$ for every additive
    $\Lambda\colon\Z^{n'}\to\Z^n$ and $c\in\Z^n$, $x\mapsto F(x+c)$, $y\mapsto F(\mathrm{init}(y))$ on
    $\Z^{n+1}$, and $x\mapsto F(x[i{:=}t])$ for $i\in\nset n$ and $t\in\Z$.
  \item If $F$ has degree $<r+1$, then $\fdiff aF$ has degree $<r$ for $a\in\Z^n$. If $F$ has degree
    $<r$, then $\fdiff aF$ has degree $<r\tm1$ and $\fdiff a^jF$ has degree $<r\tm j$ for every
    $j\in\N$.
  \end{enumerate}
\item \begin{enumerate}[label=(\roman*)]
  \item If $U'\subseteq U$ and $F$ has degree $<r$ on $U$, then $F$ has degree $<r$ on $U'$. If $F$
    and $G$ have degree $<r$ on $U$, so do $F+G$ and $F-G$, and finite sums of maps of degree $<r$ on
    $U$ have degree $<r$ on $U$.
  \item If $a,b\in\N$, $f\colon\Z^n\to\Z$ has degree $<a+1$, $G$ has degree $<b$ on $U$, and $b\ne0$
    implies $a+b\le r$, then $x\mapsto f(x)G(x)$ has degree $<r$ on $U$.
  \item Let $\Lambda\colon\Z^{n'}\to\Z^n$ be additive, $c\in\Z^n$ and $U'\subseteq\Z^{n'}$ with
    $\Lambda y+c\in U$ for every $y\in U'$. If $F$ has degree $<r$ on $U$, then $y\mapsto F(\Lambda
    y+c)$ has degree $<r$ on $U'$.
  \item Let $a\in\Z^n$ and $U'\subseteq\Z^n$ be such that for all $m\in\N$, $x\in\Z^n$ and
    $h\in(\Z^n)^m$ with $\ppd(x,h)(v)\in U'$ for every $v$, also $\ppd(x,(h,a))(v)\in U$ for every
    $v\in\cube{m+1}$. If $F$ has degree $<r$ on $U$, then $\fdiff aF$ has degree $<r\tm1$ on $U'$.
  \end{enumerate}
\item For $i\in\nset n$, $j\in\N$ and $c\in\Z$, the maps $x\mapsto\binom{x_i}j$ and
  $x\mapsto\binom{x_i-c}j$ from $\Z^n$ to $\Z$ have degree $<j+1$.
\item Let $p$ be a prime, $z\in A$ with $pz=0$, $t\in\Z$ and $j<p$. Then
  $\binom{t+p}jz=\binom tjz$. If $p\in\N$ and $pz=0$ for every $z\in A$, then $(t+p)z=tz$ for every
  $t\in\Z$ and $z\in A$.
\end{enumerate}
\end{lemma}
% Lean: mobius_eq_mobius_univ_faceMap, IsPolynomialLT, IsPolynomialLT.iteratedDiff_eq_zero, iteratedDiff_eq_zero_of_le, IsPolynomialLTOn, isPolynomialLTOn_univ, isPolynomialLTOn_iff, isPolynomialLT_iff, isPolynomialLT_succ_iff, IsPolynomialLT.mono, IsPolynomialLT.add, IsPolynomialLT.neg, IsPolynomialLT.sub, IsPolynomialLT.zsmul, IsPolynomialLT.sum, IsPolynomialLT.const, IsPolynomialLT.zero, IsPolynomialLT.smul, IsPolynomialLT.coord, IsPolynomialLT.comp_affine, IsPolynomialLT.fwdDiff, isPolynomialLT_choose, choose_add_prime_smul (B0058/Lattice/Polynomial.lean), IsPolynomialLT.eq_zero, IsPolynomialLT.fwdDiff_sub_one, IsPolynomialLT.fwdDiff_iterate, IsPolynomialLT.smul_of_le, coordinateProjection, coordinateProjection_apply, update_eq_add_smul_unitVector, update_add_unitVector, update_add_of_eq_zero, update_add_smul_unitVector_self, add_smul_unitVector_apply_self, IsPolynomialLT.comp_update (B0058/Lattice/Newton.lean), IsPolynomialLTOn.subset, IsPolynomialLTOn.add, IsPolynomialLTOn.sub, IsPolynomialLTOn.sum, IsPolynomialLTOn.smul_of_le, IsPolynomialLTOn.comp_affine, IsPolynomialLTOn.fwdDiff, unitVector_apply_self, unitVector_apply_of_ne, smul_add_prime_smul (B0058/Lattice/Region.lean), initHom, initHom_apply, IsPolynomialLT.comp_add_const, IsPolynomialLT.comp_init, isPolynomialLT_choose_sub (B0058/Lattice/Planes.lean)

\begin{proof}
(a) The subsets of $S$, viewed in $S$ or in $\iota$, correspond with the same cardinalities, and
$\fmap_{S,0}(\indv{T'})=\indv{T'}$.

(b) The first claim is \cref{lem:mobius-degree}(e) for $F\circ\ppd(x,h)$ on $\cube{r'}$, the second is
induction on $r'$ with the recursion of \cref{lem:iterated-diff}(a), and the third is the definition.
In the fourth, the forward implication is \cref{lem:mobius-degree}(e). Conversely, by
\cref{lem:mobius-degree}(c) it suffices that $\mu(F\circ\ppd(x,h))(S)=0$ for $\card S\ge r$; by (a),
\cref{lem:parallelepipeds}(b) and a relabelling $e\colon\nset{\card S}\to S$ this coefficient is
$\idiff{h\circ e}F(x)$, and the vertices of $\ppd(x,h\circ e)$ are vertices of $\ppd(x,h)$. The fifth
claim is the fourth with $U=\Z^n$ together with the second, the sixth follows from the fifth since
$\idiff h(\fdiff aF)=\idiff{(h,a)}F$, and the last is the fifth with $r=0$ and $h=()$.

(c), (d) The closure claims (c)(i), (ii) and (d)(i), (ii) are \cref{lem:mobius-degree}(d) for the
maps $F\circ\ppd(x,h)$, with parallelepipeds in $U$ for (d); in the second claim of (c)(ii) and in
(d)(ii), $b=0$ forces $G=0$ (on $U$) by (b), and otherwise $fG$ has degree $<a+b$.
(c)(iii) is \cref{lem:parallelepipeds}(e). (c)(iv) and (d)(iii) follow from
$\Lambda\ppd(x,h)(v)+c=\ppd(\Lambda x+c,\Lambda h)(v)$ (\cref{lem:parallelepipeds}(d)), the other maps
of (c)(iv) being of this form ($\Lambda$ the identity, $\mathrm{init}$, or $x\mapsto x[i{:=}0]$ with
$c=te_i$), and (c)(v), (d)(iv) follow from (b) and $\idiff h(\fdiff aF)=\idiff{(h,a)}F$, the
parallelepiped $\ppd(x,(h,a))$ lying in $U$ for (d)(iv) by its hypothesis, with induction on $j$ for the
iterate.

(e) Induction on $j$, from the constant $1$, with the sixth claim of (b): by Vandermonde's identity
$\fdiff a\binom{x_i}{j+1}=\sum_{q_1+q_2=j}\binom{a_i}{q_1+1}\binom{x_i}{q_2}$. For the second map
compose with $x\mapsto x-ce_i$ by (c)(iv).

(f) By Vandermonde's identity $\binom{t+p}j=\sum_{q_1+q_2=j}\binom t{q_1}\binom p{q_2}$, and $p$
divides $\binom p{q_2}$ for $0<q_2<p$. The second claim is $(t+p)z=tz+pz$.
\end{proof}

\begin{lemma}\label{lem:newton-torsion}
Let $F\colon\Z^n\to A$ and $u\in\Z^n$.
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime with $pz=0$ for every $z\in A$. Then $\fdiff{pu}F=\fdiff u^pF$. If $F$ has
  degree $<r$, then $\fdiff{pu}F$ has degree $<r\tm p$.
\item For $\phi\colon\Z\to A$ define $\mathrm S\phi\colon\Z\to A$ by $\mathrm
  S\phi(m)=\sum_{s=0}^{m-1}\phi(s)$ and $\mathrm S\phi(-m-1)=-\sum_{s=0}^{m}\phi(-s-1)$ for $m\in\N$.
  Then $\mathrm S\phi(0)=0$ and $\mathrm S\phi(t+1)-\mathrm S\phi(t)=\phi(t)$ for every $t\in\Z$, and
  every $\gamma\colon\Z\to A$ with $\gamma(t+1)-\gamma(t)=\phi(t)$ for all $t$ satisfies
  $\gamma(t)=\gamma(0)+\mathrm S\phi(t)$ for all $t$.
\item Let $M\in\N$ with $\fdiff u^MF=0$. Then
  $F(x+tu)=\sum_{j<M}\binom tj\fdiff u^jF(x)$ for every $t\in\Z$ and $x\in\Z^n$. In particular, if
  $i\in\nset n$ and $\fdiff{e_i}^MF=0$, then
  $F(x)=\sum_{j<M}\binom{x_i}j\fdiff{e_i}^jF(x[i{:=}0])$ for every $x$.
\item Let $p$ be a prime, $z\in A$ with $pz=0$, $t\in\Z$ and $j\in\N$. Then
  $\binom{t+p}{j+p}z=\binom t{j+p}z+\binom tjz$.
\end{enumerate}
\end{lemma}
% Lean: fwdDiff_prime_smul, IsPolynomialLT.fwdDiff_prime_smul, eq_sum_choose_of_fwdDiff_iterate_eq_zero, eq_sum_choose_coord, choose_add_prime_add_smul (B0058/Lattice/Newton.lean), indefiniteSum, indefiniteSum_zero, indefiniteSum_succ, eq_indefiniteSum (B0058/Lattice/Antidifference.lean)

\begin{proof}
(a) Newton's forward formula gives $F(x+pu)=\sum_{j=0}^p\binom pj\fdiff u^jF(x)$, and $p$ divides
$\binom pj$ for $0<j<p$; the degree bound is \cref{lem:lattice-degree}(c)(v).

(b) The difference identity is checked for $t\ge0$, $t=-1$ and $t\le-2$ by splitting off one term;
uniqueness is induction on $t$ upwards and downwards from $0$.

(c) Induction on $M$, for all $F$; for $M=0$ both sides vanish. For $M+1$, the induction hypothesis for
$\fdiff uF$ and Pascal's rule show that the maps $s\mapsto F(x+su)$ and
$s\mapsto\sum_{j<M+1}\binom sj\fdiff u^jF(x)$ have the same differences and the same value at $0$, so
they agree by (b). The particular case is $u=e_i$ at the point $x[i{:=}0]$
with $t=x_i$.

(d) By Vandermonde's identity $\binom{t+p}{j+p}=\sum_{a+b=j+p}\binom ta\binom pb$; the terms $b=0$ and
$b=p$ are $\binom t{j+p}$ and $\binom tj$, and the others vanish against $z$.
\end{proof}

\subsection{Antiderivatives and cocycles}\label{sec:lattice-anti}

\begin{proposition}\label{prop:divide-period}
Let $p$ be a prime, $A$ an abelian group with $pz=0$ for every $z\in A$, $r\in\N$, and let
$R_0,\dots,R_{n-1}\colon\Z^n\to A$ have degree $<r\tm p$ and satisfy
$\fdiff{pe_j}R_i=\fdiff{pe_i}R_j$ for all $i,j\in\nset n$. Then there is $P\colon\Z^n\to A$ of degree
$<r$ with $\fdiff{pe_i}P=R_i$ for every $i\in\nset n$.
\end{proposition}
% Lean: exists_fwdDiff_prime_smul_unitVector_eq, exists_fwdDiff_prime_smul_eq_aux, exists_fwdDiff_prime_smul_eq (B0058/Lattice/Newton.lean)

\begin{proof}
Step 1: one coordinate. Let $R\colon\Z^n\to A$ have degree $<r\tm p$ and $j\in\nset n$, and put
\[
P_j(x)=\sum_{m<r\tm p}\binom{x_j}{m+p}\,\fdiff{e_j}^mR(x[j{:=}0]).
\]
(i) $P_j$ has degree $<r$: the factor $\binom{x_j}{m+p}$ has degree $<m+p+1$
(\cref{lem:lattice-degree}(e)), the map $x\mapsto\fdiff{e_j}^mR(x[j{:=}0])$ has degree $<(r\tm p)\tm m$
(\cref{lem:lattice-degree}(c)(iv),(v)), and \cref{lem:lattice-degree}(c)(ii) applies with $a=m+p$ and
$b=(r\tm p)\tm m$, since $b\ne0$ forces $m<r-p$ and then $a+b=r$. (ii) $\fdiff{pe_j}P_j=R$: since
$\fdiff{e_j}^{r\tm p}R$ has degree $<0$ it vanishes, so
$R(x)=\sum_{m<r\tm p}\binom{x_j}m\fdiff{e_j}^mR(x[j{:=}0])$ by \cref{lem:newton-torsion}(c). As
$(x+pe_j)_j=x_j+p$ and $(x+pe_j)[j{:=}0]=x[j{:=}0]$, \cref{lem:newton-torsion}(d) gives
$P_j(x+pe_j)-P_j(x)=\sum_m\binom{x_j}m\fdiff{e_j}^mR(x[j{:=}0])=R(x)$. (iii) If $w\in\Z^n$ has $w_j=0$
and $R(x+w)=R(x)$ for all $x$, then $P_j(x+w)=P_j(x)$ for all $x$, because $(x+w)_j=x_j$,
$(x+w)[j{:=}0]=x[j{:=}0]+w$, and $\fdiff{e_j}^mR$ is invariant under translation by $w$.

Step 2: induction on a finite set $D\subseteq\nset n$, for all families $(R_i)$ as in the statement with
$R_i=0$ for $i\notin D$. For $D=\emptyset$ take $P=0$. For $D\cup\{j\}$ with $j\notin D$, let $P_j$ be
given by Step 1 for $R=R_j$. For $i\notin D\cup\{j\}$, $R_i=0$, so $\fdiff{pe_i}R_j=\fdiff{pe_j}R_i=0$:
$R_j$ is invariant under $pe_i$, and by (iii) with $w=pe_i$ so is $P_j$, that is, $\fdiff{pe_i}P_j=0$.
Put $R'_i=R_i-\fdiff{pe_i}P_j$. These have degree $<r\tm p$ (\cref{lem:newton-torsion}(a),
\cref{lem:lattice-degree}(c)), satisfy the compatibility condition because
$\fdiff{pe_k}\fdiff{pe_i}P_j=\fdiff{pe_i}\fdiff{pe_k}P_j$ (\cref{lem:iterated-diff}(c)), and vanish for
$i\notin D$: for $i=j$ by (ii), and for $i\notin D\cup\{j\}$ by what was just shown. The induction
hypothesis gives $P'$ of degree $<r$ with $\fdiff{pe_i}P'=R'_i$, and $P=P'+P_j$ satisfies
$\fdiff{pe_i}P=R_i$. The case $D=\nset n$ is the claim.
\end{proof}

\begin{proposition}\label{prop:poincare}
Let $r\in\N$ and for every $j\colon\nset r\to\nset n$ let $\delta_j\colon\Z^n\to A$. Assume
$\delta_{j\circ\sigma}=\delta_j$ for every $j$ and every permutation $\sigma$ of $\nset r$, and
$\fdiff{e_i}\delta_j=\fdiff{e_{j(l)}}\delta_{j[l:=i]}$ for every $j$, every $l\in\nset r$ and every
$i\in\nset n$. Then there is $\varphi\colon\Z^n\to A$ with
$\idiff{(e_{j(0)},\dots,e_{j(r-1)})}\varphi=\delta_j$ for every $j$.
\end{proposition}
% Lean: unitVector, indefiniteSum_fwdDiff, indefiniteSum_sub, antidifference, snoc_add_unitVector_last, snoc_add_unitVector_castSucc, antidifference_snoc, fwdDiff_antidifference, unitVector_snoc, iteratedDiff_unitVector_snoc, snocPerm, snoc_comp_perm, snoc_update, exists_iteratedDiff_eq (B0058/Lattice/Antidifference.lean)

\begin{proof}
This is the discrete Poincaré lemma. A family $(\psi_i)_{i\in\nset n}$ of maps $\Z^n\to A$ with
$\fdiff{e_{i'}}\psi_i=\fdiff{e_i}\psi_{i'}$ is integrated along coordinate paths, by induction on $n$:
$\mathrm{Int}\,\psi=0$ for $n=0$ and, for such a family $(\psi_i)_{i\in\nset{n+1}}$ on $\Z^{n+1}$,
$y\in\Z^n$ and $t\in\Z$,
$\mathrm{Int}\,\psi(y,t)=\mathrm{Int}\bigl((\psi_i(\cdot,0))_{i<n}\bigr)(y)+\mathrm S\bigl(s\mapsto\psi_n(y,s)\bigr)(t)$
with $\mathrm S$ of \cref{lem:newton-torsion}(b), the family $(\psi_i(\cdot,0))_{i<n}$ being again compatible. Then $\fdiff{e_i}\mathrm{Int}\,\psi=\psi_i$: for $i=n$
by the choice of $\mathrm S$, and for $i<n$ because by compatibility $\psi_n(y+e_i,\cdot)-\psi_n(y,\cdot)$ is the difference
of $\psi_i(y,\cdot)$, so by the uniqueness in \cref{lem:newton-torsion}(b) the second summand changes by
$\psi_i(y,t)-\psi_i(y,0)$, while the first changes by $\psi_i(y,0)$ by induction.

Now induct on $r$; for $r=0$ take $\varphi=\delta_j$. For $r+1$ write $(j,i)$ for the extension of
$j\colon\nset r\to\nset n$ by $i$. Compatibility in the last slot lets us put
$\delta'_j=\mathrm{Int}\,(i\mapsto\delta_{(j,i)})$, so $\fdiff{e_i}\delta'_j=\delta_{(j,i)}$. Since
$\mathrm{Int}$ depends only on the family, symmetry of $\delta$ under permutations fixing $r$ makes
$\delta'$ symmetric, and symmetry under the transposition of $l$ and $r$ gives
$\fdiff{e_{j(l)}}\delta'_{j[l:=i]}=\delta_{(j[l:=i],j(l))}=\delta_{(j,i)}=\fdiff{e_i}\delta'_j$. The
induction hypothesis gives $\varphi$ with $\idiff{(e_{j(0)},\dots,e_{j(r-1)})}\varphi=\delta'_j$, and by
\cref{lem:iterated-diff}(a) $\idiff{(e_{j(0)},\dots,e_{j(r-1)},e_i)}\varphi=\fdiff{e_i}\delta'_j=\delta_{(j,i)}$.
\end{proof}

\begin{proposition}\label{prop:cocycle-zero}
Let $r\in\N$ and $\varepsilon\colon\Z^n\times(\Z^n)^{r+1}\to A$ satisfy
\begin{enumerate}[label=(\roman*)]
\item $\varepsilon(x,h\circ\sigma)=\varepsilon(x,h)$ for every $x$, $h$ and permutation $\sigma$ of
  $\nset{r+1}$;
\item $\varepsilon(x,(h,a+b))=\varepsilon(x,(h,a))+\varepsilon(x+a,(h,b))$ for every $x$,
  $h\in(\Z^n)^r$ and $a,b\in\Z^n$;
\item $\varepsilon(x,(e_{j(0)},\dots,e_{j(r)}))=0$ for every $x$ and every $j\colon\nset{r+1}\to\nset n$.
\end{enumerate}
Then $\varepsilon(x,h)=0$ for every $x\in\Z^n$ and $h\in(\Z^n)^{r+1}$.
\end{proposition}
% Lean: eq_sum_unitVector, cocycle_last_eq_zero, cocycle_eq_zero (B0058/Lattice/Cocycle.lean)

\begin{proof}
Let $g\in(\Z^n)^r$ satisfy $\varepsilon(y,(g,e_i))=0$ for all $y$ and $i$. By (ii) the set of $w$ with
$\varepsilon(\cdot,(g,w))=0$ contains $0$ (take $a=b=0$), is closed under addition, contains $e_i$ by
assumption and $-e_i$ (take $a=-e_i$, $b=e_i$), so it is $\Z^n$. Now show by induction on $t\le r+1$ that $\varepsilon(x,h)=0$
whenever $h_l$ is a unit vector for every $l\ge t$: the case $t=0$ is (iii), and for $t+1$ exchange the
slots $t$ and $r$ by (i) and apply the first claim to the remaining entries $g$, for which the tuples
$(g,e_i)$ are covered by the induction hypothesis. The case $t=r+1$ is the claim.
\end{proof}

\subsection{Periodic maps}\label{sec:lattice-periodic}

\begin{definition}\label{def:interpolation}
For $a\in\nset n$ and $F\colon\Z^n\to A$ the \emph{linear interpolation} $\Lin_aF\colon\Z^n\to A$ is
\[
\Lin_aF(x)=F(x[a{:=}0])+x_a\bigl(F(x[a{:=}1])-F(x[a{:=}0])\bigr).
\]
For a list $l$ of elements of $\nset n$ the \emph{multilinear interpolation} is defined by
$\MLin_{()}F=F$ and $\MLin_{a::l}F=\Lin_a(\MLin_lF)$, where $()$ is the empty list, $(a)$ the list
with the single entry $a$, and $a::l$ the list with first entry $a$ followed by $l$.
\end{definition}
% Lean: linearInterpolation, multilinearInterpolation, multilinearInterpolation_cons (B0058/Lattice/Interpolation.lean)

\begin{proposition}\label{prop:slab-gluing}
Let $a,i\in\nset n$, let $l,l'$ be lists of elements of $\nset n$, $F,G\colon\Z^n\to A$, $r\in\N$ and
$p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\slab(())=\Z^n$; $x\in\slab(a::l)$ if and only if $x_a\in\{0,1\}$ and $x\in\slab(l)$; and if
  $x\in\slab(l)$ and $t\in\{0,1\}$, then $x[a{:=}t]\in\slab(l)$.
\item If $x_a\in\{0,1\}$, then $\Lin_aF(x)=F(x)$. If $x\in\slab(l)$, then $\MLin_lF(x)=F(x)$. If
  $V\subseteq\Z^n$ satisfies $y[b{:=}t]\in V$ for all $y\in V$, $b$ in $l$ and $t\in\{0,1\}$, and
  $F(y)=G(y)$ for all $y\in V\cap\slab(l)$, then $\MLin_lF(x)=\MLin_lG(x)$ for all $x\in V$.
\item If $pz=0$ for every $z\in A$ and $F$ is $p$-periodic, then $\Lin_aF$ and $\MLin_lF$ are
  $p$-periodic.
\item If $F$ has degree $<r+1$ on $\slab(a::l)$, then $\Lin_aF$ has degree $<r+1$ on $\slab(l)$. If $F$ has
  degree $<r+1$ on $\slab(l\mathbin{+\!\!+}l')$, where $l\mathbin{+\!\!+}l'$ is the concatenation, then
  $\MLin_lF$ has degree $<r+1$ on $\slab(l')$.
\item Let $pz=0$ for every $z\in A$, and let $P,Q\colon\Z^n\to A$ be $p$-periodic, $P$ of degree $<r+1$ on
  $\slab((i))$, $Q$ of degree $<r+1$ on $\slab(l)$, with $P(x)=Q(x)$ for every $x\in\slab(i::l)$. Then there
  is a $p$-periodic $E\colon\Z^n\to A$ of degree $<r+1$ with $E(x)=P(x)$ for every $x\in\slab((i))$ and
  $E(x)=Q(x)$ for every $x\in\slab(l)$.
\end{enumerate}
\end{proposition}
% Lean: slab, slab_nil, mem_slab_cons, update_mem_slab, linearInterpolation_eq, multilinearInterpolation_eq, multilinearInterpolation_congr, isPeriodic_linearInterpolation, isPeriodic_multilinearInterpolation, update_zero_of_eq_zero, cast_fin_two_cases, isPolynomialLTOn_linearInterpolation, isPolynomialLTOn_multilinearInterpolation, exists_eq_on_slab (B0058/Lattice/Interpolation.lean)

\begin{proof}
(a) Immediate from the definition of $\slab$.

(b) The first claim holds since $x[a{:=}x_a]=x$. The second follows by induction on $l$ using (a), the
third by induction on $l$, for all $V$: for $a::l$ apply the induction hypothesis to the set of $y\in V$
with $y_a\in\{0,1\}$, which is closed under the updates along $l$, at the two points $x[a{:=}0]$ and
$x[a{:=}1]$, and unfold $\Lin_a$.

(c) A shift by $pe_a$ leaves the points $x[a{:=}t]$ unchanged and $(x_a+p)w=x_aw$ for $w\in A$
(\cref{lem:lattice-degree}(f)); a shift by $pe_b$ with $b\ne a$ leaves $x_a$ unchanged and shifts
$x[a{:=}t]$ by $pe_b$, under which $F$ is invariant. Induction on $l$ gives the claim for $\MLin_l$.

(d) Since $x[a{:=}0]+e_a=x[a{:=}1]$,
\[
\Lin_aF(x)=F(x[a{:=}0])+x_a\,\fdiff{e_a}F(x[a{:=}0]).
\]
By (a), $x\mapsto x[a{:=}0]$ maps $\slab(l)$ into $U'=\{y\in\slab(l):y_a=0\}\subseteq\slab(a::l)$, and
the vertices of $\ppd(x,(h,e_a))$ for a parallelepiped $\ppd(x,h)$ in $U'$ are points $y[a{:=}s]$ with
$y\in U'$ and $s\in\{0,1\}$ (\cref{lem:parallelepipeds}(c)), hence lie in $\slab(a::l)$. So
$\fdiff{e_a}F$ has degree $<r$ on $U'$ (\cref{lem:lattice-degree}(d)(iv)), and by
\cref{lem:lattice-degree}(d)(iii) the maps $x\mapsto F(x[a{:=}0])$ and $x\mapsto\fdiff{e_a}F(x[a{:=}0])$
have degree $<r+1$ and $<r$ on $\slab(l)$; \cref{lem:lattice-degree}(d)(ii) with $1$ and $r$ in place of
its $a$ and $b$ handles the factor $x_a$, of degree $<2$ by \cref{lem:lattice-degree}(c)(iii), and the sum has degree $<r+1$ by \cref{lem:lattice-degree}(d)(i). For $\MLin_l$, induction on $l$ for all $l'$: for $a::l$, the
set $\slab(a::(l\mathbin{+\!\!+}l'))$ equals $\slab(l\mathbin{+\!\!+}(a::l'))$, so the induction
hypothesis gives $\MLin_lF$ of degree $<r+1$ on $\slab(a::l')$, and the first claim concludes.

(e) Put $E=\Lin_iP+\MLin_lQ-\Lin_i(\MLin_lP)$. By (d) with the empty list: $\Lin_iP$ has degree $<r+1$
on $\slab(())=\Z^n$; $\MLin_lQ$ has degree $<r+1$ on $\Z^n$; and since $P$ has degree $<r+1$ on
$\slab(l\mathbin{+\!\!+}(i))\subseteq\slab((i))$, $\MLin_lP$ has degree $<r+1$ on $\slab((i))$ and
$\Lin_i(\MLin_lP)$ on $\Z^n$. So $E$ has degree $<r+1$, and it is $p$-periodic by (c). Let
$x\in\slab((i))$. Then $\Lin_iP(x)=P(x)$ and $\Lin_i(\MLin_lP)(x)=\MLin_lP(x)$ by (b), and
$\MLin_lQ(x)=\MLin_lP(x)$ by the third claim of (b) with $V=\slab((i))$, since $Q=P$ on
$\slab((i))\cap\slab(l)=\slab(i::l)$. Hence $E(x)=P(x)$. Let $x\in\slab(l)$. Then $x[i{:=}0]$ and
$x[i{:=}1]$ lie in $\slab(l)$, so $\MLin_lP$ agrees with $P$ there and $\Lin_i(\MLin_lP)(x)=\Lin_iP(x)$;
and $\MLin_lQ(x)=Q(x)$. Hence $E(x)=Q(x)$.
\end{proof}

\begin{proposition}\label{prop:box-extension}
Let $p$ be a prime, $A$ an abelian group with $pz=0$ for every $z\in A$, $r\in\N$, and
$\delta\colon\Z^n\to A$ of degree $<r$ on $\{x\in\Z^n:0\le x_i<p\text{ for every }i\}$. Then there is a
$p$-periodic $F\colon\Z^n\to A$ of degree $<r$ with $F(x)=\delta(x)$ for every $x$ with $0\le x_i<p$ for
every $i$.
\end{proposition}
% Lean: box, isPolynomialLTOn_fwdDiff_iterate_box, exists_periodic_coord_of_box, exists_periodic_of_box_aux, exists_periodic_eq_on_box (B0058/Lattice/Interpolation.lean)

\begin{proof}
Step 1. Let $i\in\nset n$, $l$ a list and $\delta$ of degree $<r$ on $\bx_p(i::l)$. Then for every
$m\in\N$, $\fdiff{e_i}^m\delta$ has degree $<r\tm m$ on $U_m=\{y\in\bx_p(l):0\le y_i,\ y_i+m<p\}$. This
is induction on $m$: $U_0\subseteq\bx_p(i::l)$, and if all vertices of $\ppd(x,h)$ lie in $U_{m+1}$, the
vertices $y+se_i$ ($s\in\{0,1\}$) of $\ppd(x,(h,e_i))$ lie in $U_m$, so
\cref{lem:lattice-degree}(d)(iv) applies.

Step 2: one coordinate. With $i,l,\delta$ as in Step 1 put
\[
\delta'(x)=\sum_{m<p}\binom{x_i}m\fdiff{e_i}^m\delta(x[i{:=}0]).
\]
(i) $\delta'$ has degree $<r$ on $\bx_p(l)$: the map $x\mapsto x[i{:=}0]$ sends $\bx_p(l)$ into $U_m$
for $m<p$, so $x\mapsto\fdiff{e_i}^m\delta(x[i{:=}0])$ has degree $<r\tm m$ on $\bx_p(l)$
(\cref{lem:lattice-degree}(d)(iii)), and \cref{lem:lattice-degree}(d)(ii) with $a=m$, $b=r\tm m$ and
\cref{lem:lattice-degree}(e) give degree $<r$ for each term. (ii) $\delta'(x+pe_i)=\delta'(x)$, since
$(x+pe_i)[i{:=}0]=x[i{:=}0]$ and $\binom{x_i+p}mz=\binom{x_i}mz$ for $m<p$ (\cref{lem:lattice-degree}(f)).
(iii) $\delta'(x)=\delta(x)$ whenever $0\le x_i<p$: with $t=x_i\in\N$, Newton's forward formula gives
$\delta(x[i{:=}0]+te_i)=\sum_{m\le t}\binom tm\fdiff{e_i}^m\delta(x[i{:=}0])$, and the terms with
$t<m<p$ vanish. (iv) If $w_i=0$ and $\delta(x+w)=\delta(x)$ for all $x$,
then $\delta'(x+w)=\delta'(x)$ for all $x$, as in Step 1(iii) of the proof of \cref{prop:divide-period}.

Step 3. For lists $l,l'$ with $l$ without repetitions and $\delta$ of degree $<r$ on
$\bx_p(l\mathbin{+\!\!+}l')$ there is $\delta'$ of degree $<r$ on $\bx_p(l')$, invariant under $pe_a$ for
every $a$ in $l$, equal to $\delta$ on $\bx_p(l)$, and invariant under every $w$ that vanishes on the
entries of $l$ and leaves $\delta$ invariant. This is induction on $l$: for $i::l$ apply Step 2 for $i$
and the list $l\mathbin{+\!\!+}l'$ to get $\delta_1$, then the induction hypothesis for $l$ to $\delta_1$
to get $\delta_2$. Since $i$ does not occur in $l$, the vector $pe_i$ vanishes on the entries of $l$, and
it leaves $\delta_1$ invariant by Step 2(ii), so the last property of the induction hypothesis makes
$\delta_2$ invariant under $pe_i$. On $\bx_p(i::l)$, $\delta_2=\delta_1=\delta$ by the induction
hypothesis and Step 2(iii); the last property is inherited from Step 2(iv) and the induction hypothesis.

Step 4. Apply Step 3 with $l$ the list $(0,1,\dots,n-1)$ and $l'$ empty; $\bx_p(())=\Z^n$, and
$\bx_p(l)$ is the set in the statement.
\end{proof}

\section{The structure group, lifts and torsion}\label{sec:structure}

This section and the next prove \cref{thm:weak}(b) by induction on the step, and \cref{thm:weak}(a) from it
through the factors $\fac Ns$. For an $(m+1)$-step nilspace $N$ on $X$, with $\pi_m\colon X\to X/{\sim_m}$
the map onto its $m$-step factor $\fac Nm$ (\cref{def:factor,prop:factor}), the fibres of $\pi_m$ are torsors of
the structure group $Z_{m+1}(N)$, and the cubes lying over a fixed cube of the factor are a torsor of
the maps into $Z_{m+1}(N)$ of degree $<m+2$ (\cref{prop:structure-group,prop:torsor}). From this,
polynomial maps into $\fac Nm$ lift to $N$ (\cref{prop:lifting}), cubes extend to polynomial maps on
$\Z^n$ (\cref{thm:extension-cubes}), and weak $p$-homogeneity in dimension $m+1$ gives $pZ_{m+1}(N)=0$
(\cref{prop:torsion}).

We write $\parr xy_\alpha$ for the point arrow on $\cube\alpha$ (\cref{def:relation}) and $\arr_\alpha$
for the arrow of \cref{def:translation}. A vertex $v\in\cube n$ is read as the vector
$(v_0,\dots,v_{n-1})\in\Z^n$ where it is the argument of a map on $\Z^n$. For a vertex or a vector $x$,
$x[i{:=}t]$ is $x$ with the $i$-th coordinate replaced by $t$, and $(x,t)$ is $x$ with the coordinate $t$
appended at the end. We write $\ast$ for the element of a one-element index set.

\subsection{Parallelism and the structure group}\label{sec:structure-group}

\begin{definition}\label{def:structure-group}
Let $N$ be a nilspace on $X$ and $k\in\N$. For $x,y,x',y'\in X$ we write $\Par_k(x,y,x',y')$ if
\[
\arr_{\nset k}\bigl(\parr x{x'}_{\{\ast\}},\parr y{y'}_{\{\ast\}}\bigr)\in\cubes N{\nset k\sqcup\{\ast\}},
\]
that is, if the map on $\cube{\nset k\sqcup\{\ast\}}$ with value $y'$ when all coordinates are $1$, value
$y$ when the coordinates in $\nset k$ are $1$ and $v_\ast=0$, value $x'$ when some coordinate in $\nset k$
is $0$ and $v_\ast=1$, and value $x$ otherwise, is a cube. A map $\tau\colon X\to X$ is \emph{parallel in
dimension $k$} if $\Par_k(x,\tau(x),x',\tau(x'))$ for all $x,x'\in X$. If $N$ is $(m+1)$-step, the
\emph{structure group} $Z_{m+1}(N)$ is the set of maps $X\to X$ that are parallel in dimension $m+1$;
it is the top structure group of the literature, and the declaration \texttt{StructureGroup m} of the Lean development.
\end{definition}
% Lean: Nilspace.IsParallel, Nilspace.pointArrow_unit, Nilspace.IsTranslation, Nilspace.StructureGroup (B0058/Structure/Group.lean)

\begin{lemma}\label{lem:parallel}
Let $N$ be a nilspace on $X$, $k,m\in\N$ and $x,y,x',y',y_1,y_2\in X$.
\begin{enumerate}[label=(\alph*)]
\item If $N$ is $k$-step and $\Par_k(x,y,x',y_1)$ and $\Par_k(x,y,x',y_2)$ hold, then $y_1=y_2$.
\item $\Par_k(x,y,x',y')$ holds if and only if
  $\arr_{\{\ast\}}\bigl(\parr xy_{\nset k},\parr{x'}{y'}_{\nset k}\bigr)\in\cubes N{\{\ast\}\sqcup\nset k}$.
\item If $x\sim_my$, then $\Par_{m+1}(x,y,x,y)$.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.IsParallel.unique, Nilspace.isParallel_iff_swap, Nilspace.IsParallel.refl (B0058/Structure/Group.lean)

\begin{proof}
(a) The two maps are cubes on a set of $k+1$ elements that agree off $\onev$; as $N$ is $k$-step they
are equal (\cref{lem:nilspace-basic}). (b) After relabelling $\nset k\sqcup\{\ast\}$ as
$\{\ast\}\sqcup\nset k$ the two maps take the same value at every vertex. (c) The map of
$\Par_{m+1}(x,y,x,y)$ is the cube $\parr xy_{\nset{m+1}}$ composed with $v\mapsto v|_{\nset{m+1}}$.
\end{proof}

\begin{proposition}\label{prop:structure-group}
Let $N$ be an $(m+1)$-step nilspace on $X$ and $Z=Z_{m+1}(N)$.
\begin{enumerate}[label=(\alph*)]
\item For all $\tau_1,\tau_2\in Z$ and $x\in X$, $\tau_2(\tau_1(x))=\tau_1(\tau_2(x))$.
\item $Z$ is an abelian group with $\tau+\tau'=\tau\circ\tau'$, neutral element the identity map and
  $-\tau$ the inverse map of $\tau$, and $(\tau,x)\mapsto\tau+x:=\tau(x)$ is an action of $Z$ on $X$.
\item For $\tau,\tau'\in Z$ and $x,y\in X$: $x\sim_m\tau+x$; if $\tau+x=\tau'+x$ then $\tau=\tau'$; and
  if $x\sim_my$ there is $\sigma\in Z$ with $\sigma+x=y$.
\end{enumerate}
For $x,y\in X$ let $\diff(x,y)\in Z$ be the element $\sigma$ with $\sigma+x=y$ chosen by a fixed choice
operator if $x\sim_my$, and $\diff(x,y)=0$ otherwise.
\begin{enumerate}[label=(\alph*),resume]
\item If $x\sim_my$, then $\diff(x,y)+x=y$. If $\tau+x=y$, then $\diff(x,y)=\tau$.
\item $\diff(x,x)=0$. If $x\sim_my$ and $y\sim_mz$, then $\diff(y,z)+\diff(x,y)=\diff(x,z)$. If $x\sim_my$
  and $\tau\in Z$, then $\diff(x,\tau+y)=\tau+\diff(x,y)$.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.squareMap, Nilspace.StructureGroup.eq_of_square, Nilspace.StructureGroup.exists_square, Nilspace.StructureGroup.comm_apply, Nilspace.StructureGroup.apply_neg_apply, Nilspace.StructureGroup.neg_apply_apply, Nilspace.StructureGroup.rel_vadd, Nilspace.StructureGroup.eq_of_vadd_eq, Nilspace.StructureGroup.exists_vadd_eq, Nilspace.StructureGroup.instAddCommGroup, Nilspace.StructureGroup.instAddAction, Nilspace.difference, Nilspace.difference_vadd, Nilspace.difference_eq (B0058/Structure/Commutative.lean), Nilspace.difference_self (B0058/Homogeneity/Obstruction.lean), Nilspace.difference_trans, Nilspace.difference_vadd_right (B0058/Structure/Lifting.lean), Nilspace.StructureGroup.isTranslation_comp, Nilspace.StructureGroup.isTranslation_id, Nilspace.StructureGroup.isTranslation_surjInv, Nilspace.StructureGroup.exists_eq (B0058/Structure/Group.lean)

\begin{proof}
We use five properties of parallelism. (P1) If $\Par_k(x,y,x',y')$ and $\Par_k(y,w,y',w')$, then
$\Par_k(x,w,x',w')$, by composition of arrows in the direction $\nset k$ (\cref{lem:arrows}(a)).
(P2) If $\Par_{m+1}(x,y,x',y')$, then $\Par_{m+1}(y,x,y',x')$, by reversal of arrows
(\cref{lem:arrows}(d)). (P3) If $\Par_k(x,y,x',y')$, then $\Par_k(x',y',x,y)$, by composing with the
reflection of the coordinate $\ast$ (\cref{lem:discrete}(h), \cref{lem:nilspace-basic}(b)). (P4) If
$\Par_k(x,y,x',y')$ and $\Par_k(x',y',x'',y'')$, then $\Par_k(x,y,x'',y'')$: by \cref{lem:parallel}(b)
both are arrows in the direction $\{\ast\}$ between point arrows on $\cube{\nset k}$, and
\cref{lem:arrows}(a) composes them. (P5) $\Par_k(x,x,x',x')$ holds, its map being the point arrow
$\parr x{x'}_{\{\ast\}}$ composed with $v\mapsto v_\ast$ (\cref{lem:nilspace-basic}(a),(b)); and
$\Par_{m+1}(x,y,x',y')$ implies $x\sim_my$, by restriction to the face $v_\ast=0$. Moreover, if
$x\sim_my$ and $x'\in X$, there is $y'$ with $\Par_{m+1}(x,y,x',y')$: the map of
$\Par_{m+1}(x,y,x',\cdot)$ is a corner, whose lower faces are the point arrow of $x\sim_my$ and maps
depending on the coordinate $\ast$ only, and \cref{lem:nilspace-basic}(c) completes it.

(a) Write $x_i=\tau_i(x)$ and let $q_w$, for $w\in X$, be the map on $\cube{\nset2}$ with values
$x,x_1,x_2,w$ at $(0,0),(1,0),(0,1),(1,1)$. The arrow $\arr_{\nset m}(\text{const}\,x,q_x)$ on
$\cube{\nset m\sqcup\nset2}$ is a corner: its lower faces in the direction $\nset m$ are constant, and
those in a square coordinate are pulled back (\cref{prop:factor}(h)) from the point arrows of $x\sim_mx_1$ and
$x\sim_mx_2$, which hold by (P5). Let $H=\arr_{\nset m}(\text{const}\,x,q_w)$ be its completion
(\cref{lem:nilspace-basic}(c)), with last value $w$. Prepend, in the block of $m$ coordinates, the arrow
from the square $(u,v)\mapsto x_u$, with $x_0=x$, to the constant square $x$. This arrow is a cube,
because it is pulled back from a map on $m+1$ coordinates that is pointwise $\sim_m$-related to the
constant cube $x$ (\cref{prop:factor}(l)). Composing it with $H$ (\cref{lem:arrows}(a)) gives
$\arr_{\nset m}((u,v)\mapsto x_u,q_w)$, and placing the second square coordinate $v$ in the first block
turns this cube into the map of $\Par_{m+1}(x,x_2,x_1,w)$. Since $\tau_2$ is parallel,
$\Par_{m+1}(x,\tau_2(x),x_1,\tau_2(x_1))$ also holds, and \cref{lem:parallel}(a) gives
$w=\tau_2(\tau_1(x))$. The cube $H$ composed with the exchange of the two square coordinates is
$\arr_{\nset m}(\text{const}\,x,q'_w)$, where $q'_w$ has the values $x_2$ and $x_1$ exchanged, so the same
argument with $\tau_1,\tau_2$ exchanged gives $w=\tau_1(\tau_2(x))$.

(b) For $\tau,\tau'\in Z$, $\tau\circ\tau'$ is parallel by (P1) applied to
$\Par_{m+1}(x,\tau'(x),x',\tau'(x'))$ and $\Par_{m+1}(\tau'(x),\tau(\tau'(x)),\tau'(x'),\tau(\tau'(x')))$,
and the identity is parallel by (P5). Each $\tau\in Z$ is injective: if $\tau(a)=\tau(b)$, (P2) turns
$\Par_{m+1}(a,\tau(a),b,\tau(b))$ into $\Par_{m+1}(\tau(a),a,\tau(a),b)$, while
$\Par_{m+1}(\tau(a),a,\tau(a),a)$ holds by \cref{lem:parallel}(c), as $\tau(a)\sim_ma$ by (P5) and
\cref{prop:factor}(i); so $a=b$ by \cref{lem:parallel}(a). It is surjective: for $x'\in X$ choose $y$
with $\Par_{m+1}(\tau(x'),x',x',y)$; by (P2) and the parallelism of $\tau$, both
$\Par_{m+1}(x',\tau(x'),y,x')$ and $\Par_{m+1}(x',\tau(x'),y,\tau(y))$ hold, so $\tau(y)=x'$. The inverse
map $\sigma$ of $\tau$ is parallel, since (P2) turns $\Par_{m+1}(\sigma(x),x,\sigma(x'),x')$ into
$\Par_{m+1}(x,\sigma(x),x',\sigma(x'))$. So $Z$ is a group under composition, abelian by (a), and
$(\tau,x)\mapsto\tau(x)$ is an action.

(c) By (P5), $x\sim_m\tau+x$. If $\tau+x=\tau'+x$, then for every $x'$ the parallelism of $\tau$ and
$\tau'$ gives $\Par_{m+1}(x,\tau(x),x',\tau(x'))$ and $\Par_{m+1}(x,\tau(x),x',\tau'(x'))$, so
$\tau(x')=\tau'(x')$ by \cref{lem:parallel}(a). Let $x\sim_my$. For $x'\in X$ let $\sigma(x')$ be an
element with $\Par_{m+1}(x,y,x',\sigma(x'))$. Then $\sigma$ is parallel: for $x',x''\in X$, (P3) gives
$\Par_{m+1}(x',\sigma(x'),x,y)$, and (P4) with $\Par_{m+1}(x,y,x'',\sigma(x''))$ gives
$\Par_{m+1}(x',\sigma(x'),x'',\sigma(x''))$. Finally $\Par_{m+1}(x,y,x,y)$ by \cref{lem:parallel}(c), so
$\sigma(x)=y$ by \cref{lem:parallel}(a).

(d) If $x\sim_my$, $\diff(x,y)+x=y$ by the choice. If $\tau+x=y$, then $x\sim_my$ by (c), and
$\diff(x,y)+x=\tau+x$, so $\diff(x,y)=\tau$ by (c). (e) The three identities follow from the second
claim of (d), since $0+x=x$, $(\diff(y,z)+\diff(x,y))+x=\diff(y,z)+y=z$, and
$(\tau+\diff(x,y))+x=\tau+y$ by (b) and the first claim of (d).
\end{proof}

\subsection{Fibres of cubes}\label{sec:structure-torsor}

\begin{proposition}\label{prop:torsor}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$ and $\tau\in Z$.
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha$ and $\beta$ be finite sets with $\card\alpha\le m+1$ and $g\in\cubes N\beta$. Then
  $\arr_\alpha(g,\tau+g)\in\cubes N{\alpha\sqcup\beta}$, where $(\tau+g)(y)=\tau+g(y)$.
\end{enumerate}
Let $\iota$ be a finite set and $c,c'\in\cubes N\iota$.
\begin{enumerate}[label=(\alph*),resume]
\item If $S\subseteq\iota$ and $\card S\le m+1$, then the map with value $\tau+c(v)$ at the vertices $v$
  with $S\subseteq\supp v$ and value $c(v)$ at the other vertices lies in $\cubes N\iota$.
\item If $d\colon\cube\iota\to Z$ has degree $<m+2$, then $v\mapsto d(v)+c(v)$ lies in $\cubes N\iota$.
\item If $c(v)\sim_mc'(v)$ for every $v\in\cube\iota$, then $v\mapsto\diff(c(v),c'(v))$ has degree $<m+2$.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.StructureGroup.arrow_vadd_mem_fin, Nilspace.StructureGroup.arrow_vadd_mem, Nilspace.StructureGroup.arrow_vadd_mem_of_card_le, Nilspace.ite_vadd_mem, Nilspace.vadd_mem_of_isDegreeLT, Nilspace.isDegreeLT_difference (B0058/Structure/Bundle.lean)

\begin{proof}
Part (a) for $\alpha=\nset{m+1}$, $\beta=\nset n$ is an induction on $n$: for $n=0$ the arrow is the point arrow of
$x\sim_m\tau+x$ (\cref{prop:structure-group}(c), \cref{prop:factor}(h)), and in the step it is a corner
(its lower faces are cubes by the induction hypothesis), with a completion $c$
(\cref{lem:nilspace-basic}(c)). In $c$ fix the coordinates of the second block other than the last one
equal to $1$ (\cref{lem:discrete}(h), \cref{lem:nilspace-basic}(b)). Since $c$ agrees with the arrow
off $\onev$, the resulting $(m+2)$-cube is the map of
$\Par_{m+1}(g(u_0),\tau+g(u_0),g(\onev),c(\onev))$, where $u_0\in\cube n$ is the vertex with last
coordinate $0$ and all others $1$. Since $\tau$ is parallel,
$\Par_{m+1}(g(u_0),\tau+g(u_0),g(\onev),\tau+g(\onev))$ also holds, and \cref{lem:parallel}(a) gives
$c(\onev)=\tau+g(\onev)$, so the arrow equals $c$ and is a cube. General $\alpha$ follows by filling the missing coordinates with $1$.
Part (b) is (a) for $\alpha=S$ on the face $\{v:v|_S=\onev\}$ with \cref{lem:arrows}, and (c) follows by
adding the Möbius coefficients $a(S)$, $\card S\le m+1$, of $d=\ms_a$ one subset at a time. For (d),
$\mu d(S)=0$ for $\card S\ge m+2$ by strong induction on $\card S$: on the face of $S$, $c'$ and the cube
obtained from $c$ by (c) with the coefficients $\mu d(S')$, $S'\subsetneq S$, agree off $\onev$, hence
everywhere (\cref{lem:nilspace-basic}), and their values at $\onev$ give $\mu d(S)=0$ by
\cref{prop:structure-group}(c) and \cref{lem:mobius-degree}.
\end{proof}

\subsection{Lifting polynomial maps and extending cubes}\label{sec:structure-lifting}

The lifting theorem below is the main tool of the induction on the step; compare Corollary~A.7 of
Candela, Gonz\'alez-S\'anchez and Szegedy \cite[Corollary~A.7, p.~59]{CandelaGonzalezSanchezSzegedy2023}.
The obstruction to a pointwise lift being polynomial is a symmetric cocycle on $(m+2)$-dimensional
parallelepipeds with values in $Z_{m+1}(N)$, and it is removed by the discrete Poincaré lemma
(\cref{prop:poincare,prop:cocycle-zero}).

\begin{proposition}\label{prop:lifting}
\begin{enumerate}[label=(\alph*)]
\item Let $N$ be a nilspace on $X$, $\iota$ a finite set, $i_0\in\iota$ and $c_1,c_2\in\cubes N\iota$ with
  $c_1(v[i_0{:=}1])=c_2(v[i_0{:=}0])$ for every $v\in\cube\iota$. Then the map with value
  $c_2(v[i_0{:=}1])$ at the vertices $v$ with $v_{i_0}=1$ and value $c_1(v[i_0{:=}0])$ at the other
  vertices lies in $\cubes N\iota$.
\item Let $N$ be an $(m+1)$-step nilspace on $X$, $n\in\N$, and $b\colon\Z^n\to X/{\sim_m}$ a polynomial
  map into $\fac Nm$. Then there is a polynomial map $g\colon\Z^n\to X$ into $N$ with $\pi_m(g(x))=b(x)$
  for every $x\in\Z^n$.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.rel_of_factorMap_eq, Nilspace.mergeVertex, Nilspace.concat_mem_at, Nilspace.cocycle, Nilspace.cocycle_eq_of_cube, Nilspace.cocycle_comp_perm, Nilspace.cocycle_snoc_add, Nilspace.cocycle_vadd, Nilspace.isPolynomialMap_of_cocycle, Nilspace.exists_lift (B0058/Structure/Lifting.lean)

\begin{proof}
(a) Relabelling $\iota$ as $\{i_0\}\sqcup(\iota\setminus\{i_0\})$, the hypothesis gives maps $F_0,F_1,F_2$ on $\cube{\iota\setminus\{i_0\}}$ with $c_1=\arr_{\{i_0\}}(F_0,F_1)$ and
$c_2=\arr_{\{i_0\}}(F_1,F_2)$, and the map of the statement is $\arr_{\{i_0\}}(F_0,F_2)$, a cube by
composition of arrows (\cref{lem:arrows}).

(b) Let $Z=Z_{m+1}(N)$ and write $\mu$ for the top Möbius coefficient $\mu(\cdot)(\nset{m+2})$.
For $x\in\Z^n$ and $h\in(\Z^n)^{m+2}$ the map $b\circ\ppd(x,h)$ is a cube of $\fac Nm$; fix
$L(x,h)\in\cubes N{m+2}$ with $\pi_m\circ L(x,h)=b\circ\ppd(x,h)$, and $g_0(x)\in X$ with
$\pi_m(g_0(x))=b(x)$. For $g\colon\Z^n\to X$ with $\pi_m\circ g=b$ put
\[
\rho_g(x,h)=\mu\bigl(v\mapsto\diff\bigl(L(x,h)(v),g(\ppd(x,h)(v))\bigr)\bigr)\in Z;
\]
the arguments of $\diff$ are $\sim_m$-related (\cref{prop:factor}). Let $g$ be any map with
$\pi_m\circ g=b$.

(i) Independence of the lift cube. If $c\in\cubes N{m+2}$ lies over $b\circ\ppd(x,h)$, then $\rho_g(x,h)$
is also the top coefficient of $v\mapsto\diff(c(v),g(\ppd(x,h)(v)))$: the two maps differ by
$v\mapsto\diff(c(v),L(x,h)(v))$ (\cref{prop:structure-group}(e)), which has degree $<m+2$ by
\cref{prop:torsor}(d) and so top coefficient $0$ (\cref{lem:mobius-degree}).

(ii) Symmetry. $\rho_g(x,h\circ\sigma)=\rho_g(x,h)$ for a permutation $\sigma$ of $\nset{m+2}$, by (i)
applied to the cube $v\mapsto L(x,h)(v\circ\sigma^{-1})$ over $b\circ\ppd(x,h\circ\sigma)$
(\cref{lem:parallelepipeds}), since $\mu$ is invariant under relabelling (\cref{lem:mobius-degree}).

(iii) Additivity in the last slot. For $h\in(\Z^n)^{m+1}$ and $a,a'\in\Z^n$,
\[
\rho_g(x,(h,a+a'))=\rho_g(x,(h,a))+\rho_g(x+a,(h,a')).
\]
Put $L_1=L(x,(h,a))$ and $L_2=L(x+a,(h,a'))$. Since $\ppd(y,(h,a))(w,t)=\ppd(y+ta,h)(w)$
(\cref{lem:parallelepipeds}), $L_2(w,0)\sim_mL_1(w,1)$, and $e(w,t)=\diff(L_2(w,0),L_1(w,1))$ has degree
$<m+2$, being pulled back from $\cube{m+1}$ (\cref{lem:mobius-degree}). So $c_2=e+L_2$ is a cube over
$b\circ\ppd(x+a,(h,a'))$ with $c_2(w,0)=L_1(w,1)$ (\cref{prop:torsor}(c), \cref{prop:structure-group}(c),(d)),
and (a) glues $L_1$ and $c_2$ along the last coordinate to a cube $G$ over $b\circ\ppd(x,(h,a+a'))$ with
$G(w,0)=L_1(w,0)$, $G(w,1)=c_2(w,1)$. Writing each of the three values of $\rho_g$ by (i) with $G$, $L_1$,
$c_2$ and splitting $\mu$ on $\cube{m+2}$ as $\mu(w\mapsto f(w,1))-\mu(w\mapsto f(w,0))$
(\cref{lem:mobius-degree}), the middle face $w\mapsto L_1(w,1)$ cancels and the identity follows.

(iv) Change of lift. For $\varphi\colon\Z^n\to Z$ and $g'(y)=\varphi(y)+g(y)$,
$\rho_{g'}(x,h)=\rho_g(x,h)+\idiff h\varphi(x)$, since $\diff(z,\varphi(y)+g(y))=\varphi(y)+\diff(z,g(y))$
(\cref{prop:structure-group}(e)), $\mu$ is additive and $\mu(\varphi\circ\ppd(x,h))=\idiff h\varphi(x)$
(\cref{def:lattice}).

(v) Vanishing cocycle. If $\rho_g\equiv0$, then $g$ is a polynomial map into $N$. By \cref{prop:polymaps}(d)
it suffices that $g\circ\ppd(x,h)$ is a cube for $h\in(\Z^n)^{m'}$, $m'\le m+2$. For $m'\le m+1$ this holds
because $\pi_m\circ g\circ\ppd(x,h)=b\circ\ppd(x,h)$ is a cube of $\fac Nm$ (\cref{prop:factor}). For
$m'=m+2$ the map $d(v)=\diff(L(x,h)(v),g(\ppd(x,h)(v)))$ has top coefficient $\rho_g(x,h)=0$, hence degree
$<m+2$ (\cref{lem:mobius-degree}), and $g\circ\ppd(x,h)=d+L(x,h)$ (\cref{prop:structure-group}(d)) is a cube by \cref{prop:torsor}(c).

Construction. By (ii), (iii) holds in every slot $l$. For $j\colon\nset{m+2}\to\nset n$ let
$E_j=(e_{j(0)},\dots,e_{j(m+1)})$ and $\delta_j(x)=-\rho_{g_0}(x,E_j)$. By (ii) $\delta_j$ is symmetric
in $j$, and expanding $\rho_{g_0}(x,E_j[l{:=}e_{j(l)}+e_i])$ by additivity in the slot $l$ in the two
orders gives $\fdiff{e_i}\delta_j=\fdiff{e_{j(l)}}\delta_{j[l:=i]}$. By \cref{prop:poincare} there is
$\varphi\colon\Z^n\to Z$ with $\idiff{E_j}\varphi=\delta_j$; then $g=\varphi+g_0$ lies over $b$
(\cref{prop:structure-group}(c)), $\rho_g(x,E_j)=0$ by (iv), so $\rho_g\equiv0$ by (ii), (iii) and
\cref{prop:cocycle-zero} with $r=m+1$, and $g$ is polynomial by (v).
\end{proof}

\begin{theorem}\label{thm:extension-cubes}
Let $k\in\N$, let $N$ be a $k$-step nilspace on $X$, $n\in\N$ and $c\in\cubes Nn$. Then there is a
polynomial map $g\colon\Z^n\to X$ into $N$ with $g(v)=c(v)$ for every $v\in\cube n$.
\end{theorem}
% Lean: Nilspace.exists_isPolynomialMap_eq (B0058/Structure/Extension.lean)

Lemma~3.2 of Candela, Gonz\'alez-S\'anchez and Szegedy states the same fact for every nilspace, with
morphisms $\Dg1{\Z^n}\to N$ in place of polynomial maps (\cref{prop:polymaps}(a)), and the sentence
before it notes that for a prime $p$ every $p$-homogeneous nilspace is weakly $p$-homogeneous
\cite[Lemma~3.2 and the sentence before it, p.~24]{CandelaGonzalezSanchezSzegedy2023}.

\begin{corollary}\label{cor:weak-of-homog}
Let $p,k\in\N$ with $p\ge2$, and let $N$ be a $k$-step nilspace that is $p$-homogeneous. Then $N$ is
weakly $p$-homogeneous in dimension $n$ for every $n\in\N$.
\end{corollary}
% Lean: Nilspace.isWeaklyHomogeneousInDimension_of_isHomogeneous (B0058/Structure/Extension.lean)

\subsection{Torsion}\label{sec:structure-torsion}

Weak homogeneity in the top dimension forces $p$ to annihilate the structure group; this is used in
every step of the induction of \cref{sec:homogeneity}. For weakly $p$-homogeneous nilspaces this is
contained in Proposition~3.5 of Candela, Gonz\'alez-S\'anchez and Szegedy (and Proposition~1.5 for $p$-homogeneous
ones) \cite[Proposition~1.5, p.~5, and Proposition~3.5, p.~24]{CandelaGonzalezSanchezSzegedy2023}; here
homogeneity is asked in the single dimension $m+1$.

\begin{proposition}\label{prop:torsion}
Let $N$ be an $(m+1)$-step nilspace on $X$ and $p\in\N$ with $p\neq0$, and let $N$ be weakly
$p$-homogeneous in dimension $m+1$. Then $p\tau=0$ for every $\tau\in Z_{m+1}(N)$.
\end{proposition}
% Lean: Nilspace.scaleLast, Nilspace.lastPoint, Nilspace.lastPoint_apply, Nilspace.parallelepiped_eq_lastPoint, Nilspace.arrow_lastPoint_mem, Nilspace.lastPoint_update_one, Nilspace.lastPoint_succ, Nilspace.nsmul_eq_zero_of_isWeaklyHomogeneousInDimension (B0058/Homogeneity/Torsion.lean)

\begin{proof}
If $X=\emptyset$, $Z_{m+1}(N)$ is trivial. Let $x\in X$. Since
$x\sim_m\tau+x$, the point arrow $\parr x{\tau+x}_{\nset{m+1}}$ is an $(m+1)$-cube, and weak
$p$-homogeneity gives a morphism $f\colon\Dg1{(\Zm p)^{m+1}}\to N$ with $f(v)=\parr x{\tau+x}(v)$ for
$v\in\cube{m+1}$. By \cref{prop:polymaps} the map $\beta(y)=f(y)$, $y\in\Z^{m+1}$ read in
$(\Zm p)^{m+1}$, is a polynomial map on $\Z^{m+1}$, and $\beta(y+pd)=\beta(y)$ for all $y,d$. Let
$g(y)=(\prod_{l\in\nset{m+1}}y_l)\tau+x$. For every parallelepiped $\ppd(y,h)$ the map
$v\mapsto(\prod_l\ppd(y,h)(v)_l)\tau$ has degree $<m+2$, since each coordinate of a parallelepiped
has degree $<2$ (\cref{lem:parallelepipeds}(e), \cref{lem:mobius-degree}(d)(iii),(iv)),
so $g$ is polynomial by \cref{prop:torsor}(c) applied to the constant cube $x$. At a vertex $w$ the
product $\prod_lw_l$ is $1$ if $w=\onev$ and $0$ otherwise; so $g(w)=\parr x{\tau+x}(w)=\beta(w)$.

For $a,j\in\Z$ and $w\in\cube{m+1}$ let $\lambda_{a,j}(w)=(w_0,\dots,w_{m-1},jw_m+a)\in\Z^{m+1}$. For a
polynomial map $F\colon\Z^{m+1}\to X$ and $a,d,j\in\Z$, the map
$\arr_{\{\ast\}}(F\circ\lambda_{a,j},F\circ\lambda_{a+d,j})$ on $\cube{\{\ast\}\sqcup\nset{m+1}}$ is a
cube: it is $F\circ\ppd(ae_m,h)$ with $h_\ast=de_m$, $h_i=e_i$ for $i<m$ and $h_m=je_m$, because
$\ppd(ae_m,h)(v)=\lambda_{a+dv_\ast,j}(v|_{\nset{m+1}})$, and $F$ is polynomial
(\cref{prop:polymaps}).

Strips. For $i\in\Z$ the map $A_i=\arr_{\{\ast\}}(g\circ\lambda_{i,1},\beta\circ\lambda_{i,1})$ is a
cube, by composition of arrows (\cref{lem:arrows}) of the cubes
$\arr_{\{\ast\}}(g\circ\lambda_{i,1},g\circ\lambda_{0,1})$ and
$\arr_{\{\ast\}}(\beta\circ\lambda_{0,1},\beta\circ\lambda_{i,1})$ of the previous paragraph, which
meet because $g$ and $\beta$ agree on $\lambda_{0,1}(\cube{m+1})=\cube{m+1}$.

Gluing. For $j\in\N$ the map $B_j=\arr_{\{\ast\}}(g\circ\lambda_{0,j+1},\beta\circ\lambda_{0,j+1})$
is a cube, by induction on $j$. For $j=0$, $B_0=A_0$. For the step, apply \cref{prop:lifting}(a) to
$c_1=B_j$, $c_2=A_{j+1}$ and the coordinate $m$ of $\nset{m+1}$: the hypothesis holds because
$\lambda_{0,j+1}(w[m{:=}1])=\lambda_{j+1,1}(w[m{:=}0])$, and the glued cube is $B_{j+1}$ because
$\lambda_{0,j+2}(w)$ equals $\lambda_{j+1,1}(w[m{:=}1])$ if $w_m=1$ and $\lambda_{0,j+1}(w[m{:=}0])$ if
$w_m=0$.

Conclusion. Take $j=p-1$. For $w\in\cube{m+1}$, $\prod_l\lambda_{0,p}(w)_l$ is $p$ if $w=\onev$ and
$0$ otherwise, so $g\circ\lambda_{0,p}=\parr x{p\tau+x}_{\nset{m+1}}$. Also
$\lambda_{0,p}(w)=w[m{:=}0]+p\,w_me_m$, so $\beta(\lambda_{0,p}(w))=\beta(w[m{:=}0])=x$ since
$w[m{:=}0]\neq\onev$. Hence $\arr_{\{\ast\}}(\parr x{p\tau+x}_{\nset{m+1}},\parr xx_{\nset{m+1}})$ is a
cube, that is, $\Par_{m+1}(x,p\tau+x,x,x)$ by \cref{lem:parallel}(b). Since $x\sim_mp\tau+x$, also
$\Par_{m+1}(x,p\tau+x,x,p\tau+x)$ by \cref{lem:parallel}(c), and \cref{lem:parallel}(a) gives
$p\tau+x=x=0+x$; so $p\tau=0$ by \cref{prop:structure-group}(c).
\end{proof}

\section{Periodic lifts and homogeneity in finite step}\label{sec:homogeneity}

This section completes the proof of \cref{thm:weak}. For an $(m+1)$-step nilspace $N$ with
structure group $Z=Z_{m+1}(N)$ and a prime $p$ with $pZ=0$ (\cref{prop:torsion}), a $p$-periodic
polynomial map into $\fac Nm$ lifts to a polynomial map $f$ into $N$ (\cref{prop:lifting}) whose period
differences $\PD uf(x)=\diff(f(x),f(x+pu))$ lie in $Z$ and have degree $<m+1$. Their degree is lowered
one step at a time to $<(m+2)\tm p$: the top iterated differences of $\PD uf$ form an additive period form, which depends only on $\pi_m\circ f$ and is carried along slabs to that of a periodic map agreeing with $f$ on the unit cube, using two extension properties of the
factor carried through the induction on the step; then we solve the compatible system
$\fdiff{pe_i}P=\PD{e_i}f$ while retaining the degree bound $<m+2$, correct $f$ by $P$ to a periodic lift,
and derive homogeneity from periodic lifts.

\subsection{Extension properties}\label{sec:homogeneity-tower}

\begin{definition}\label{def:extension-properties}
Let $N$ be a nilspace on $X$ and $p,m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $N$ has \emph{periodic lifts} $\HPL(p,m)$ if for every $n\in\N$ and every $p$-periodic polynomial
  map $b\colon\Z^n\to X/{\sim_m}$ into $\fac Nm$ there is a $p$-periodic polynomial map
  $g\colon\Z^n\to X$ into $N$ with $\pi_m(g(x))=b(x)$ for every $x\in\Z^n$.
\item $N$ \emph{extends from planes}, $\EFP(p)$, if for every $n\in\N$, every $i\in\nset n$ and all
  $p$-periodic polynomial maps $b,b'\colon\Z^n\to X$ into $N$ with $b(x)=b'(x)$ for every
  $x\in\slab((i))$, there is a $p$-periodic polynomial map $c\colon\Z^{n+1}\to X$ into $N$ with
  \[
  c(x,0)=b(x),\qquad c(x[i{:=}0],x_i)=b(x[i{:=}0]),\qquad c(x,x_i-1)=b'(x)\qquad(x\in\Z^n).
  \]
\item $N$ \emph{extends from slabs}, $\EFS(p)$, if for every $n\in\N$, every $i\in\nset n$, every list
  $l$ of elements of $\nset n$ and all $p$-periodic polynomial maps $b,b'\colon\Z^n\to X$ into $N$ with
  $b(x)=b'(x)$ for every $x\in\slab(i\mathbin{::}l)$, there is a $p$-periodic polynomial map
  $c\colon\Z^n\to X$ into $N$ with $c(x)=b(x)$ for $x\in\slab((i))$ and $c(x)=b'(x)$ for $x\in\slab(l)$.
\end{enumerate}
\end{definition}
% Lean: Nilspace.HasPeriodicLifts, Nilspace.ExtendsFromPlanes, Nilspace.ExtendsFromSlabs (B0058/Homogeneity/Tower.lean)

\begin{lemma}\label{lem:tower}
Let $N$ be a nilspace on $X$, and $n,p,s\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $b\colon\Z^n\to X$ is $p$-periodic, then so is $\pi_s\circ b$.
\end{enumerate}
Let moreover $m\in\N$, $N$ be $(m+1)$-step and $Z=Z_{m+1}(N)$.
\begin{enumerate}[label=(\alph*),resume]
\item If $U\subseteq\Z^n$ and $F,G\colon\Z^n\to X$ are polynomial maps into $N$ with $F(x)\sim_mG(x)$ for
  every $x\in U$, then $x\mapsto\diff(F(x),G(x))$ has degree $<m+2$ on $U$.
\item If $E\colon\Z^n\to Z$ has degree $<m+2$ and $F\colon\Z^n\to X$ is a polynomial map into $N$, then
  $x\mapsto E(x)+F(x)$ is a polynomial map into $N$.
\item If $F,G\colon\Z^n\to X$ and $E\colon\Z^n\to Z$ are $p$-periodic, then so are
  $x\mapsto\diff(F(x),G(x))$ and $x\mapsto E(x)+F(x)$.
\end{enumerate}
\end{lemma}
% Lean: IsPeriodic.factorMap, Nilspace.isPolynomialLTOn_difference, Nilspace.isPolynomialMap_vadd, IsPeriodic.difference, IsPeriodic.vadd (B0058/Homogeneity/Tower.lean)

\begin{proof}
(a) and (d) hold pointwise, as $\pi_s$, $\diff$ and the action are applied to the values at $x$ and
$x+pe_j$. (b) and (c) are \cref{prop:torsor}(d) and (c), applied to the cubes $F\circ\ppd(x,h)$,
$G\circ\ppd(x,h)$ for every parallelepiped with vertices in $U$, respectively in $\Z^n$.
\end{proof}

The extension from planes in the step of the induction rests on the following interpolation of
maps into an abelian group on three planes.

\begin{proposition}\label{prop:three-planes}
Let $p$ be a prime, $A$ an abelian group with $pz=0$ for every $z\in A$, $r\in\N$, $i\in\nset n$, and
let $P,Q,S\colon\Z^n\to A$ be $p$-periodic of degree $<r$ with
\[
P(x[i{:=}0])=Q(x[i{:=}0]),\qquad S(x[i{:=}1])=P(x[i{:=}1]),\qquad S(x[i{:=}0])=Q(x[i{:=}{-1}])
\]
for every $x\in\Z^n$. Then there is a $p$-periodic $E\colon\Z^{n+1}\to A$ of degree $<r$ with
\[
E(x,0)=P(x),\qquad E(x[i{:=}0],x_i)=Q(x),\qquad E(x,x_i-1)=S(x)
\]
for every $x\in\Z^n$.
\end{proposition}
% Lean: mul_mul_choose_sub_two, exists_mul_smul_eq, not_dvd_two_mul_choose, update_sub_one_eq, exists_eq_on_planes (B0058/Lattice/Planes.lean)

In the coordinates $(u,s)=(y_i,y_n)$ of $y\in\Z^{n+1}$ the conditions prescribe $E$ on the planes
$s=0$, $u=0$ and $s=u-1$, and the three hypotheses say that the prescriptions agree where these planes
meet. The sum $P(y')+Q(y'[i{:=}s])-P(y'[i{:=}0])$, with $y'=\mathrm{init}(y)$, is right on the first two
planes, and its defect $D$ on the third, a combination of the $\binom u{l+2}$ with $l+2<p$ by Newton's
formula, is matched by a correction $us\,G$, which vanishes on the first two planes: on the third plane $us=u(u-1)$, $u(u-1)\binom{u-2}l=2\binom{l+2}2\binom u{l+2}$, and $2\binom{l+2}2$ is invertible
modulo $p$.

\begin{proof}
Write $p=q+2$. Note $x[i{:=}x_i-1]=x-e_i$ and $x[i{:=}t]-e_i=x[i{:=}t-1]$. Put
\[
D(x)=S(x)-\bigl(P(x)+Q(x-e_i)-P(x[i{:=}0])\bigr).
\]
By \cref{lem:lattice-degree}(c) and \cref{lem:periodicity}(c), $D$ has degree $<r$ and is
$p$-periodic. The hypotheses give $D(x[i{:=}0])=S(x[i{:=}0])-Q(x[i{:=}{-1}])=0$ and
$D(x[i{:=}1])=S(x[i{:=}1])-P(x[i{:=}1])-Q(x[i{:=}0])+P(x[i{:=}0])=0$. By \cref{lem:newton-torsion}(a)
and periodicity, $\fdiff{e_i}^pD=\fdiff{pe_i}D=0$, so by \cref{lem:newton-torsion}(c), and since the
terms $j=0$ and $j=1$ are $D(x[i{:=}0])=0$ and $D(x[i{:=}1])-D(x[i{:=}0])=0$,
\[
D(x)=\sum_{l<q}\binom{x_i}{l+2}\fdiff{e_i}^{l+2}D(x[i{:=}0]).\tag{$*$}
\]
For $l<q$ the prime $p$ does not divide $2\binom{l+2}2=(l+2)(l+1)$, because $l+2<p$; so by Bézout there
is $w_l\in\Z$ with $\bigl(w_l\cdot2\binom{l+2}2\bigr)z=z$ for every $z\in A$ (write
$1=pa+2\binom{l+2}2b$ and use $pz=0$). For $y\in\Z^{n+1}$ let $y'=\mathrm{init}(y)$, $u=y'_i$ and
$s=y_n$, let $\Lambda(y)=y'[i{:=}s]$, an additive map $\Z^{n+1}\to\Z^n$, and put
\[
E(y)=P(y')+Q(\Lambda(y))-P(y'[i{:=}0])+\sum_{l<q}w_l\,u\,s\binom{u-2}l\fdiff{e_i}^{l+2}D(y'[i{:=}0]).
\]

Degree and periodicity. The first three terms, and $y\mapsto\fdiff{e_i}^{l+2}D(\mathrm{init}(y)[i{:=}0])$,
are $p$-periodic by \cref{lem:periodicity}(c), the maps composed with being additive, and of degree $<r$,
respectively $<r\tm(l+2)$, by \cref{lem:lattice-degree}(c). Multiplying the latter by
$\binom{u-2}l$ (degree $<l+1$, \cref{lem:lattice-degree}(e)), by $s$ and by $u$ (degree $<2$, \cref{lem:lattice-degree}(c)(iii)) gives degree $<r\tm2$, $<r\tm1$ and $<r$ by
\cref{lem:lattice-degree}(c)(ii), and keeps periodicity by \cref{lem:periodicity}(d), as these scalar
factors with $l<q<p$ may be shifted by multiples of $p$ against elements of $A$.

Values. For $y=(x,0)$, $s=0$, $\Lambda(y)=x[i{:=}0]$, and the hypothesis $P(x[i{:=}0])=Q(x[i{:=}0])$
gives $E(x,0)=P(x)$. For $y=(x[i{:=}0],x_i)$, $u=0$ and $\Lambda(y)=x$, so $E(y)=Q(x)$. For $y=(x,x_i-1)$,
$u=x_i$, $s=x_i-1$ and $\Lambda(y)=x-e_i$. By the identity
$t(t-1)\binom{t-2}l=2\binom{l+2}2\binom t{l+2}$ for $t\in\Z$ and $l\in\N$, which follows from
$2\binom t2=t(t-1)$ and $\binom{l+2}2\binom t{l+2}=\binom t2\binom{t-2}l$, the $l$-th
term of the sum equals $\binom{x_i}{l+2}\bigl(w_l\cdot2\binom{l+2}2\bigr)\fdiff{e_i}^{l+2}D(x[i{:=}0])=
\binom{x_i}{l+2}\fdiff{e_i}^{l+2}D(x[i{:=}0])$, so the sum is $D(x)$ by $(*)$, and
$E(x,x_i-1)=P(x)+Q(x-e_i)-P(x[i{:=}0])+D(x)=S(x)$.
\end{proof}

\begin{proposition}\label{prop:tower}
Let $N$ be an $(m+1)$-step nilspace on $X$, $p\in\N$, $p\tau=0$ for every $\tau\in Z_{m+1}(N)$, and let $N$
have periodic lifts $\HPL(p,m)$.
\begin{enumerate}[label=(\alph*)]
\item If $p$ is prime and $\fac Nm$ extends from planes, then $N$ extends from planes.
\item If $\fac Nm$ extends from slabs, then $N$ extends from slabs.
\end{enumerate}
\end{proposition}
% Lean: snocHom, snocHom_apply, snoc_sub_one_eq, Nilspace.extendsFromPlanes_of_factor, Nilspace.extendsFromSlabs_of_factor (B0058/Homogeneity/Tower.lean)

\begin{proof}
(a) Let $n,i,b,b'$ be as in \cref{def:extension-properties}(b). The maps $\pi_m\circ b$, $\pi_m\circ b'$
are $p$-periodic polynomial maps into $\fac Nm$ (\cref{prop:polymaps}, \cref{lem:tower}(a)) that agree
on $\slab((i))$, so the factor gives $c$ on $\Z^{n+1}$ with the three prescribed values for them, and
$\HPL(p,m)$ gives a $p$-periodic polynomial $\Lambda\colon\Z^{n+1}\to X$ with $\pi_m\circ\Lambda=c$. Put
$L_1(x)=(x,0)$, $L_2(x)=(x[i{:=}0],x_i)$, $L_3(x)=(x,x_i-1)$ and $b_0(x)=b(x[i{:=}0])$. Then
$\Lambda\circ L_1\sim_mb$, $\Lambda\circ L_2\sim_mb_0$, $\Lambda\circ L_3\sim_mb'$ pointwise
(\cref{prop:factor}), so
\[
P(x)=\diff(\Lambda(L_1x),b(x)),\quad Q(x)=\diff(\Lambda(L_2x),b_0(x)),\quad S(x)=\diff(\Lambda(L_3x),b'(x))
\]
are $p$-periodic of degree $<m+2$ (\cref{prop:polymaps}, \cref{lem:periodicity}, \cref{lem:tower}(b),
(d)). They agree where the planes meet, $P(x[i{:=}0])=Q(x[i{:=}0])$, $S(x[i{:=}1])=P(x[i{:=}1])$ and
$S(x[i{:=}0])=Q(x[i{:=}{-1}])$, because $L_1$ and $L_2$ agree at $x[i{:=}0]$,
$L_3(x[i{:=}1])=L_1(x[i{:=}1])$, $L_3(x[i{:=}0])=L_2(x[i{:=}{-1}])$, and $b=b'$ on $\slab((i))$. So \cref{prop:three-planes} ($p$ prime, $pZ=0$) gives a $p$-periodic $E\colon\Z^{n+1}\to Z$
of degree $<m+2$ with $E\circ L_1=P$, $E\circ L_2=Q$, $E\circ L_3=S$, and $c'=E+\Lambda$ is polynomial,
$p$-periodic (\cref{lem:tower}(c), (d)) and has the required values by \cref{prop:structure-group}(d).

(b) As in (a), with $c=\pi_m\circ b$ on $\slab((i))$ and $c=\pi_m\circ b'$ on $\slab(l)$, the
differences $P=\diff(\Lambda,b)$ and $Q=\diff(\Lambda,b')$ are $p$-periodic, of degree $<m+2$ on
$\slab((i))$ and on $\slab(l)$ respectively (\cref{lem:tower}), and equal on $\slab(i\mathbin{::}l)$.
\Cref{prop:slab-gluing} with $r=m+1$ gives a $p$-periodic $E\colon\Z^n\to Z$ of degree $<m+2$ with $E=P$
on $\slab((i))$ and $E=Q$ on $\slab(l)$, and $c'=E+\Lambda$ is the required map.
\end{proof}

\subsection{Period differences and the period form}\label{sec:homogeneity-period}

\begin{definition}\label{def:period-form}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$ and $p,n\in\N$. For $f\colon\Z^n\to X$ and
$u,x\in\Z^n$, the \emph{period difference} is
\[
\PD uf(x)=\diff\bigl(f(x),f(x+pu)\bigr)\in Z.
\]
For $s\in\N$, $\PDD(s)$ is the statement: for every $n\in\N$, every polynomial map $f\colon\Z^n\to X$ into
$N$ such that $\pi_m\circ f$ is $p$-periodic, and every $u\in\Z^n$, the map $\PD uf\colon\Z^n\to Z$ has
degree $<s$. For $s\in\N$ and $w=(w_0,\dots,w_s)\in(\Z^n)^{s+1}$, the \emph{period form} of $f$ is
\[
\Phi_f(w)=\idiff{(w_0,\dots,w_{s-1})}\bigl(\PD{w_s}f\bigr)(0)\in Z.
\]
\end{definition}
% Lean: Nilspace.periodDifference, Nilspace.PeriodDifferenceDegreeLT, Nilspace.periodForm (B0058/Homogeneity/Obstruction.lean)

\begin{lemma}\label{lem:period-difference}
Let $N$ be an $(m+1)$-step nilspace on $X$, $p,n\in\N$ and $f\colon\Z^n\to X$.
\begin{enumerate}[label=(\alph*)]
\item If $\pi_m\circ f$ is $p$-periodic, then $f(x)\sim_mf(x+pw)$ for all $x,w\in\Z^n$.
\item If $\pi_m\circ f$ is $p$-periodic, then $\PD{u+u'}f(x)=\PD{u'}f(x+pu)+\PD uf(x)$ for all
  $u,u',x\in\Z^n$.
\item For $l\in\N$, an additive map $L\colon\Z^l\to\Z^n$, $c\in\Z^n$ and $w,y\in\Z^l$,
  $\PD w(f\circ(L\cdot+c))(y)=\PD{Lw}f(Ly+c)$, where $f\circ(L\cdot+c)$ is $z\mapsto f(Lz+c)$.
\item If $f$ is $p$-periodic, then $\PD uf(x)=0$ for all $u,x$.
\item If $f$ is a polynomial map into $N$ and $\pi_m\circ f$ is $p$-periodic, then $\PD uf$ has degree
  $<m+1$ for every $u\in\Z^n$. In particular $\PDD(m+1)$ holds.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.rel_add_prime_smul, Nilspace.periodDifference_add, Nilspace.periodDifference_comp_affine, Nilspace.periodDifference_of_isPeriodic, Nilspace.isPolynomialLT_periodDifference (B0058/Homogeneity/Obstruction.lean)

\begin{proof}
(a) follows from \cref{lem:periodicity} and \cref{prop:factor}, (b) from (a) and the cocycle identity of
\cref{prop:structure-group}(e), (c) from $L(y+pw)+c=(Ly+c)+pLw$, and (d) from $f(x+pu)=f(x)$ and $\diff(z,z)=0$.

(e) By \cref{lem:lattice-degree} it suffices that $\idiff h(\PD uf)(x)=0$ for all $h\in(\Z^n)^{m+1}$ and
$x\in\Z^n$. The $(m+2)$-cubes $c=f\circ\ppd(x,(h,pu))$ and $c'=f\circ\ppd(x,(h,0))$ are vertexwise
$\sim_m$-related by (a), since $\ppd(x,(h,a))(w,t)=\ppd(x,h)(w)+ta$ (\cref{lem:parallelepipeds}). So
$d=\diff(c',c)$ has degree $<m+2$ (\cref{prop:torsor}(d)) and its top Möbius coefficient on
$\nset{m+2}$, which is $\mu(d(\cdot,1))(\nset{m+1})-\mu(d(\cdot,0))(\nset{m+1})$, vanishes
(\cref{lem:mobius-degree}). With $y=\ppd(x,h)(w)$ we have $d(w,0)=\diff(f(y),f(y))=0$ and
$d(w,1)=\PD uf(y)$, so $0=\mu(\PD uf\circ\ppd(x,h))(\nset{m+1})=\idiff h(\PD uf)(x)$ (\cref{def:lattice}).
\end{proof}

\begin{lemma}\label{lem:period-form}
\begin{enumerate}[label=(\alph*)]
\item Let $A$ be an abelian group, $n,s\in\N$ and $F\colon\Z^n\to A$ with $\idiff vF(x)=\idiff vF(0)$ for
  all $v\in(\Z^n)^s$ and $x\in\Z^n$. Then for every $v\in(\Z^n)^s$, $r\in\nset s$ and $a,a'\in\Z^n$,
  \[
  \idiff{v[r:=a+a']}F(0)=\idiff{v[r:=a]}F(0)+\idiff{v[r:=a']}F(0).
  \]
\end{enumerate}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$, $p,s,n\in\N$, and assume $\PDD(s+1)$. Let
$f\colon\Z^n\to X$ be a polynomial map into $N$ with $\pi_m\circ f$ $p$-periodic.
\begin{enumerate}[label=(\alph*),resume]
\item $\idiff v(\PD uf)(x)=\idiff v(\PD uf)(0)$ for all $v\in(\Z^n)^s$ and $u,x\in\Z^n$.
\item $\idiff v(\PD{u+u'}f)(0)=\idiff v(\PD uf)(0)+\idiff v(\PD{u'}f)(0)$ for all $v\in(\Z^n)^s$ and
  $u,u'\in\Z^n$.
\item For $l\in\N$, an additive map $L\colon\Z^l\to\Z^n$, $c\in\Z^n$ and $w\in(\Z^l)^{s+1}$,
  $\Phi_{f\circ(L\cdot+c)}(w)=\Phi_f(Lw)$, where $Lw=(Lw_0,\dots,Lw_s)$.
\item $\Phi_f(w[r{:=}a+a'])=\Phi_f(w[r{:=}a])+\Phi_f(w[r{:=}a'])$ for all $w\in(\Z^n)^{s+1}$,
  $r\in\nset{s+1}$ and $a,a'\in\Z^n$.
\item $\Phi_f(w[r{:=}0])=0$ for all $w\in(\Z^n)^{s+1}$ and $r\in\nset{s+1}$.
\end{enumerate}
Let $N$, $Z$, $p$, $s$, $n$ be as before, without assuming $\PDD(s+1)$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $p$ be prime, $p\tau=0$ for every $\tau\in Z$, $(m+2)\tm p\le s$, and let $f,f'\colon\Z^n\to X$ be
  polynomial maps into $N$ with $\pi_m\circ f=\pi_m\circ f'$ and $\pi_m\circ f$ $p$-periodic. Then
  $\idiff v(\PD u{f'})(x)=\idiff v(\PD uf)(x)$ for all $v\in(\Z^n)^s$ and $u,x\in\Z^n$, and
  $\Phi_{f'}(w)=\Phi_f(w)$ for every $w\in(\Z^n)^{s+1}$.
\item If $f\colon\Z^n\to X$ is any $p$-periodic map, then $\Phi_f(w)=0$ for every $w\in(\Z^n)^{s+1}$.
\end{enumerate}
\end{lemma}
% Lean: iteratedDiff_update_add (B0058/Homogeneity/Obstruction.lean), Nilspace.iteratedDiff_periodDifference_eq, Nilspace.iteratedDiff_periodDifference_add, Nilspace.periodForm_comp_affine, Nilspace.periodForm_update_add, Nilspace.periodForm_update_zero, Nilspace.iteratedDiff_periodDifference_lift, Nilspace.periodForm_lift, Nilspace.periodForm_of_isPeriodic (B0058/Homogeneity/Obstruction.lean)

\begin{proof}
(a) Moving the slot $r$ to the last place by symmetry of iterated differences, each term has the form
$\idiff{v[r:=b]}F(0)=\idiff WF(b)-\idiff WF(0)$ for the remaining $s-1$ directions $W$
(\cref{lem:iterated-diff}), and the hypothesis for $(W,a')$ at $a$ says
$\idiff WF(a+a')-\idiff WF(a)=\idiff WF(a')-\idiff WF(0)$.

(b) $\idiff v(\PD uf)(x)-\idiff v(\PD uf)(0)=\idiff{(v,x)}(\PD uf)(0)$ (\cref{lem:iterated-diff}), which
vanishes as $\PD uf$ has degree $<s+1$ (\cref{lem:lattice-degree}). (c) Apply $\idiff v$ at $0$ to
\cref{lem:period-difference}(b); additivity and translation invariance of $\idiff v$ and (b) remove the
shift by $pu$. (d) is \cref{lem:period-difference}(c) together with (b), which moves the base point
$c$ to $0$. (e) is (c) for $r=s$ and (a) for $F=\PD{w_s}f$, with hypothesis (b), for $r<s$. (f) is (e)
with $a=a'=0$. (h) is \cref{lem:period-difference}(d).

(g) Since $f\sim_mf'$ pointwise (\cref{prop:factor}), $E(x)=\diff(f(x),f'(x))$ has degree $<m+2$
(\cref{lem:tower}(b)). As $f(y)$, $f(y+pu)$, $f'(y)$, $f'(y+pu)$ are $\sim_m$-related
(\cref{lem:period-difference}(a)), the cocycle identity of \cref{prop:structure-group}(e) gives
$\PD u{f'}(y)=\PD uf(y)+E(y+pu)-E(y)$, that is, $\PD u{f'}=\PD uf+\fdiff{pu}E$. By
\cref{lem:newton-torsion}, $\fdiff{pu}E$ has degree $<(m+2)\tm p\le s$, so $\idiff v$ kills it
(\cref{lem:lattice-degree}); this is the first claim, and the second is its case $v=(w_0,\dots,w_{s-1})$,
$u=w_s$, $x=0$.
\end{proof}

\subsection{Periodic lifts}\label{sec:homogeneity-lifts}

In this subsection $e=(e_0,\dots,e_s)$ is the standard basis of $\Z^{s+1}$. By \cref{lem:period-form}
(g) the period form of a polynomial map depends only on its image in the factor, and the next lemma
uses this on three planes of $\Z^{s+2}$ on which an extension from planes prescribes the factor map.

\begin{lemma}\label{lem:one-slab}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$, $p$ a prime with $p\tau=0$ for every $\tau\in Z$,
and $s\in\N$ with $(m+2)\tm p\le s$. Assume $\PDD(s+1)$ and that $\fac Nm$ extends from planes. Let
$f,f'\colon\Z^{s+1}\to X$ be polynomial maps into $N$ with $\pi_m\circ f$ and $\pi_m\circ f'$
$p$-periodic, $i\in\nset{s+1}$, and $\pi_m(f(x))=\pi_m(f'(x))$ for every $x\in\slab((i))$. Then
$\Phi_f(e)=\Phi_{f'}(e)$.
\end{lemma}
% Lean: update_unitVector_self, Nilspace.periodForm_eq_of_slab (B0058/Homogeneity/PeriodicLift.lean)

\begin{proof}
Let $M(x)=x[i{:=}0]$ and let $L_1(x)=(x,0)$, $L_2(x)=(x[i{:=}0],x_i)$, $L_3(x)=(x,x_i)$ be additive
maps $\Z^{s+1}\to\Z^{s+2}$, so that $L_3x+(0,\dots,0,-1)=(x,x_i-1)$. In the coordinates $(x_i,t)$ of a
point $(x,t)$ the images of $L_1$, $L_2$ and $x\mapsto(x,x_i-1)$ are the lines $t=0$, $x_i=0$ and
$t=x_i-1$, and on them we prescribe $\pi_m\circ f$, $\pi_m\circ f\circ M$ and $\pi_m\circ f'$. The
prescriptions agree where two lines meet, at $(x_i,t)=(0,0)$, $(1,0)$ and $(0,-1)$, because
$x[i{:=}1],x[i{:=}0]\in\slab((i))$; this is the hypothesis of the extension from planes. Since $\pi_m\circ f$, $\pi_m\circ f'$ are $p$-periodic
polynomial maps into $\fac Nm$ (\cref{prop:polymaps}), the factor gives a $p$-periodic polynomial map
$c\colon\Z^{s+2}\to X/{\sim_m}$ into $\fac Nm$ with these values on the three lines, and
\cref{prop:lifting} a polynomial $F$ with $\pi_m\circ F=c$.

By \cref{lem:period-form}(d) and (g), applied to $F\circ L_1$ over $\pi_m\circ f$ and to
$x\mapsto F(x,x_i-1)$ over $\pi_m\circ f'$ (polynomial by \cref{prop:polymaps}), $\Phi_f(e)=\Phi_F(L_1e)$
and $\Phi_{f'}(e)=\Phi_F(L_3e)$. In the same way, with $F\circ L_2$ over $\pi_m\circ f\circ M$,
$\Phi_F(L_2e)=\Phi_{f\circ M}(e)=\Phi_f(Me)$, which vanishes by \cref{lem:period-form}(f) because
$Me_i=0$: the map $f\circ M$ does not depend on $x_i$. Finally the three maps send $e_j$, $j\ne i$, to
$(e_j,0)$, while in the coordinates $(x_i,t)$ they send $e_i$ to $(1,0)$, $(0,1)$ and
$(1,1)=(1,0)+(0,1)$; so $L_3e=(L_1e)[i{:=}L_1e_i+L_2e_i]$, $L_2e=(L_1e)[i{:=}L_2e_i]$, and additivity in
the slot $i$ (\cref{lem:period-form}(e)) gives
$\Phi_{f'}(e)=\Phi_F(L_1e)+\Phi_F(L_2e)=\Phi_f(e)$.
\end{proof}

\begin{lemma}\label{lem:slab-list}
Let $N$, $Z$, $p$ and $s$ be as in \cref{lem:one-slab}, assume $\PDD(s+1)$ and that $\fac Nm$ extends
from planes and from slabs. Let
$l$ be a list of elements of $\nset{s+1}$, $i\in\nset{s+1}$, and $f,f'\colon\Z^{s+1}\to X$ polynomial
maps into $N$ with $\pi_m\circ f$ and $\pi_m\circ f'$ $p$-periodic and $\pi_m(f(x))=\pi_m(f'(x))$ for
every $x\in\slab(i\mathbin{::}l)$. Then $\Phi_f(e)=\Phi_{f'}(e)$.
\end{lemma}
% Lean: Nilspace.periodForm_eq_of_slab_list (B0058/Homogeneity/PeriodicLift.lean)

\begin{proof}
Induction on $l$, for all $i$, $f$, $f'$; the empty list is \cref{lem:one-slab}. For $l=j\mathbin{::}l'$,
the extension from slabs gives a $p$-periodic polynomial map $c$ into $\fac Nm$ with $c=\pi_m\circ f$ on
$\slab((i))$ and $c=\pi_m\circ f'$ on $\slab(j\mathbin{::}l')$, with a polynomial lift $F$
(\cref{prop:lifting}). Then $\Phi_f(e)=\Phi_F(e)$ by \cref{lem:one-slab}, and $\Phi_F(e)=\Phi_{f'}(e)$ by
the induction hypothesis for $l'$, $j$, $F$, $f'$.
\end{proof}

\begin{lemma}\label{lem:period-form-zero}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$, $p$ a prime with $p\tau=0$ for every $\tau\in Z$,
and $s\in\N$ with $(m+2)\tm p\le s\le m$. Assume $\PDD(s+1)$, that $N$ is weakly $p$-homogeneous in
dimension $m+1$, and that $\fac Nm$ extends from planes and from slabs. Then $\Phi_f(e)=0$ for every
polynomial map $f\colon\Z^{s+1}\to X$ into $N$ with $\pi_m\circ f$ $p$-periodic.
\end{lemma}
% Lean: Nilspace.periodForm_eq_zero (B0058/Homogeneity/PeriodicLift.lean)

\begin{proof}
The restriction of $f$ to $\cube{s+1}$ is $f\circ\ppd(0,e)$, hence is an $(s+1)$-cube, and $N$ is weakly
$p$-homogeneous in dimension $s+1\le m+1$ (\cref{lem:weak-factor}(b)), so it extends to a morphism
$\varphi\colon\Dg1{(\Zm p)^{s+1}}\to N$. Then $\beta(x)=\varphi(x\bmod p)$ is a $p$-periodic polynomial
map on $\Z^{s+1}$ (\cref{prop:polymaps}), so $\pi_m\circ\beta$ is $p$-periodic (\cref{lem:tower}(a)), and $\beta$ equals $f$ on
$\slab(0\mathbin{::}(1,\dots,s))=\cube{s+1}$. By \cref{lem:slab-list} with $i=0$,
$\Phi_f(e)=\Phi_\beta(e)$, which is $0$ by \cref{lem:period-form}(h).
\end{proof}

\begin{proposition}\label{prop:pdd-descent}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$ and $p$ a prime with $p\tau=0$ for every
$\tau\in Z$. Assume that $N$ is weakly $p$-homogeneous in dimension $m+1$ and that $\fac Nm$ extends
from planes and from slabs.
\begin{enumerate}[label=(\alph*)]
\item If $s\in\N$, $(m+2)\tm p\le s\le m$ and $\PDD(s+1)$ holds, then $\PDD(s)$ holds.
\item $\PDD((m+2)\tm p)$ holds.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.periodDifferenceDegreeLT_of_succ, Nilspace.periodDifferenceDegreeLT_prime (B0058/Homogeneity/PeriodicLift.lean)

\begin{proof}
(a) Let $f\colon\Z^n\to X$ be polynomial with $\pi_m\circ f$ $p$-periodic and $u\in\Z^n$. By
\cref{lem:lattice-degree} and \cref{lem:period-form}(b) it suffices that
$\idiff v(\PD uf)(0)=\Phi_f(w)$ vanishes for $w=(v,u)\in(\Z^n)^{s+1}$. The additive map
$L\colon\Z^{s+1}\to\Z^n$, $t\mapsto\sum_jt_jw_j$, has $Le=w$, and $f\circ L$ is polynomial with
$\pi_m\circ f\circ L$ $p$-periodic (\cref{prop:polymaps}, \cref{lem:periodicity}); so
$\Phi_f(w)=\Phi_{f\circ L}(e)=0$ by \cref{lem:period-form}(d) and \cref{lem:period-form-zero}.

(b) Starting from $\PDD(m+1)$ (\cref{lem:period-difference}(e)), apply (a) for $s=m,m-1,\dots,(m+2)\tm p$,
which is possible as $(m+2)\tm p\le m$ for $p\ge2$.
\end{proof}

\begin{proposition}\label{prop:periodic-lifts}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$ and $p$ a prime with $p\tau=0$ for every
$\tau\in Z$. Assume that $N$ is weakly $p$-homogeneous in dimension $m+1$ and that $\fac Nm$ extends from
planes and from slabs. Then $N$ has periodic lifts $\HPL(p,m)$.
\end{proposition}
% Lean: Nilspace.hasPeriodicLifts (B0058/Homogeneity/PeriodicLift.lean)

\begin{proof}
Let $b\colon\Z^n\to X/{\sim_m}$ be a $p$-periodic polynomial map into $\fac Nm$ and $f$ a polynomial
lift of $b$ (\cref{prop:lifting}). The maps $R_i=\PD{e_i}f$, $i\in\nset n$, have degree $<(m+2)\tm p$
(\cref{prop:pdd-descent}(b)), and \cref{lem:period-difference}(b) for $e_i+e_j$ in both orders gives
$R_j(x+pe_i)+R_i(x)=R_i(x+pe_j)+R_j(x)$, that is, $\fdiff{pe_j}R_i=\fdiff{pe_i}R_j$. By
\cref{prop:divide-period} with $r=m+2$ there is $P\colon\Z^n\to Z$ of degree $<m+2$ with
$\fdiff{pe_i}P=R_i$ for every $i$. Then $g=(-P)+f$ is polynomial (\cref{lem:tower}(c)), lifts $b$
(\cref{prop:structure-group}(c), \cref{prop:factor}), and is $p$-periodic: since $f(x+pe_i)=R_i(x)+f(x)$
(\cref{lem:period-difference}(a), \cref{prop:structure-group}(d)) and $P(x+pe_i)=P(x)+R_i(x)$,
\[
g(x+pe_i)=\bigl(-P(x)-R_i(x)\bigr)+\bigl(R_i(x)+f(x)\bigr)=g(x).
\]
\end{proof}

A polynomial lift of a $p$-periodic map need not be $p$-periodic, even when periodic lifts exist.

\begin{corollary}\label{cor:lift-not-periodic}
Let $p$ be a prime and $N=\Df{\degF{\Zm p}p}$ the degree-$p$ nilspace of $\Zm p$. Then $\Zm p$ is finite, $N$ is
$p$-step and $p$-homogeneous and has periodic lifts $\HPL(p,p\tm1)$, and there is a $p$-periodic polynomial map
$b\colon\Z^1\to(\Zm p)/{\sim_{p-1}}$ into $\fac N{p\tm1}$ such that the map $f\colon\Z^1\to\Zm p$,
$f(x)=\binom{x_0}p\cdot1$, is a polynomial map into $N$ with $\pi_{p-1}(f(x))=b(x)$ and $f(x+pe_0)=f(x)+1$ for every
$x\in\Z^1$; in particular $f$ is not $p$-periodic.
\end{corollary}
% Lean: cor_lift_not_periodic_step, zmod_nsmul_self_eq_zero (P0018Structure/Supplement.lean)

\begin{proof}
$N$ is $p$-step by \cref{lem:degree-nilspace}(c), and $p$-homogeneous by \cref{prop:homog-filtration}(d), as
$p\Zm p=0$ and the level $p+1$ of $\degF{\Zm p}p$ is $0$. Its level $p$ is $\Zm p$, so all points are
$\sim_{p-1}$-related (\cref{prop:filtered-factors}(e)), every map into $\fac N{p\tm1}$ is constant, $\HPL(p,p\tm1)$
holds with constant lifts, and $b$ is constant. The map $f$ has degree $<p+1$ (\cref{lem:lattice-degree}), hence is
polynomial into $N$ (\cref{lem:degree-nilspace}(c)), and $f(x+pe_0)=f(x)+1\ne f(x)$ by \cref{lem:newton-torsion}(d)
with $j=0$ and $z=1$.
\end{proof}

\subsection{Homogeneity in finite step}\label{sec:homogeneity-main}

\begin{proposition}\label{prop:homog-of-lifts}
Let $N$ be an $(m+1)$-step nilspace on $X$, $Z=Z_{m+1}(N)$ and $p$ a prime with $p\tau=0$ for every
$\tau\in Z$. If $N$ has periodic lifts $\HPL(p,m)$ and $\fac Nm$ is $p$-homogeneous, then $N$ is
$p$-homogeneous.
\end{proposition}
% Lean: Nilspace.isHomogeneous_of_hasPeriodicLifts (B0058/Homogeneity/Main.lean)

\begin{proof}
By \cref{prop:polymaps}(f) it suffices that $x\mapsto g(\val x)$, where $\val x=(\val x_0,\dots,\val x_{n-1})$ with $\val x_i$ as in \cref{def:periodic}, is polynomial for every polynomial map
$g\colon\Z^n\to X$ into $N$. As $\fac Nm$ is $p$-homogeneous, $b=\per_p(\pi_m\circ g)$ is a $p$-periodic
polynomial map into $\fac Nm$ (\cref{prop:polymaps}, \cref{lem:periodicity}), and $\HPL(p,m)$ gives a
$p$-periodic polynomial lift $\beta$ of $b$. On the box $B=\{x\in\Z^n:0\le x_i<p\}$ we have $\val x=x$, so
$\beta\sim_mg$ there (\cref{prop:factor}) and $\delta=\diff(\beta,g)$ has degree $<m+2$ on $B$
(\cref{lem:tower}(b)). \Cref{prop:box-extension} ($p$ prime, $pZ=0$) extends $\delta|_B$ to a
$p$-periodic $\Delta\colon\Z^n\to Z$ of degree $<m+2$, and $G=\Delta+\beta$ is a $p$-periodic polynomial
map (\cref{lem:tower}(c), (d)) equal to $g$ on $B$ (\cref{prop:structure-group}(d)). As $\val x\in B$,
$g(\val x)=G(\val x)=G(x)$ by periodicity (\cref{lem:periodicity}), so $x\mapsto g(\val x)$ is the
polynomial map $G$.
\end{proof}

\begin{proposition}\label{prop:homog-of-step}
Let $p$ be a prime. For every $k\in\N$ and every $k$-step nilspace $N$ that is weakly $p$-homogeneous in
dimension $k$, $N$ is $p$-homogeneous, extends from planes and extends from slabs.
\end{proposition}
% Lean: Nilspace.isHomogeneous_extendsFromPlanes_extendsFromSlabs, Nilspace.isHomogeneous_of_isStep (B0058/Homogeneity/Main.lean)

\begin{proof}
Induction on $k$, for all nilspaces at once. For $k=0$, $X$ has at most one point (\cref{lem:zero-step}),
so every map into it is a constant cube (\cref{lem:nilspace-basic}) and all three properties hold
trivially (\cref{prop:polymaps}; take $c$ constant).

Let $k=m+1$. The factor $\fac Nm$ is $m$-step (\cref{prop:factor}) and weakly $p$-homogeneous in
dimension $m$ (\cref{lem:weak-factor}(a), (b)), so by induction it is $p$-homogeneous and extends from
planes and from slabs. By \cref{prop:torsion} $pZ_{m+1}(N)=0$, so $N$ has periodic lifts $\HPL(p,m)$
(\cref{prop:periodic-lifts}), is $p$-homogeneous (\cref{prop:homog-of-lifts}) and extends from planes and
from slabs (\cref{prop:tower}).
\end{proof}

\begin{proof}[Proof of \cref{thm:weak}(a)]
For a weakly $p$-homogeneous nilspace $N$, every factor $\fac Ns$ is $s$-step (\cref{prop:factor}) and
weakly $p$-homogeneous in dimension $s$ (\cref{lem:weak-factor}(a)), hence $p$-homogeneous by
\cref{prop:homog-of-step}, and so $N$ is $p$-homogeneous (\cref{lem:weak-factor}(c)).
\end{proof}

\begin{proof}[Proof of \cref{thm:weak}(b)]
A $p$-homogeneous nilspace is weakly $p$-homogeneous in every dimension by \cref{cor:weak-of-homog},
as $p\ge2$, and the converse in dimension $k$ is \cref{prop:homog-of-step}.
\end{proof}

\section{Filtered abelian groups}\label{sec:filtered}

This section treats the group nilspaces $\Df G$ of filtrations of abelian groups: their cubes,
polynomial maps and factors, the criterion for $p$-homogeneity, and the cyclic models and adapted
bases on which the splitting theorem of \cref{sec:splitting} rests.

We use the following notation in
\cref{sec:filtered,sec:extensions,sec:translations}. For a statement $\Phi$, $[\Phi]$ is $1$ if
$\Phi$ holds and $0$ otherwise. For finite sets $\alpha$ and $\beta$ we identify $\cube{\alpha\sqcup\beta}$
with $\cube\alpha\times\cube\beta$ and write $v=(w,y)$ with $w=v|_\alpha$ and $y=v|_\beta$; in
particular $(\onev,y)$ is the vertex that is $1$ on $\alpha$ and $y$ on $\beta$. For $v\in\cube\iota$,
$i\in\iota$ and $b\in\{0,1\}$, $v[i:=b]$ is the vertex that agrees with $v$ off $i$ and has $i$-th
coordinate $b$. The sign of a vertex is $\sgn(v)=\prod_{i\in\iota}(-1)^{1-v_i}$. For an abelian group
$A$, $z\in A$ and a finite set $\iota$, $[v=\onev]z$ denotes the map $\cube\iota\to A$ that is $z$ at
$\onev$ and $0$ elsewhere. For $p\in\N$ and $m\in\Z$, $\val(m\bmod p)$ is $\val$ of the image of $m$ in
$\Zm p$. A family $G=(G_i)_{i\in\N}$ of subgroups is \emph{antitone} if $G_j\subseteq G_i$ whenever
$i\le j$.

\begin{definition}\label{def:cyclic}
Let $p,k,n\in\N$ and $\ell\in\N^n$. The \emph{cyclic product} is
\[
\Cyc pk\ell=\prod_{i\in\nset n}\Zm{p^{\cexp p{\ell_i}{k+1}}},
\]
and its \emph{cyclic filtration} is the family of subgroups
$\Cyc pk\ell_j=\prod_{i\in\nset n}p^{\cexp p{\ell_i}j}\,\Zm{p^{\cexp p{\ell_i}{k+1}}}$ ($j\in\N$),
where $p^d\,\Zm{p^e}$ is the subgroup generated by the image of $p^d$.
\end{definition}
% Lean: CyclicProduct, cyclicFiltration (B0063/Filtered/Cyclic.lean)

Candela, Gonz\'alez-S\'anchez and Szegedy define nilspaces $\mathcal U_{k,\ell}$ and the class
$\mathcal Q_{p,k}$ of nilspaces isomorphic to products of these, and by their Theorem~1.7 every finite
$p$-homogeneous $k$-step nilspace is the image of a fibration from a member of $\mathcal Q_{p,k}$
\cite[Definition~1.6 and Theorem~1.7, p.~6]{CandelaGonzalezSanchezSzegedy2023}.

\begin{definition}\label{def:prodquot}
Let $G$ and $H$ be families of subgroups of abelian groups $A$ and $B$, and $K$ a subgroup of $A$.
The \emph{product family} $G\times H$ on $A\times B$ has levels $(G\times H)_i=G_i\times H_i$, and the
\emph{quotient family} $G/K$ on $A/K$ has as level $i$ the image of $G_i$ in $A/K$.
\end{definition}
% Lean: prodFiltration (B0063/Filtered/Product.lean), quotientFiltration (B0063/Filtered/Quotient.lean)

\begin{definition}\label{def:adapted}
Let $p,k\in\N$ and let $G$ be a family of subgroups of an abelian group $A$. We say that $G$ \emph{has
an adapted basis} for $(p,k)$ if $G$ is a $p$-homogeneous filtration with $G_{k+1}=0$ and there are
$n\in\N$, $e\in A^n$ and $\ell\in\N^n$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\ell_i\ge1$ and $e_i\in G_{\ell_i}$ for every $i\in\nset n$.
\item Every $a\in A$ equals $\sum_im_ie_i$ for some $m\in\Z^n$.
\item For every $m\in\Z^n$ and $j\in\N$, if $\sum_im_ie_i\in G_j$ then $m_ie_i\in G_j$ for every $i$.
\item For every $i\in\nset n$, $j\le k+1$ and $m\in\Z$, if $me_i\in G_j$ then $p^{\cexp p{\ell_i}j}$
  divides $m$.
\end{enumerate}
\end{definition}
% Lean: HasAdaptedBasis (B0063/Filtered/AdaptedBasis.lean)

\begin{lemma}[Host--Kra cubes]\label{lem:hostkra}
Let $A$ and $B$ be abelian groups, $\iota$ and $\kappa$ finite sets, and $G=(G_i)_{i\in\N}$ a family of
subgroups of $A$.
\begin{enumerate}[label=(\alph*)]
\item A map $c\colon\cube\iota\to A$ is a Host--Kra cube of $G$ if and only if $\mu c(S)\in G_{\card S}$
  for every $S\subseteq\iota$.
\item The map $v\mapsto0$ is a Host--Kra cube of $G$ on $\iota$; if $c$ and $d$ are Host--Kra cubes of
  $G$ on $\iota$, so are $c+d$, $-c$ and $c-d$; a finite sum of Host--Kra cubes of $G$ on $\iota$ is a
  Host--Kra cube of $G$.
\item Every filtration is antitone. Suppose that $G$ is antitone. If $s\in\N$, $f\colon\cube\iota\to\Z$
  has degree $<s+1$ and $g\in G_s$, then $v\mapsto f(v)g$ is a Host--Kra cube of $G$. If $c$ is a
  Host--Kra cube of $G$ on $\iota$ and $\varphi\colon\cube\kappa\to\cube\iota$ is a discrete cube
  morphism, then $c\circ\varphi$ is a Host--Kra cube of $G$ on $\kappa$. If $k\in\N$ and $G_{k+1}=0$,
  every Host--Kra cube of $G$ on $\iota$ has degree $<k+1$.
\item If $G$ is a filtration and $\card\iota\le1$, every map $\cube\iota\to A$ is a Host--Kra cube of
  $G$.
\item If $H=(H_i)_{i\in\N}$ is a family of subgroups of $B$ and $\varphi\colon A\to B$ is a homomorphism
  with $\varphi(G_i)\subseteq H_i$ for every $i$, then $\varphi\circ c$ is a Host--Kra cube of $H$ for
  every Host--Kra cube $c$ of $G$ on $\iota$.
\item Let $S\subseteq\iota$. For $f\colon\cube\iota\to\Z$, $g\in A$ and $m\in\Z$,
  $\mu(v\mapsto f(v)g)(S)=\mu f(S)g$ and $\mu(v\mapsto mf(v))(S)=m\,\mu f(S)$. For a homomorphism
  $\varphi\colon A\to B$ and $f\colon\cube\iota\to A$, $\mu(\varphi\circ f)(S)=\varphi(\mu f(S))$. For
  $T\subseteq\iota$, $\indv T=\onev$ if and only if $T=\iota$. For $z\in A$,
  $\mu([v=\onev]z)(\iota)=z$, and $\mu([v=\onev]z)(S)=0$ if $S\ne\iota$. For $f\colon\cube\iota\to A$
  and $y\in A$, let $f'$ agree with $f$ off $\onev$ and satisfy $f'(\onev)=y$; then $\mu f'(S)=\mu f(S)$
  if $S\ne\iota$, and $\mu f'(\iota)=\mu f(\iota)+(y-f(\onev))$.
\item For finite sets $\alpha$ and $\beta$, $w\in\cube\alpha$ and $y\in\cube\beta$,
  $\sgn(w,y)=\sgn(w)\sgn(y)$, and the map $v\mapsto\prod_{a\in\alpha}v_a$ on $\cube{\alpha\sqcup\beta}$,
  with values in $\Z$, has degree $<\card\alpha+1$. For $n\in\N$, $w\in\cube n$ and $j\in\nset n$ with
  $w_j\ne1$, $\sum_{i\in\nset n}w_i<n$.
\end{enumerate}
\end{lemma}
% Lean: IsFiltration.antitone, vertexSign_sumElim, isDegreeLT_prod_inl, sum_val_lt_of_ne_one, mobius_smul_const, mobius_map, indicatorVertex_eq_one_iff, mobius_univ_single_one, mobius_update_one, mobius_univ_update_one, isHostKraCube_iff, IsHostKraCube.zero, IsHostKraCube.add, IsHostKraCube.neg, IsHostKraCube.sub, IsHostKraCube.sum, IsHostKraCube.smul_const, IsHostKraCube.comp, IsHostKraCube.of_card_le_one, IsHostKraCube.map, IsHostKraCube.isDegreeLT (B0063/Filtered/Basic.lean), mobius_single_one_of_ne (B0063/Filtered/Quotient.lean), mobius_const_mul (B0063/Filtered/Homogeneous.lean)

\begin{proof}
Part (a) is Möbius inversion with uniqueness of the coefficients (\cref{lem:mobius-degree}(c)), and
(b) and (e) follow from (a) by the additivity of $\mu$ (\cref{lem:mobius-degree}(f)) and by (f). In (c), $\mu(v\mapsto f(v)g)(S)=\mu f(S)g$ is
$0$ for $\card S>s$ and lies in $G_s\subseteq G_{\card S}$ otherwise; $c\circ\varphi$ is the sum of the
maps $v\mapsto(\prod_{i\in S}\varphi(v)_i)\mu c(S)$, each of degree $<\card S+1$
(\cref{lem:mobius-degree}(d)); and $\mu c(S)\in G_{k+1}=0$ for $\card S\ge k+1$. Part (d) holds as
$G_0=G_1=A$, (f) is the signed-sum formula of \cref{def:mobius} with $f'=f+[v=\onev](y-f(\onev))$, and
(g) is direct, the degree claim by \cref{lem:mobius-degree}(d).
\end{proof}

\begin{proposition}[the group nilspace]\label{prop:group-nilspace}
Let $G$ be a filtration of an abelian group $A$.
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$ and $c\colon\cube{n+1}\to A$ be such that $w\mapsto c(\ins_i(w))$ is a Host--Kra cube
  of $G$ for every $i\in\nset{n+1}$. Then there is a Host--Kra cube $c'$ of $G$ on $\nset{n+1}$ with
  $c'(v)=c(v)$ for every $v\ne\onev$.
\item $\Df G$ is a nilspace on $A$.
\item For every finite set $\iota$, $\cubes{\Df G}\iota$ is the set of Host--Kra cubes of $G$ on $\iota$.
\item If $k\in\N$ and $G_{k+1}=0$, then $\Df G$ is $k$-step.
\end{enumerate}
\end{proposition}
% Lean: insertNth_comp_succAbove, mem_filtered_iff, exists_filtered_completion, Nilspace.ofFiltration, mem_cubeOn_ofFiltration_iff, isStep_ofFiltration (B0063/Filtered/Basic.lean)

\begin{proof}
In (a), put $c'(\onev)=c(\onev)-\mu c(\nset{n+1})$, so that $\mu c'(\nset{n+1})=0$ and the other
coefficients are those of $c$ (\cref{lem:hostkra}(f)). For $S\ne\nset{n+1}$ and $i\notin S$, $\mu c(S)$ is
a coefficient of the face $w\mapsto c(\ins_i(w))$ composed with a discrete cube morphism
(\cref{lem:mobius-degree}(e)), hence lies in $G_{\card S}$ by \cref{lem:hostkra}(c),(a), and $c'$ is a
Host--Kra cube. Part (b) follows from \cref{lem:hostkra}(c),(d) and part (a), and (c) by relabelling along a
bijection. In (d), two $(k+1)$-cubes that agree off $\onev$ differ by $[v=\onev]z$ with $z\in G_{k+1}=0$
(\cref{lem:hostkra}(b),(f),(a)).
\end{proof}

\begin{lemma}[polynomial maps into group nilspaces]\label{lem:filtered-polymaps}
Let $A$ and $V$ be abelian groups.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $\iota$, $x\in V$, $h\in V^\iota$ and $T\subseteq\iota$,
  $\ppd(x,h)(\indv T)=x+\sum_{i\in T}h_i$.
\item Let $f\colon V\to A$ and $x\in V$. For $m\in\N$ and $h\in V^m$,
  $\mu(f\circ\ppd(x,h))(\nset m)=\cdiff hf(x)$. For a finite set $\iota$, $h\in V^\iota$ and
  $S\subseteq\iota$, $\mu(f\circ\ppd(x,h))(S)=\cdiff{h\circ s^S}f(x)$, where
  $s^S\colon\nset{\card S}\to S$ is a bijection fixed for every finite set $S$.
\item Let $G$ be a filtration of $A$. A map $f\colon V\to A$ is a polynomial map into $\Df G$ if and only
  if $\cdiff hf(x)\in G_m$ for every $m\in\N$, $x\in V$ and $h\in V^m$.
\item Let $G$ be a filtration of $A$, $n,s\in\N$, $f\colon\Z^n\to\Z$ of degree $<s+1$ and $g\in G_s$.
  Then $x\mapsto f(x)g$ is a polynomial map into $\Df G$.
\item Let $G$ be a filtration of $A$. If $f,f'\colon V\to A$ are polynomial maps into $\Df G$, so is
  $f+f'$; a finite sum of polynomial maps $V\to A$ into $\Df G$ is a polynomial map into $\Df G$.
\item For $n\in\N$ and $S\subseteq\nset n$, the map $x\mapsto\prod_{i\in S}x_i$ on $\Z^n$ has degree
  $<\card S+1$.
\end{enumerate}
\end{lemma}
% Lean: parallelepiped_indicatorVertex, mobius_univ_parallelepiped, mobius_parallelepiped_eq_cubeDiff, isPolynomialMap_ofFiltration_iff, isPolynomialMap_smul_const, IsPolynomialMap.add_ofFiltration, IsPolynomialMap.sum_ofFiltration, isPolynomialLT_prod (B0063/Filtered/Morphism.lean)

\begin{proof}
Part (a) holds as $\indv T$ has coordinates $[i\in T]$, and with (a) the top coefficient in (b) is the
sum of \cref{def:cubediff}; the coefficient at $S$ is the top coefficient on the face $\fmap_{S,0}$
(\cref{lem:lattice-degree}(a)), on which $\ppd(x,h)$ restricts to $\ppd(x,h|_S)$
(\cref{lem:parallelepipeds}(b)), and relabelling $S$ along $s^S$ (\cref{lem:mobius-degree}(f) and \cref{lem:parallelepipeds}(a)) reduces to the top coefficient. Part (c) follows from (b), \cref{prop:group-nilspace}(c) and
\cref{lem:hostkra}(a). For (d), $f\circ\ppd(x,h)$ has degree $<s+1$ (\cref{def:lattice}); apply
\cref{lem:hostkra}(c). Part (e) follows from \cref{lem:hostkra}(b). In (f) every coordinate of $\ppd(x,h)$ has degree $<2$
(\cref{lem:parallelepipeds}(e)); apply \cref{lem:mobius-degree}(d).
\end{proof}

For filtrations of finite degree of groups that need not be abelian, Candela, Gonz\'alez-S\'anchez and
Szegedy prove that the group nilspace is $p$-homogeneous if and only if the filtration is
\cite[Theorem~1.4, p.~5, and Theorem~3.8, p.~28]{CandelaGonzalezSanchezSzegedy2023}; for abelian groups
the two directions are \cref{prop:homog-filtration}(d) and \cref{prop:homog-converse}(e).

\begin{proposition}[homogeneous filtrations give homogeneous nilspaces]\label{prop:homog-filtration}
Let $A$ be an abelian group, $G$ a family of subgroups of $A$ and $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $G$ is $p$-homogeneous and $p\ge1$, then $p^da\in G_{s+d(p-1)}$ for all $s,d\in\N$ and
  $a\in G_s$.
\item If $G$ is a $p$-homogeneous filtration and $p\ge2$, then $p^{\cexp ps m}a\in G_m$ for all
  $s,m\in\N$ and $a\in G_s$.
\item If $p$ is prime and $G$ is a $p$-homogeneous filtration, then $\Df G$ is weakly $p$-homogeneous in
  dimension $n$ for every $n\in\N$.
\item If $p$ is prime, $G$ is a $p$-homogeneous filtration, $k\in\N$ and $G_{k+1}=0$, then $\Df G$ is
  $p$-homogeneous.
\end{enumerate}
\end{proposition}
% Lean: IsHomogeneousFiltration.pow_nsmul_mem, IsHomogeneousFiltration.zpow_smul_mem, isWeaklyHomogeneousInDimension_ofFiltration, isHomogeneous_ofFiltration (B0063/Filtered/Criterion.lean)

\begin{proof}
(a) Induction on $d$: if $p^da\in G_{s+d(p-1)}$, homogeneity gives $p^{d+1}a\in
G_{(s+d(p-1)+p)\tm1}=G_{s+(d+1)(p-1)}$. (b) Apply (a) with $d=\cexp psm$; then $m\le s+\cexp psm(p-1)$
by (\ref{id:prodval-c}), and a filtration is antitone.

(c) Let $c$ be an $n$-cube of $\Df G$ and put
$F(x)=\sum_{S\subseteq\nset n}\bigl(\prod_{j\in S}\val x_j\bigr)\mu c(S)$ for $x\in(\Zm p)^n$. Since
$\val v_j=v_j$ for $v\in\cube n$, Möbius inversion (\cref{lem:mobius-degree}(c)) gives $F(v)=c(v)$. It
remains to show that $F$ is a morphism $\Dg1{(\Zm p)^n}\to\Df G$, that is, a polynomial map
(\cref{prop:polymaps}(a)), and by \cref{lem:filtered-polymaps}(c) that $\cdiff hF(x)\in G_m$ for all
$h\in((\Zm p)^n)^m$ and $x$. Cube differences are additive and commute with the homomorphisms
$z\mapsto z\,\mu c(S)$ by (\ref{id:mixed-b}) and (\ref{id:mixed-h}), so $\cdiff hF(x)$ is the sum over $S$ of
$\cdiff h\bigl[y\mapsto\prod_{j\in S}\val y_j\bigr](x)\,\mu c(S)$. This map has $p$-adic degree
$\card S$, so its cube difference is an integer multiple of $p^{\cexp p{\card S}m}$
by (\ref{id:prodval-a}) and (\ref{id:prodval-b}), and $p^{\cexp p{\card S}m}\mu c(S)\in G_m$ by (b), since
$\mu c(S)\in G_{\card S}$ (\cref{lem:hostkra}(a)).

(d) $\Df G$ is $k$-step (\cref{prop:group-nilspace}(d)) and weakly $p$-homogeneous in dimension $k$ by
(c), hence $p$-homogeneous by \cref{thm:weak}(b).
\end{proof}

\begin{proposition}[the converse]\label{prop:homog-converse}
Let $A$ be an abelian group.
\begin{enumerate}[label=(\alph*)]
\item For finite sets $\alpha$ and $\beta$, $\varphi\colon\cube\alpha\to\Z$, $\psi\colon\cube\beta\to\Z$
  and $a\in A$,
  \[
  \mu\bigl((w,y)\mapsto\varphi(w)\psi(y)a\bigr)(\alpha\sqcup\beta)=\mu\varphi(\alpha)\,\mu\psi(\beta)\,a.
  \]
\item For $p\ge2$ and a finite set $\beta$, the map $u\mapsto\prod_{j\in\beta}\val(u_j\bmod p)$ on
  $\cube\beta$ has top Möbius coefficient $\mu(\cdot)(\beta)=1$.
\item For $p\ge2$, the map $w\mapsto\val\bigl((\sum_{j\in\nset p}w_j)\bmod p\bigr)$ on $\cube p$ has top
  Möbius coefficient $-p$.
\item Let $p$ be prime and $G$ a filtration of $A$ such that $\Df G$ is $p$-homogeneous. Then
  $pa\in G_{p+r}$ for every $r\in\N$ and $a\in G_{r+1}$.
\item Let $p$ be prime and $G$ a filtration of $A$ such that $\Df G$ is $p$-homogeneous. Then $G$ is
  $p$-homogeneous.
\end{enumerate}
\end{proposition}
% Lean: mobius_univ_sumElim, mobius_univ_prod_val, mobius_univ_val_card, nsmul_mem_of_isHomogeneous, isHomogeneousFiltration_of_isHomogeneous (B0063/Filtered/Homogeneous.lean)

\begin{proof}
(a) The top Möbius coefficient of a map $f$ is $\sum_v\sgn(v)f(v)$ (\cref{lem:mobius-degree}(f)), and
$\sgn(w,y)=\sgn(w)\sgn(y)$ (\cref{lem:hostkra}(g)), so the sum factorises.
(b) Since $p\ge2$, the map is $u\mapsto[u=\onev]$; apply \cref{lem:hostkra}(f).
(c) For $w\ne\onev$ we have $0\le\sum_jw_j<p$ (\cref{lem:hostkra}(g)), and for $w=\onev$ the sum is $p$,
with residue $0$; so the map is $w\mapsto\sum_jw_j-p[w=\onev]$. The first summand has degree $<2\le p$,
so its top coefficient on $\cube p$ vanishes (\cref{lem:mobius-degree}(d),(e)); the second has top
coefficient $-p$ (\cref{lem:hostkra}(f)).

(d) The map $f(x)=(\prod_{i\in\nset{r+1}}x_i)a$ on $\Z^{r+1}$ is polynomial into $\Df G$
(\cref{lem:filtered-polymaps}(d),(f) with $s=r+1$), hence so is
$F(x)=f(\val(x_0\bmod p),\dots,\val(x_r\bmod p))$ by homogeneity (\cref{prop:polymaps}(f)). Let
$h\colon\nset p\sqcup\nset r\to\Z^{r+1}$ send every element of $\nset p$ to $e_0$ and $i\in\nset r$ to
$e_{i+1}$. Then $F\circ\ppd(0,h)$ is a cube of $\Df G$ (\cref{prop:polymaps}(b)), hence a Host--Kra cube
(\cref{prop:group-nilspace}(c)), and its top Möbius coefficient lies in $G_{p+r}$. At $v=(w,u)$,
\[
F(\ppd(0,h)(w,u))=\Bigl(\val\bigl((\textstyle\sum_jw_j)\bmod p\bigr)\cdot\prod_{i\in\nset r}\val(u_i\bmod p)\Bigr)a,
\]
so by (a), (c) and (b) the top coefficient is $-pa$, and $pa\in G_{p+r}$.

(e) For $a\in G_{r+1}$ this is (d), since $(r+1+p)\tm1=p+r$. For $a\in G_0=G_1$, (d) with $r=0$ gives
$pa\in G_p\subseteq G_{p-1}$.
\end{proof}

\begin{proposition}[factors and isomorphisms]\label{prop:filtered-factors}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $N$ and $M$ be nilspaces on $X$ and $Y$, $\varphi\colon X\to Y$ a morphism $N\to M$, $V$ an
  abelian group and $f\colon V\to X$ a polynomial map into $N$. Then $\varphi\circ f$ is a polynomial map
  into $M$.
\item Let $N$ and $M$ be nilspaces on $X$ and $Y$, $e\colon X\to Y$ a cube isomorphism $N\to M$, and
  $p\ne0$. If $N$ is $p$-homogeneous, so is $M$.
\item Let $p$ be prime, $k\in\N$ and $N$ a $k$-step $p$-homogeneous nilspace. Then $\fac Ns$ is
  $p$-homogeneous for every $s\in\N$.
\item Let $G$ be a family of subgroups of an abelian group $A$, $K$ a subgroup of $A$ and $\iota$ a
  finite set. If $G$ is a filtration, so is $G/K$. If $p\in\N$ and $G$ is $p$-homogeneous, so is $G/K$.
  If $k\in\N$ and $G_{k+1}=0$, then $(G/K)_{k+1}=0$. If $c$ is a Host--Kra cube of $G$ on $\iota$, then
  $v\mapsto c(v)+K$ is a Host--Kra cube of $G/K$. Every Host--Kra cube of $G/K$ on $\iota$ is of the form
  $v\mapsto c'(v)+K$ for a Host--Kra cube $c'$ of $G$.
\item Let $G$ be a filtration of $A$ and $s\in\N$. For $x,y\in A$, $x\sim_sy$ in $\Df G$ if and only if
  $y-x\in G_{s+1}$. Hence $\pi_s(x)\mapsto x+G_{s+1}$ is a well-defined bijection
  $\fac{\Df G}s\to A/G_{s+1}$, and it is a cube isomorphism from $\fac{\Df G}s$ to
  $\Df{G/G_{s+1}}$.
\end{enumerate}
\end{proposition}
% Lean: Nilspace.IsPolynomialMap.comp_isMorphism, Nilspace.isHomogeneous_of_isIsomorphism, Nilspace.IsHomogeneous.factor, IsFiltration.quotient, IsHomogeneousFiltration.quotient, quotientFiltration_eq_bot, IsHostKraCube.mk, IsHostKraCube.exists_lift_quotient, rel_ofFiltration_iff, factorEquivQuotient, factorEquivQuotient_factorMap, isIsomorphism_factorEquivQuotient (B0063/Filtered/Quotient.lean)

\begin{proof}
(a) $\varphi$ maps the cube $f\circ\ppd(x,h)$ to a cube. (b) The criterion of
\cref{prop:polymaps}(f) transfers from $N$ to $M$ by composing with $e^{-1}$ and $e$ and using (a).

(c) $N$ is weakly $p$-homogeneous in dimension $s$ (\cref{cor:weak-of-homog}, as $p\ge2$), hence so is
$\fac Ns$ (\cref{lem:weak-factor}(a)); $\fac Ns$ is $s$-step (\cref{prop:factor}(e)), so it is
$p$-homogeneous by \cref{prop:homog-of-step}.

(d) The quotient map is a surjective homomorphism, which gives the first three claims and, by
\cref{lem:hostkra}(e), the fourth; for the last, lift each Möbius coefficient of a Host--Kra cube of
$G/K$ at $S$ to $G_{\card S}$ (\cref{lem:hostkra}(a)).

(e) The point arrow $\parr xy$ on $\cube{s+1}$ is $x+[v=\onev](y-x)$, with Möbius coefficients $x$ at
$\emptyset$, $y-x$ at $\nset{s+1}$ and $0$ elsewhere, so $x\sim_sy$ if and only if $y-x\in G_{s+1}$
(\cref{lem:hostkra}(a),(f) and \cref{prop:group-nilspace}(c)). The cubes of the factor are the maps
$\pi_s\circ c'$ with $c'$ a cube of $\Df G$ (\cref{def:factor}), which by (d) correspond to the
Host--Kra cubes of $G/G_{s+1}$.
\end{proof}

\begin{proposition}[cyclic models]\label{prop:cyclic}
Let $p,R,d,d'\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $p$ is prime, $d\le R$ and $m\in\Z$, then the image of $m$ in $\Zm{p^R}$ lies in the subgroup
  $p^d\,\Zm{p^R}$ if and only if $p^d$ divides $m$.
\item If $d\le d'$, then $p^{d'}\Zm{p^R}\subseteq p^d\,\Zm{p^R}$. For $N\ge1$, the subgroup of $\Zm N$
  generated by $1$ is $\Zm N$.
\end{enumerate}
Let $k,n\in\N$ and $\ell\in\N^n$.
\begin{enumerate}[label=(\alph*),resume]
\item $\Cyc pk\ell_{k+1}=0$.
\item For $j\in\N$ and $x\in\Cyc pk\ell$, $x\in\Cyc pk\ell_j$ if and only if
  $x_i\in p^{\cexp p{\ell_i}j}\Zm{p^{\cexp p{\ell_i}{k+1}}}$ for every $i\in\nset n$.
\end{enumerate}
Suppose now that $p$ is prime.
\begin{enumerate}[label=(\alph*),resume]
\item If $j\in\N$ and $j\le\ell_i$ for every $i$, then $\Cyc pk\ell_j=\Cyc pk\ell$.
\item If $\ell_i\ge1$ for every $i$, the cyclic filtration $(\Cyc pk\ell_j)_{j\in\N}$ is a filtration.
\item The cyclic filtration is $p$-homogeneous.
\item If $\ell_i\ge1$ for every $i$, the cyclic filtration has an adapted basis for $(p,k)$.
\end{enumerate}
\end{proposition}
% Lean: intCast_mem_zmultiples_pow_iff, zmultiples_pow_le, zmultiples_one_eq_top, mem_cyclicFiltration_iff, cyclicFiltration_eq_top_of_le, isFiltration_cyclicFiltration, cyclicFiltration_eq_bot, isHomogeneousFiltration_cyclicFiltration, hasAdaptedBasis_cyclicFiltration (B0063/Filtered/Cyclic.lean)

\begin{proof}
Parts (a) to (c) are elementary facts on $\Zm{p^R}$ ($p^d$ divides $p^R$, $p^{d'}=p^{d'-d}p^d$,
$x=\val x\cdot1$ and $p^R\,\Zm{p^R}=0$), and (d) is \cref{def:cyclic}. By (\ref{id:prodval-c}), $\cexp p{\ell_i}j$ vanishes for
$j\le\ell_i$ and is monotone in $j$, which gives (e); in (f) the levels $0$ and $1$ are everything by (e), as $\ell_i\ge1$, and the levels decrease by (b) and (d). In (g), for
$x\in\Cyc pk\ell_j$ and $\nu=\cexp p{\ell_i}j$, $j\le\ell_i+\nu(p-1)$ gives
$\cexp p{\ell_i}{j+p-1}\le\nu+1$ by (\ref{id:prodval-c}), so $px_i\in p^{\nu+1}\Zm{p^{\cexp p{\ell_i}{k+1}}}$
lies in level $(j+p)\tm1$ by (b) and (d). In (h), (f), (g) and (c) make the family a $p$-homogeneous filtration that
vanishes at $k+1$, and the unit vectors with the given $\ell$ are an adapted basis: clause (a) of \cref{def:adapted} holds by (d), as $\ell_i\ge1$ and $\cexp p{\ell_i}{\ell_i}=0$, clause (b) as every $a$ is $\sum_i\val(a_i)e_i$, clause (c) coordinatewise by (d), and clause (d) from (a), as
$\cexp p{\ell_i}j\le\cexp p{\ell_i}{k+1}$ for $j\le k+1$.
\end{proof}

\begin{corollary}\label{cor:adapted-coefficients}
Let $p$ be a prime, $k\in\N$ and $G$ a $p$-homogeneous filtration of an abelian group $A$ with $G_{k+1}=0$. Let
$n\in\N$, $e\in A^n$ and $\ell\in\N^n$ satisfy $e_i\in G_{\ell_i}$ for every $i\in\nset n$ and clauses (b), (c) and
(d) of \cref{def:adapted}. Then there is an isomorphism of abelian groups $\Phi\colon\Cyc pk\ell\to A$ with
$\Phi(m)=\sum_{i\in\nset n}\val(m_i)\,e_i$ for every $m$, and $\Phi(\Cyc pk\ell_j)=G_j$ for every $j\in\N$.
\end{corollary}
% Lean: cor_adapted_coefficient_equiv (P0018Structure/Supplement.lean)

\begin{proof}
By \cref{prop:homog-filtration}(b), $p^{\cexp p{\ell_i}{k+1}}e_i\in G_{k+1}=0$, so $\Phi$ is a well-defined
homomorphism. It is surjective by clause (b). If $\Phi(m)=0\in G_{k+1}$, clause (c) gives $\val(m_i)e_i\in G_{k+1}$,
and clause (d) gives that $p^{\cexp p{\ell_i}{k+1}}$ divides $\val(m_i)$, so $m=0$. For $j>k+1$ both levels are
$0$, as $G_j\subseteq G_{k+1}$ and $\cexp p{\ell_i}j\ge\cexp p{\ell_i}{k+1}$ by (\ref{id:prodval-c}) and
\cref{prop:cyclic}(d). Let $j\le k+1$. By \cref{prop:cyclic}(a),(d), $m\in\Cyc pk\ell_j$ if and only if
$p^{\cexp p{\ell_i}j}$ divides $\val(m_i)$ for every $i$. If so, $\val(m_i)e_i\in G_j$ by
\cref{prop:homog-filtration}(b), and $\Phi(m)\in G_j$. Conversely, if $\Phi(m)\in G_j$, clauses (c) and (d) give
that $p^{\cexp p{\ell_i}j}$ divides $\val(m_i)$ for every $i$.
\end{proof}

\begin{corollary}\label{cor:cyclic-single}
Let $p$ be a prime, $k,\ell_0\in\N$ with $\ell_0\le k$, $r=\fl{(k-\ell_0)/(p-1)}+1$, $n=1$ and $\ell=(\ell_0)$.
There is an isomorphism of abelian groups $\varphi\colon\Cyc pk\ell\to\Zm{p^r}$ with
$\varphi(\Cyc pk\ell_i)=\Zm{p^r}$ for $i\le\ell_0$ and
$\varphi(\Cyc pk\ell_i)=p^{\fl{(i-\ell_0-1)/(p-1)}+1}\,\Zm{p^r}$ for $i\ge\ell_0+1$.
\end{corollary}
% Lean: cor_cyclic_single_equiv (P0018Structure/Supplement.lean)

\begin{proof}
By \eqref{eq:ceilexp}, $\cexp p{\ell_0}i=0$ for $i\le\ell_0$ and $\cexp p{\ell_0}i=\fl{(i-\ell_0-1)/(p-1)}+1$
for $i\ge\ell_0+1$, which is $r$ at $i=k+1$; take $\varphi(m)=m_0$ and read the levels off \cref{def:cyclic}.
\end{proof}

For $1\le\ell_0\le k$, these are precisely the group and the levels of the filtered group with which
Candela, Gonz\'alez-S\'anchez and Szegedy define $\mathcal U_{k,\ell_0}$
\cite[Definition~1.6, p.~6]{CandelaGonzalezSanchezSzegedy2023}.

\begin{proposition}[quotients, arrows and products]\label{prop:adapted}
Let $p,k\in\N$, and let $G$ and $H$ be families of subgroups of abelian groups $A$ and $B$.
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a subgroup of $A$, $j\in\N$ and $K\subseteq G_j$. For $x\in A$, $x+K\in(G/K)_j$ if and only
  if $x\in G_j$.
\item If $G$ has an adapted basis for $(p,k)$ and $t\le k$, then $G/G_{t+1}$ has an adapted basis for
  $(p,t)$.
\item Suppose that $G$ is antitone. Let $\alpha$ and $\beta$ be finite sets, $c$ a Host--Kra cube of $G$
  on $\beta$ and $g\in G_{\card\alpha}$. Then $\arr_\alpha(c,c+g)$ is a Host--Kra cube of $G$ on
  $\alpha\sqcup\beta$.
\item For $i\in\N$ and $x\in A\times B$, $x\in(G\times H)_i$ if and only if $x_1\in G_i$ and $x_2\in H_i$.
  If $G$ and $H$ are filtrations, so is $G\times H$; if they are $p$-homogeneous, so is $G\times H$; if
  $G_k=0$ and $H_k=0$, then $(G\times H)_k=0$. For a finite set $\iota$, a map
  $c\colon\cube\iota\to A\times B$ is a Host--Kra cube of $G\times H$ if and only if its components
  $v\mapsto c(v)_1$ and $v\mapsto c(v)_2$ are Host--Kra cubes of $G$ and of $H$. If $G$ and $H$ have
  adapted bases for $(p,k)$, so has $G\times H$.
\end{enumerate}
\end{proposition}
% Lean: mk_mem_quotientFiltration_iff, HasAdaptedBasis.quotient, IsHostKraCube.arrow_add (B0063/Filtered/AdaptedBasis.lean), mem_prodFiltration_iff, IsFiltration.prod, IsHomogeneousFiltration.prod, prodFiltration_eq_bot, isHostKraCube_prod_iff, HasAdaptedBasis.prod (B0063/Filtered/Product.lean)

\begin{proof}
(a) If $x+K=y+K$ with $y\in G_j$, then $x=y+(x-y)$ with $x-y\in K\subseteq G_j$.

(b) By \cref{prop:filtered-factors}(d), $\bar G=G/G_{t+1}$ is a $p$-homogeneous filtration with
$\bar G_{t+1}=0$, and the reduced generators $\bar e_i$ with the same $\ell$ are an adapted basis for
$(p,t)$: each clause of \cref{def:adapted} for $\bar G$ at a level $j$ follows from that clause for $G$ at
level $\min(j,t+1)\le k+1$ by (a), as $\bar G_j=0$ for $j>t+1$.

(c) $\arr_\alpha(c,c+g)(w,y)=c(y)+\bigl(\prod_{a\in\alpha}w_a\bigr)g$; apply \cref{lem:hostkra}(g),(c),(b).

(d) The first claim is \cref{def:prodquot}, the next three follow levelwise, and the criterion for Host--Kra
cubes holds because the Möbius coefficients of the components are the components of the Möbius
coefficients (\cref{lem:hostkra}(f),(a)). For adapted bases, take the generators $(e^1_i,0)$ and $(0,e^2_i)$
with the levels of the two bases; each clause of \cref{def:adapted} then holds componentwise.
\end{proof}

\section{Extensions}\label{sec:extensions}

This section collects the facts on extensions of nilspaces by abelian groups that
\cref{sec:translations,sec:splitting,sec:abelian} use. The two examples that matter are the factor maps
$\pi_m\colon X\to\fac Nm$ of an $(m+1)$-step nilspace (\cref{prop:extension-axioms}(g)) and the arrow
spaces of \cref{sec:translations}.

\begin{definition}\label{def:extension}
Let $W$ and $E$ be sets, $A_0$ an abelian group acting on $E$ (written $(a,x)\mapsto a+x$, with
$0+x=x$ and $(a+b)+x=a+(b+x)$), $N_W$ a nilspace on $W$, $\mathcal S_E$ a cube structure on $E$,
$P\colon E\to W$ and $t\in\N$. Then $P$ is a \emph{degree-$t$ extension} of $N_W$ by $A_0$ with cube
structure $\mathcal S_E$ if the following hold.
\begin{enumerate}[label=(\arabic*)]
\item $P(a+x)=P(x)$ for all $a\in A_0$ and $x\in E$.
\item If $P(x)=P(y)$, then $a+x=y$ for some $a\in A_0$.
\item If $a+x=b+x$, then $a=b$.
\item For $n\in\N$, $c\in\cubes{\mathcal S_E}n$ and $d\colon\cube n\to A_0$ of degree $<t+1$, the map
  $v\mapsto d(v)+c(v)$ lies in $\cubes{\mathcal S_E}n$.
\item For $n\in\N$, $c,c'\in\cubes{\mathcal S_E}n$ and $d\colon\cube n\to A_0$ with $d(v)+c(v)=c'(v)$
  for every $v$, the map $d$ has degree $<t+1$.
\item For every $n\in\N$ and $c\in\cubes{N_W}n$ there is $c'\in\cubes{\mathcal S_E}n$ with
  $P\circ c'=c$.
\item $P\circ c\in\cubes{N_W}n$ for every $n\in\N$ and $c\in\cubes{\mathcal S_E}n$.
\end{enumerate}
For $x,y\in E$, $\adiff(x,y)\in A_0$ is the element chosen by a fixed choice operator from the set
$\{a\in A_0:a+x=y\}$; it lies in this set if the set is non-empty, and is an unspecified element of
$A_0$ otherwise.
\end{definition}
% Lean: IsExtension (B0063/Extension/Basic.lean), actionDifference (B0063/Extension/Lifting.lean)

Throughout, $W$ and $E$ are sets, $A_0$ is an abelian group acting on $E$, $N_W$ is a nilspace on $W$,
$P\colon E\to W$ and $t\in\N$. If $N_E$ is a nilspace on $E$, \enquote{$P$ is a degree-$t$ extension of
$N_W$ by $A_0$ with cube structure $N_E$} refers to the cube structure of $N_E$.

\begin{lemma}[the degree nilspace]\label{lem:degree-nilspace}
Let $A$ be an abelian group and $t\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $t\ge1$, $\degF At$ is a filtration.
\item For a finite set $\iota$, a map $c\colon\cube\iota\to A$ is a Host--Kra cube of $\degF At$ if and
  only if it has degree $<t+1$.
\item Let $t\ge1$. For every finite set $\iota$, $\cubes{\Df{\degF At}}\iota$ is the set of maps
  $\cube\iota\to A$ of degree $<t+1$; for $n\in\N$, the $n$-cubes of $\Df{\degF At}$ are the maps
  $\cube n\to A$ of degree $<t+1$; and $\Df{\degF At}$ is $t$-step.
\item Let $t\ge1$, $\alpha$ and $\beta$ finite sets and $e\colon\cube{\alpha\sqcup\beta}\to A$ such that
  for every $a\in\alpha$ the map $v\mapsto e(v[a:=0])$ has degree $<t+1$. Then there is
  $e'\colon\cube{\alpha\sqcup\beta}\to A$ of degree $<t+1$ with $e'(v)=e(v)$ for every $v=(w,y)$ with
  $w\ne\onev$.
\end{enumerate}
\end{lemma}
% Lean: isFiltration_degreeFiltration, isHostKraCube_degreeFiltration_iff, degreeNilspace, mem_degreeNilspace_cubeOn_iff, mem_degreeNilspace_cube_iff, isStep_degreeNilspace, exists_isDegreeLT_extend (B0063/Extension/Basic.lean)

\begin{proof}
Parts (a) to (c) are the standard description of the group nilspace of degree $t$ on $A$: the condition
of \cref{lem:hostkra}(a) asks $\mu c(S)=0$ exactly for $\card S>t$, which is degree $<t+1$
(\cref{lem:mobius-degree}), and \cref{prop:group-nilspace}(c),(d) give the cubes and the step. For (d),
let $\mathcal H$ be the family, closed under taking subsets, of the sets $T\subseteq\alpha\sqcup\beta$ that
miss some $a\in\alpha$; for such $T$, $e\circ\fproj_T$ is $v\mapsto e(v[a:=0])$ composed with a discrete
cube morphism, hence a cube by (c) (\cref{lem:discrete,lem:nilspace-basic}), and \cref{lem:simplicial}
gives a cube $e'$ equal to $e$ at every $v$ with $\supp v\in\mathcal H$, that is, with $w\ne\onev$.
\end{proof}

\begin{proposition}[consequences of the extension axioms]\label{prop:extension-axioms}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $P$ be a degree-$t$ extension of $N_W$ by $A_0$ with cube structure $\mathcal S_E$. If $I$ is a
  set and $c,c'\colon I\to E$ satisfy $P\circ c=P\circ c'$, there is $d\colon I\to A_0$ with
  $d(v)+c(v)=c'(v)$ for every $v$. The map $P$ is surjective. If $N_{W'}$ is a nilspace on a set $W'$
  and $e\colon W\to W'$ a cube isomorphism $N_W\to N_{W'}$, then $e\circ P$ is a degree-$t$ extension of
  $N_{W'}$ by $A_0$ with cube structure $\mathcal S_E$.
\item Let $P$ be a degree-$t$ extension of $N_W$ by $A_0$ with cube structure $\mathcal S_E$, where
  $t\ge1$ and $c\circ\varphi\in\cubes{\mathcal S_E}m$ for all $m,n\in\N$, every discrete cube morphism
  $\varphi\colon\cube m\to\cube n$ and every $c\in\cubes{\mathcal S_E}n$. Then for every $n\in\N$ and
  every $l\colon\cube{n+1}\to E$ with $(w\mapsto l(\ins_i(w)))\in\cubes{\mathcal S_E}n$ for every
  $i\in\nset{n+1}$ there is $c'\in\cubes{\mathcal S_E}{n+1}$ with $c'(v)=l(v)$ for every $v\ne\onev$. If
  moreover every map $\cube1\to E$ lies in $\cubes{\mathcal S_E}1$, then $\mathcal S_E$ is a nilspace on
  $E$.
\end{enumerate}
In (c) to (f), $N_E$ is a nilspace on $E$, $P$ is a degree-$t$ extension of $N_W$ by $A_0$ with cube
structure $N_E$, and $\iota$ is a finite set.
\begin{enumerate}[label=(\alph*),resume]
\item If $k\in\N$, $N_W$ is $k$-step and $t\le k$, then $N_E$ is $k$-step.
\item The axioms (4) to (7) of \cref{def:extension} hold for cubes on $\iota$: if
  $c\in\cubes{N_E}\iota$ and $d\colon\cube\iota\to A_0$ has degree $<t+1$, then
  $(v\mapsto d(v)+c(v))\in\cubes{N_E}\iota$; if $c,c'\in\cubes{N_E}\iota$ and
  $d\colon\cube\iota\to A_0$ satisfies $d(v)+c(v)=c'(v)$ for every $v$, then $d$ has degree $<t+1$; for
  every $c\in\cubes{N_W}\iota$ there is $c'\in\cubes{N_E}\iota$ with $P\circ c'=c$; and
  $P\circ c\in\cubes{N_W}\iota$ for every $c\in\cubes{N_E}\iota$.
\item Let $t\ge1$, $x\in E$ and $c\in\cubes{N_W}\iota$ with $c(v)=P(x)$ for every $v\ne\onev$. Then there
  is $c'\in\cubes{N_E}\iota$ with $c'(v)=x$ for every $v\ne\onev$ and $P(c'(\onev))=c(\onev)$.
\item Let $t\ge1$ and $c\colon\cube\iota\to E$. Then $c\in\cubes{N_E}\iota$ if and only if
  $P\circ c\in\cubes{N_W}\iota$ and $(w\mapsto c(\fmap_{T,b}(w)))\in\cubes{N_E}T$ for every
  $T\subseteq\iota$ with $\card T=t+1$ and every $b\in\cube\iota$.
\item Let $N$ be an $(m+1)$-step nilspace on a set $X$, $m\in\N$, and let $Z=Z_{m+1}(N)$ be its structure
  group (\cref{def:structure-group}) with its action on $X$ (\cref{prop:structure-group}). Then
  $\pi_m\colon X\to\fac Nm$ is a degree-$(m+1)$ extension of $\fac Nm$ by $Z$ with cube structure $N$.
\end{enumerate}
\end{proposition}
% Lean: IsExtension.exists_vadd_fun, IsExtension.surjective, IsExtension.comp_isIsomorphism, IsExtension.corner_completion, Nilspace.ofExtension, IsExtension.isStep, IsExtension.vadd_mem_cubeOn, IsExtension.isDegreeLT_of_vadd_cubeOn, IsExtension.exists_lift_cubeOn, IsExtension.map_mem_cubeOn, IsExtension.exists_lift_of_eq, IsExtension.mem_cubeOn_of_faces, isExtension_factorMap (B0063/Extension/Basic.lean), mem_cubeOn_iff_faces (P0018Structure/Corollaries.lean)

\begin{proof}
(a) The map $d$ comes from axiom (2) pointwise, and a point over $w\in W$ from a lift (axiom (6)) of the
constant $0$-cube $w$ (\cref{lem:nilspace-basic}). For $e\circ P$, axiom (2) uses injectivity of $e$, and
(6) and (7) hold because $e$ is a cube isomorphism; the others follow from those for $P$.

(b) and (e) In (b), complete the corner $P\circ l$ in $N_W$ (its faces are cubes by axiom (7)) and lift
the completion to $c_h$ by axiom (6); in (e), lift $c$ to $c_h$ by (d). By axiom (2) there is $d$ with
$d(\onev)=0$ and $d(v)+c_h(v)=l(v)$ for $v\ne\onev$ (in (e), $d(v)+c_h(v)=x$). The faces of $c_h$ are
cubes (in (b) by the hypothesis on composition, since $\ins_i$ is a discrete cube morphism,
\cref{lem:discrete}), so by axiom (5) the faces $d\circ\ins_i$ (in (e), the maps $v\mapsto d(v[i:=0])$)
have degree $<t+1$. Thus $d$ is a corner of $\Df{\degF{A_0}t}$ (\cref{lem:degree-nilspace}(c)); with its
completion $d'$, the map $d'+c_h$ is a cube by axiom (4), and it is the cube sought (in (e),
$P(c_h(\onev))=c(\onev)$ and axiom (1) give the last property). In (b) the last claim follows, since the
composition axiom and ergodicity are assumed.

(c) Two $(k+1)$-cubes of $N_E$ that agree off $\onev$ have the same image under $P$, since $N_W$ is
$k$-step, so they differ by a map $d$ that vanishes off $\onev$ (axiom (3)) and has degree
$<t+1\le k+1$ (axiom (5)). Its top Möbius coefficient on $\cube{k+1}$ is $d(\onev)$
(\cref{lem:hostkra}(f)) and vanishes (\cref{lem:mobius-degree}).

(d) Transport the axioms along a bijection $\iota\to\nset{\card\iota}$ (\cref{lem:nilspace-basic}); degree
$<t+1$ is preserved by relabelling (\cref{lem:mobius-degree}).

(f) Necessity holds by (d), \cref{lem:nilspace-basic}(b) and \cref{lem:discrete}. Conversely, lift $P\circ c$
to $c_h$ by (d) and write $c=d+c_h$ by (a). Every map on a cube of dimension at most $t$ has degree
$<t+1$, and for $\card T=t+1$ the face $d\circ\fmap_{T,b}$ has degree $<t+1$ by the hypothesis and (d);
so $d$ is a cube of the $t$-step nilspace $\Df{\degF{A_0}t}$ (\cref{prop:factor}(m),
\cref{lem:degree-nilspace}(c)), and $c=d+c_h$ is a cube by (d).

(g) Axioms (1) to (3) are \cref{prop:structure-group}; axioms (4) and (5) are \cref{prop:torsor} for maps of degree $<m+2$,
the map $d$ of (5) being $v\mapsto\diff(c(v),c'(v))$; axioms (6) and (7) hold because the $n$-cubes of
$\fac Nm$ are the maps $\pi_m\circ c'$ with $c'\in\cubes Nn$ (\cref{def:factor}).
\end{proof}

\begin{definition}[block derivative and block completion]\label{def:block}
Let $A$ be an abelian group, $\alpha$ and $\beta$ finite sets and $f\colon\cube{\alpha\sqcup\beta}\to A$.
The \emph{block derivative} of $f$ is the map $\bder\alpha f\colon\cube\beta\to A$,
\[
\bder\alpha f(y)=\sum_{w\in\cube\alpha}\sgn(w)\,f(w,y),
\]
and the \emph{block completion} of $f$ is the map $\bc(f)\colon\cube{\alpha\sqcup\beta}\to A$ with
$\bc(f)(\onev,y)=f(\onev,y)-\bder\alpha f(y)$ and $\bc(f)(w,y)=f(w,y)$ for $w\ne\onev$. For
$h\colon\cube\beta\to A$ we write $\chi_\alpha h$ for the map $(w,y)\mapsto[w=\onev]\,h(y)$ on
$\cube{\alpha\sqcup\beta}$.
\end{definition}
% Lean: blockDerivative, blockCompletion, blockCompletion_of_not (B0063/Extension/Block.lean)

\begin{lemma}[block calculus]\label{lem:block}
Let $A$ be an abelian group, $\alpha$ and $\beta$ finite sets, $f\colon\cube{\alpha\sqcup\beta}\to A$,
$h\colon\cube\beta\to A$ and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\mu f(\alpha\sqcup\beta)=\mu(\bder\alpha f)(\beta)$.
\item For $S\subseteq\beta$, $\mu(\bder\alpha f)(S)$ is the top Möbius coefficient of the map
  $u\mapsto f\bigl(u|_\alpha,\fmap_{S,0}(u|_S)\bigr)$ on $\cube{\alpha\sqcup S}$.
\item If $f$ has degree $<r$, then $\bder\alpha f$ has degree $<r\tm\card\alpha$.
\item $\bder\alpha(\chi_\alpha h)=h$.
\item If $\card\alpha\le r$ and $h$ has degree $<r\tm\card\alpha$, then $\chi_\alpha h$ has degree $<r$.
\item If $\chi_\alpha h$ has degree $<r$, then $h$ has degree $<r\tm\card\alpha$.
\item Let $t\ge1$ and $\card\alpha\le t+1$, and suppose that for every $a\in\alpha$ the map
  $v\mapsto f(v[a:=0])$ has degree $<t+1$. Then $\bc(f)$ has degree $<t+1$.
\end{enumerate}
\end{lemma}
% Lean: mobius_univ_eq_mobius_blockDerivative, mobius_blockDerivative, IsDegreeLT.blockDerivative, blockDerivative_ite, IsDegreeLT.ite_block, isDegreeLT_of_ite_block, isDegreeLT_blockCompletion (B0063/Extension/Block.lean)

\begin{proof}
(a) Write the top coefficient as $\sum_v\sgn(v)f(v)$ (\cref{lem:mobius-degree}) with
$\sgn(w,y)=\sgn(w)\sgn(y)$ (\cref{lem:hostkra}(g)) and sum first over $w$. (b) By
\cref{lem:lattice-degree}(a), $\mu(\bder\alpha f)(S)$ is the top coefficient of $\bder\alpha f\circ\fmap_{S,0}$,
which is the block derivative of the map in the statement; apply (a) to that map. (c) For
$\card S\ge r\tm\card\alpha$ that map is $f$ composed with a discrete cube morphism (\cref{lem:discrete}),
so it has degree $<r$ on a cube of dimension at least $r$, and its top coefficient vanishes
(\cref{lem:mobius-degree}). (d) Only $w=\onev$ contributes, and $\sgn(\onev)=1$.
(e) $\chi_\alpha h(w,y)=\bigl(\prod_{a\in\alpha}w_a\bigr)h(y)$ is a product of maps of degrees
$<\card\alpha+1$ and $<r\tm\card\alpha$ (\cref{lem:hostkra}(g), \cref{lem:mobius-degree}), hence of degree
$<r$, as $\card\alpha\le r$. (f) is (c) for $\chi_\alpha h$, with (d).

(g) By \cref{lem:degree-nilspace}(d) there is $f_0$ of degree $<t+1$ with $f_0(w,y)=f(w,y)$ for
$w\ne\onev$. Since $\bder\alpha f-\bder\alpha f_0=(f-f_0)(\onev,\cdot)$, we get
$\bc(f)=f_0+\chi_\alpha(-\bder\alpha f_0)$, and the second summand has degree $<t+1$ by (c) and (e)
with $r=t+1$.
\end{proof}

\needspace{8\baselineskip}
\begin{proposition}[lifting through an extension]\label{prop:extension-lifting}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $x,y\in E$. If $a+x=y$ for some $a\in A_0$, then $\adiff(x,y)+x=y$.
\end{enumerate}
In (b) and (c), $N_E$ is a nilspace on $E$ and $P$ is a degree-$t$ extension of $N_W$ by $A_0$ with cube
structure $N_E$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $x,y,z\in E$ and $a\in A_0$. If $P(x)=P(y)$, then $\adiff(x,y)+x=y$ and
  $\adiff(x,a+y)=a+\adiff(x,y)$. If $a+x=y$, then $\adiff(x,y)=a$. If $P(x)=P(y)=P(z)$, then
  $\adiff(y,z)+\adiff(x,y)=\adiff(x,z)$. If $\iota$ is a finite set and $c,c'\in\cubes{N_E}\iota$
  satisfy $P\circ c=P\circ c'$, then $v\mapsto\adiff(c(v),c'(v))$ has degree $<t+1$.
\item Let $t\ge1$, $n\in\N$ and $b\colon\Z^n\to W$ a polynomial map into $N_W$. Then there is a
  polynomial map $g\colon\Z^n\to E$ into $N_E$ with $P\circ g=b$.
\end{enumerate}
\end{proposition}
% Lean: actionDifference_vadd, IsExtension.vadd_actionDifference, IsExtension.actionDifference_eq, IsExtension.actionDifference_trans, IsExtension.actionDifference_vadd_right, IsExtension.isDegreeLT_actionDifference, extensionCocycle, extensionCocycle_eq_of_cube, extensionCocycle_comp_perm, extensionCocycle_snoc_add, extensionCocycle_vadd, isPolynomialMap_of_extensionCocycle, IsExtension.exists_lift_polynomialMap (B0063/Extension/Lifting.lean)

\begin{proof}
(a) is the property of the choice in \cref{def:extension}. (b) If $P(x)=P(y)$, axiom (2) and (a) give
$\adiff(x,y)+x=y$; each of the identities then says that two elements of $A_0$ move $x$ to the same point,
and they are equal by axiom (3) (with $P(a+y)=P(y)$ by axiom (1)). The last claim is
\cref{prop:extension-axioms}(d) applied to $c$, $c'$ and $v\mapsto\adiff(c(v),c'(v))$.

(c) The proof of \cref{prop:lifting}(b) applies with $P$, $A_0$, $\adiff$, $t$ and (b), \cref{prop:lifting}(a),
\cref{prop:extension-axioms}(a),(d),(f) in place of $\pi_m$, $Z_{m+1}(N)$, $\diff$, $m+1$ and the
properties of the structure group used there: the cocycle is now the top Möbius coefficient of
$v\mapsto\adiff(L(x,h)(v),g(\ppd(x,h)(v)))$ for lifts $L(x,h)\in\cubes{N_E}{\nset{t+1}}$ of
$b\circ\ppd(x,h)$, and \cref{prop:poincare,prop:cocycle-zero} again give $\varphi$ with $\varphi+g_0$
polynomial for a lift $g_0$ of $b$; in step (v), where $N_E$ need not be of finite step,
\cref{prop:extension-axioms}(f) replaces \cref{prop:polymaps}(d), since $P\circ g\circ\ppd(x,h)=b\circ\ppd(x,h)$
is a cube and the $(t+1)$-faces of $g\circ\ppd(x,h)$ are $g$ composed with $(t+1)$-dimensional
parallelepipeds, which are cubes because the cocycle vanishes. Compare Corollary~A.7 of Candela,
Gonz\'alez-S\'anchez and Szegedy \cite[Corollary~A.7, p.~59]{CandelaGonzalezSanchezSzegedy2023}.
\end{proof}

\begin{proposition}[factors and sections]\label{prop:extension-factors}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every nilspace $N$ on a set $X$ and every $s\in\N$, $\pi_s\colon X\to\fac Ns$ is surjective.
\end{enumerate}
In (b) to (h), $N_E$ is a nilspace on $E$, $P$ is a degree-$t$ extension of $N_W$ by $A_0$ with cube
structure $N_E$, and $\pi^E_t$, $\pi^W_t$ are the factor maps of $N_E$ and $N_W$.
\begin{enumerate}[label=(\alph*),resume]
\item If $s\in\N$ and $x\sim_sy$ in $N_E$, then $P(x)\sim_sP(y)$ in $N_W$.
\item If $x\sim_ty$ in $N_E$ and $a\in A_0$, then $a+x\sim_ta+y$.
\item If $x\in E$, $a\in A_0$ and $x\sim_ta+x$, then $a=0$.
\item Let $t\ge1$. If $x\in E$, $w\in W$ and $P(x)\sim_tw$, there is $x'\in E$ with $x\sim_tx'$ and
  $P(x')=w$.
\item Let $t\ge1$, $\iota$ a finite set and $c_1,c_2\in\cubes{N_E}\iota$ with
  $P(c_2(v))\sim_tP(c_1(v))$ for every $v$. Then there is $c_2'\in\cubes{N_E}\iota$ with
  $P\circ c_2'=P\circ c_1$ and $c_2'(v)\sim_tc_2(v)$ for every $v$.
\item The rules $\bar P(\pi^E_t(x))=\pi^W_t(P(x))$ and $a+\pi^E_t(x)=\pi^E_t(a+x)$ define a map
  $\bar P\colon\fac{N_E}t\to\fac{N_W}t$ and an action of $A_0$ on $\fac{N_E}t$. If $t\ge1$, then
  $\bar P$ is a degree-$t$ extension of $\fac{N_W}t$ by $A_0$, with this action, with cube structure
  $\fac{N_E}t$.
\item Let $t\ge1$ and let $\sigma\colon\fac{N_W}t\to\fac{N_E}t$ be a morphism of these nilspaces with
  $\bar P(\sigma(q))=q$ for every $q$. Then there is a morphism $s\colon N_W\to N_E$ with $P(s(w))=w$
  for every $w\in W$.
\end{enumerate}
\end{proposition}
% Lean: factorMap_surjective, IsExtension.rel_map, IsExtension.rel_vadd, IsExtension.eq_zero_of_rel, IsExtension.exists_rel, IsExtension.exists_cube_rel, IsExtension.factorMapOf, IsExtension.factorMapOf_factorMap, IsExtension.factorAction, IsExtension.factor, IsExtension.exists_section_of_factor (B0063/Extension/Factor.lean)

\begin{proof}
(a) $\fac Ns$ is the set of classes of $\sim_s$ (\cref{def:factor}). (b) to (d) are
\cref{prop:extension-axioms}(d) applied to point arrows: $P\circ\parr xy=\parr{P(x)}{P(y)}$;
$\parr{a+x}{a+y}$ is $\parr xy$ moved by the constant map $a$; and $\parr x{a+x}$ is the constant cube $x$
moved by $[v=\onev]a$, whose top coefficient $a$ (\cref{lem:hostkra}(f)) must then vanish
(\cref{lem:mobius-degree}). (e) is \cref{prop:extension-axioms}(e) applied to $x$ and the point arrow
$\parr{P(x)}w$ on $\nset{t+1}$. (f) Move each $c_2(v)$ by (e) to a point $c_2'(v)$ over $P(c_1(v))$; then
$P\circ c_2'=P\circ c_1$ is a cube of $N_W$, the faces of dimension $t+1$ of $c_2'$ are pointwise
$\sim_t$-related to faces of $c_2$, hence cubes (\cref{prop:factor}(l)), and $c_2'$ is a cube by
\cref{prop:extension-axioms}(f).

(g) The rules are well defined by (b) and (c). For axiom (2), if $P(x)\sim_tP(y)$, choose by (e)
$x'\sim_tx$ with $P(x')=P(y)$, and by axiom (2) for $P$ an $a$ with $a+x'=y$; then
$a+\pi^E_t(x)=\pi^E_t(y)$ by (c). Axiom (3) is (d). For axiom (5), lift the two factor cubes to
$c_1,c_2\in\cubes{N_E}n$ (\cref{def:factor}) and let $d(v)+\pi^E_t(c_1(v))=\pi^E_t(c_2(v))$ for every $v$.
Then $d(v)+c_1(v)\sim_tc_2(v)$, so $P(c_2(v))\sim_tP(c_1(v))$ by (b) and axiom (1), and (f) gives
$c_2'\in\cubes{N_E}n$ with $P\circ c_2'=P\circ c_1$ and $c_2'(v)\sim_tc_2(v)$. By
\cref{prop:extension-axioms}(a) there is $d'$ with $d'(v)+c_1(v)=c_2'(v)$; it has degree $<t+1$ by
axiom (5) for $P$, and $d'=d$ because both move $\pi^E_t(c_1(v))$ to $\pi^E_t(c_2(v))$ and the induced
action is free by (d). The other axioms pass to the factors because the
cubes of a factor are the images of cubes (\cref{def:factor}).

(h) By \cref{prop:extension-axioms}(a), axiom (2) for $P$ and axioms (2) and (3) of (g), each $w\in W$ has exactly one
point $s(w)\in E$ with $P(s(w))=w$ and $\pi^E_t(s(w))=\sigma(\pi^W_t(w))$. For a cube $c$ of $N_W$ with a
lift $c_h$, the cubes $\pi^E_t\circ c_h$ and $\sigma\circ\pi^W_t\circ c$ of $\fac{N_E}t$ lie over
$\pi^W_t\circ c$, so they differ by a map $d$ of degree $<t+1$ (axiom (5) of (g)); the cube $d+c_h$
(axiom (4)) has both properties at every vertex, hence equals $s\circ c$.
\end{proof}

\begin{proposition}[periodic lifts and homogeneity of extensions]\label{prop:extension-periodic}
Let $N_E$ be a nilspace on $E$ and $P$ a degree-$t$ extension of $N_W$ by $A_0$ with cube structure
$N_E$.
\begin{enumerate}[label=(\alph*)]
\item If $V$ is an abelian group and $g\colon V\to E$ is a polynomial map into $N_E$, then $P\circ g$ is a
  polynomial map into $N_W$.
\item If $n\in\N$, $\Delta\colon\Z^n\to A_0$ has degree $<t+1$ and $g\colon\Z^n\to E$ is a polynomial map
  into $N_E$, then $x\mapsto\Delta(x)+g(x)$ is a polynomial map into $N_E$.
\item Let $t\ge1$, $p\ne0$, $N_E$ $p$-homogeneous, $n\in\N$ and $b\colon\Z^n\to W$ a $p$-periodic
  polynomial map into $N_W$. Then there is a $p$-periodic polynomial map $g\colon\Z^n\to E$ into $N_E$
  with $P\circ g=b$.
\item Let $p$ be prime, $pa=0$ for every $a\in A_0$, and $N_W$ $p$-homogeneous. Suppose that for every
  $n\in\N$ and every $p$-periodic polynomial map $b\colon\Z^n\to W$ into $N_W$ there is a $p$-periodic
  polynomial map $g\colon\Z^n\to E$ into $N_E$ with $P\circ g=b$. Then $N_E$ is $p$-homogeneous.
\end{enumerate}
\end{proposition}
% Lean: IsExtension.isPolynomialMap_comp, IsExtension.isPolynomialMap_vadd, IsExtension.exists_periodic_lift, IsExtension.isHomogeneous (B0063/Extension/Periodic.lean)

\begin{proof}
(a) is axiom (7), and (b) is \cref{prop:extension-axioms}(d) applied to the cubes $g\circ\ppd(x,h)$, since
$\Delta\circ\ppd(x,h)$ has degree $<t+1$ (\cref{def:lattice}). (c) Lift $b$ to a polynomial map $g$
(\cref{prop:extension-lifting}(c)); its periodisation $\per_pg$ is polynomial by $p$-homogeneity
(\cref{prop:polymaps}), $p$-periodic, and lies over $\per_pb=b$ (\cref{lem:periodicity}).

(d) By \cref{prop:polymaps} it suffices to show that $\per_pg$ is polynomial for every polynomial map
$g\colon\Z^n\to E$. By (a), homogeneity of $N_W$ and the hypothesis, the $p$-periodic polynomial map
$\per_p(P\circ g)$ has a $p$-periodic polynomial lift $\beta$. On the box $B=\{x\in\Z^n:0\le x_i<p\text{
for every }i\}$, $\beta$ and $g$ lie over the same map, and $\eta(x)=\adiff(\beta(x),g(x))$ has degree
$<t+1$ there, since on every parallelepiped inside $B$ the maps $\beta\circ\ppd(x,h)$ and
$g\circ\ppd(x,h)$ are cubes over the same map (\cref{prop:extension-lifting}(b)). By
\cref{prop:box-extension} there is a $p$-periodic $\Delta\colon\Z^n\to A_0$ of degree $<t+1$ equal to
$\eta$ on $B$. Then $\Delta+\beta$ is $p$-periodic and equal to $g$ on $B$
(\cref{prop:extension-lifting}(b)), hence equal to $\per_pg$ (\cref{lem:periodicity}), and it is
polynomial by (b).
\end{proof}

\begin{definition}[pullback]\label{def:pullback}
Let $W$, $W'$ and $X$ be sets, $b\colon W\to W'$ and $\pi\colon X\to W'$. The \emph{pullback} is the set
$W\times_{W'}X=\{(w,x)\in W\times X:b(w)=\pi(x)\}$. If $N_W$ and $N_X$ are nilspaces on $W$ and $X$, the
\emph{pullback cube structure} on $W\times_{W'}X$ has as $n$-cubes the maps $c$ such that
$v\mapsto c(v)_1$ is an $n$-cube of $N_W$ and $v\mapsto c(v)_2$ is an $n$-cube of $N_X$. If $\pi$ is a
degree-$t$ extension of a nilspace $N_{W'}$ by $A_0$ with cube structure $N_X$, then $A_0$ acts on
$W\times_{W'}X$ by $a+(w,x)=(w,a+x)$, which lies in $W\times_{W'}X$ by axiom (1).
\end{definition}
% Lean: Pullback, pullbackAction, pullbackCubes (B0063/Extension/Pullback.lean)

\begin{proposition}[pullback]\label{prop:pullback}
Let $N_W$, $N_{W'}$ and $N_X$ be nilspaces on sets $W$, $W'$ and $X$, $b\colon W\to W'$ a morphism
$N_W\to N_{W'}$, and $\pi\colon X\to W'$ a degree-$t$ extension of $N_{W'}$ by $A_0$ with cube
structure $N_X$.
\begin{enumerate}[label=(\alph*)]
\item The projection $(w,x)\mapsto w$ is a degree-$t$ extension of $N_W$ by $A_0$ with the pullback
  cube structure.
\item If $t\ge1$, the pullback cube structure is a nilspace on $W\times_{W'}X$.
\item If $t\ge1$, $V$ is an abelian group and $f\colon V\to W\times_{W'}X$, then $f$ is a polynomial map
  into the nilspace of (b) if and only if $x\mapsto f(x)_1$ is a polynomial map into $N_W$ and
  $x\mapsto f(x)_2$ is a polynomial map into $N_X$.
\item If $t\ge1$, $p\ne0$, and $N_W$ and $N_X$ are $p$-homogeneous, the nilspace of (b) is
  $p$-homogeneous.
\end{enumerate}
\end{proposition}
% Lean: isExtension_pullback, pullbackNilspace, isPolynomialMap_pullbackNilspace_iff, isHomogeneous_pullbackNilspace (B0063/Extension/Pullback.lean)

\begin{proof}
(a) The axioms follow from those for $\pi$ in the second component; for axiom (6), lift $b\circ c$ through
$\pi$ and pair the lift with $c$. (b) follows from (a) and \cref{prop:extension-axioms}(b), since
composition with discrete cube morphisms and ergodicity hold componentwise. (c) Both conditions say that
the components of every $f\circ\ppd(x,h)$ are cubes, and (d) follows from (c) and \cref{prop:polymaps}.
\end{proof}

\section{Translations of prescribed height}\label{sec:translations}

The splitting theorem of \cref{sec:splitting} builds a section of an extension of a group nilspace
$\Df G$ from one permutation of the total space for each generator of an adapted basis. This section treats translations of
prescribed height (\cref{def:translation}) and their powers, the morphism $\Df G\to N$ built from such
permutations, and the arrow space, an extension of $\Df G$ of lower degree whose sections yield the
permutations. The arrow space is a form of the translation bundles of Candela \cite[Lemma~3.3.38 and
Proposition~3.3.39, pp.~56--57]{Candela2017}, where a translation of $F_{k-1}(X)$ lifts when the
associated extension splits. The notation is that of \cref{sec:filtered}, and for $\sigma\colon X\to X$ and a cube $c$ we write
$\sigma\circ c$ for $v\mapsto\sigma(c(v))$.

\begin{lemma}[translations of prescribed height]\label{lem:height}
Let $N$ be a nilspace on a set $X$ and $i\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $\sigma\colon X\to X$ be a translation of height $i$ and $\beta$ a finite set. For every
  $c\in\cubes N\beta$, $\arr_{\nset i}(c,\sigma\circ c)\in\cubes N{\nset i\sqcup\beta}$ and
  $\sigma\circ c\in\cubes N\beta$. For a finite set $\gamma$ with $\card\gamma\le i$ and
  $c\in\cubes N\beta$, $\arr_\gamma(c,\sigma\circ c)\in\cubes N{\gamma\sqcup\beta}$. For a finite set
  $\iota$, $c\in\cubes N\iota$ and $S\subseteq\iota$ with $\card S\le i$, the map that sends $v$ to
  $\sigma(c(v))$ if $S\subseteq\supp v$ and to $c(v)$ otherwise lies in $\cubes N\iota$.
\item If $\sigma$ is a translation of height $i$ and $j\le i$, then $\sigma$ is a translation of height
  $j$. If $\sigma$ and $\sigma'$ are translations of height $i$, so is $\sigma\circ\sigma'$.
\item The identity of $X$ is a translation of height $j$ for every $j\in\N$.
\item Let $X$ be finite and $\sigma$ a permutation of $X$ that is a translation of height $i$. Then
  $\sigma^n$ is a translation of height $i$ for every $n\in\N$ and for every $n\in\Z$.
\item If $k\in\N$, $N$ is $k$-step and $\sigma\colon X\to X$ is a translation of height $k+1$, then
  $\sigma(x)=x$ for every $x\in X$.
\item If $m\in\N$, $N$ is $(m+1)$-step and $\tau$ lies in its structure group
  (\cref{def:structure-group}), then $x\mapsto\tau+x$ is a translation of height $m+1$.
\end{enumerate}
\end{lemma}
% Lean: Nilspace.IsTranslationOfHeight.arrow_mem, Nilspace.IsTranslationOfHeight.arrow_mem_of_card_le, Nilspace.IsTranslationOfHeight.ite_mem, Nilspace.IsTranslationOfHeight.mem_cubeOn, Nilspace.IsTranslationOfHeight.mono, Nilspace.IsTranslationOfHeight.comp, Nilspace.isTranslationOfHeight_id, Nilspace.IsTranslationOfHeight.pow, Nilspace.IsTranslationOfHeight.zpow, Nilspace.IsTranslationOfHeight.eq_of_isStep, Nilspace.isTranslationOfHeight_vadd (B0063/Translation/Basic.lean)

\begin{proof}
(a) The first claim is \cref{def:translation} after relabelling $\beta$ (\cref{lem:nilspace-basic}),
$\sigma\circ c$ being the face where the block $\nset i$ is $\onev$. The second follows by composing with
the discrete cube morphism (\cref{lem:discrete}) that maps $\gamma$ injectively into $\nset i$, is $1$
elsewhere on $\nset i$ and the identity on $\beta$; the third, writing $\iota=S\sqcup(\iota\setminus S)$,
replaces the face $f=c(\onev,\cdot)$ by $\sigma\circ f$ along the arrow of the second claim
(\cref{lem:arrows}(c)).

(b) The first claim is (a) with $\gamma=\nset j$; for the second, \cref{lem:arrows}(a) composes the
arrows from $c$ to $\sigma'\circ c$ and on to $\sigma\circ\sigma'\circ c$. (c) $\arr_{\nset j}(c,c)$ is
$c$ composed with $(w,y)\mapsto y$. (d) Induction with (b), (c); for $n\in\Z$ take the residue of $n$
modulo the order of $\sigma$.

(e) The point arrows $\parr x{\sigma(x)}$ and $\parr xx$ on $\nset{k+1}$ are cubes
(\cref{def:translation}, \cref{prop:factor}(h),(i)) that agree off $\onev$, so they are equal as $N$ is
$k$-step (\cref{lem:nilspace-basic}).

(f) This is \cref{prop:torsor}(a) with $\alpha=\nset{m+1}$ and $\beta=\nset n$
(\cref{lem:nilspace-basic}(b)).
\end{proof}

\begin{proposition}[powers of translations]\label{prop:height-powers}
Let $N$ be a nilspace on a finite set $X$ and $\sigma$ a permutation of $X$.
\begin{enumerate}[label=(\alph*)]
\item Let $\iota$ be a finite set, $c\in\cubes N\iota$ and $m\colon\mathcal P(\iota)\to\Z$ such that
  $\sigma^{m(S)}$ is a translation of height $\card S$ for every $S\subseteq\iota$. Then
  $v\mapsto\sigma^{\ms_m(v)}(c(v))$ lies in $\cubes N\iota$.
\item Let $i\in\N$ and let $\sigma$ be a translation of height $i$. Let $V$ be an abelian group,
  $F\colon V\to X$ a polynomial map into $N$ and $e\colon V\to\Z$ such that $e\circ\ppd(x,h)$ has
  degree $<i+1$ for every $m\in\N$, $x\in V$ and $h\in V^m$. Then $x\mapsto\sigma^{e(x)}(F(x))$ is a
  polynomial map into $N$.
\end{enumerate}
In (c) to (f), $k\in\N$, $p$ is a prime, and $N$ is $k$-step and $p$-homogeneous.
\begin{enumerate}[label=(\alph*),resume]
\item If $i\in\N$ and $\sigma$ is a translation of height $i+1$, then $\sigma^p$ is a translation of
  height $i+p$.
\item If $\ell\ge1$ and $\sigma$ is a translation of height $\ell$, then $\sigma^{p^e}$ is a translation of
  height $\ell+e(p-1)$ for every $e\in\N$.
\item If $\ell\ge1$, $\sigma$ is a translation of height $\ell$, $j\in\N$, $n\in\Z$ and $p^{\cexp p\ell j}$
  divides $n$, then $\sigma^n$ is a translation of height $j$.
\item If $\ell\ge1$, $\sigma$ is a translation of height $\ell$, $n\in\Z$ and $p^{\cexp p\ell{k+1}}$
  divides $n$, then $\sigma^n$ is the identity.
\end{enumerate}
\end{proposition}
% Lean: isDegreeLT_two_parallelepiped_apply_fintype, val_natCast_fin_two, Nilspace.zpow_monomialSum_mem, Nilspace.isPolynomialMap_zpow, Nilspace.isPolynomialMap_periodize_fintype, Nilspace.arrow_mem_of_equiv, Nilspace.IsTranslationOfHeight.pow_prime, Nilspace.IsTranslationOfHeight.pow_prime_pow, Nilspace.IsTranslationOfHeight.zpow_of_dvd, Nilspace.IsTranslationOfHeight.zpow_eq_one (B0063/Translation/Power.lean)

Part (c) is the case of finite nilspaces of Proposition~3.11 of Candela, Gonz\'alez-S\'anchez and Szegedy,
which states that the filtration of the translation group of a $p$-homogeneous nilspace by height is
$p$-homogeneous
\cite[Proposition~3.11, p.~30]{CandelaGonzalezSanchezSzegedy2023}; parts (d) to (f) and
\cref{cor:translation-order} are the resulting bounds on exponents.

\begin{proof}
(a) Apply \cref{lem:height}(a), third claim, to the translations $\sigma^{m(S)}$ of height $\card S$, one
subset $S\subseteq\iota$ at a time; after all subsets the exponent at $v$ is
$\sum_{S\subseteq\supp v}m(S)=\ms_m(v)$.

(b) Let $q=\mu(e\circ\ppd(x,h))$. By \cref{lem:mobius-degree}, $\ms_q=e\circ\ppd(x,h)$ and $q(S)=0$ for
$\card S>i$, so $\sigma^{q(S)}$ is a translation of height $\card S$ for every $S$
(\cref{lem:height}(b),(c),(d)). Apply (a) to the cube $F\circ\ppd(x,h)$.

(c) We show that $\arr_{\nset{i+p}}(d,\sigma^{-p}\circ d)$ is a cube for every $m$-cube $d$. Applied to
the cube $\sigma^p\circ d$ (\cref{lem:height}(a),(d)) this says that $\arr_{\nset{i+p}}(\sigma^p\circ d,d)$
is a cube, and since $\nset{i+p}\ne\emptyset$, \cref{lem:arrows}(d) reverses the arrow.

Extend $d$ to a polynomial map $D\colon\Z^m\to X$ (\cref{thm:extension-cubes}). On $\Z^\kappa$ with
$\kappa=(\nset i\sqcup\{*\})\sqcup\nset m$ and $z=(z',z_*,z'')$, put $E(z)=(\prod_{j\in\nset i}z'_j)z_*$;
each coordinate has degree $<2$ along a parallelepiped, so $E\circ\ppd(x,h)$ has degree $<i+2$
(\cref{lem:mobius-degree}). By (b) for $\sigma$ of height $i+1$, $F_0(z)=\sigma^{E(z)}(D(z''))$ is
polynomial; by $p$-homogeneity so is $F_1(z)=F_0((\val(z_c\bmod p))_{c\in\kappa})$ (\cref{prop:polymaps},
after relabelling $\kappa$ by $\nset{\card\kappa}$); by (b) with the exponent $-E$, so is
$F_2(z)=\sigma^{-E(z)}(F_1(z))$. Compose $F_2$ with the parallelepiped with base $0$ whose directions,
indexed by $(\nset i\sqcup\nset p)\sqcup\nset m$, are the unit vectors at $j\in\nset i$, $p$ copies of the
unit vector at $*$, and the unit vectors at $l\in\nset m$. Since $\val(b\bmod p)=b$ for $b\in\{0,1\}$, its
value at the vertex $(u,w,y)$ is
\[
\sigma^{-UW+U\val(W\bmod p)}(d(y)),\qquad U=\prod_{j\in\nset i}u_j,\quad W=\sum_{q\in\nset p}w_q.
\]
The exponent is $-p$ if $(u,w)=\onev$, and $0$ otherwise, because then $U=0$, or $U=1$ and $0\le W<p$
(\cref{lem:hostkra}(g)). So this cube is $\arr_{\nset i\sqcup\nset p}(d,\sigma^{-p}\circ d)$; relabel
$\nset i\sqcup\nset p$ as $\nset{i+p}$.

(d) Induction on $e$ with (c), writing $\ell+e(p-1)=i+1$, which is possible as $\ell\ge1$.

(e) Write $n=q\,p^{\cexp p\ell j}$. By (d) and \cref{lem:height}(d), $\sigma^n$ is a translation of height
$\ell+\cexp p\ell j(p-1)$, which is at least $j$ (by (\ref{id:prodval-c})); apply \cref{lem:height}(b).

(f) By (e) with $j=k+1$ and \cref{lem:height}(e).
\end{proof}

\begin{corollary}\label{cor:translation-order}
Let $X$ be a finite set, $k\in\N$, $N$ a $k$-step nilspace on $X$, $p$ a prime with $N$
$p$-homogeneous, $\ell\ge1$, and $\sigma$ a permutation of $X$ that is a translation of height $\ell$.
Then the order of $\sigma$ divides $p^{\cexp p\ell{k+1}}$.
\end{corollary}
% Lean: cor_translation_order (P0018Structure/Corollaries.lean)

\begin{proof}
\Cref{prop:height-powers}(f) with $n=p^{\cexp p\ell{k+1}}$.
\end{proof}

For $\ell\in\N$ we write $(\ell)$ for the tuple with $n=1$ and $\ell_0=\ell$ in \cref{def:cyclic}, and $1$ for the
element of $\Cyc pk{(\ell)}$ whose coordinate is $1$.

\begin{corollary}\label{cor:cyclic-sharp}
Let $p$ be a prime and $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Every $a\in\Cyc pk{(1)}$ satisfies $p^{\fl{(k+p-2)/(p-1)}}a=0$, and $1$ has additive order
  $p^{\fl{(k+p-2)/(p-1)}}$.
\item Let $\ell\ge1$ and let $G$ be the cyclic filtration of $\Cyc pk{(\ell)}$. Then $\Cyc pk{(\ell)}$ is finite,
  $\Df G$ is $k$-step and $p$-homogeneous, and the permutation $x\mapsto x+1$ is a translation of height $\ell$ of
  $\Df G$ whose order is $p^{\cexp p\ell{k+1}}$.
\end{enumerate}
\end{corollary}
% Lean: cor_cyclic_exponent_sharp, zmod_nsmul_self_eq_zero, cyclicProduct_single_nsmul_eq_zero, dvd_of_cyclicProduct_single_nsmul_eq_zero, addRight_pow_apply, cor_translation_order_sharp (P0018Structure/Supplement.lean)

\begin{proof}
Here $\Cyc pk{(\ell)}=\Zm{p^{\cexp p\ell{k+1}}}$, and (a) is the case $\ell=1$, as
$\cexp p1{k+1}=\fl{(k+p-2)/(p-1)}$ by \eqref{eq:ceilexp}. (b) By \cref{prop:cyclic}(c),(f),(g) the cyclic
filtration is $p$-homogeneous with $G_{k+1}=0$, so $\Df G$ is $k$-step and $p$-homogeneous
(\cref{prop:group-nilspace}, \cref{prop:homog-filtration}(d)); as $\cexp p\ell\ell=0$, $1\in G_\ell$, so
$x\mapsto x+1$ has height $\ell$ (\cref{prop:adapted}(c)), and its order is the additive order of $1$.
\end{proof}

\begin{proposition}[sections from translations]\label{prop:sections-translations}
Let $Y$ be a finite set, $k\in\N$, $p$ a prime and $N$ a $k$-step $p$-homogeneous nilspace on $Y$. Let
$G$ be a filtration of an abelian group $A$, $n\in\N$, $e\in A^n$ and $\ell\in\N^n$ with $\ell_i\ge1$ for
every $i$, satisfying clauses (b), (c) and (d) of \cref{def:adapted} (with this $k$). Let $P\colon Y\to A$
be a map, $y_0\in Y$ with $P(y_0)=0$, and $\beta_0,\dots,\beta_{n-1}$ permutations of $Y$ such that
$\beta_i$ is a translation of height $\ell_i$ and $P(\beta_i(y))=P(y)+e_i$ for every $i$ and $y$. Then
there is a morphism $s\colon\Df G\to N$ with $P(s(a))=a$ for every $a\in A$.
\end{proposition}
% Lean: prodZpow, prodZpow_zero, prodZpow_succ, prodZpow_congr, map_zpow_apply, map_prodZpow_apply, Nilspace.prodZpow_mem, Nilspace.exists_morphism_of_translations (B0063/Translation/Orbit.lean)

\begin{proof}
For $E\in\Z^n$ put $\beta^E=\beta_0^{E_0}\circ\dots\circ\beta_{n-1}^{E_{n-1}}$. By induction on the
exponents and on $n$, $P(\beta^E(y))=P(y)+\sum_iE_ie_i$; by induction on $n$ with
\cref{prop:height-powers}(a), if $c\in\cubes N\iota$ and $M_i\colon\mathcal P(\iota)\to\Z$ are such that
$\beta_i^{M_i(S)}$ is a translation of height $\card S$ for all $i$ and $S$, then
$v\mapsto\beta^{(\ms_{M_i}(v))_i}(c(v))$ lies in $\cubes N\iota$. The permutations need not commute: the
order of the factors is fixed once.

If $\sum_iE_ie_i=\sum_iE'_ie_i$, then every $(E_i-E'_i)e_i$ lies in $G_{k+1}$ by clause (c), so
$p^{\cexp p{\ell_i}{k+1}}$ divides $E_i-E'_i$ by clause (d), and $\beta_i^{E_i}=\beta_i^{E'_i}$ by
\cref{prop:height-powers}(f); hence $\beta^E=\beta^{E'}$. By clause (b) choose $m(a)\in\Z^n$ with
$a=\sum_im(a)_ie_i$, and put $s(a)=\beta^{m(a)}(y_0)$, so that $P(s(a))=a$ and
$s(\sum_iE_ie_i)=\beta^E(y_0)$ for every $E$.

Let $c$ be a cube of $\Df G$ on $\iota$, $q=\mu c$, so that $q(S)\in G_{\card S}$
(\cref{lem:hostkra}(a)), and $M_i(S)=m(q(S))_i$. Möbius inversion gives $c(v)=\sum_i\ms_{M_i}(v)e_i$, and
clause (c) gives $M_i(S)e_i\in G_{\card S}$. If $\card S\le k+1$, clause (d) and
\cref{prop:height-powers}(e) make $\beta_i^{M_i(S)}$ a translation of height $\card S$; otherwise
$M_i(S)e_i\in G_{k+1}$ and $\beta_i^{M_i(S)}$ is the identity (\cref{prop:height-powers}(f)), which has
every height (\cref{lem:height}(c)). Applied to the constant cube $y_0$ (\cref{lem:nilspace-basic}), the
first paragraph shows that $v\mapsto\beta^{(\ms_{M_i}(v))_i}(y_0)=s(c(v))$ is a cube.
\end{proof}

\begin{definition}[the arrow space]\label{def:arrow-space}
Let $G$ be a filtration of an abelian group $A$, $k\in\N$, $A_0$ an abelian group acting on a set $Y$,
$N_Y$ a nilspace on $Y$, and $P\colon Y\to A$ a degree-$k$ extension of $\Df G$ by $A_0$ with cube
structure $N_Y$. Let $g\in A$. Two pairs $(y_1,y'_1)$ and $(y_2,y'_2)$ of points of $Y$ with
$P(y'_j)=P(y_j)+g$ are \emph{equivalent} if there is $a\in A_0$ with $y_2=a+y_1$ and $y'_2=a+y'_1$; this
is an equivalence relation. The \emph{arrow space} $T$ is the set of classes $[y,y']$ of pairs with
$P(y')=P(y)+g$; thus $[y_1,y'_1]=[y_2,y'_2]$ if and only if the pairs are equivalent. The \emph{base map}
$T\to A$ is $[y,y']\mapsto P(y)$, and $A_0$ acts on $T$ by $a+[y,y']=[y,a+y']$; both are well defined by
axiom (1) and because $A_0$ is abelian. For $\ell\in\N$, the \emph{cubes of order $\ell$} are the maps
$c\colon\cube n\to T$ ($n\in\N$) for which there are $c_1,c_2\colon\cube n\to Y$ with
$P(c_2(v))=P(c_1(v))+g$ and $c(v)=[c_1(v),c_2(v)]$ for every $v$, and
$\arr_{\nset\ell}(c_1,c_2)\in\cubes{N_Y}{\nset\ell\sqcup\nset n}$.
\end{definition}
% Lean: ArrowPair, arrowSetoid, ArrowSpace, arrowClass, arrowClass_eq_iff, arrowClass_surjective, arrowBase, arrowBase_arrowClass, arrowShift, arrowAction, arrowClass_vadd, arrowCubes (B0063/Translation/ArrowSpace.lean)

\begin{proposition}[the arrow space]\label{prop:arrow-space}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $N_Y$ be a nilspace on a set $Y$, $\ell\ge1$, $\beta$ a finite set and
  $c_1,c_2\colon\cube\beta\to Y$. If $\arr_{\nset\ell}(c_1,c_2)\in\cubes{N_Y}{\nset\ell\sqcup\beta}$, then
  $c_1\in\cubes{N_Y}\beta$.
\end{enumerate}
In (e), $A_0$ is an abelian group acting on a set $Y$, $N_Y$ a nilspace on $Y$, $P\colon Y\to A$ a map
into an abelian group $A$ and $g\in A$, and $T$ and the cubes of order $\ell$ are defined from these data
as in \cref{def:arrow-space}. In (b), (c), (d), (f), (g) and (h), the data are those of
\cref{def:arrow-space} and $k\ge1$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $\ell\in\N$, $g\in G_\ell$, $\beta$ a finite set and $c\in\cubes{N_Y}\beta$. There is
  $c'\colon\cube\beta\to Y$ with $P(c'(v))=P(c(v))+g$ for every $v$ and
  $\arr_{\nset\ell}(c,c')\in\cubes{N_Y}{\nset\ell\sqcup\beta}$.
\item Let $\ell\in\N$, $g\in G_\ell$, $\beta$ a finite set with $\ell+\card\beta\le k$,
  $c_1\in\cubes{N_Y}\beta$ and $c_2\colon\cube\beta\to Y$ with $P(c_2(v))=P(c_1(v))+g$ for every $v$. Then
  $\arr_{\nset\ell}(c_1,c_2)\in\cubes{N_Y}{\nset\ell\sqcup\beta}$.
\item Let $1\le\ell\le k$ and $g\in G_\ell$. The base map is a degree-$(k-\ell)$ extension of $\Df G$ by
  $A_0$, with the action of \cref{def:arrow-space}, with the cubes of order $\ell$ as cube structure.
\item Let $\ell\in\N$. For $m,n\in\N$, every discrete cube morphism $\varphi\colon\cube m\to\cube n$ and
  every $n$-cube $c$ of order $\ell$, $c\circ\varphi$ is an $m$-cube of order $\ell$.
\item Let $\ell\in\N$, $g\in G_\ell$ and $n\le1$ with $\ell+n\le k$. Every map $\cube n\to T$ is an
  $n$-cube of order $\ell$.
\item Let $\ell\ge1$, $\ell+1\le k$ and $g\in G_\ell$. The cubes of order $\ell$ form a nilspace
  $T_\ell$ on $T$, and the base map is a degree-$(k-\ell)$ extension of $\Df G$ by $A_0$ with cube
  structure $T_\ell$.
\item If moreover $G_{k+1}=0$, then $T_\ell$ is $k$-step.
\end{enumerate}
\end{proposition}
% Lean: mem_cubeOn_of_arrow, exists_arrow_lift, arrow_mem_of_card_le, isExtension_arrowSpace, arrowCubes_comp, arrowCubes_mem_of_card_le, arrowNilspace, isExtension_arrowNilspace, isStep_arrowNilspace (B0063/Translation/ArrowSpace.lean)

\begin{proof}
(a) As $\ell\ge1$, the composite of the arrow with $y\mapsto(0,y)$ is $c_1$.

(b) The arrow $\arr_{\nset\ell}(P\circ c,P\circ c+g)$ is a cube of $\Df G$ (\cref{prop:extension-axioms}(d),
\cref{prop:group-nilspace}(c), \cref{prop:adapted}(c)); lift it to a cube $C$ of $N_Y$
(\cref{prop:extension-axioms}(d)) and put $e(w,y)=\adiff(c(y),C(w,y))$. Off the top block, $C(w,y)$ lies
over $P(c(y))$, so by \cref{prop:extension-lifting}(b) the restriction of $e$ to each face $w_a=0$ has
degree $<k+1$, and \cref{lem:degree-nilspace}(d) gives $\hat e$ of degree $<k+1$ equal to $e$ off the top
block. The cube $-\hat e+C$ (\cref{prop:extension-axioms}(d)) is $c(y)$ off the top block, so it is
$\arr_{\nset\ell}(c,c')$ with $c'(y)=-\hat e(\onev,y)+C(\onev,y)$, and $P\circ c'=P\circ c+g$.

(c) With $c'$ as in (b), $c_2=d+c'$ for some $d$ (\cref{prop:extension-axioms}(a)), and
$\arr_{\nset\ell}(c_1,c_2)=\chi_{\nset\ell}d+\arr_{\nset\ell}(c_1,c')$, where $\chi_{\nset\ell}d$ has degree
$<k+1$ because its domain has $\ell+\card\beta\le k$ coordinates (\cref{lem:mobius-degree}); apply
\cref{prop:extension-axioms}(d).

(d) The axioms of \cref{def:extension} in degree $k-\ell$, where $(k+1)\tm\ell=(k-\ell)+1$. The action
on $T$ preserves the base and is free and transitive on fibres because that on $Y$ is. For a cube
$c=[c_1,c_2]$ and $d$ on its domain, $d+c=[c_1,d+c_2]$ and
$\arr_{\nset\ell}(c_1,d+c_2)=\chi_{\nset\ell}d+\arr_{\nset\ell}(c_1,c_2)$; by \cref{lem:block}(e),(f),
as $\ell\le k+1$, $\chi_{\nset\ell}d$ has degree $<k+1$ exactly when $d$ has degree
$<(k-\ell)+1$. So $d+c$ is a cube if $d$ has degree $<(k-\ell)+1$ (\cref{prop:extension-axioms}(d));
conversely, if $d+c$ is a cube $[b+c_1,b+(d+c_2)]$, then $b$ has degree $<k+1$ since $c_1$ and $b+c_1$
are cubes by (a), and comparing the two arrows, $(w,y)\mapsto b(y)+\chi_{\nset\ell}d(w,y)$ has degree
$<k+1$, hence so has $\chi_{\nset\ell}d$ (\cref{lem:mobius-degree}). A cube of $\Df G$ lifts to a cube
of $N_Y$ and by (b) to a cube of order $\ell$, and the base of $[c_1,c_2]$ is $P\circ c_1$, a cube by (a).

(e) $\arr_{\nset\ell}(c_1\circ\varphi,c_2\circ\varphi)=\arr_{\nset\ell}(c_1,c_2)\circ(\mathrm{id}\times\varphi)$,
and $\mathrm{id}\times\varphi$ is a discrete cube morphism (\cref{lem:discrete}).

(f) For any representatives $c_1$, $c_2$, the map $c_1$ is a cube since $n\le1$ (\cref{lem:nilspace-basic});
apply (c).

(g) \Cref{prop:extension-axioms}(b) applied to the extension of (d), of degree $k-\ell\ge1$, with (e) and
(f) for $n=1$.

(h) $\Df G$ is $k$-step (\cref{prop:group-nilspace}(d)) and $k-\ell\le k$; apply
\cref{prop:extension-axioms}(c).
\end{proof}

\begin{proposition}[homogeneity of the arrow space and translations]\label{prop:arrow-space-homog}
Let the data be those of \cref{def:arrow-space}, with $k\ge1$, $\ell\ge1$, $\ell+1\le k$ and
$g\in G_\ell$, and let $T_\ell$ be the nilspace of \cref{prop:arrow-space}(g).
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be prime, $N_Y$ and $\Df G$ $p$-homogeneous, $n\in\N$ and $b\colon\Z^n\to A$ a $p$-periodic
  polynomial map into $\Df G$. There is a $p$-periodic polynomial map $F\colon\Z^n\to T$ into $T_\ell$
  whose composite with the base map is $b$.
\item Let $p$ be prime, $N_Y$ and $\Df G$ $p$-homogeneous, and $pa=0$ for every $a\in A_0$. Then $T_\ell$
  is $p$-homogeneous.
\item Let $Y$ be finite and $\sigma\colon A\to T$ a morphism $\Df G\to T_\ell$ whose composite with the
  base map is the identity of $A$. Then there is a permutation $\beta$ of $Y$ that is a translation of
  height $\ell$ with $P(\beta(y))=P(y)+g$ for every $y\in Y$.
\end{enumerate}
\end{proposition}
% Lean: exists_periodic_lift_arrowNilspace, isHomogeneous_arrowNilspace, exists_translation_of_section (B0063/Translation/Lift.lean)

\begin{proof}
(a) On $\Z^{n+\ell}$, with $z=(x,u)$, the map $B(x,u)=b(x)+(\prod_{j\in\nset\ell}u_j)g$ is polynomial into
$\Df G$ (\cref{prop:polymaps} and \cref{lem:filtered-polymaps}(d),(e),(f) with $s=\ell$). By homogeneity
of $\Df G$, $\per_pB$ is a $p$-periodic polynomial map (\cref{prop:polymaps,lem:periodicity}), and
\cref{prop:extension-periodic}(c) lifts it to a $p$-periodic polynomial map $\Phi\colon\Z^{n+\ell}\to Y$.
For $w\in\cube\ell$ put $\Psi(x,w)=\Phi(x,w)$. As $b=\per_pb$ (\cref{lem:periodicity}) and
$\val(w_j\bmod p)=w_j$, $P(\Psi(x,w))=b(x)+(\prod_jw_j)g$, which is $b(x)$ for $w\ne\onev$ and $b(x)+g$
for $w=\onev$. Put $E(x,w)=\adiff(\Psi(x,0),\Psi(x,w))$ and
\[
y'(x)=-\Bigl(E(x,\onev)-\sum_{w\in\cube\ell}\sgn(w)E(x,w)\Bigr)+\Psi(x,\onev),\qquad F(x)=[\Psi(x,0),y'(x)].
\]
Since $\sgn(\onev)=1$, the value $E(x,\onev)$, taken between points of different fibres, cancels
against the term $w=\onev$ of the sum, so the bracket equals $-\sum_{w\ne\onev}\sgn(w)E(x,w)$, and every
remaining $E(x,w)$ is taken between points of one fibre. Since the action preserves $P$, $P(y'(x))=P(\Psi(x,\onev))=P(\Psi(x,0))+g$, the base of $F(x)$ is $b(x)$, and $F$ is $p$-periodic because
$\Phi$ is.

$F$ is polynomial. Let $\rho=\ppd(x_0,h)$ with $h\in(\Z^n)^m$. The parallelepiped in $\Z^{n+\ell}$ with
base $(x_0,0)$ and directions $(0,e_j)$, $j\in\nset\ell$, and $(h_i,0)$, $i\in\nset m$, shows that
$C(w,y)=\Psi(\rho(y),w)$ is a cube on $\nset\ell\sqcup\nset m$, and so is its composite
$C_0(w,y)=\Psi(\rho(y),0)$ with $(w,y)\mapsto(0,y)$. For $w\ne\onev$, $C_0(w,y)$ and $C(w,y)$ lie in the
same fibre; let $e=\adiff(C_0,C)$. On each face $w_a=0$, $e$ has degree $<k+1$
(\cref{prop:extension-lifting}(b)), so its block completion $\bc(e)$ has degree $<k+1$ (\cref{lem:block}(g)
with $t=k$ and $\ell\le k+1$) and $-\bc(e)+C$ is a cube (\cref{prop:extension-axioms}(d)). Off the top
block, $\bc(e)=e$ (\cref{def:block}) and $-\bc(e)+C=C_0$; on it, $\bder{\nset\ell}e(y)=\sum_w\sgn(w)E(\rho(y),w)$
and $-\bc(e)+C=y'\circ\rho$. So $-\bc(e)+C=\arr_{\nset\ell}(\Psi(\rho(\cdot),0),y'\circ\rho)$, and $F\circ\rho$ is
a cube of order $\ell$.

(b) Apply \cref{prop:extension-periodic}(d) to the extension of \cref{prop:arrow-space}(g), with the periodic
lifts of (a).

(c) As $A_0$ acts simply transitively on the fibre of $P(y)$, the class $\sigma(P(y))$ has exactly one
representative $[y,\beta(y)]$ with first entry $y$. Then $P(\beta(y))=P(y)+g$ and $\beta(b+y)=b+\beta(y)$
for $b\in A_0$, as $P(b+y)=P(y)$ and $[b+y,b+\beta(y)]=[y,\beta(y)]$; points with the same image lie in one fibre, so by
equivariance and freeness $\beta$ is injective, hence a permutation of the finite set $Y$. Let $c$ be an $n$-cube of $N_Y$. Then $\sigma\circ P\circ c$ is a cube of order
$\ell$, given by $(c_1,c_2)$; as $P\circ c_1=P\circ c$, there is $e$ with $e+c_1=c$
(\cref{prop:extension-axioms}(a)), of degree $<k+1$ because $c_1$ is a cube (\cref{prop:arrow-space}(a),
\cref{prop:extension-axioms}(d)). By uniqueness $\beta\circ c=e+c_2$, so
$\arr_{\nset\ell}(c,\beta\circ c)=\bigl((w,y)\mapsto e(y)\bigr)+\arr_{\nset\ell}(c_1,c_2)$ is a cube
(\cref{prop:extension-axioms}(d)).
\end{proof}

\section{The splitting theorem}\label{sec:splitting}

This section proves the splitting theorem (\cref{thm:splitting}) and its form as the lifting property
used in \cref{prop:lifted-morphism} (\cref{cor:splitting-lift}). The theorem is the splitting statement of
Proposition~4.3 of Candela, Gonz\'alez-S\'anchez and Szegedy, with Lemma~4.4 and the proof after it
\cite[Proposition~4.3 and Lemma~4.4, p.~33]{CandelaGonzalezSanchezSzegedy2023}, in a formulation with
adapted bases. As there, the proof is an induction on the degree in which translations of prescribed
height are lifted and assembled into the section (\cref{prop:sections-translations}); here they come
from arrow spaces of smaller degree or from the structure group.

\begin{lemma}\label{lem:degree-zero}
Let $\iota$ be a finite set, $B$ an abelian group and $f\colon\cube\iota\to B$ a map of degree $<1$.
Then $f(v)=f(w)$ for all $v,w\in\cube\iota$.
\end{lemma}
% Lean: IsDegreeLT.eq_of_lt_one (B0063/Splitting/Main.lean)

\begin{proof}
By \cref{def:mobius}, $f=\ms_a$ with $a(S)=0$ whenever $\card S\ge1$, so $f(v)=a(\emptyset)$ for every
$v$.
\end{proof}

\begin{lemma}\label{lem:top-generator}
Let $A$ and $A_0$ be abelian groups, $Y$ a set on which $A_0$ acts, $G$ a filtration of $A$, $N_Y$ a
nilspace on $Y$, $m\in\N$ and $P\colon Y\to A$ a degree-$(m+1)$ extension of $\Df G$ by $A_0$ with cube
structure $N_Y$. Assume $G_{m+2}=0$ and let $g\in G_{m+1}$. Then there is a bijection $\beta\colon Y\to
Y$ that is a translation of height $m+1$ of $N_Y$ and satisfies $P(\beta(y))=P(y)+g$ for every $y\in Y$.
\end{lemma}
% Lean: exists_translation_of_top (B0063/Splitting/Main.lean)

\begin{proof}
The nilspaces $\Df G$ and $N_Y$ are $(m+1)$-step (\cref{prop:group-nilspace}(d) and
\cref{prop:extension-axioms}(c)); let $Z=Z_{m+1}(N_Y)$ be the structure group with its action on $Y$
(\cref{prop:structure-group}(b)). Fix $y_0\in Y$ ($P$ is surjective by \cref{prop:extension-axioms}(a)).
Since $g\in G_{m+1}$, the point arrow $\parr{P(y_0)}{P(y_0)+g}$ is a cube of $\Df G$ on $\nset{m+1}$
(\cref{prop:filtered-factors}(e), \cref{def:relation}); a lift by \cref{prop:extension-axioms}(e) is a
cube $\parr{y_0}{y_1}$ with $P(y_1)=P(y_0)+g$, and \cref{prop:structure-group}(c) gives $\tau\in Z$ with
$\tau+y_0=y_1$. Then $\beta(y)=\tau+y$ is a permutation and a translation of height $m+1$
(\cref{lem:height}(f)), and it remains to show that $h(y)=P(\tau+y)-P(y)$ is constant.

For $y\in Y$ let $c_0\colon\cube1\to Y$ be the cube with $c_0(0)=y_0$, $c_0(1)=y$
(\cref{lem:nilspace-basic}(a)). The image under $P$ of the cube $\arr_{\nset{m+1}}(c_0,\tau+c_0)$
(\cref{lem:height}(a), \cref{prop:extension-axioms}(d)) is a Host--Kra cube of $G$
(\cref{prop:group-nilspace}(c)), of degree $<m+2$ since $G_{m+2}=0$ (\cref{lem:hostkra}(c)), and
$u\mapsto P(c_0(u|_{\nset1}))$ has degree $<2$ (\cref{lem:mobius-degree}(d)(i) and (v)). Their
difference, of degree $<m+2$, is the map equal to $h(c_0(u|_{\nset1}))$ at the vertices $u$ with $u_a=1$
for every $a\in\nset{m+1}$ and to $0$ at the other vertices, so $w\mapsto h(c_0(w))$ has degree $<1$ by \cref{lem:block}(f), and $h(y)=h(y_0)=g$ by
\cref{lem:degree-zero}.
\end{proof}

\begin{theorem}\label{thm:splitting}
Let $p$ be a prime and $k\in\N$ with $k\ge1$. Let $A$ be an abelian group and $G$ a family of subgroups
of $A$ that has an adapted basis for $(p,k)$. Let $Y$ be a finite set, $A_0$ an abelian group acting
on $Y$ with $pa=0$ for every $a\in A_0$, $N_Y$ a $p$-homogeneous nilspace on $Y$, and $P\colon Y\to A$
a degree-$k$ extension of $\Df G$ by $A_0$ with cube structure $N_Y$. Then there is a morphism
$s\colon\Df G\to N_Y$ with $P(s(a))=a$ for every $a\in A$.
\end{theorem}
% Lean: exists_section_of_hasAdaptedBasis (B0063/Splitting/Main.lean)

\begin{proof}
We argue by strong induction on $k$. The nilspaces $\Df G$ and $N_Y$ are $k$-step
(\cref{prop:group-nilspace}(d) and \cref{prop:extension-axioms}(c)), and $\Df G$ is $p$-homogeneous
(\cref{prop:homog-filtration}(d)). Let $n$, $e$ and $\ell$ be as in \cref{def:adapted}, and let
$y_0\in Y$ with $P(y_0)=0$ (axiom~(6) of \cref{def:extension}). By \cref{prop:sections-translations} it
suffices to find, for every $i\in\nset n$, a permutation $\beta_i$ of $Y$ that is a translation of
height $\ell_i$ of $N_Y$ with $P(\beta_i(y))=P(y)+e_i$ for every $y$.

If $\ell_i>k$, then $e_i\in G_{k+1}=0$ and $\beta_i$ is the identity (\cref{lem:height}(c)). If
$\ell_i=k$, write $k=m+1$; then $e_i\in G_{m+1}$, $G_{m+2}=0$, and \cref{lem:top-generator} gives
$\beta_i$.

Let $\ell_i<k$ and $t=k-\ell_i$; since $\ell_i\ge1$ (\cref{def:adapted}(a)), $1\le t<k$. Let $T$ be the arrow space of $P$ and $e_i$
(\cref{def:arrow-space}). By \cref{prop:arrow-space}(g) and (h) and \cref{prop:arrow-space-homog}(b),
$T_{\ell_i}$ is a $k$-step $p$-homogeneous nilspace and the base map $T\to A$ is a degree-$t$
extension of $\Df G$ by $A_0$ with cube structure $T_{\ell_i}$; the set $T$ is finite, being the image
of a subset of $Y\times Y$. The induced map $\fac{T_{\ell_i}}t\to\fac{\Df G}t$ is a degree-$t$
extension (\cref{prop:extension-factors}(g)); transported along the cube isomorphism
$\fac{\Df G}t\to\Df{G/G_{t+1}}$ of \cref{prop:filtered-factors}(e) it becomes a degree-$t$ extension of
$\Df{G/G_{t+1}}$ by $A_0$ (\cref{prop:extension-axioms}(a)) with finite (\cref{prop:extension-factors}(a))
and $p$-homogeneous (\cref{prop:filtered-factors}(c)) total space, and $G/G_{t+1}$ has an adapted basis
for $(p,t)$ (\cref{prop:adapted}(b)). The induction hypothesis for $t$, transported back, gives a
morphism $\fac{\Df G}t\to\fac{T_{\ell_i}}t$ that is a section of the induced map. By
\cref{prop:extension-factors}(h) it lifts to a morphism $\Df G\to T_{\ell_i}$ that is a section of the
base map, and \cref{prop:arrow-space-homog}(c) turns this section into $\beta_i$.
\end{proof}

\begin{corollary}\label{cor:splitting-lift}
Let $p$ be a prime, $m\in\N$, $A$ a finite abelian group and $G$ a family of subgroups of $A$ that has
an adapted basis for $(p,m+1)$. Let $X$ be a finite set, $N$ an $(m+1)$-step $p$-homogeneous nilspace on
$X$, and $b\colon A\to\fac Nm$ a morphism $\Df G\to\fac Nm$. Then there is a morphism $s\colon\Df G\to N$
with $\pi_m(s(a))=b(a)$ for every $a\in A$.
\end{corollary}
% Lean: exists_lift_of_hasAdaptedBasis (B0063/Splitting/Main.lean)

\begin{proof}
Let $Z=Z_{m+1}(N)$. The factor map $\pi_m$ is a degree-$(m+1)$ extension of $\fac Nm$ by $Z$
(\cref{prop:extension-axioms}(g)), and $pz=0$ for every $z\in Z$, since $N$ is weakly $p$-homogeneous
in dimension $m+1$ (\cref{cor:weak-of-homog,prop:torsion}). By \cref{prop:pullback}(a), (b) and (d)
and \cref{prop:homog-filtration}(d), the set $E=\{(a,x)\in A\times X:b(a)=\pi_m(x)\}$, with $Z$ acting
on the second coordinate and the pairs of cubes as cubes, is a $p$-homogeneous nilspace, finite as a subset of $A\times X$, and
$(a,x)\mapsto a$ is a degree-$(m+1)$ extension of $\Df G$ by $Z$ with this cube structure.
\Cref{thm:splitting} gives a morphism $\sigma\colon\Df G\to E$ of the form $\sigma(a)=(a,s(a))$. Since
the cubes of $E$ are pairs of cubes, $s$ is a morphism $\Df G\to N$, and $\pi_m(s(a))=b(a)$ because
$\sigma(a)\in E$.
\end{proof}

\section{Nilspaces of step at most \texorpdfstring{$p+1$}{p+1}}\label{sec:abelian}

This section proves the forward implication of \cref{thm:thresholds}(a) by induction on the step. For an $(m+1)$-step $p$-homogeneous
nilspace $N$ on a finite set whose factor $\fac Nm$ is cube-isomorphic to $\Df H$ for a $p$-homogeneous
filtration $H$ of an abelian group $B$, the group $B$ is parametrised by $\F_p^r\times\Cyc p{m+1}\ell$
(\cref{prop:parametrisation}), and \cref{cor:splitting-lift} lifts the parametrisation to a morphism $s$ into
$N$ (\cref{prop:lifted-morphism}). The failure of $s$ to descend is measured by a cocycle with values in the
structure group (\cref{lem:kernel-cocycle}), which is constant when $m\le p$ because the kernel of the
parametrisation lies in level $p+1$ of the cyclic filtration (\cref{lem:step-arith}); this is the only place
where $k\le p+1$ enters, and a constant cocycle makes $N$ a quotient of the parameter group times the
structure group (\cref{prop:gluing}).

For $p,k,n\in\N$ and $\ell\in\N^n$ we write $\Cyc pk\ell_\bullet$ for the cyclic filtration
$(\Cyc pk\ell_j)_{j\in\N}$ of \cref{def:cyclic}, and for $r\in\N$ we write $e_t$ ($t\in\nset r$) for the
unit vectors of $\F_p^r$.

\subsection{Layer families}\label{sec:abelian-layers}

\begin{definition}\label{def:layer}
Let $p\in\N$, $B$ an abelian group and $H$ a family of subgroups of $B$.
\begin{enumerate}[label=(\alph*)]
\item Let $j_0,m,n\in\N$, $b\in B^n$ and $\ell\in\N^n$. The pair $(b,\ell)$ is a \emph{layer family} of
  $H$ for the levels $j_0$ to $m$ if
  \begin{enumerate}[label=(\roman*)]
  \item $j_0\le\ell_i\le m$ for every $i\in\nset n$;
  \item $b_i\in H_{\ell_i}$ for every $i$;
  \item for every $j\ge j_0$ and every $x\in H_j$ there is $c\in\Z^n$ with $c_i=0$ whenever $\ell_i\ne j$
    and $x-\sum_ic_ib_i\in H_{j+1}$;
  \item for every $j\ge j_0$ and every $c\in\Z^n$ with $c_i=0$ whenever $\ell_i\ne j$ and
    $\sum_ic_ib_i\in H_{j+1}$, $p$ divides every $c_i$.
  \end{enumerate}
\item Let $k,n\in\N$, $\ell\in\N^n$ and $b\in B^n$ with $p^{\cexp p{\ell_i}{k+1}}b_i=0$ for every
  $i$. The \emph{layer map} is the homomorphism $\theta\colon\Cyc pk\ell\to B$,
  $\theta(y)=\sum_i z_ib_i$, where $z_i\in\Z$ is any integer whose image in
  $\Zm{p^{\cexp p{\ell_i}{k+1}}}$ is $y_i$; the value does not depend on the choice of the $z_i$, because
  $p^{\cexp p{\ell_i}{k+1}}b_i=0$.
\item Let $p$ be a prime, $r\in\N$ and $b_1\in B^r$. The map $\sigma\colon\F_p^r\to B$ is
  $\sigma(x)=\sum_{t\in\nset r}\val(x_t)\,b_1(t)$.
\end{enumerate}
\end{definition}
% Lean: IsLayerFamily, layerMap (B0063/Abelian/Layer.lean), degreeOneSection (B0063/Abelian/Generators.lean)

When $\theta$ is
the layer map of $\Cyc p{m+1}\ell$ and $\sigma$ is as in (c), we write
$\iota(q)=\sigma(q_1)+\theta(q_2)$ for $q=(q_1,q_2)\in\F_p^r\times\Cyc p{m+1}\ell$.

\begin{lemma}\label{lem:layer}
Let $p\in\N$, $B$ an abelian group and $H$ a family of subgroups of $B$.
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be prime and $V$ a finite abelian group with a structure of $\F_p$-vector space. There are
  $d\in\N$ and $w\in V^d$ such that every $v\in V$ equals $\sum_tc_tw_t$ for some $c\in\Z^d$, and
  $\sum_tc_tw_t=0$ with $c\in\Z^d$ implies that $p$ divides every $c_t$.
\item Let $p$ be prime, $B$ finite, and $N,N'$ subgroups of $B$ with $px\in N'$ for every $x\in N$. There
  are $d\in\N$ and $w\in B^d$ with $w_t\in N$ for every $t$, such that for every $x\in N$ there is
  $c\in\Z^d$ with $x-\sum_tc_tw_t\in N'$, and $\sum_tc_tw_t\in N'$ with $c\in\Z^d$ implies that $p$
  divides every $c_t$.
\item Let $H$ be a filtration, $j_0,m\in\N$ with $H_{m+1}=0$ and $m+1\le j_0$. Then the empty pair ($n=0$)
  is a layer family of $H$ for the levels $j_0$ to $m$.
\item Let $p$ be prime, $B$ finite, $H$ a $p$-homogeneous filtration and $m\in\N$ with $H_{m+1}=0$. For
  every $j_0\in\N$ with $1\le j_0\le m+1$ there are $n\in\N$, $b\in B^n$ and $\ell\in\N^n$
  such that $(b,\ell)$ is a layer family of $H$ for the levels $j_0$ to $m$.
\item Let $p\ge2$, $H$ a $p$-homogeneous filtration and $k,\ell\in\N$ with $H_{k+1}=0$. Then
  $p^{\cexp p\ell{k+1}}b=0$ for every $b\in H_\ell$.
\end{enumerate}
In (f) to (h) let $k,n\in\N$, $\ell\in\N^n$, $b\in B^n$ with $p^{\cexp p{\ell_i}{k+1}}b_i=0$ for
every $i$, and let $\theta$ be the layer map of $\Cyc pk\ell$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $z\in\Z^n$, $\theta\bigl((z_i\bmod p^{\cexp p{\ell_i}{k+1}})_i\bigr)=\sum_iz_ib_i$.
\item Let $p$ be prime, $H$ a $p$-homogeneous filtration with $b_i\in H_{\ell_i}$ for every $i$, and
  $j\in\N$. Then $\theta(y)\in H_j$ for every $y\in\Cyc pk\ell_j$.
\item Let $p$ be prime, $H$ a filtration, $m\in\N$ with $H_{m+1}=0$ and $k=m+1$, and let $(b,\ell)$ be a
  layer family of $H$ for the levels $2$ to $m$. For all $d,j\in\N$ with $2\le j$ and $m+1\le j+d$ and
  every $x\in H_j$ there is $y\in\Cyc p{m+1}\ell_j$ with $\theta(y)=x$.
\end{enumerate}
\end{lemma}
% Lean: exists_zmod_basis, exists_layer_basis, isLayerFamily_empty, exists_isLayerFamily, pow_ceilExponent_smul_eq_zero, layerMap_intCast, layerMap_mem, layerMap_surjective_level (B0063/Abelian/Layer.lean), cor_exists_isLayerFamily (P0018Structure/Corollaries.lean)

The parameter $d$ in (h) is an induction variable; $d=m+1$ gives the conclusion for every $j\ge2$.

\begin{proof}
(a) Take a basis $w$ of the finite vector space $V$ and, for $v=\sum_t\lambda_tw_t$, the integers
$c_t=\val(\lambda_t)$; a relation $\sum_tc_tw_t=0$ gives $c_t\equiv0\pmod p$ by linear independence.

(b) Since $px\in N\cap N'$ for $x\in N$, the finite group $N/(N\cap N')$ is an $\F_p$-vector space. Lift to
$N$ the tuple that (a) gives for it.

(c) Only (iii) has content, and it holds as $H_j\subseteq H_{m+1}=0$ for $j\ge j_0$.

(d) Downward induction on $j_0$ from the base $j_0=m+1$, which is (c): put the tuple that (b) gives for
$N=H_{j_0}$, $N'=H_{j_0+1}$ (as $pH_{j_0}\subseteq H_{j_0+p-1}\subseteq H_{j_0+1}$ by $p$-homogeneity) at level $j_0$ in front of
the family for the levels $j_0+1$ to $m$. The result lifts bases of the $\F_p$-vector spaces $H_j/H_{j+1}$, $j_0\le j\le m$.

(e) By \cref{prop:homog-filtration}(b), $p^{\cexp p\ell{k+1}}b\in H_{k+1}=0$.

(f) This is the definition of $\theta$.

(g) By \cref{def:cyclic}, $y_i$ is the image of $q_ip^{\cexp p{\ell_i}j}$ for some $q_i\in\Z$, so by (f)
$\theta(y)=\sum_iq_i\,p^{\cexp p{\ell_i}j}b_i$, which lies in $H_j$ by \cref{prop:homog-filtration}(b).

(h) Induction on $d$, with $y=0$ when $m+1\le j$. Otherwise (iii) gives $c$ supported on
$\{i:\ell_i=j\}$ with $x-\sum_ic_ib_i\in H_{j+1}$, the induction hypothesis gives $y'$ in level $j+1$ with
$\theta(y')=x-\sum_ic_ib_i$, and $y=(c_i\bmod p^{\cexp p{\ell_i}{m+2}})_i+y'$ has $\theta(y)=x$ by (f) and
lies in level $j$ because $\cexp p{\ell_i}j=0$ when $\ell_i=j$ (by (\ref{id:prodval-c})) and the cyclic
filtration is a filtration (\cref{prop:cyclic}(f), $\ell_i\ge2$).
\end{proof}

\begin{lemma}\label{lem:step-arith}
Let $p\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $p\ge2$ and $w,j\in\N$ satisfy $w\ge2$, $j\le p$ and $w\ne j$, then
  $\cexp pw{j+1}\le\cexp pwj$.
\end{enumerate}
In (b) and (c) let $p$ be prime, $B$ an abelian group, $H$ a $p$-homogeneous filtration of $B$,
$m,n\in\N$, $(b,\ell)$ a layer family of $H$ for the levels $2$ to $m$ with
$p^{\cexp p{\ell_i}{m+2}}b_i=0$ for every $i$, and $\theta$ the layer map of $\Cyc p{m+1}\ell$.
\begin{enumerate}[label=(\alph*),resume]
\item If $2\le j\le p$, $u\in\Cyc p{m+1}\ell_j$ and $\theta(u)\in H_{j+1}$, then
  $u\in\Cyc p{m+1}\ell_{j+1}$.
\item If $\theta(u)=0$, then $u\in\Cyc p{m+1}\ell_j$ for every $j$ with $2\le j\le p+1$.
\end{enumerate}
\end{lemma}
% Lean: ceilExponent_succ_le_of_ne, layerMap_mem_succ, layerMap_ker_le (B0063/Abelian/Layer.lean)

\begin{proof}
(a) By (\ref{id:prodval-c}), $\cexp pw{j+1}\le D$ holds if and only if $j+1\le w+D(p-1)$, and
$j\le w+D(p-1)$ for $D=\cexp pwj$. If $w<j$, then $D\ge1$, since $D=0$ would give $j\le w$; hence
$j+1\le p+1\le w+(p-1)\le w+D(p-1)$, using $w\ge2$. If $w>j$, then $j+1\le w\le w+D(p-1)$.

(b) Let $z\in\Z^n$ be $z_i=\val(u_i)$ if $\ell_i=j$ and $z_i=0$ otherwise, and
$u'=u-(z_i\bmod p^{\cexp p{\ell_i}{m+2}})_i$. Then $u'\in\Cyc p{m+1}\ell_{j+1}$: if $\ell_i=j$, then
$u'_i=0$; if $\ell_i\ne j$, then $u'_i=u_i$ lies in the subgroup generated by $p^{\cexp p{\ell_i}j}$,
which is contained in the subgroup generated by $p^{\cexp p{\ell_i}{j+1}}$ by (a), applied with $w=\ell_i\ge2$.
By \cref{lem:layer}(f), $\sum_iz_ib_i=\theta(u)-\theta(u')$; here $\theta(u)\in H_{j+1}$ by hypothesis and
$\theta(u')\in H_{j+1}$ by \cref{lem:layer}(g), so $\sum_iz_ib_i\in H_{j+1}$. Since $z_i=0$ whenever
$\ell_i\ne j$ and $j\ge2$, condition (iv) of the layer family gives $p\mid z_i$ for every $i$. Now let
$i\in\nset n$. If $\ell_i=j$, then $\cexp p{\ell_i}{j+1}\le1$ by (\ref{id:prodval-c}), as $j+1\le j+(p-1)$;
and $u_i$ is the image of $\val(u_i)=pq$ for some $q\in\Z$, so $u_i$ lies in the subgroup generated by $p$,
which is contained in that generated by $p^{\cexp p{\ell_i}{j+1}}$. If $\ell_i\ne j$, then $u_i=u'_i$, which
lies in the $i$-th factor of $\Cyc p{m+1}\ell_{j+1}$. Hence $u\in\Cyc p{m+1}\ell_{j+1}$.

(c) Induction on $j$. Level $2$ of the cyclic filtration is everything, because $\ell_i\ge2$ for every
$i$ (\cref{prop:cyclic}(e)). If $2\le j\le p$ and $u\in\Cyc p{m+1}\ell_j$, then (b) applies, since
$\theta(u)=0\in H_{j+1}$, and gives $u\in\Cyc p{m+1}\ell_{j+1}$.
\end{proof}

\subsection{The parametrisation of \texorpdfstring{$B$}{B}}\label{sec:abelian-parametrisation}

\Cref{prop:parametrisation} describes $B$ through the map $\iota$ on
$Q=\F_p^r\times\Cyc p{m+1}\ell$: it is surjective, its fibres are the cosets of $K=\{0\}\times\ker\theta$, and
Host--Kra cubes of $H$ lift along it to Host--Kra cubes of $\degF{\F_p^r}1\times\Cyc p{m+1}\ell_\bullet$ (parts
(i), (k) and (l)). The degree-one section $\sigma$ adds the least representatives $\val(x_t)$; the proofs use no additivity
of $\sigma$ or of $\iota$, only that $\sigma$ is a section of the homomorphism
$\coord$ (parts (e) and (f)) and a morphism $\Dg1{\F_p^r}\to\Df H$, which is where the $p$-homogeneity of $\Df H$ enters
(part (h)).

For a prime $p$, an abelian group $B$, a family $H$ of subgroups of $B$, $r\in\N$ and $b_1\in B^r$
consider the conditions
\begin{itemize}[align=left,leftmargin=4em,labelwidth=3.5em,labelsep=0.5em]
\item[(span)] for every $x\in B$ there is $c\in\Z^r$ with $x-\sum_tc_tb_1(t)\in H_2$;
\item[(ind)] if $c\in\Z^r$ and $\sum_tc_tb_1(t)\in H_2$, then $p$ divides every $c_t$.
\end{itemize}

\begin{proposition}\label{prop:parametrisation}
Let $p$ be a prime, $B$ an abelian group, $H$ a family of subgroups of $B$, $r\in\N$, $b_1\in B^r$, and
$\sigma$ as in \cref{def:layer}(c).
\begin{enumerate}[label=(\alph*)]
\item Assume (ind). If $x\in B$ and $c,c'\in\Z^r$ satisfy $x-\sum_tc_tb_1(t)\in H_2$ and
  $x-\sum_tc'_tb_1(t)\in H_2$, then $c_t\equiv c'_t\pmod p$ for every $t$.
\item Assume (span) and (ind). The map $\coord\colon B\to\F_p^r$, $\coord(x)=(c_t\bmod p)_t$ for any
  $c\in\Z^r$ with $x-\sum_tc_tb_1(t)\in H_2$, is well defined and a homomorphism.
\item Assume (span) and (ind). If $x\in H_2$, then $\coord(x)=0$.
\item If $H$ is a $p$-homogeneous filtration, then $\sigma\bigl((c_t\bmod p)_t\bigr)-\sum_tc_tb_1(t)\in H_2$
  for every $c\in\Z^r$.
\item Assume (span) and (ind). Then $\coord(\sigma(x))=x$ for every $x\in\F_p^r$.
\item Assume (span) and (ind), and let $H$ be a $p$-homogeneous filtration. Then
  $x-\sigma(\coord(x))\in H_2$ for every $x\in B$.
\item Assume (span) and (ind), and let $H$ be a filtration. If $d\in\N$ and $c$ is a Host--Kra cube of $H$ on $\nset
  d$, then $\coord\circ c$ has degree $<2$.
\item Let $H$ be a $p$-homogeneous filtration and $m\in\N$ with $H_{m+1}=0$. If $d\in\N$ and $c\colon\cube d\to\F_p^r$
  has degree $<2$, then $\sigma\circ c$ is a Host--Kra cube of $H$.
\end{enumerate}
In (i) to (l) assume (span) and (ind), let $H$ be a $p$-homogeneous filtration, $m,n\in\N$, $(b,\ell)$ a
layer family of $H$ for the levels $2$ to $m$ with $p^{\cexp p{\ell_i}{m+2}}b_i=0$ for every $i$, $\theta$
the layer map of $\Cyc p{m+1}\ell$, and $\iota(q)=\sigma(q_1)+\theta(q_2)$ on
$Q=\F_p^r\times\Cyc p{m+1}\ell$.
\begin{enumerate}[label=(\alph*),resume]
\item If $H_{m+1}=0$, then $\iota$ is surjective.
\item If $\sigma(x)+\theta(y)=\sigma(x')+\theta(y')$, then $x=x'$ and $\theta(y)=\theta(y')$.
\item Let $K=\{0\}\times\ker\theta\subseteq Q$. Every $u\in K$ satisfies $u_1=0$ and $\theta(u_2)=0$;
  $\iota(q+u)=\iota(q)$ for all $q\in Q$ and $u\in K$; and $\iota(q)=\iota(q')$ implies $q'-q\in K$.
\item If $H_{m+1}=0$, $d\in\N$ and $c$ is a Host--Kra cube of $H$ on $\nset d$, there are $c_1\colon\cube
  d\to\F_p^r$ of degree $<2$ and a Host--Kra cube $c_2$ of $\Cyc p{m+1}\ell_\bullet$ on $\nset d$ with
  $\sigma(c_1(v))+\theta(c_2(v))=c(v)$ for every $v$.
\item If $B$ is finite, $H$ is a $p$-homogeneous filtration and $m\in\N$ satisfies $H_{m+1}=0$, there are $r'\in\N$, $b'_1\in B^{r'}$, $n\in\N$, $b\in B^n$ and $\ell\in\N^n$ such that (span) and (ind) hold for $r'$ and $b'_1$, $(b,\ell)$ is a layer family of $H$ for the levels $2$ to $m$, and $p^{\cexp p{\ell_i}{m+2}}b_i=0$ for every $i$.
\end{enumerate}
\end{proposition}
% Lean: intCast_eq_of_sub_mem, degreeOneCoord, degreeOneCoord_eq, degreeOneCoord_eq_zero, degreeOneSection_sub_mem, degreeOneCoord_section, sub_degreeOneSection_mem, degreeOneCoord_isDegreeLT, degreeOneSection_isHostKraCube, exists_eq_degreeOneSection_add_layerMap, degreeOneSection_add_layerMap_injective, degreeOneSection_add_layerMap_fibers, exists_cube_lift (B0063/Abelian/Generators.lean), exists_generating_data (B0063/Abelian/Main.lean)

\begin{proof}
(a) Apply (ind) to the difference of the two given elements of $H_2$.

(b) A $c$ exists by (span), its reduction modulo $p$ is unique by (a), and admissible tuples for $x$ and $x'$
add to one for $x+x'$.

(c) Take $c=0$.

(d) The difference is $-\sum_t\fl{c_t/p}\,pb_1(t)$, and $pB\subseteq H_p\subseteq H_2$ by $p$-homogeneity.

(e) Take $c_t=\val(x_t)$ in the definition of $\coord$.

(f) Subtract (d), for the tuple $c$ defining $\coord(x)$, from $x-\sum_tc_tb_1(t)\in H_2$.

(g) The homomorphism $\coord$ maps $H_i$ into level $i$ of $\degF{\F_p^r}1$ for every $i$ (for $i\ge2$ as
$H_i\subseteq H_2$ and by (c)), so
$\coord\circ c$ is a Host--Kra cube of $\degF{\F_p^r}1$ (\cref{lem:hostkra}(e)), that is, of degree $<2$
(\cref{lem:degree-nilspace}(b)).

(h) The map $z\mapsto\sum_tz_tb_1(t)$ is a polynomial map $\Z^r\to\Df H$ (\cref{lem:lattice-degree}(c)(iii),
\cref{lem:filtered-polymaps}(d) with $s=1$, \cref{lem:filtered-polymaps}(e)), hence a morphism $\Dg1{\Z^r}\to\Df H$
(\cref{prop:polymaps}(a)). As $H_{m+1}=0$, $\Df H$ is $p$-homogeneous (\cref{prop:homog-filtration}(d)), so by
\cref{def:homogeneous} the map $x\mapsto\sum_t\val(x_t)b_1(t)=\sigma(x)$ is a morphism $\Dg1{\F_p^r}\to\Df H$,
and it maps the cube $c$ of $\Dg1{\F_p^r}$ (\cref{def:cubestructure}) to a cube of $\Df H$.

(i) For $x\in B$, (f) and \cref{lem:layer}(h) with $j=2$ and $m+1$ in place of $d$ give $y$ with
$\theta(y)=x-\sigma(\coord(x))$, so $\iota(\coord(x),y)=x$.

(j) Level $2$ of the cyclic filtration is everything as $\ell_i\ge2$ (\cref{prop:cyclic}(e)), so $\theta$
takes values in $H_2$ (\cref{lem:layer}(g)); apply $\coord$ and use (b), (e), (c), then cancel $\sigma(x)$.

(k) The first claim is the definition of $K$, the second holds as $\theta$ is a homomorphism, and the third
follows from (j).

(l) Let $c_1=\coord\circ c$, of degree $<2$ by (g), and $c'=c-\sigma\circ c_1$. By (h) and \cref{lem:hostkra}(b)
(Host--Kra cubes form a group), $c'$ is a Host--Kra cube of $H$, and $c'(v)\in H_2$ for every $v$ by (f). Hence
$\mu c'(S)\in H_{\max(2,\card S)}$ for every $S\subseteq\nset d$: for $\card S\ge2$ by \cref{lem:hostkra}(a),
and for $\card S\le1$ because $\mu c'(S)$ is an integer combination of values of $c'$. For each $S$,
\cref{lem:layer}(h) with $j=\max(2,\card S)$ and $m+1$ in place of $d$ gives $y_S\in\Cyc p{m+1}\ell_{\max(2,\card S)}$ with
$\theta(y_S)=\mu c'(S)$. Let $c_2=\ms_y$. It is a Host--Kra cube of the cyclic filtration, since $y_S$ lies in
level $\max(2,\card S)$, which is contained in level $\card S$ because the cyclic filtration is a filtration ($\ell_i\ge2$, \cref{prop:cyclic}(f)). By Möbius inversion
(\cref{lem:mobius-degree}(c)), $\theta(c_2(v))=\sum_{S\subseteq\supp v}\mu c'(S)=c'(v)$, so
$\sigma(c_1(v))+\theta(c_2(v))=c(v)$.

(m) As $pB\subseteq H_p\subseteq H_2$, \cref{lem:layer}(b) with $N=B$, $N'=H_2$ gives $r'$ and $b'_1$;
\cref{lem:layer}(d) with $j_0=2$ (or (c) if $m=0$) gives $(b,\ell)$; and \cref{lem:layer}(e) with $k=m+1$,
as $H_{m+2}=0$, gives the last condition.
\end{proof}

\begin{proposition}\label{prop:lifted-morphism}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item Let $m,r,d\in\N$ and let $c\colon\cube d\to\F_p^r$ have degree $<2$. Then the map
  $v\mapsto\bigl(\val(c(v)_t)\bmod p^{\cexp p1{m+1}}\bigr)_{t\in\nset r}$ is a Host--Kra cube of the cyclic
  filtration $\Cyc pm{\underline1}_\bullet$, where $\underline1=(1,\dots,1)\in\N^r$.
\item Let $X$ be a finite set, $m\in\N$, $N$ an $(m+1)$-step $p$-homogeneous nilspace on $X$, $B$ an abelian
  group, $H$ a $p$-homogeneous filtration of $B$ with $H_{m+1}=0$, and $e\colon\fac Nm\to B$ a bijection
  that is a cube isomorphism $\fac Nm\to\Df H$. Let $r,n\in\N$, $b_1\in B^r$, and let $(b,\ell)$ be a layer
  family of $H$ for the levels $2$ to $m$ with $p^{\cexp p{\ell_i}{m+2}}b_i=0$ for every $i$; let $\sigma$
  and $\theta$ be as in \cref{def:layer}. Then there is a morphism $s\colon\Df\Gamma\to N$, where
  $\Gamma=\degF{\F_p^r}1\times\Cyc p{m+1}\ell_\bullet$, with
  $e(\pi_m(s(q)))=\sigma(q_1)+\theta(q_2)$ for every $q\in\F_p^r\times\Cyc p{m+1}\ell$.
\end{enumerate}
\end{proposition}
% Lean: isHostKraCube_valCast, exists_lift_morphism (B0063/Abelian/Section.lean)

\begin{proof}
(a) Write $c=\ppd(x,h)$ (\cref{lem:mobius-degree}(c), \cref{lem:parallelepipeds}(f)). As Möbius coefficients
commute with homomorphisms (\cref{lem:hostkra}(f)), the $t$-th coordinate of the Möbius coefficient at
$S\subseteq\nset d$ is the image of the integer $\mu\bigl(v\mapsto\val(c(v)_t)\bigr)(S)$, which is the cube
difference $\cdiff{(h_s)_{s\in S}}F(x)$ of $F(y)=\val(y_t)$ (\cref{lem:filtered-polymaps}(b)). Since $F$ has
$p$-adic degree $1$ (\cref{lem:padic-val}), $p^{\cexp p1{\card S}}$ divides it (\ref{id:prodval-b}), so the
coefficient lies in level $\card S$ (\cref{def:cyclic}), and \cref{lem:hostkra}(a) applies.

(b) Let $R=\cexp p1{m+2}\ge1$ (\ref{id:prodval-c}), so that
$\Cyc p{m+1}{\underline1}=(\Zm{p^R})^r$. The cyclic filtrations of $\Cyc p{m+1}{\underline1}$ and of
$\Cyc p{m+1}\ell$ ($\ell_i\ge2$) have adapted bases for $(p,m+1)$ (\cref{prop:cyclic}(h)), and so has their
product $\Gamma'$ (\cref{prop:adapted}(d)). Reduction modulo $p$, $\rho\colon(\Zm{p^R})^r\to\F_p^r$, maps level $i$
of $\Cyc p{m+1}{\underline1}_\bullet$ into level $i$ of $\degF{\F_p^r}1$, as $\cexp p1i\ge1$ for $i\ge2$.

Let $b_Q(q)=\sigma(\rho(q_1))+\theta(q_2)$. Then $e^{-1}\circ b_Q$ is a morphism $\Df{\Gamma'}\to\fac Nm$: for
a Host--Kra cube $(c_1,c_2)$ of $\Gamma'$ (\cref{prop:adapted}(d)), $\rho\circ c_1$ has degree $<2$
(\cref{lem:hostkra}(e), \cref{lem:degree-nilspace}(b)), so $\sigma\circ\rho\circ c_1$ is a Host--Kra cube of
$H$ by \cref{prop:parametrisation}(h), and so is $\theta\circ c_2$ (\cref{lem:layer}(g), \cref{lem:hostkra}(e)),
hence their sum. As the group is finite, \cref{cor:splitting-lift} gives a morphism $\hat s\colon\Df{\Gamma'}\to N$
with $\pi_m\circ\hat s=e^{-1}\circ b_Q$.

Let $\tau(x)_t=\val(x_t)\bmod p^R$, so that $\rho\circ\tau=\mathrm{id}$, and $s(q)=\hat s(\tau(q_1),q_2)$. For a
Host--Kra cube $(c_1,c_2)$ of $\Gamma$, $c_1$ has degree $<2$, so $\tau\circ c_1$ is a Host--Kra cube of
$\Cyc p{m+1}{\underline1}_\bullet$ by (a) with $m+1$ in place of $m$, and $(\tau\circ c_1,c_2)$ one of
$\Gamma'$ (\cref{prop:adapted}(d), \cref{lem:degree-nilspace}(b)). So $s$ is a morphism, and
$e(\pi_m(s(q)))=b_Q(\tau(q_1),q_2)=\sigma(q_1)+\theta(q_2)$.
\end{proof}

\subsection{The kernel cocycle and the gluing}\label{sec:abelian-gluing}

\begin{definition}\label{def:kernel-cocycle}
Let $X$ be a set, $m\in\N$, $N$ an $(m+1)$-step nilspace on $X$ with structure group $Z$
(\cref{def:structure-group}), $Q$ an abelian group and $s\colon Q\to X$. For $u,q\in Q$ the \emph{kernel
cocycle} is $\kappa_s(u,q)=\adiff\bigl(s(q),s(q+u)\bigr)\in Z$, where $\adiff$ is taken for the action of $Z$
on $X$ (\cref{def:extension}).
\end{definition}
% Lean: kernelCocycle (B0063/Abelian/Kernel.lean)

The kernel cocycle is the obstruction to descending $s$ along a subgroup $K$ on which the parametrisation is
constant: $s(q+u)=\kappa_s(u,q)+s(q)$ for $u\in K$ (\cref{lem:kernel-cocycle}(c)), and for $u$ in level $j$ of
the filtration it has degree $<(m+2)\tm j$ along Host--Kra cubes (\cref{lem:kernel-cocycle}(e)). The kernel of the
parametrisation lies in level $p+1$ (\cref{lem:step-arith}(c)), so the cocycle is constant up to step $p+1$,
where \cref{prop:gluing} absorbs it into the structure group, and of degree $<2$ at step $p+2$, where it is
removed after applying characters of the structure group (\cref{prop:character-coordinates}).

\begin{lemma}\label{lem:kernel-cocycle}
Let $X$ be a set, $N$ a nilspace on $X$, $Q$ an abelian group and $s\colon Q\to X$.
\begin{enumerate}[label=(\alph*)]
\item Let $\Gamma$ be a filtration of $Q$ such that $s$ is a morphism $\Df\Gamma\to N$, and $c$ a Host--Kra
  cube of $\Gamma$ on a finite set $J$. Then $s\circ c\in\cubes NJ$.
\end{enumerate}
In (b) to (e) let moreover $m\in\N$, $B$ a set, $e\colon\fac Nm\to B$ a bijection, $\iota\colon Q\to B$ a map with
$e(\pi_m(s(q)))=\iota(q)$ for every $q\in Q$, and $K$ a subgroup of $Q$ with $\iota(q+u)=\iota(q)$ for all
$q\in Q$ and $u\in K$. In (c) to (e) let $N$ be $(m+1)$-step, with structure group $Z$.
\begin{enumerate}[label=(\alph*),resume]
\item If $u\in K$, then $\pi_m(s(q))=\pi_m(s(q+u))$ for every $q$.
\item If $u\in K$, then $\kappa_s(u,q)+s(q)=s(q+u)$ for every $q$.
\item If $u,u'\in K$, then $\kappa_s(u+u',q)=\kappa_s(u,q+u')+\kappa_s(u',q)$ for every $q$.
\item Let $\Gamma$ be a filtration of $Q$ such that $s$ is a morphism $\Df\Gamma\to N$, $j\in\N$,
  $u\in K\cap\Gamma_j$, $d\in\N$ and $\gamma$ a Host--Kra cube of $\Gamma$ on $\nset d$. Then
  $v\mapsto\kappa_s(u,\gamma(v))$ has degree $<(m+2)\tm j$.
\end{enumerate}
\end{lemma}
% Lean: mem_cubeOn_of_isHostKraCube, factorMap_add_eq, kernelCocycle_vadd, kernelCocycle_add, isDegreeLT_kernelCocycle (B0063/Abelian/Kernel.lean)

\begin{proof}
(a) Transport $c$ to $\cube{\card J}$ along a bijection $J\cong\nset{\card J}$ (\cref{lem:hostkra}(c)), apply
$s$ and transport back (\cref{lem:nilspace-basic}(b)).

(b) $e(\pi_m(s(q)))=\iota(q)=\iota(q+u)=e(\pi_m(s(q+u)))$, and $e$ is injective.

(c), (d) The factor map $\pi_m$ is a degree-$(m+1)$ extension of $\fac Nm$ by $Z$
(\cref{prop:extension-axioms}(g)), by (b) the points $s(q)$, $s(q+u)$ lie in one fibre, and so do $s(q)$, $s(q+u')$, $s(q+u'+u)$, and in a
fibre $\adiff(x,y)+x=y$ and $\adiff(y,z)+\adiff(x,y)=\adiff(x,z)$ (\cref{prop:extension-lifting}(b)).

(e) Let $h_1(w)=\gamma(w|_{\nset d})$ and $h_2=\arr_{\nset j}(\gamma,\gamma+u)$ on
$\cube{\nset j\sqcup\nset d}$. The map $h_1$ is $\gamma$ composed with a discrete cube morphism, hence a
Host--Kra cube of $\Gamma$ (\cref{lem:hostkra}(c)); $h_2$ is a Host--Kra cube of $\Gamma$ by
\cref{prop:adapted}(c), since $u\in\Gamma_j=\Gamma_{\card{\nset j}}$. By (a), $s\circ h_1$ and $s\circ h_2$ are
cubes of $N$ on $\nset j\sqcup\nset d$, and for every $w$ the points $s(h_1(w))$ and $s(h_2(w))$ lie in one
fibre of $\pi_m$: if $w_a=1$ for every $a\in\nset j$, then $h_2(w)=h_1(w)+u$ and (b) applies, and otherwise
$h_2(w)=h_1(w)$. By \cref{prop:extension-lifting}(b), $w\mapsto\adiff(s(h_1(w)),s(h_2(w)))$ has degree $<m+2$.
This map equals $\kappa_s(u,\gamma(w|_{\nset d}))$ if $w_a=1$ for every $a\in\nset j$, and $\adiff(x,x)=0$
otherwise (\cref{prop:extension-lifting}(b), as $0+x=x$). By \cref{lem:block}(f), $v\mapsto\kappa_s(u,\gamma(v))$
has degree $<(m+2)\tm j$.
\end{proof}

\begin{proposition}\label{prop:gluing}
Let $X$ be a set, $m\in\N$, $N$ an $(m+1)$-step nilspace on $X$ with structure group $Z$, $p$ a prime such
that $N$ is $p$-homogeneous, $Q$ an abelian group with a filtration $\Gamma$ such that $\Gamma_{m+2}=0$, $B$
an abelian group, $H$ a family of subgroups of $B$, $e\colon\fac Nm\to B$ a bijection that is a cube
isomorphism $\fac Nm\to\Df H$, $s\colon Q\to X$ a morphism $\Df\Gamma\to N$, $\iota\colon Q\to B$ a map with
$e(\pi_m(s(q)))=\iota(q)$ for every $q$, and $K$ a subgroup of $Q$. Assume:
\begin{enumerate}[label=(\roman*)]
\item $\iota(q+u)=\iota(q)$ for all $q\in Q$ and $u\in K$;
\item $\iota(q)=\iota(q')$ implies $q'-q\in K$;
\item $\iota$ is surjective;
\item for every $d\in\N$ and every Host--Kra cube $c$ of $H$ on $\nset d$ there is a Host--Kra cube $\gamma$
  of $\Gamma$ on $\nset d$ with $\iota\circ\gamma=c$;
\item $\kappa_s(u,q)=\kappa_s(u,q')$ for all $u\in K$ and $q,q'\in Q$.
\end{enumerate}
Then there are an abelian group $A$, a $p$-homogeneous filtration $G$ of $A$ with $G_{m+2}=0$, and a
bijection $E\colon X\to A$ that is a cube isomorphism $N\to\Df G$.
\end{proposition}
% Lean: exists_isIsomorphism_of_surjection (B0063/Abelian/Isomorphism.lean)

\begin{proof}
We number the axioms (\cref{def:extension}) of the degree-$(m+1)$ extension $\pi_m$ of $\fac Nm$ by $Z$
(\cref{prop:extension-axioms}(g)). By (v) and \cref{lem:kernel-cocycle}(d), $\cst(u)=\kappa_s(u,q)$ does not
depend on $q$ and $\cst\colon K\to Z$ is a homomorphism. Let $K'=\{(u,-\cst(u)):u\in K\}$,
$\tilde\Gamma=\Gamma\times\degF Z{m+1}$ (a filtration by \cref{lem:degree-nilspace}(a), \cref{prop:adapted}(d)),
$A=(Q\times Z)/K'$ and $G=\tilde\Gamma/K'$ (\cref{prop:filtered-factors}(d)); $G_{m+2}=0$ as $\tilde\Gamma_{m+2}=\Gamma_{m+2}\times0=0$.

By \cref{lem:kernel-cocycle}(c), $\phi(q,z)=z+s(q)$ is constant on the cosets of $K'$, and the induced map
$\bar\phi\colon A\to X$ is a bijection. Indeed, if $z+s(q)=z'+s(q')$, axiom~(1) gives
$\pi_m(s(q))=\pi_m(s(q'))$, hence $\iota(q)=\iota(q')$, so $u=q'-q\in K$ by (ii), and axiom~(3) applied to $z+s(q)=(z'+\cst(u))+s(q)$ gives
$(q',z')-(q,z)\in K'$; and for $x\in X$, (iii) and the injectivity of $e$ give $q$ with $\pi_m(s(q))=\pi_m(x)$ and axiom~(2) gives $z$
with $z+s(q)=x$. Let $E=\bar\phi^{-1}$.

For a $d$-cube $c$ of $N$, $e\circ\pi_m\circ c$ is a Host--Kra cube of $H$, and (iv) gives a Host--Kra cube
$\gamma$ of $\Gamma$ with $\iota\circ\gamma=e\circ\pi_m\circ c$, hence $\pi_m\circ s\circ\gamma=\pi_m\circ c$ as $e$ is injective. Then $\eta_v=\adiff(s(\gamma(v)),c(v))$
satisfies $\eta_v+s(\gamma(v))=c(v)$ (\cref{prop:extension-lifting}(b)) and has degree $<m+2$ by axiom~(5) applied to the cubes $s\circ\gamma$ and $c$,
so it is a Host--Kra cube of $\degF Z{m+1}$ (\cref{lem:degree-nilspace}(b)), and $E\circ c$, the image of
$(\gamma,\eta)$, is a Host--Kra cube of $G$ (\cref{prop:adapted}(d), \cref{prop:filtered-factors}(d)).
Conversely, a Host--Kra cube of $G$ lifts to a Host--Kra cube $(g_1,g_2)$ of $\tilde\Gamma$
(\cref{prop:filtered-factors}(d)); $s\circ g_1$ is a cube of $N$ and $g_2$ has degree $<m+2$, so axiom~(4) makes $\bar\phi$ of it, $v\mapsto g_2(v)+s(g_1(v))$, a cube
of $N$. So $E$ is a cube isomorphism $N\to\Df G$, and $\Df G$ is $p$-homogeneous as $N$ is (\cref{prop:filtered-factors}(b)), and so is $G$
(\cref{prop:homog-converse}(e)).
\end{proof}

\begin{proposition}\label{prop:abelian-step}
Let $p$ be a prime and $m\in\N$ with $m\le p$. Let $X$ be a finite set, $N$ an $(m+1)$-step $p$-homogeneous
nilspace on $X$, $B$ an abelian group, $H$ a $p$-homogeneous filtration of $B$ with $H_{m+1}=0$, and
$e\colon\fac Nm\to B$ a bijection that is a cube isomorphism $\fac Nm\to\Df H$. Then there are an abelian
group $A$, a $p$-homogeneous filtration $G$ of $A$ with $G_{m+2}=0$, and a bijection $E\colon X\to A$ that
is a cube isomorphism $N\to\Df G$.
\end{proposition}
% Lean: exists_isIsomorphism_filtered (B0063/Abelian/Main.lean)

\begin{proof}
As $B$ is in bijection with $\fac Nm$, the image of $X$, it is finite, and \cref{prop:parametrisation}(m) gives $r$, $b_1$, $n$, $b$, $\ell$; with $\sigma$, $\theta$,
$\iota$ as in \cref{def:layer}, $Q=\F_p^r\times\Cyc p{m+1}\ell$, the filtration
$\Gamma=\degF{\F_p^r}1\times\Cyc p{m+1}\ell_\bullet$ (with $\Gamma_{m+2}=0$ by \cref{lem:degree-nilspace}(a),
\cref{prop:cyclic}(c),(f), \cref{prop:adapted}(d)), $s$ from \cref{prop:lifted-morphism}(b) and
$K=\{0\}\times\ker\theta$ we apply \cref{prop:gluing}. Its conditions (i) to (iv) are
\cref{prop:parametrisation}(k), (i) and (l), a map of degree $<2$ being a Host--Kra cube of $\degF{\F_p^r}1$
(\cref{lem:degree-nilspace}(b), \cref{prop:adapted}(d)).

For (v), let $u\in K$ and $q,q'\in Q$. By \cref{prop:parametrisation}(k), $u_1=0$ and $\theta(u_2)=0$, so
$u_2\in\Cyc p{m+1}\ell_{p+1}\subseteq\Cyc p{m+1}\ell_{m+1}$ by \cref{lem:step-arith}(c) and $m+1\le p+1$; hence
$u\in\Gamma_{m+1}$. The map $\gamma\colon\cube1\to Q$ with $\gamma(v)=q'$ if $v_0=1$ and $\gamma(v)=q$
otherwise is a Host--Kra cube of $\Gamma$ (\cref{lem:hostkra}(d)). By \cref{lem:kernel-cocycle}(e) with
$j=m+1$, the map $v\mapsto\kappa_s(u,\gamma(v))$ has degree $<1$, so it is constant (\cref{lem:degree-zero}),
and $\kappa_s(u,q)=\kappa_s(u,q')$. \Cref{prop:gluing} gives $A$, $G$ and $E$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:thresholds}(a), forward implication}{the threshold theorem, part (a), forward implication}}\label{sec:abelian-proof}

\begin{proof}[Proof of \cref{thm:thresholds}(a), forward implication]
Induction on $k$. For $k=0$, $X$ is a point (\cref{lem:zero-step}) and the trivial group with $G_i=A$
works, all maps from a discrete cube being constant cubes (\cref{lem:nilspace-basic}(a),(b)). For
$k=m+1\le p+1$, the factor $\fac Nm$ is finite, non-empty, $m$-step (\cref{prop:factor}(e)) and
$p$-homogeneous (\cref{prop:filtered-factors}(c)), so the induction hypothesis gives $B$, $H$, $e$ for
\cref{prop:abelian-step}, which applies as $m\le p$.
\end{proof}

\section{Nilspaces of step \texorpdfstring{$p+2$}{p+2}}\label{sec:subabelian}

This section proves the forward implication of \cref{thm:thresholds}(b) for an abelian group $A$ that need
not be finite; the proof of \cref{thm:thresholds} in \cref{sec:twisted-proofs} then makes $A$ finite. For $k=p+2$ and $X\ne\emptyset$ the factor $\fac N{p+1}$ is cube-isomorphic to a group nilspace $\Df H$ on a group $B$ by the forward implication of \cref{thm:thresholds}(a), and we keep the parametrisation and the lifted morphism $s$ of
\cref{sec:abelian}; for every homomorphism $\lambda$ from the structure group to $\Q/\Z$ we construct a
$\lambda$-equivariant function $\Phi\colon X\to\Q/\Z$ of degree $<p+3$ on cubes
(\cref{prop:character-coordinates}).

\begin{lemma}\label{lem:character}
\begin{enumerate}[label=(\alph*)]
\item Let $Y$ be an abelian group, $S$ and $V$ subgroups of $Y$, and $g\colon S\to\Q/\Z$ a homomorphism with
  $g(w)=0$ for every $w\in S\cap V$. Then there is a homomorphism $\chi\colon Y\to\Q/\Z$ with $\chi(w)=g(w)$
  for every $w\in S$ and $\chi(v)=0$ for every $v\in V$.
\item Let $\iota$ be a finite set, $A$ an abelian group, $f\colon\cube\iota\to\Z$, $g\colon\cube\iota\to A$
  and $r\in\N$. If $\mu f(S)\,\mu g(T)=0$ for all $S,T\subseteq\iota$ with $r\le\card S+\card T$, then
  $v\mapsto f(v)g(v)$ has degree $<r$.
\item Let $Q$ and $T$ be abelian groups, $\Gamma$ a filtration of $Q$, $f\colon Q\to T$ and $r\in\N$ such
  that $f\circ\gamma$ has degree $<r$ for every $d\in\N$ and every Host--Kra cube $\gamma$ of $\Gamma$ on
  $\nset d$. Let $j\in\N$, $a\in\Gamma_j$, $n\in\N$ and $c_0$ a Host--Kra cube of $\Gamma$ on $\nset n$.
  Then $w\mapsto f(c_0(w)+a)-f(c_0(w))$ has degree $<r\tm j$.
\item Let $\iota$ be a finite set, $A$ and $B$ abelian groups, $r\in\N$, $f\colon\cube\iota\to A$ of degree
  $<r$ and $\varphi\colon A\to B$ a homomorphism. Then $\varphi\circ f$ has degree $<r$.
\end{enumerate}
\end{lemma}
% Lean: exists_character_extension, isDegreeLT_smul_of_mobius, isDegreeLT_sub_of_forall (B0063/Subabelian/Character.lean), IsDegreeLT.map (B0063/Subabelian/Affine.lean)

\begin{proof}
(a) Since $g$ vanishes on $S\cap V$, it induces a homomorphism on $S/(S\cap V)$, which embeds in $Y/V$. The
group $\Q/\Z$ is divisible, hence injective, so this homomorphism extends to $Y/V$; composed with $Y\to Y/V$
it is the required $\chi$.

(b) Möbius inversion (\cref{lem:mobius-degree}(c)) writes $f(v)g(v)$ as the sum over $S,T\subseteq\iota$ of
$[S\cup T\subseteq\supp v]\,\mu f(S)\,\mu g(T)$. The terms with $\card S+\card T\ge r$ vanish, each other term
has degree $<\card{S\cup T}+1\le r$ (\cref{lem:mobius-degree}(d)(ii)), and so has the sum
(\cref{lem:mobius-degree}(d)(i)).

(c) Since $a\in\Gamma_j$, the arrow $\arr_{\nset j}(c_0,c_0+a)$ is a Host--Kra cube of $\Gamma$ on
$\nset j\sqcup\nset n$ (\cref{prop:adapted}(c), \cref{lem:hostkra}(c)). After relabelling by $\nset{j+n}$
(\cref{lem:hostkra}(c)), $f$ composed with it has degree $<r$, and so has $u\mapsto f(c_0(u|_{\nset n}))$
(\cref{lem:mobius-degree}(d)(v)). Their difference is $f(c_0(w)+a)-f(c_0(w))$, with $w=u|_{\nset n}$, on the
face $\{u_b=1\text{ for } b\in\nset j\}$ and $0$ off it, so \cref{lem:block}(f) gives degree $<r\tm j$.

(d) By \cref{lem:hostkra}(f), $\mu(\varphi\circ f)(S)=\varphi(\mu f(S))$, which is $0$ for $\card S\ge r$ by
\cref{lem:mobius-degree}(c).
\end{proof}

\begin{lemma}\label{lem:affine}
Let $p$ be a prime and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $d\in\N$, $c\colon\cube d\to\F_p^r$ of degree $<2$, $t\in\nset r$ and $S\subseteq\nset d$. Then
  $p^{\cexp p1{\card S}}$ divides $\mu\bigl(v\mapsto\val(c(v)_t)\bigr)(S)$.
\end{enumerate}
In (b) and (c) let $Y$ and $T$ be abelian groups, $F$ a filtration of $Y$,
$\Gamma=\degF{\F_p^r}1\times F$, and $f\colon\F_p^r\times Y\to T$ such that $f\circ\gamma$ has degree $<2$ for
every $d\in\N$ and every Host--Kra cube $\gamma$ of $\Gamma$ on $\nset d$.
\begin{enumerate}[label=(\alph*),resume]
\item $f(q+a)=f(q)$ for every $q\in\F_p^r\times Y$ and every $a\in\Gamma_2$.
\item If $F_2=Y$, then $f(q)=f(0)+\sum_{t\in\nset r}\val(q_{1,t})\bigl(f(e_t,0)-f(0)\bigr)$ for every
  $q=(q_1,q_2)\in\F_p^r\times Y$, where $q_{1,t}$ is the $t$-th coordinate of $q_1$.
\end{enumerate}
\end{lemma}
% Lean: pow_ceilExponent_dvd_mobius_val, eq_of_add_mem_two, eq_affine (B0063/Subabelian/Affine.lean)

\begin{proof}
(a) As in the proof of \cref{prop:lifted-morphism}(a): $c=\ppd(x,h)$ (\cref{lem:mobius-degree}(c),
\cref{lem:parallelepipeds}(f)), the Möbius coefficient is the cube difference of $y\mapsto\val(y_t)$ along
$(h_s)_{s\in S}$ at $x$ (\cref{lem:filtered-polymaps}(b)), and this map has $p$-adic degree $1$
(\cref{lem:padic-val}), so (\ref{id:prodval-b}) applies.

(b) $\Gamma$ is a filtration (\cref{lem:degree-nilspace}(a), \cref{prop:adapted}(d)); \cref{lem:character}(c)
with $j=2$, $n=0$ and the constant cube $q$ (\cref{lem:hostkra}(d)) gives a map on $\cube0$ of degree $<0$,
which vanishes.

(c) By \cref{lem:character}(c) with $j=1$, $n=1$ and the Host--Kra cube with values $q$ and $q'$
(\cref{lem:hostkra}(d)), $f(q+a)-f(q)$ is independent of $q$ (\cref{lem:degree-zero}), so
$g(x)=f(x,0)-f(0)$ is additive and $g(x)=\sum_t\val(x_t)\,g(e_t)$. By (b) with $a=(0,y)\in\Gamma_2=\{0\}\times F_2=\{0\}\times Y$,
$f(q)=f(q_1,0)=f(0)+g(q_1)$.
\end{proof}

\begin{proposition}\label{prop:character-coordinates}
Let $p$ be a prime, $X$ a finite set, $N$ a $(p+2)$-step nilspace on $X$ with structure group $Z=Z_{p+2}(N)$, $B$ an
abelian group, $H$ a $p$-homogeneous filtration of $B$ with $H_{p+2}=0$, and $e\colon\fac N{p+1}\to B$ a
bijection that is a cube isomorphism $\fac N{p+1}\to\Df H$. Let $r\in\N$ and $b_1\in B^r$ satisfy (span) and
(ind) of \cref{sec:abelian-parametrisation}, let $n\in\N$ and $(b,\ell)$ be a layer family of $H$ for the
levels $2$ to $p+1$ with $p^{\cexp p{\ell_i}{p+3}}b_i=0$ for every $i$, let $\sigma$ and $\theta$ be as in
\cref{def:layer}, with $\theta$ the layer map of $\Cyc p{p+2}\ell$, and let
$s\colon\F_p^r\times\Cyc p{p+2}\ell\to X$ be a morphism $\Df\Gamma\to N$, where
$\Gamma=\degF{\F_p^r}1\times\Cyc p{p+2}\ell_\bullet$, with $e(\pi_{p+1}(s(q)))=\sigma(q_1)+\theta(q_2)$ for
every $q$. Then for every homomorphism $\lambda\colon Z\to\Q/\Z$ there is $\Phi\colon X\to\Q/\Z$ such that
$\Phi\circ c$ has degree $<p+3$ for every $d\in\N$ and every $c\in\cubes Nd$, and
$\Phi(z+x)=\Phi(x)+\lambda(z)$ for all $z\in Z$ and $x\in X$.
\end{proposition}
% Lean: exists_character_coordinate (B0063/Subabelian/Main.lean)

At step $p+2$ the kernel $K=\{0\}\times\ker\theta$ lies in level $p+1$ of $\Gamma$, so the kernel cocycle has
degree $<2$ along Host--Kra cubes and, after a character $\lambda$ of $Z$ is applied, is affine in the parameter
(\cref{lem:affine}(c)). The proof writes it as the coboundary $\Psi(q+(0,w))-\Psi(q)$ of an explicit $\Psi$ of
degree $<p+3$, and $\Psi$, corrected by $\lambda$ of the difference to $s$, descends to $X$.

\begin{proof}
Let $\lambda$ be given. The factor map $\pi_{p+1}$ is a degree-$(p+2)$ extension of $\fac N{p+1}$ by $Z$
(\cref{prop:extension-axioms}(g)); we use its axioms (\cref{def:extension}) by number. Since $\ell_i\ge2$ for every
$i$, the cyclic filtration is a filtration whose level $2$ is everything (\cref{prop:cyclic}(e),(f)), and $\Gamma$ is a
filtration (\cref{lem:degree-nilspace}(a), \cref{prop:adapted}(d)). Write $Q=\F_p^r\times\Cyc p{p+2}\ell$,
$\iota(q)=\sigma(q_1)+\theta(q_2)$ and $K=\{0\}\times\ker\theta$. By \cref{prop:parametrisation}(k),
$\iota(q+u)=\iota(q)$ for $u\in K$, and $\iota(q)=\iota(q')$ implies $q'-q\in K$; so
\cref{lem:kernel-cocycle}(b) to (e) apply with $m=p+1$.

For $w\in\ker\theta$ and $q\in Q$ put $F_w(q)=\lambda(\kappa_s((0,w),q))$.

Step 1: for $w\in\ker\theta$, $d\in\N$ and every Host--Kra cube $\gamma$ of $\Gamma$ on $\nset d$,
$F_w\circ\gamma$ has degree $<2$. Indeed, $w\in\Cyc p{p+2}\ell_{p+1}$ by \cref{lem:step-arith}(c) (with $m=p+1$ and $j=p+1$), so
$(0,w)\in K\cap\Gamma_{p+1}$; \cref{lem:kernel-cocycle}(e) with $j=p+1$ gives degree $<(p+3)-(p+1)=2$ for
$v\mapsto\kappa_s((0,w),\gamma(v))$, and $\lambda$ preserves this (\cref{lem:character}(d)).

Step 2: $F_{w+w'}=F_w+F_{w'}$ for $w,w'\in\ker\theta$. By \cref{lem:kernel-cocycle}(d),
$\kappa_s((0,w+w'),q)=\kappa_s((0,w),q+(0,w'))+\kappa_s((0,w'),q)$; applying $\lambda$ gives
$F_{w+w'}(q)=F_w(q+(0,w'))+F_{w'}(q)$. Since $(0,w')\in\Gamma_2$ (level $2$ of
$\degF{\F_p^r}1$ contains $0$ and level $2$ of the cyclic filtration is everything), Step 1 and
\cref{lem:affine}(b) give $F_w(q+(0,w'))=F_w(q)$.

Step 3. By Step 2 the maps $\ker\theta\to\Q/\Z$, $w\mapsto F_w(0)$ and, for $t\in\nset r$,
$\alpha_t(w)=F_w(e_t,0)-F_w(0)$, are homomorphisms. If $w\in\ker\theta\cap\Cyc p{p+2}\ell_{p+2}$, then
$\alpha_t(w)=0$: here $(0,w)\in K\cap\Gamma_{p+2}$, the map $\gamma\colon\cube1\to Q$ with $\gamma(v)=(e_t,0)$ if
$v_0=1$ and $\gamma(v)=0$ otherwise is a Host--Kra cube of $\Gamma$ (\cref{lem:hostkra}(d)), and
\cref{lem:kernel-cocycle}(e) with $j=p+2$ and \cref{lem:character}(d) show that $v\mapsto F_w(\gamma(v))$ has
degree $<1$, so it is constant (\cref{lem:degree-zero}).

Step 4. By \cref{lem:character}(a) with $V=0$ there is a homomorphism $D\colon\Cyc p{p+2}\ell\to\Q/\Z$
with $D(w)=F_w(0)$ for $w\in\ker\theta$. By \cref{lem:character}(a) and Step 3, for every $t$ there is a
homomorphism $\chi_t\colon\Cyc p{p+2}\ell\to\Q/\Z$ with $\chi_t(w)=\alpha_t(w)$ for $w\in\ker\theta$ and
$\chi_t=0$ on $\Cyc p{p+2}\ell_{p+2}$; this vanishing is what Step 6 uses.

Step 5. Put $\Psi(x,y)=D(y)+\sum_t\val(x_t)\chi_t(y)$ on $Q$. For $q\in Q$ and $w\in\ker\theta$,
\[
\Psi(q+(0,w))-\Psi(q)=D(w)+\sum_t\val(q_{1,t})\chi_t(w)
=F_w(0)+\sum_t\val(q_{1,t})\bigl(F_w(e_t,0)-F_w(0)\bigr)=F_w(q),
\]
where the last equality is \cref{lem:affine}(c), applied to $f=F_w$, $Y=\Cyc p{p+2}\ell$ and the cyclic
filtration, using Step 1.

Step 6: $\Psi\circ\gamma$ has degree $<p+3$ for every Host--Kra cube $\gamma=(\gamma_1,\gamma_2)$ of
$\Gamma$ on $\nset d$. The component $\gamma_1$ has degree $<2$ (\cref{prop:adapted}(d), \cref{lem:degree-nilspace}(b)), and
$\gamma_2$ is a Host--Kra cube of the cyclic filtration (\cref{prop:adapted}(d)). Since level $p+3$ of the cyclic
filtration is $0$ (\cref{prop:cyclic}(c)), $\gamma_2$ has degree $<p+3$ (\cref{lem:hostkra}(c)), and so has
$D\circ\gamma_2$ (\cref{lem:character}(d)). Fix $t$ and apply \cref{lem:character}(b) to $f(v)=\val(\gamma_1(v)_t)$,
$g=\chi_t\circ\gamma_2$ and $r=p+3$. Let $S,T\subseteq\nset d$ with $\card S+\card T\ge p+3$ and
$E=\cexp p1{\card S}$. By \cref{lem:affine}(a), $\mu f(S)=p^Ez$ with $z\in\Z$, and
$\mu g(T)=\chi_t(\mu\gamma_2(T))$ (\cref{lem:hostkra}(f)). So $\mu f(S)\mu g(T)=z\,\chi_t(p^E\mu\gamma_2(T))$.
Here $\mu\gamma_2(T)$ lies in level $\card T$ (\cref{lem:hostkra}(a)), so $p^E\mu\gamma_2(T)$ lies in level
$\card T+E(p-1)$, because the cyclic filtration is $p$-homogeneous (\cref{prop:cyclic}(g), \cref{prop:homog-filtration}(a)).
By (\ref{id:prodval-c}), $\card S\le1+E(p-1)$, so $\card T+E(p-1)\ge\card T+\card S-1\ge p+2$, and
$p^E\mu\gamma_2(T)$ lies in level $p+2$, where $\chi_t$ vanishes. Hence $v\mapsto\val(\gamma_1(v)_t)\chi_t(\gamma_2(v))$
has degree $<p+3$, and summing over $t$ gives the claim.

Step 7: definition of $\Phi$. For each $x\in X$ choose $q_x\in Q$ with
$\iota(q_x)=e(\pi_{p+1}(x))$ (\cref{prop:parametrisation}(i)); then $\pi_{p+1}(s(q_x))=\pi_{p+1}(x)$, since $e$ is
injective. Put $\Phi(x)=\Psi(q_x)+\lambda(\adiff(s(q_x),x))$.

Step 8: $\Phi(z+s(q))=\Psi(q)+\lambda(z)$ for all $q\in Q$ and $z\in Z$. Let $x=z+s(q)$. By axiom~(1),
$\pi_{p+1}(s(q_x))=\pi_{p+1}(x)=\pi_{p+1}(s(q))$, so $\iota(q)=\iota(q_x)$ and $q_x=q+(0,w)$ with
$w\in\ker\theta$ (\cref{prop:parametrisation}(k)). By \cref{lem:kernel-cocycle}(c),
$s(q_x)=\kappa_s((0,w),q)+s(q)$. With $\eta=\adiff(s(q_x),x)$ we have $\eta+s(q_x)=x$
(\cref{prop:extension-lifting}(b)), so $(\eta+\kappa_s((0,w),q))+s(q)=x=z+s(q)$, and axiom~(3) gives
$\eta+\kappa_s((0,w),q)=z$. Therefore, by Step 5,
\[
\Phi(x)=\Psi(q+(0,w))+\lambda(z)-\lambda(\kappa_s((0,w),q))=\Psi(q)+F_w(q)+\lambda(z)-F_w(q)=\Psi(q)+\lambda(z).
\]

Step 9: the degree. Let $c\in\cubes Nd$. Then $\pi_{p+1}\circ c$ is a cube of $\fac N{p+1}$ (\cref{prop:factor}(f)), so
$e\circ\pi_{p+1}\circ c$ is a Host--Kra cube of $H$, and
\cref{prop:parametrisation}(l) gives $c_1$ of degree $<2$ and a Host--Kra cube $c_2$ of the cyclic filtration with
$\iota(c_1(v),c_2(v))=e(\pi_{p+1}(c(v)))$; so $\gamma=(c_1,c_2)$ is a Host--Kra cube of $\Gamma$
(\cref{lem:degree-nilspace}(b), \cref{prop:adapted}(d)), $s\circ\gamma$ is a cube of $N$, and $\pi_{p+1}(s(\gamma(v)))=\pi_{p+1}(c(v))$.
Let $\eta_v=\adiff(s(\gamma(v)),c(v))$, so that $\eta_v+s(\gamma(v))=c(v)$; by axiom~(5),
$v\mapsto\eta_v$ has degree $<p+3$. By Step 8, $\Phi(c(v))=\Psi(\gamma(v))+\lambda(\eta_v)$, which has degree
$<p+3$ by Step 6 and \cref{lem:character}(d).

Step 10: equivariance. Let $z\in Z$ and $x\in X$, and $\eta=\adiff(s(q_x),x)$, so $x=\eta+s(q_x)$. By
Step 8, $\Phi(z+x)=\Phi((z+\eta)+s(q_x))=\Psi(q_x)+\lambda(z)+\lambda(\eta)=\Phi(x)+\lambda(z)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:thresholds}(b), forward implication, for $A$ not necessarily finite]
If $X$ is empty, the trivial group and the empty map will do; let $X\ne\emptyset$. If $k\le p+1$, the cube
isomorphism $e\colon N\to\Df G$
of the forward implication of \cref{thm:thresholds}(a), with $G_{k+1}=0$, is the required map: Host--Kra cubes of $G$ have degree $<k+1$
(\cref{lem:hostkra}(c), \cref{lem:mobius-degree}(c)).

Let $k=p+2$ and $Z=Z_{p+2}(N)$. The factor $\fac N{p+1}$ is finite, non-empty, $(p+1)$-step
(\cref{prop:factor}(e)) and $p$-homogeneous (\cref{prop:filtered-factors}(c)), so the forward implication of
\cref{thm:thresholds}(a) gives a finite abelian group $B$ with a $p$-homogeneous filtration $H$, $H_{p+2}=0$, and a bijection $e\colon\fac N{p+1}\to B$ that is a cube isomorphism $\fac N{p+1}\to\Df H$. \Cref{prop:parametrisation}(m) with $m=p+1$ and \cref{prop:lifted-morphism}(b) give
the data of \cref{prop:character-coordinates}, which gives $\Phi_\lambda$ for every $\lambda\in\Hom(Z,\Q/\Z)$.
Let $I=\Hom(B,\Q/\Z)\sqcup\Hom(Z,\Q/\Z)$, $A=(\Q/\Z)^I$, $f(x)(\chi)=\chi(e(\pi_{p+1}(x)))$ and
$f(x)(\lambda)=\Phi_\lambda(x)$.

$f$ is injective. Homomorphisms into $\Q/\Z$ separate the points of an abelian group (extend a non-zero homomorphism on a cyclic subgroup by \cref{lem:character}(a) with $V=0$), so $f(x)=f(x')$ gives $e(\pi_{p+1}(x))=e(\pi_{p+1}(x'))$, hence $\pi_{p+1}(x)=\pi_{p+1}(x')$ as $e$ is injective, hence
$x'=z+x$ with $z\in Z$ by axiom~(2) of the extension $\pi_{p+1}$ (\cref{prop:extension-axioms}(g)), and then
$\lambda(z)=\Phi_\lambda(x')-\Phi_\lambda(x)=0$ for every $\lambda$, so $z=0$.

$f$ is a morphism into $\Dg{p+2}A$. Möbius coefficients are computed coordinatewise (\cref{lem:hostkra}(f)). For a
cube $c$ of $N$, $\chi\circ e\circ\pi_{p+1}\circ c$ has degree $<p+2$, since $e\circ\pi_{p+1}\circ c$ is a
Host--Kra cube of $H$ (\cref{prop:factor}(f)) and $H_{p+2}=0$ (\cref{lem:hostkra}(c), \cref{lem:character}(d)), and
$\Phi_\lambda\circ c$ has degree $<p+3$ (\cref{prop:character-coordinates}); so $f\circ c$ has degree $<p+3$
(\cref{lem:mobius-degree}(c)).
\end{proof}

\section{Nilspaces on \texorpdfstring{$p^3$}{p\textasciicircum 3} points and the exact thresholds}\label{sec:twisted}

This section proves \cref{thm:twisted,thm:thresholds}. The cubes of $\Tw pb$ are the images under $\twm p$
of the Host--Kra cubes of $\Gtw pb$: the map forgets the carry of the middle coordinate and moves it, multiplied by
the first coordinate, into the last. Two lifts of one cube differ in the carry by a map of degree $<p+2$
(\cref{lem:twist-lifts}), which gives the nilspace axioms and the exact step (\cref{prop:twisted-nilspace}); the two obstructions are \cref{prop:twisted-not-group} for $b=1$ and
\cref{prop:twisted-not-subabelian} for $b\ge2$.

Throughout, $\iota,\kappa,\alpha,\beta$ denote finite sets and $A$, $Q$ abelian groups, and we use the notation
fixed at the beginning of \cref{sec:filtered} ($[v=\onev]z$, $v=(w,y)$ on $\cube{\alpha\sqcup\beta}$, antitone
families). In this section $\F_p$ denotes $\Zm p$ for every $p\in\N$, $\F_p^3=\F_p\times\F_p\times\F_p$, and
$t_1,t_2,t_3$ are the coordinates of $t\in\F_p^3$; for a map $c$ with values in $\F_p^3$ we write
$c=(c_1,c_2,c_3)$. For $\Phi\colon\N\to A$ we put $\fdiff1\Phi(n)=\Phi(n+1)-\Phi(n)$.

\subsection{The twisted cube structures}\label{sec:twisted-cubes}

\begin{definition}\label{def:twisted}
Let $p,b\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\Hsq p$ is the family of subgroups of $\Zm{p^2}$ with $\Hsq p_i=\Zm{p^2}$ for $i\le2$,
  $\Hsq p_i=p\,\Zm{p^2}$, the subgroup generated by the image of $p$, for $2<i\le p+1$, and $\Hsq p_i=0$ for
  $i>2$ with $i>p+1$.
\item $C_p=\F_p\times\Zm{p^2}\times\F_p$, with elements written $(x,y,z)$, and
  $\Gtw pb=\degF{\F_p}b\times\bigl(\Hsq p\times\degF{\F_p}{p+1+b}\bigr)$, a family of subgroups of $C_p$
  (\cref{def:degfilt,def:prodquot}). We put $e_x=(1,0,0)$, $e_y=(0,1,0)$ and $e_z=(0,0,1)$ in $C_p$.
\item $\twm p\colon C_p\to\F_p^3$ is the map $\twm p(x,y,z)=\bigl(x,\ \val y,\ z-x\fl{\val y/p}\bigr)$, where the
  natural numbers $\val y$ and $\fl{\val y/p}$ are read in $\F_p$.
\item For a map $f\colon X\to Y$ and a cube structure $\mathcal S$ on $X$, $f_*\mathcal S$ is the cube structure on
  $Y$ with $\cubes{f_*\mathcal S}n=\{f\circ q:q\in\cubes{\mathcal S}n\}$ for $n\in\N$. We put
  $\Tw pb=(\twm p)_*\Df{\Gtw pb}$.
\item A map $c\colon\cube\iota\to\F_p^3$ is a \emph{twisted cube} for $(p,b)$ on $\iota$ if there is a Host--Kra
  cube $q$ of $\Gtw pb$ on $\iota$ with $c(v)=\twm p(q(v))$ for every $v\in\cube\iota$.
\item $\red\colon\Zm{p^2}\to\F_p$ and $\dig\colon\Zm{p^2}\to\F_p$ are the maps of \cref{def:phase}. The
  \emph{digit shift} $\dsh\colon\F_p\to\Zm{p^2}$ is the homomorphism induced by $k\mapsto kp$ on $\Z$, and the
  \emph{digit lift} $\dlf\colon\F_p\to\Zm{p^2}$ sends $u$ to the image of $\val u$.
\item $\Prs0=\emptyset$ and $\Prs{m+1}=\nset2\sqcup\Prs m$ for $m\in\N$, a finite set made of $m$ disjoint
  pairs. The \emph{pair count} $\psum m\colon\cube{\Prs m}\to\N$ is given by $\psum0=0$ and
  $\psum{m+1}(v)=v_{(0)}v_{(1)}+\psum m(v|_{\Prs m})$, where $(0)$ and $(1)$ are the two elements of the copy
  of $\nset2$.
\item Let $G$ be a family of subgroups of $Q$ and $r\in\N$. A map $F\colon Q\to A$ \emph{has degree $<r$ on
  $\Df G$} if $F\circ q$ has degree $<r$ for every finite set $\iota$ and every Host--Kra cube $q$ of $G$ on
  $\iota$.
\end{enumerate}
\end{definition}
% Lean: zmodSquareFiltration, twistFiltration, twistMap, imageCubeStructure, twistedCubes (B0119/Statements/Main.lean), IsTwistedCube (B0119/Twisted/Nilspace.lean), digitShift, reduction, secondDigit (B0119/Twisted/Digit.lean), liftDigit (B0119/Twisted/Filtration.lean), Pairs, instFintypePairs, instDecidableEqPairs, instIsEmptyPairsZero, pairSum (B0119/Cube/Pairs.lean), IsFilteredPolynomialLT (B0119/Twisted/NotSubabelian.lean)

For a prime $p$, parts (a) to (d) are the objects displayed before \cref{thm:twisted}.

\begin{lemma}\label{lem:cube-products}
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a commutative ring, $r,r'\in\N$, and $f,g\colon\cube\iota\to R$ of degree $<r$ and $<r'$. Then
  $v\mapsto f(v)g(v)$ has degree $<(r+r')\tm1$.
\item Let $r\in\N$ with $r\le\card\iota$, and let $f,g\colon\cube\iota\to A$ have degree $<r$ and satisfy
  $f(v)=g(v)$ for every $v\ne\onev$. Then $f=g$.
\item Let $\alpha\ne\emptyset$. Then $\sum_{w\in\cube\alpha}\sgn(w)=0$ in $\Z$. For $x,y\in A$ let
  $h\colon\cube\alpha\to A$ be $x$ at $\onev$ and $y$ elsewhere; then $\sum_{w}\sgn(w)h(w)=x-y$ and
  $\mu h(\alpha)=x-y$.
\item Let $\alpha\ne\emptyset$, $\beta$ a set and $g_0,g_1\colon\cube\beta\to A$. Then
  $\sum_{w\in\cube\alpha}\sgn(w)\arr_\alpha(g_0,g_1)(w,y)=g_1(y)-g_0(y)$ for every $y\in\cube\beta$. If $\beta$ is
  finite, then $\mu\bigl(\arr_\alpha(g_0,g_1)\bigr)(\alpha\sqcup\beta)=\mu(g_1-g_0)(\beta)$.
\item Let $\alpha\ne\emptyset$, $r\in\N$ and $g_0,g_1\colon\cube\beta\to A$. If $\arr_\alpha(g_0,g_1)$ has degree
  $<r$, then $g_1-g_0$ has degree $<r\tm\card\alpha$.
\item If $f\colon\cube\iota\to A$ has degree $<1$, then $f(v)=\mu f(\emptyset)$ for every $v$. A map
  $\cube0\to A$ of degree $<0$ is $0$.
\item Let $G$ be an antitone family of subgroups of $A$, $\sigma\colon\kappa\to\iota$ a map and
  $g\in G_{\card\kappa}$. Then the map $\cube\iota\to A$ that is $g$ at the $v$ with $v_{\sigma(a)}=1$ for every
  $a\in\kappa$ and $0$ at the other $v$ is a Host--Kra cube of $G$.
\item Let $G$ be an antitone family of subgroups of $A$. A map $c\colon\cube\iota\to A$ is a Host--Kra cube of
  $G$ if and only if $w\mapsto c(w\circ e_\iota)$ is a Host--Kra cube of $G$ on $\nset{\card\iota}$.
\end{enumerate}
\end{lemma}
% Lean: isDegreeLT_mul, eq_of_isDegreeLT, sum_vertexSign, sum_vertexSign_smul_ite, mobius_univ_ite_forall, blockDerivative_ite_forall, mobius_univ_ite_inl, eq_zero_of_isDegreeLT_zero, isHostKraCube_ite, isHostKraCube_iff_equivFin (B0119/Cube/Degree.lean), isDegreeLT_sub_of_ite, isDegreeLT_one_apply_eq_mobius_empty, isDegreeLT_one_apply_eq (B0119/Twisted/NotGroup.lean)

\begin{proof}
(a) Write $f=\ms_a$ with $a(S)=0$ for $\card S\ge r$; then $fg$ is the sum over $\card S<r$ of
$v\mapsto a(S)[S\subseteq\supp v]g(v)$, of degree $<\card S+r'\le(r+r')\tm1$ (\cref{lem:mobius-degree}(d)(i),(ii),
\cref{lem:character}(d)). (b) $f-g=[v=\onev](f(\onev)-g(\onev))$ has degree $<r\le\card\iota$, so its top coefficient
$f(\onev)-g(\onev)$ vanishes (\cref{lem:mobius-degree}(d)(i),(e), \cref{lem:hostkra}(f)). (c) The top
coefficient of the constant $1$, of degree $<1\le\card\alpha$, is $\sum_w\sgn(w)=0$
(\cref{lem:mobius-degree}(e),(f)), and $h=y+[w=\onev](x-y)$. (d) is (c) at each $y$ together with
\cref{lem:block}(a), and (e) is (d) with \cref{lem:block}(c). (f) By \cref{lem:mobius-degree}(c), $f=\ms_{\mu f}$ with $\mu f$
vanishing off $\emptyset$, so $f(v)=\mu f(\emptyset)$; for a map of degree $<0$ the same criterion gives $\mu f=0$. (g) The map is $v\mapsto\bigl(\prod_{a\in\kappa}v_{\sigma(a)}\bigr)g$, a
product of degree $<\card\kappa+1$ times $g$ (\cref{lem:mobius-degree}(d)(i),(iv), \cref{lem:hostkra}(c)).
(h) \cref{lem:hostkra}(c) along $e_\iota$ and $e_\iota^{-1}$ (\cref{lem:discrete}(c)).
\end{proof}

\begin{lemma}\label{lem:pair-sums}
\begin{enumerate}[label=(\alph*)]
\item For $m\in\N$, $\card{\Prs m}=2m$. For $\Phi\colon\N\to A$ and $m,s\in\N$,
  $\mu\bigl(v\mapsto\Phi(s+\psum m(v))\bigr)(\Prs m)=\fdiff1^m\Phi(s)$; in particular
  $\mu(\Phi\circ\psum m)(\Prs m)=\fdiff1^m\Phi(0)$.
\item Let $p$ be a prime and $\Phi\colon\N\to\F_p$. Then $\fdiff1^p\Phi(0)=\Phi(p)-\Phi(0)$.
\item Let $F\colon Q\to A$ and $a,b,x\in Q$. Then $\fdiff x0=0$ for the zero map $0\colon Q\to A$,
  $\fdiff a\fdiff bF=\fdiff b\fdiff aF$, and $\fdiff a\fdiff b^jF=\fdiff b^j\fdiff aF$ for every $j\in\N$.
\item Let $p$ be a prime, $x\in Q$ with $px=0$ and $K\colon Q\to A$ with $\fdiff x^pK=0$. Then $p\,\fdiff xK=0$.
\end{enumerate}
\end{lemma}
% Lean: card_pairs, mobius_pairSum, mobius_pairSum_zero, fwdDiff_iter_prime_apply_zero (B0119/Cube/Pairs.lean), fwdDiff_zero_fun, fwdDiff_comm, fwdDiff_iter_comm, nsmul_fwdDiff_eq_zero (B0119/Twisted/NotSubabelian.lean)

\begin{proof}
(a) Induction on $m$, for all $\Phi$ and $s$. For $m=0$ the cube has its unique vertex and its top coefficient
is $\Phi(s)$ (\cref{lem:mobius-degree}). For $m+1$ the map is
$\arr_{\nset2}\bigl(y\mapsto\Phi(s+\psum my),\,y\mapsto\Phi(s+1+\psum my)\bigr)$, whose top coefficient is that
of $y\mapsto\fdiff1\Phi(s+\psum my)$ by \cref{lem:cube-products}(d). (b) Newton's formula
$\fdiff1^p\Phi(0)=\sum_k(-1)^{p-k}\binom pk\Phi(k)$, with $p\mid\binom pk$ for $0<k<p$ and $(-1)^p=-1$ in $\F_p$.
(c) Expand; induction on $j$. (d) Newton's formula $F(q+px)=\sum_{j=0}^p\binom pj\fdiff x^jF(q)$ for
$F=\fdiff x^{n-1}K$ and $px=0$ gives $\sum_{j=1}^p\binom pj\fdiff x^{n-1+j}K=0$, where $\fdiff x^{n-1+p}K=0$ and
$p\mid\binom pj$ for $1<j<p$. Descending induction on $n$ from $p$ to $1$ then gives $p\,\fdiff x^nK=0$.
\end{proof}

\begin{lemma}\label{lem:twist-digits}
In (a) to (e), (g) and (h) let $p$ be a prime, $a\in\Zm{p^2}$, $m,u,x,z\in\F_p$, $y\in\Zm{p^2}$ and $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\red a$ is the image of $\val a$ in $\F_p$, $\red(n)=n$, and $\twm p(x,y,z)=(x,\red y,z-x\dig y)$.
\item $\dsh(m)$ is the image of $\val m\cdot p$ in $\Zm{p^2}$, $\val m\cdot p<p^2$, and $p<p^2$.
\item $\dig(a+\dsh m)=\dig(a)+m$.
\item $\red(\dsh m)=0$ and $\dsh(1)=p$.
\item If $\red a=0$, then $a=\dsh(m')$ for some $m'\in\F_p$, and $\dsh(\dig a)=a$.
\item For every $p\in\N$, $p\cdot p=0$ in $\Zm{p^2}$, and $pa'=0$ for every $a'\in p\,\Zm{p^2}$. If $p$ is prime, then
  $pa\in p\,\Zm{p^2}$ for every $a\in\Zm{p^2}$, and reduction kills this subgroup: $\red a'=0$ for every
  $a'\in p\,\Zm{p^2}$.
\item $\dig(p)=1$ and $\dig(0)=0$.
\item $\red(\dlf u)=u$, $\dig(\dlf u)=0$, $\dlf(0)=0$, and $\twm p(x,\dlf u,z)=(x,u,z)$.
\item For every $p\in\N$, $\Hsq p$ is a filtration.
\item If $p$ is prime, $\Hsq p$ is $p$-homogeneous.
\item For all $p,t\in\N$, $\degF{\F_p}t$ is $p$-homogeneous.
\item For $p\in\N$ and $b\ge1$, $\Gtw pb$ is a filtration; for $p$ prime and every $b\in\N$, $\Gtw pb$ is
  $p$-homogeneous.
\item For $p,b\in\N$, a map $q=(x,y,z)\colon\cube\iota\to C_p$ is a Host--Kra cube of $\Gtw pb$ if and only if $x$
  has degree $<b+1$, $y$ is a Host--Kra cube of $\Hsq p$ and $z$ has degree $<p+1+b+1$.
\item For $p\in\N$, if $\card\iota\le2$, every map $\cube\iota\to\Zm{p^2}$ is a Host--Kra cube of $\Hsq p$.
\item For $p\in\N$, $y\colon\cube\iota\to\Zm{p^2}$ and $S\subseteq\iota$, $\mu(\red\circ y)(S)=\red(\mu y(S))$; for
  abelian groups $A,B$, a homomorphism $\varphi\colon A\to B$, $a\colon\mathcal P(\iota)\to A$ and $v\in\cube\iota$,
  $\varphi(\ms_a(v))=\ms_{\varphi\circ a}(v)$; and $\mu(0)(S)=0$ for the zero map $0\colon\cube\iota\to A$.
\end{enumerate}
\end{lemma}
% Lean: neZero_of_prime, reduction_apply, reduction_natCast, twistMap_apply, digitShift_apply, val_mul_lt_sq, lt_sq, div_mod_sq, secondDigit_add_digitShift, reduction_digitShift, digitShift_one, exists_digitShift_eq, reduction_eq_zero_of_mem, secondDigit_natCast_self, secondDigit_zero (B0119/Twisted/Digit.lean), natCast_mul_self_eq_zero, nsmul_eq_zero_of_mem, nsmul_mem_zmultiples_natCast, digitShift_secondDigit, reduction_liftDigit, secondDigit_liftDigit, liftDigit_zero, twistMap_liftDigit, zmodSquareFiltration_of_le_two, zmodSquareFiltration_of_two_lt, zmodSquareFiltration_eq_bot, degreeFiltration_of_le, degreeFiltration_of_lt, isFiltration_zmodSquareFiltration, isHomogeneousFiltration_zmodSquareFiltration, isHomogeneousFiltration_degreeFiltration, isFiltration_twistFiltration, isHomogeneousFiltration_twistFiltration, isHostKraCube_twistFiltration_iff, isHostKraCube_zmodSquareFiltration_of_card_le, mobius_reduction, map_monomialSum, mobius_zero (B0119/Twisted/Filtration.lean)

\begin{proof}
Parts (a), (b), (d), (f), (g) and (h) are evaluations of $\val$, with $\val(\dlf u)=\val u<p$ and $\val p=p<p^2$. For (c), $\val(a+\dsh m)=(\val a+\val m\cdot p)\bmod p^2$ by (b), and
$\fl{((N+m'p)\bmod p^2)/p}=(\fl{N/p}+m')\bmod p$ for $N,m'\in\N$. For (e),
$\red a=0$ gives $\val a=pt$ with $t<p$, so $a=\dsh(t)$, and then $\dig a=t$ by (c) and (g).

(i) Levels $0$, $1$, $2$ are $\Zm{p^2}$ and the levels decrease. (j) For $a\in\Hsq p_i$: if $i\le2$, then
$(i+p)\tm1\le2$ or $pa\in p\,\Zm{p^2}=\Hsq p_{(i+p)\tm1}$ by (f); if $2<i\le p+1$, then $pa=0$ by (f); otherwise
$a=0$. (k) $pa=0$ in $\F_p$. (l), (m) \cref{prop:adapted}(d) with \cref{lem:degree-nilspace}(a),(b), and (i), (j),
(k); $\degF{\F_p}b$ is a filtration as $b\ge1$. (n) \cref{lem:hostkra}(a): every coefficient sits in a level
$\card S\le2$, which is $\Zm{p^2}$. (o) \cref{lem:hostkra}(f), additivity of $\varphi$, and \cref{def:mobius}.
\end{proof}

The next lemma is the estimate behind all positive properties of $\Tw pb$: the reductions of the Host--Kra cubes
of $\Hsq p$ are exactly the maps of degree $<3$, and the second digits of two such cubes with the same reduction differ by a map of
degree $<p+2$.

\begin{lemma}\label{lem:twist-lifts}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item If $y$ is a Host--Kra cube of $\Hsq p$ on $\iota$, then $\red\circ y$ has degree $<3$.
\item If $u\colon\cube\iota\to\F_p$ has degree $<3$, there is a Host--Kra cube $y$ of $\Hsq p$ on $\iota$ with
  $\red(y(v))=u(v)$ for every $v$.
\item Let $y,y'$ be Host--Kra cubes of $\Hsq p$ on $\iota$ with $\red(y(v))=\red(y'(v))$ for every $v$. Then there
  is $t\colon\cube\iota\to\F_p$ of degree $<p+2$ with $\dig(y'(v))=\dig(y(v))+t(v)$ for every $v$.
\item Let $b\in\N$, $q=(x,y_0,z)$ a Host--Kra cube of $\Gtw pb$ on $\iota$ and $y$ a Host--Kra cube of $\Hsq p$
  on $\iota$ with $\red(y(v))=\red(y_0(v))$ for every $v$. Then
  $v\mapsto\bigl(z(v)-x(v)\dig(y_0(v))\bigr)+x(v)\dig(y(v))$ has degree $<p+1+b+1$.
\end{enumerate}
\end{lemma}
% Lean: isDegreeLT_reduction, exists_lift_of_isDegreeLT, exists_secondDigit_eq_add, isDegreeLT_twist_correction (B0119/Twisted/Filtration.lean)

\begin{proof}
(a) For $\card S\ge3$, $\mu y(S)$ lies in $\Hsq p_{\card S}$, which is $p\,\Zm{p^2}$ or $0$
(\cref{lem:hostkra}(a)), and $\red$ kills it (\cref{lem:twist-digits}(f),(o)). (b) Lift the coefficients: the
coefficients of $y=\ms_{\dlf\circ\mu u}$ lie in $\Hsq p_{\card S}=\Zm{p^2}$ for $\card S\le2$ and vanish for
$\card S\ge3$, and $\red\circ y=\ms_{\mu u}=u$ (\cref{lem:twist-digits}(h),(o), \cref{lem:mobius-degree}(c)).
(c) $d=y'-y$ is a Host--Kra cube of $\Hsq p$ (\cref{lem:hostkra}(b)) with $\red\circ d=0$, so every
$\mu d(S)$ equals $\dsh(\dig\mu d(S))$ and vanishes for $\card S\ge p+2$ (\cref{lem:hostkra}(a), \cref{lem:twist-digits}(e),(o)). Then
$t=\ms_{\dig\circ\mu d}$ has degree $<p+2$ and $\dsh\circ t=d$, so $y'(v)=y(v)+\dsh(t(v))$, and
\cref{lem:twist-digits}(c) gives the claim. (d) By \cref{lem:twist-digits}(m), $x$ has degree $<b+1$ and $z$
degree $<p+b+2$; by (c), $\dig\circ y=\dig\circ y_0+t$ with $t$ of degree $<p+2$, so the map is $z+xt$, and
$xt$ has degree $<(b+1)+(p+2)\tm1$ by \cref{lem:cube-products}(a) with $R=\F_p$.
\end{proof}

\begin{lemma}\label{lem:twisted-cubes}
Let $p,b\in\N$ and $c=(c_1,c_2,c_3)\colon\cube\iota\to\F_p^3$.
\begin{enumerate}[label=(\alph*)]
\item For $n\in\N$, a map $c\colon\cube n\to\F_p^3$ lies in $\cubes{\Tw pb}n$ if and only if it is a twisted cube
  for $(p,b)$ on $\nset n$.
\item Let $b\ge1$. If $c$ is a twisted cube for $(p,b)$ and $\varphi\colon\cube\kappa\to\cube\iota$ is a discrete cube
  morphism, then $c\circ\varphi$ is a twisted cube for $(p,b)$.
\item Let $b\ge1$. Then $c$ is a twisted cube for $(p,b)$ if and only if $w\mapsto c(w\circ e_\iota)$ is a twisted cube
  for $(p,b)$ on $\nset{\card\iota}$.
\item Let $p$ be prime, $b\ge1$ and $\card\iota\le1$. Then every $c$ is a twisted cube for $(p,b)$.
\item Let $p$ be prime. For every Host--Kra cube $y$ of $\Hsq p$ on $\iota$, $v\mapsto(0,\red(y(v)),0)$ is a twisted
  cube for $(p,b)$. If $\card\iota\le2$, then $v\mapsto(0,u(v),0)$ is a twisted cube for $(p,b)$ for every
  $u\colon\cube\iota\to\F_p$.
\item Let $p$ be prime. If $c$ is a twisted cube for $(p,b)$, then $c_1$ has degree $<b+1$ and $c_2$ has degree $<3$.
\item Let $p$ be prime, $c$ a twisted cube for $(p,b)$ and $y$ a Host--Kra cube of $\Hsq p$ on $\iota$ with
  $\red(y(v))=c_2(v)$ for every $v$. Then $v\mapsto c_3(v)+c_1(v)\dig(y(v))$ has degree $<p+1+b+1$.
\item For $m\in\N$, the map $v\mapsto\psum m(v)$, read in $\Zm{p^2}$, is a Host--Kra cube of $\Hsq p$ on $\Prs m$.
\end{enumerate}
\end{lemma}
% Lean: mem_twistedCubes_iff, IsTwistedCube.comp, isTwistedCube_iff_equivFin, isTwistedCube_of_card_le_one, isTwistedCube_zero_reduction, IsTwistedCube.isDegreeLT_fst, IsTwistedCube.isDegreeLT_snd, IsTwistedCube.isDegreeLT_correction, isDiscreteCubeMorphism_insertNth, insertNth_ne_one (B0119/Twisted/Nilspace.lean), mem_twistedNilspace_iff (B0119/Twisted/Step.lean), isTwistedCube_zero_of_card_le, isHostKraCube_pairSum (B0119/Twisted/NotGroup.lean)

\begin{proof}
(a) \cref{def:hostkra}. (b) If $c=\twm p\circ q$, then $c\circ\varphi=\twm p\circ(q\circ\varphi)$, and
$q\circ\varphi$ is a Host--Kra cube since $\Gtw pb$ is a filtration (\cref{lem:twist-digits}(l),
\cref{lem:hostkra}(c)). (c) (b) for the reindexings along $e_\iota$ and $e_\iota^{-1}$ (\cref{lem:discrete}(c)).
(d) $q=(c_1,\dlf\circ c_2,c_3)$ is a Host--Kra cube (\cref{lem:hostkra}(d)) with $\twm p\circ q=c$
(\cref{lem:twist-digits}(h)). (e) $(0,y,0)$ is a Host--Kra cube of $\Gtw pb$ (\cref{lem:twist-digits}(m)) with
image $(0,\red\circ y,0)$ (\cref{lem:twist-digits}(a)); for $\card\iota\le2$ take $y=\dlf\circ u$
(\cref{lem:twist-digits}(n),(h)). (f), (g) For $c=\twm p\circ q$ with $q=(x,y_0,z)$ we have $c_1=x$,
$c_2=\red\circ y_0$ and $c_3+c_1\dig\circ y=(z-x\dig\circ y_0)+x\dig\circ y$; apply \cref{lem:twist-digits}(m) and
\cref{lem:twist-lifts}(a),(d). (h) Induction on $m$: $\psum{m+1}$ is the sum of the map that is $1\in\Hsq p_2$ where
the first pair is $1$ and $0$ elsewhere (\cref{lem:cube-products}(g) with $\sigma$ the inclusion of $\nset2$) and of
$v\mapsto\psum m(v|_{\Prs m})$ (\cref{lem:hostkra}(b),(c), \cref{lem:discrete}(c)).
\end{proof}

\subsection{The nilspaces \texorpdfstring{$\Ntw pb$}{N(p,b)}}\label{sec:twisted-nilspace}

\begin{proposition}\label{prop:twisted-nilspace}
Let $p$ be a prime and $b\in\N$ with $b\ge1$.
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$ and $c\colon\cube{n+1}\to\F_p^3$ be such that $w\mapsto c(\ins_i(w))$ is a twisted cube for
  $(p,b)$ on $\nset n$ for every $i\in\nset{n+1}$. Then there is a twisted cube $c'$ for $(p,b)$ on $\nset{n+1}$ with
  $c'(v)=c(v)$ for every $v\ne\onev$.
\item There is a nilspace $\Ntw pb$ on $\F_p^3$ whose cube structure is $\Tw pb$.
\item $\Ntw pb$ is $(p+1+b)$-step.
\item $\Ntw pb$ is not $(p+b)$-step.
\item $\Ntw pb$ is $p$-homogeneous.
\end{enumerate}
\end{proposition}
% Lean: exists_twisted_completion, twistedNilspace (B0119/Twisted/Nilspace.lean), isStep_twistedNilspace, not_isStep_twistedNilspace (B0119/Twisted/Step.lean), isHomogeneous_twistedNilspace (B0119/Twisted/Homogeneous.lean)

\begin{proof}
(a) Write $c=(x_0,u_0,z_0)$. By \cref{lem:twisted-cubes}(f) the faces of $x_0$ and $u_0$ have degree $<b+1$ and
$<3$, so corner completion in $\Df{\degF{\F_p}b}$ and $\Df{\degF{\F_p}2}$ (\cref{prop:group-nilspace}(a),
\cref{lem:degree-nilspace}(a),(b)) gives $x$ of degree $<b+1$ and $u$ of degree $<3$ equal to $x_0$ and $u_0$ off
$\onev$, and \cref{lem:twist-lifts}(b) a Host--Kra cube $y$ of $\Hsq p$ with $\red\circ y=u$. Since
$\ins_i(w)\ne\onev$, \cref{lem:twisted-cubes}(g), applied to the faces of $c$ and to the faces of $y$
(\cref{lem:hostkra}(c), \cref{lem:discrete}(g)), shows that the faces of $z_0+x\dig\circ y$ have degree $<p+b+2$;
completing it in $\Df{\degF{\F_p}{p+1+b}}$ to some $z$ and putting $c'=\twm p\circ(x,y,z)$ gives the claim
(\cref{lem:twist-digits}(a),(m)).

(b) The axioms of \cref{def:nilspace} hold by \cref{lem:twisted-cubes}(a): composition by
\cref{lem:twisted-cubes}(b), ergodicity by \cref{lem:twisted-cubes}(d) and corner completion by (a).

(c) Let $\twm p\circ q$ and $\twm p\circ q'$ be cubes on $\nset{p+b+2}$ that agree off $\onev$, with
$q=(x,y,z)$ and $q'=(x',y',z')$ Host--Kra cubes of $\Gtw pb$. Off $\onev$ this gives $x=x'$, $\red\circ y=\red\circ
y'$ and $z-x\dig\circ y=z'-x'\dig\circ y'$ (\cref{lem:twist-digits}(a)), and by \cref{lem:cube-products}(b), with
the degree bounds of \cref{lem:twist-digits}(m) and \cref{lem:twist-lifts}(a), the first two hold everywhere. Then
\cref{lem:twist-lifts}(c) gives $\dig\circ y'=\dig\circ y+t$ with $t$ of degree $<p+2$, and $z$ and $z'-xt$
have degree $<p+b+2$ (\cref{lem:cube-products}(a)) and agree off $\onev$, so they are equal
(\cref{lem:cube-products}(b)), and the two cubes are equal.

(d) On $\nset{p+b+1}$ the constant map $(0,0,0)=\twm p\circ0$ and $v\mapsto(0,0,[v=\onev]1)=\twm
p(0,0,[v=\onev]1)$ are cubes, since every map on $p+b+1$ coordinates has degree $<p+b+2$
(\cref{lem:mobius-degree}(d)(i), \cref{lem:twist-digits}(m)); they agree off $\onev$ and differ at $\onev$.

(e) By (c) and \cref{thm:weak}(b) it suffices that every cube $\twm p\circ q$ on $\nset{p+1+b}$ is the restriction of
a morphism $\Dg1{\F_p^{p+1+b}}\to\Ntw pb$. As $\Gtw pb$ is a $p$-homogeneous filtration
(\cref{lem:twist-digits}(l)), \cref{prop:homog-filtration}(c) gives a morphism
$f\colon\Dg1{\F_p^{p+1+b}}\to\Df{\Gtw pb}$ with $f(v)=q(v)$ on $\cube{p+1+b}$, and $\twm p\circ f$ is the required
morphism by \cref{def:twisted}(d).
\end{proof}

\subsection{The two obstructions}\label{sec:twisted-obstructions}

For $b=1$ the obstruction uses the translations of a hypothetical group structure, for $b\ge2$ the polynomial
$f\circ\twm p$ on $C_p$ attached to a morphism $f$ into $\Dg{p+1+b}A$. In \cref{prop:twisted-not-group} let
$p\in\N$, let $G$ be a filtration of $A$ and $e\colon\F_p^3\to A$ a bijection, and put $T_g(t)=e^{-1}(e(t)+g)$ for
$g\in A$ and $t\in\F_p^3$.

\begin{proposition}\label{prop:twisted-not-group}
\begin{enumerate}[label=(\alph*)]
\item Suppose that $e$ is a cube isomorphism $\Tw p1\to\Df G$. Then $e\circ c$ is a Host--Kra cube of $G$ for every
  twisted cube $c$ for $(p,1)$ on $\iota$, and $e^{-1}\circ d$ is a twisted cube for $(p,1)$ for every Host--Kra cube
  $d$ of $G$ on $\iota$.
\item Suppose that $e$ is a cube isomorphism $\Tw p1\to\Df G$, and let $g\in A$ and $c$ a twisted cube for $(p,1)$ on
  $\beta$. Then $\arr_{\{*\}}(c,T_g\circ c)$ is a twisted cube for $(p,1)$ on $\{*\}\sqcup\beta$.
\item Let $p$ be prime and suppose that $e$ is a cube isomorphism $\Tw p1\to\Df G$. Let $g\in A$ and
  $u\colon\cube\beta\to\F_p$ be such that $y\mapsto(0,u(y),0)$ is a twisted cube for $(p,1)$. Then
  $y\mapsto T_g(0,u(y),0)_1$ has degree $<1$ and $y\mapsto T_g(0,u(y),0)_2-u(y)$ has degree $<2$.
\item Let $p$ be prime. Then $e$ is not a cube isomorphism $\Tw p1\to\Df G$.
\end{enumerate}
\end{proposition}
% Lean: isHostKraCube_of_isIsomorphism, isTwistedCube_of_isIsomorphism, isTwistedCube_shift, isDegreeLT_shift, not_isIsomorphism_twistedCubes (B0119/Twisted/NotGroup.lean)

\begin{proof}
(a) Transport to $\nset{\card\iota}$ (\cref{lem:cube-products}(h), \cref{lem:twisted-cubes}(c)) and use
\cref{lem:twisted-cubes}(a), \cref{prop:group-nilspace}(c) and the two halves of the isomorphism.

(b) The map $(w,y)\mapsto e(c(y))$ is a Host--Kra cube of $G$ by \cref{lem:twisted-cubes}(b) and (a), and
$(w,y)\mapsto[w=\onev]g$ is one by \cref{lem:cube-products}(g), as $g\in G_1=A$. Their sum is a Host--Kra cube
(\cref{lem:hostkra}(b)), its image under $e^{-1}$ is twisted by (a), and this image is $T_g(c(y))$ at $w=\onev$ and
$c(y)$ at $w=0$.

(c) By (b), $C=\arr_{\{*\}}\bigl((0,u,0),T_g\circ(0,u,0)\bigr)$ is twisted for $(p,1)$, so its coordinates
$C_1=\arr_{\{*\}}(0,T_g(0,u,0)_1)$ and $C_2=\arr_{\{*\}}(u,T_g(0,u,0)_2)$ have degree $<2$ and $<3$
(\cref{lem:twisted-cubes}(f)); apply \cref{lem:cube-products}(e) with $\card{\{*\}}=1$.

(d) Suppose that $e$ is a cube isomorphism $\Tw p1\to\Df G$, and let $g=e(1,0,0)-e(0,0,0)$, so that
$T_g(0,0,0)=(1,0,0)$.

Step 1: $T_g(0,s,0)_1=1$ for every $s\in\F_p$. For $u=[w=\onev]s$ on $\cube{\{*\}}$ the map $(0,u,0)$ is twisted
(\cref{lem:twisted-cubes}(e)), so $T_g(0,u,0)_1$ has degree $<1$ by (c) and is constant
(\cref{lem:cube-products}(f)); its value at $0$ is $T_g(0,0,0)_1=1$.

Step 2: $T_g(0,s,0)_2=s$ for every $s\in\F_p$. For $u=[w=\onev]s$ on $\cube2$ the map $(0,u,0)$ is twisted
(\cref{lem:twisted-cubes}(e)), so $D=T_g(0,u,0)_2-u$ has degree $<2$ on two coordinates and $\mu D(\nset2)=0$
(\cref{lem:mobius-degree}(e)). As $D$ vanishes off $\onev$, $\mu D(\nset2)=T_g(0,s,0)_2-s$
(\cref{lem:cube-products}(c)).

Step 3: a cube made of $p$ pairs of variables. Let $y=\psum p$ on $\cube{\Prs p}$, read in $\Zm{p^2}$; it is a
Host--Kra cube of $\Hsq p$ (\cref{lem:twisted-cubes}(h)), and so is $\tilde y(w,v)=y(v)$ on $\{*\}\sqcup\Prs p$
(\cref{lem:hostkra}(c), \cref{lem:discrete}(c)). The map $B(v)=(0,\red(y(v)),0)$ is twisted for $(p,1)$
(\cref{lem:twisted-cubes}(e)), and so is $C=\arr_{\{*\}}(B,T_g\circ B)$ by (b). By Step 2, $C_2(w,v)=\red(y(v))$ both
for $w=0$ and for $w=\onev$, that is, $C_2=\red\circ\tilde y$. Hence \cref{lem:twisted-cubes}(g) with $b=1$ shows
that $W=C_3+C_1\,\dig\circ\tilde y$ has degree $<p+3$. Put $\Phi(n)=T_g(0,\red(n),0)_3+\dig(n)$ for $n\in\N$, with $n$
read in $\Zm{p^2}$. At $w=0$ we have $C=B$, so $W(0,v)=0$; at $w=\onev$ we have $C_1=1$ by Step 1, so
$W(\onev,v)=\Phi(\psum p(v))$. Thus $W=\arr_{\{*\}}(0,\Phi\circ\psum p)$, and $\Phi\circ\psum p$ has degree $<p+2$ by
\cref{lem:cube-products}(e).

Step 4: the carry is $0$ and $1$ at once. Since $\card{\Prs p}=2p\ge p+2$ as $p\ge2$ (\cref{lem:pair-sums}(a)), the top
coefficient $\mu(\Phi\circ\psum p)(\Prs p)$ vanishes (\cref{lem:mobius-degree}(e)). By \cref{lem:pair-sums}(a),(b)
this coefficient is $\fdiff1^p\Phi(0)=\Phi(p)-\Phi(0)$. As $\red(p)=0=\red(0)$ (\cref{lem:twist-digits}(a)), the
first terms of $\Phi(p)$ and $\Phi(0)$ are both $T_g(0,0,0)_3$, and $\dig(p)=1$, $\dig(0)=0$
(\cref{lem:twist-digits}(g)); so $\Phi(p)-\Phi(0)=1\ne0$ in $\F_p$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:twisted-not-subabelian}
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be a family of subgroups of $Q$, $F\colon Q\to A$ and $r\le r'$ in $\N$. If $F$ has degree $<r$ on
  $\Df G$, it has degree $<r'$ on $\Df G$.
\item Let $G$ be a filtration of $Q$ and $F\colon Q\to A$ of degree $<0$ on $\Df G$. Then $F(x)=0$ for every $x\in Q$.
\item Let $G$ be an antitone family of subgroups of $Q$, $r,d\in\N$ with $d\ge1$, $h\in G_d$ and $F\colon Q\to A$ of
  degree $<r$ on $\Df G$. Then $\fdiff hF$ has degree $<r\tm d$ on $\Df G$, and $\fdiff h^nF$ has degree $<r\tm nd$
  on $\Df G$ for every $n\in\N$.
\item Let $p$ be a prime, $b\ge1$ and $f\colon\F_p^3\to A$ a morphism $\Tw pb\to\Dg{p+1+b}A$. Then
  $f\circ\twm p\colon C_p\to A$ has degree $<p+1+b+1$ on $\Df{\Gtw pb}$.
\item Let $p$ be a prime, $b\ge2$ and $f\colon\F_p^3\to A$ a morphism $\Tw pb\to\Dg{p+1+b}A$. Then
  $f(w+(0,0,t))=f(w)$ for every $w\in\F_p^3$ and $t\in\F_p$.
\item Let $p$ be a prime, $b\ge2$ and $f\colon\F_p^3\to A$ a morphism $\Tw pb\to\Dg{p+1+b}A$. Then $f$ is not
  injective.
\end{enumerate}
\end{proposition}
% Lean: IsFilteredPolynomialLT.mono, IsFilteredPolynomialLT.eq_zero, isFilteredPolynomialLT_fwdDiff, isFilteredPolynomialLT_fwdDiff_iter, isFilteredPolynomialLT_of_isMorphism, eq_of_isMorphism, not_injective_of_isMorphism_twistedCubes (B0119/Twisted/NotSubabelian.lean), cor_isMorphism_invariant (P0018Twisted/Corollaries.lean)

\begin{proof}
(a) \cref{lem:mobius-degree}(d)(i). (b) The cube on $\nset0$ with value $x$ is a Host--Kra cube
(\cref{lem:hostkra}(d)); apply \cref{lem:cube-products}(f). (c) For a Host--Kra cube $q$ of $G$ on $\iota$, the map
$(w,v)\mapsto q(v)+[w=\onev]h$ on $\nset d\sqcup\iota$ is a Host--Kra cube (\cref{lem:hostkra}(b),(c),
\cref{lem:cube-products}(g)), and $F$ composed with it is $\arr_{\nset d}(F\circ q,F\circ(q+h))$; so
$\fdiff hF\circ q$ has degree $<r\tm d$ by \cref{lem:cube-products}(e). The second claim follows by induction on $n$,
as $(r\tm nd)\tm d=r\tm(n+1)d$. (d) For a Host--Kra cube $q$ of $\Gtw pb$ on $\iota$, $\twm p\circ q$ is twisted;
transport it to $\nset{\card\iota}$ (\cref{lem:twisted-cubes}(c),(a)), apply $f$, and transport back
(\cref{lem:mobius-degree}(c),(d)(v)).

(e) Put $F=f\circ\twm p$. By (d), $F$ has degree $<p+b+2$ on $\Df{\Gtw pb}$, and $\Gtw pb$ is a filtration
(\cref{lem:twist-digits}(l)). By \cref{prop:adapted}(d) and \cref{def:degfilt,def:twisted}, $e_x\in\Gtw pb_b$,
$e_y\in\Gtw pb_2$ and $e_z\in\Gtw pb_{p+1+b}$. We have $p\ge2$.

Step 1: $F$ is affine along $e_z$. By (c) with $d=p+1+b$, $\fdiff{e_z}F$ has degree $<1$, and by (c) with $d=1$,
for every $h\in C_p=\Gtw pb_1$, $\fdiff h\fdiff{e_z}F$ has degree $<0$, so it vanishes by (b). At the point $0$
with $h=q$ this reads $F(q+e_z)=F(q)+l$ with $l=F(e_z)-F(0)$, so $F(q+me_z)=F(q)+ml$ for every $m\in\N$.

Step 2: the fibres of $\twm p$. For $q=(x,y,z)\in C_p$ we have $q+pe_y+\val(x)e_z=(x,y+\dsh(1),z+x)$
(\cref{lem:twist-digits}(d)), and by \cref{lem:twist-digits}(a),(c),(d),
$\twm p(x,y+\dsh(1),z+x)=\bigl(x,\red y,z+x-x(\dig y+1)\bigr)=\twm p(q)$. So $F(q+pe_y+\val(x)e_z)=F(q)$, and by
Step 1,
\[
F(q+pe_y)=F(q)-\val(x)\,l\qquad(q=(x,y,z)\in C_p).
\]

Step 3: two mixed differences vanish. By (c), $\fdiff{e_x}^p\fdiff{e_y}F$ has degree $<((p+b+2)\tm2)\tm pb=0$, since
$pb\ge p+b$ for $p,b\ge2$, and $\fdiff{e_x}\fdiff{e_y}^pF$ has degree $<((p+b+2)\tm2p)\tm b=0$, since $p\ge2$; by
(b), $\fdiff{e_x}^p\fdiff{e_y}F=0$ and $\fdiff{e_x}\fdiff{e_y}^pF=0$.

Step 4: $p$-torsion. Since $pe_x=0$, \cref{lem:pair-sums}(d) with $x=e_x$ and $K=\fdiff{e_y}F$ gives
$p\,\fdiff{e_x}\fdiff{e_y}F=0$, hence $p\,\fdiff{e_x}\fdiff{e_y}^kF=\fdiff{e_y}^{k-1}\bigl(p\,\fdiff{e_x}\fdiff{e_y}F\bigr)=0$
for $k\ge1$ (\cref{lem:pair-sums}(c)).

Step 5: the shift of $y$ by $p$ does not see $x$. Newton's formula
$F(q'+pe_y)=\sum_{k=0}^p\binom pk\fdiff{e_y}^kF(q')$ at $q'=q+e_x$ and at $q'=q$ gives
\[
\bigl(F(q+e_x+pe_y)-F(q+pe_y)\bigr)-\bigl(F(q+e_x)-F(q)\bigr)=\sum_{k=1}^p\binom pk\fdiff{e_x}\fdiff{e_y}^kF(q).
\]
The term $k=p$ is $0$ by Step 3, and for $1\le k<p$ the term is $0$ since $\binom pk$ is a multiple of $p$, by Step 4.
So $F(q+e_x+pe_y)-F(q+e_x)=F(q+pe_y)-F(q)$ for every $q\in C_p$.

Step 6. At $q=0$, Step 2 turns the two sides of Step 5 into $-\val(1)\,l=-l$ and $-\val(0)\,l=0$, so $l=0$. By
Step 1, $F(q+me_z)=F(q)$ for every $q\in C_p$ and $m\in\N$. For $w=(x,u,z)\in\F_p^3$ and $t\in\F_p$ take
$q=(x,\dlf u,z)$ and $m=\val t$; by \cref{lem:twist-digits}(h), $\twm p(q)=w$ and $\twm p(q+me_z)=w+(0,0,t)$, so
$f(w+(0,0,t))=f(w)$.

(f) By (e) with $w=0$ and $t=1$, as $(0,0,1)\ne(0,0,0)$.
\end{proof}

\subsection{Isomorphisms and the proofs of the main theorems}\label{sec:twisted-proofs}

\begin{proof}[Proof of \cref{thm:twisted}]
Let $p$ be a prime and $b\ge1$, and let $N=\Ntw pb$, whose cube structure is $\Tw pb$
(\cref{prop:twisted-nilspace}(b)). Items (1) and (2) are \cref{prop:twisted-nilspace}(c),(d) and (e), and (4) is
\cref{prop:twisted-not-subabelian}(f). For (3), if $b=1$ this is \cref{prop:twisted-not-group}(d). Let $b\ge2$,
$k=p+1+b$, and suppose that $e$ is a cube isomorphism $\Tw pb\to\Df G$ for a filtration $G$ of $A$. For
$a\in G_{k+1}$ the maps $[v=\onev]a$ and $0$ on $\cube{k+1}$ are $(k+1)$-cubes of $\Df G$
(\cref{lem:hostkra}(a),(f)); their images under $e^{-1}$ are $(k+1)$-cubes of the $k$-step nilspace $N$
(\cref{prop:twisted-nilspace}(c)) that agree off $\onev$, hence are equal, and $a=0$ as $e^{-1}$ is injective. So
$G_{k+1}=0$. For a cube $c$ of $N$ and $\card S>k$, $\mu(e\circ c)(S)\in G_{\card S}\subseteq G_{k+1}=0$
(\cref{lem:hostkra}(a),(c)), so $e$ is an injective morphism $\Tw pb\to\Dg kA$, against (4).
% Lean: eq_bot_of_isIsomorphism, isMorphism_degree_of_isIsomorphism (B0119/Threshold/Main.lean)
\end{proof}

For a nilspace $N$ on $X$ and a bijection $e\colon X\to Y$, the maps $c\colon\cube n\to Y$, $n\in\N$, with
$e^{-1}\circ c\in\cubes Nn$ are the cubes of a nilspace on $Y$, the \emph{transport} of $N$ along $e$; $e$ is a
cube isomorphism from $N$ to its transport, and if $N$ is $k$-step, so is the transport. A composite of two
bijections that are cube isomorphisms is a cube isomorphism, and for $k\le k'$ every $k$-step nilspace is
$k'$-step. The first two facts follow by unfolding \cref{def:nilspace}, the third from
\cref{lem:nilspace-basic}(b),(d) with $\iota=\nset{k'+1}$.
% Lean: transportNilspace, isIsomorphism_transportNilspace, isStep_transportNilspace, isIsomorphism_trans, isStep_of_le (B0119/Nilspace/Transport.lean)

\begin{proof}[Proof of \cref{thm:thresholds}]
Let $p$ be a prime and $k\in\N$. The implication from left to right in (a) is proved in
\cref{sec:abelian-proof}.

For the implication from left to right in (b), let $k\le p+2$, $X$ a finite set and $N$ a $k$-step
$p$-homogeneous nilspace on $X$, and let $f'\colon X\to A'$ be the injective morphism $N\to\Dg k{A'}$ into an
abelian group $A'$ constructed in \cref{sec:subabelian}. For each of the $r$ pairs $x\ne y$ in $X$ choose a
homomorphism $\chi\colon A'\to\Q/\Z$ with $\chi(f'(x))\ne\chi(f'(y))$ (see the proof in \cref{sec:subabelian}),
and let $g\colon X\to(\Q/\Z)^r$ have these maps $\chi\circ f'$ as coordinates. Then $g$ is injective, and $g\circ c$
has degree $<k+1$ for every cube $c$ of $N$ (\cref{lem:mobius-degree}(c), \cref{lem:character}(d),
\cref{lem:hostkra}(f)). As $b\cdot(a/b)=0$ in $\Q/\Z$, the subgroup $A$ generated by $g(X)$ is finitely generated
and torsion, hence finite; the injective inclusion $A\to(\Q/\Z)^r$ carries the Möbius coefficients of $g\circ c$
read in $A$ to those read in $(\Q/\Z)^r$, so $g$ is an injective morphism $N\to\Dg kA$
(\cref{lem:hostkra}(f), \cref{lem:mobius-degree}(c)). Composing with an isomorphism onto a copy of $A$ in the
universe of $X$ keeps this (\cref{lem:hostkra}(f)).
% Lean: cor_subabelian_finite, addCircle_rat_nsmul_eq_zero, pi_addCircle_rat_nsmul_eq_zero, isMorphism_degree_comp (P0018Structure/Supplement.lean), cor_subabelian_circle, isMorphism_degree_restrict (P0018Structure/Corollaries.lean)
The topological sentence after \cref{thm:thresholds} holds since a finite discrete space is compact and second
countable, addition and negation are continuous on a discrete space, and every map out of a discrete space is
continuous.
% Lean: cor_subabelian_finite_topology (P0018Structure/Supplement.lean)

For the converse implications fix the universe in which the right-hand sides are read and, for $b\ge1$, a
bijection $e_0$ from $\F_p^3$ onto a set $X$ of that universe; let $N$ be the transport of $\Ntw pb$ along $e_0$.
It is a nilspace on the finite non-empty set $X$, it is $(p+1+b)$-step and $p$-homogeneous, and $e_0$ is a cube
isomorphism $\Tw pb\to N$ (\cref{prop:twisted-nilspace}(b),(c),(e), \cref{prop:filtered-factors}(b) with
$p\ne0$).

(a) Let $k\ge p+2$ and suppose the right-hand side holds. Take $b=1$; then $N$ is $k$-step, so there are an
abelian group $A$, a filtration $G$ of $A$ and a bijection $e\colon X\to A$ that is a cube isomorphism
$N\to\Df G$. Then $e\circ e_0$ is a cube isomorphism $\Tw p1\to\Df G$, against \cref{prop:twisted-not-group}(d).
Hence $k\le p+1$.

(b) Let $k\ge p+3$ and suppose the right-hand side holds. Take $b=k-(p+1)\ge2$; then $N$ is $k$-step, so there is an
injective map $f\colon X\to A$ into an abelian group that is a morphism $N\to\Dg kA$. Since $e_0$ is a morphism
$\Tw pb\to N$, the map $f\circ e_0$ is an injective morphism $\Tw pb\to\Dg{p+1+b}A$, against
\cref{prop:twisted-not-subabelian}(f). Hence $k\le p+2$.

With $e_0$ the identity of $\F_p^3$ the same arguments give the witnesses on $\F_p^3$ itself: for every $k\ge p+2$
the nilspace $\Ntw p1$ is $k$-step and $p$-homogeneous and is cube-isomorphic to $\Df G$ for no filtration $G$ of
an abelian group, and for every $k\ge p+3$ the nilspace $\Ntw p{k-p-1}$ is $k$-step and $p$-homogeneous and has
no injective morphism into $\Dg kA$ for any abelian group $A$. At the threshold, the implication from left to
right in (b) with $k=p+2$, applied to the $(p+2)$-step $p$-homogeneous nilspace $\Ntw p1$, gives an abelian group
$A$ and an injective map $f\colon\F_p^3\to A$ that is a morphism $\Tw p1\to\Dg{p+2}A$.
% Lean: cor_not_abelian, cor_not_subabelian, cor_twisted_one_subabelian, thm_twisted (P0018Twisted/Theorems.lean), isStep_of_le (B0119/Nilspace/Transport.lean)
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Explicit constants and the threshold}\label{app:explicit}

% Explicit constants and the threshold (app:explicit).
This appendix proves the bound of \cref{lem:nsmul-deviation}(a), the estimates of the constants of
\cref{sec:intro-results} and the threshold estimate used in \cref{thm:admissible-dimension}. For a prime $p$,
$\binom pi/p\in\N$ for $0<i<p$, and throughout $\Brec j$, $\Srec$, $\Ccb pk$, $\cfl pk$, $r_M$, $\pexp M$ and $\Thr M$ are as in
\cref{sec:intro-results}.

\subsection{The recurrence and the constants}

\begin{proof}[Proof of \cref{lem:nsmul-deviation}(a)]
Strong induction on $p\tm j$. If $j\ge p$, then $\dev(w\mapsto p\cdot g_j(w))\le p\,\dev(g_j)\le p\,2^{j-p}\dev(g_p)$
by \eqref{eq:deviation} and \cref{lem:nsmul-deviation}(c). If $1\le j<p$, identity (ii) at $l=j-1$, in which the term
$m=0$ cancels against the right side and $\binom pm=p\cdot\frac{\binom pm}p$ with a natural quotient for $2\le m\le p-1$,
gives
\[
p\cdot g_j(w)=-\Bigl(g_{p+j-1}(w)+\sum_{m=2}^{p-1}\frac{\binom pm}p\bigl(p\cdot g_{m+j-1}(w)\bigr)\Bigr).
\]
The rules of \eqref{eq:deviation} for $-L$, sums and natural multiples, the bound $\dev(g_{p+j-1})\le2^{j-1}\dev(g_p)$
of \cref{lem:nsmul-deviation}(c), and the induction hypothesis at the indices $m+j-1\ge j+1$, for which
$p\tm(m+j-1)<p\tm j$, give the factor $2^{j-1}+\sum_{m=2}^{p-1}\frac{\binom pm}p\Brec{m+j-1}=\Brec j$.
\end{proof}

\begin{lemma}\label{lem:recurrence-size}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime. Then $\Brec j\le p\,2^{p((p+1)\tm j)+(j\tm p)}$ for every $j\in\N$ with $j\ge1$.
\item For every $p\in\N$, $2p\sum_{i=1}^{p-1}\fl{\binom pi/p}\,2^{i-1}\le3^p$.
\end{enumerate}
\end{lemma}
% Lean: binomialRecurrence_le, two_mul_mul_sum_le (B0133/ConstantBound.lean)

\begin{proof}
(a) Strong induction on $p\tm j$; for $j\ge p$ the bound is immediate. For $1\le j<p$ put $E=p(p-j)$. For
$2\le m\le p-1$ the exponent of the induction hypothesis at $l=m+j-1\ge j+1$ is at most $E$ (it is $p(p+1-l)$ if
$l\le p$, and $l-p\le p\le E$ otherwise), so $\frac{\binom pm}p\Brec l\le\binom pm2^E$; with $2^{j-1}\le2^E$ and
$1+\sum_{m=2}^{p-1}\binom pm\le2^p$ this gives $\Brec j\le2^{E+p}\le p\,2^{E+p}$, and $E+p=p((p+1)\tm j)+(j\tm p)$.
(b) Since $p\fl{\binom pi/p}\le\binom pi$, the left side is at most $\sum_{i=0}^p\binom pi2^i=3^p$.
\end{proof}

\begin{lemma}\label{lem:failure-constant}
Let $p$ be a prime and $J=p\bigl(2^p(1+\Brec1\Srec)+2p(p-1)\bigr)\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $1+J\le2^{p^2+4p}$, and $2(2+2^{k+2}\Ccb pk)=4+2^{2k+2}J$ for every $k\in\N$.
\item $2^{-(p^2+4p+2k+2)}\le\cfl pk\le2^{-(2k+5)}$ for every $k\in\N$.
\item $\Ccb pk=2^{k-1}J$ for every $k\in\N$ with $k\ge1$, and $\cfl pk=1/(4+2^{2k+2}J)$ for every $k\in\N$.
\item $2p\Srec=3^p-2^p-1$.
\item $4^k\cfl pk\to1/(4J)$ as $k\to\infty$.
\item $\cfl2k=1/(4+96\cdot4^k)$ for every $k\in\N$.
\end{enumerate}
\end{lemma}
% Lean: one_add_le_two_pow, two_mul_denominator_eq, failureConstant_bounds (B0133/ConstantBound.lean), binomialSum, correlationCore, cor_cubeCorrelationConstant_eq, cor_failureConstant_eq, cor_two_mul_S, correlationCore_pos, cor_failureConstant_tendsto, cor_failureConstant_two (P0018Explicit/Theorems.lean)

\begin{proof}
(a) Put $a_0=2^p$ and $X_0=2^{p^2}$. By \cref{lem:recurrence-size}, $\Brec1\le pX_0$ and $2p\Srec\le3^p\le a_0^2$, so
with $p\le a_0$ the term $pa_0\Brec1\Srec$ of $1+J=1+pa_0+pa_0\Brec1\Srec+2p^2(p-1)$ is at most $X_0a_0^4/2$, and the
other terms add up to at most $1+a_0^2+2a_0^3\le4a_0^4\le X_0a_0^4/2$, as $X_0\ge2^4$; so $1+J\le X_0a_0^4=2^{p^2+4p}$. The identity is the expansion of $\Ccb pk$.
(b) By (a), $\cfl pk=1/(4+2^{2k+2}J)$, and $2^{2k+5}\le4+2^{2k+2}J\le2^{2k+2}(1+J)$ since $J\ge p\,2^p\ge8$ and
$4\le2^{2k+2}$, and $2^{2k+2}(1+J)\le2^{p^2+4p+2k+2}$ by (a); taking reciprocals gives (b). (c) and (d) are expansions of the definitions, the latter with
$2p\cdot\frac{\binom pi}p2^{i-1}=\binom pi2^i$ and the binomial theorem for $(1+2)^p$. (e) By (c),
$4^k\cfl pk=1/(4\cdot4^{-k}+4J)$ with $J>0$. (f) For $p=2$, $\Brec1=1$, $\Srec=1$ and $J=24$.
\end{proof}

\subsection{The threshold}

\begin{lemma}\label{lem:threshold}
Let $p$ be a prime, $k\in\N$ with $k\ge2$, $C'\in\R$ and $\gamma\in\N$ with $(1+2C')^2\le2^\gamma$, and let
$M,n\in\N$ and $\eta\in\R$ with $\eta>0$ and
\[
\bigl(5k^2(2k+4)^k+4k+14+\gamma\bigr)\Bigl((M+1)^{k-1}+\max\bigl(0,\log(1/\eta)\bigr)\Bigr)\le n,
\]
where $\log$ is the natural logarithm. Then $8(1+2C')^2(M+1)^2r_M\,p^{r_M+5\pexp M}\le\eta\,p^n$.
\end{lemma}
% Lean: threshold_condition (B0133/Threshold.lean)

\begin{proof}
Put $K=5k^2(2k+4)^k+4k+14+\gamma$, $Y=(M+1)^{k-1}$, $u=\max(0,\log(1/\eta))\ge0$, and let $l$ be the least natural
number with $l\ge u/\log2$; then $l\le2u+1$ as $\log2>1/2$, and $1\le\eta\,2^l\le\eta\,p^l$. By \cref{lem:exponent}(a)
with base $2$, $M+1\le2^M$ and $r_M\le2^{r_M}$, so by $8=2^3$, $(1+2C')^2\le2^\gamma$ and $2\le p$ the left side is at most $p^{3+\gamma+2M+2r_M+5\pexp M}\cdot\eta\,p^l$,
and
\[
3+\gamma+2M+2r_M+5\pexp M+l\le5\pexp M+4M+4k+12+\gamma+2u\le K(Y+u)\le n
\]
by $5\pexp M\le5k^2(2k+4)^kY$ (\cref{prop:derived-count}(m)), $4M+4k+12+\gamma\le(4k+14+\gamma)Y$ (as $k\ge2$) and
$2u\le Ku$.
\end{proof}

For a prime $p$ and $k\in\N$ with $k\ge2$, $\Thr M\le(\Thr0)^{(M+1)^{k-1}}$ for every $M\in\N$, and
$\lceil\log_p\Thr0\rceil$ is the least integer $D$ with $\Thr M\le p^{D(M+1)^{k-1}}$ for every $M\in\N$.
% Lean: thresholdValue_le_pow, cor_dimension_least (P0018Explicit/Dimension.lean), thresholdValue (P0018Explicit/Joint.lean)

Let $p,q,e,a,b,k$ be as in \cref{thm:admissible}, $R$ an admissible family with parameters $(p,q,a,b,k)$, and
$M\in\N$, $\eta\in\R$, $n\in\N$ with $\Thr M\le\eta\,p^n$. Then
$\TA_k\bigl(\Capp,1/(2(M+1));\ee(\ph p\circ V),h\bigr)$ with $\Capp=2+\Ccb pk\,2^{k+2}$ (see the definitions
before \cref{thm:recovery}) fails for at most $\eta\,\card{R_n}\,q^{nM}$ pairs $(V,h)\in R_n\times((\Zm q)^n)^M$.
Indeed, by \cref{lem:pattern-transfer}(e) with $\Ccube=\Ccb pk$, for which $\Ccube\ge0$ and $\CCB(p,k,a,b,\Ccube)$
hold by \cref{prop:ccb}, and $\tau=1/(2(1+2\Ccube)(M+1))$, so that $\tau(1+2\Ccube)=1/(2(M+1))$, every pair with
$D_V(h)\le\tau$ satisfies it. By \cref{prop:equidistribution}(c) with $s=k+1$ and \cref{prop:derived-count}(l), the
pairs with $D_V(h)>\tau$ are at most $(\Thr M/p^n)\,\card{R_n}\,q^{nM}\le\eta\,\card{R_n}\,q^{nM}$, as
$\card{((\Zm q)^n)^M}=q^{nM}$ and $1/\tau^2=4(1+2\Ccube)^2(M+1)^2$.
% Lean: card_pair_not_approx_le (P0018Explicit/Pairs.lean)

\section{Correspondence with the Lean development}\label{app:lean}
\raggedright

The Lean proofs are those of batches
\href{https://github.com/clareLab/math/tree/\rev/batches/B0057}{\texttt{B0057}} (commit
\texttt{\StrLeft{\rev}{8}}), \href{https://github.com/clareLab/math/tree/\revB/batches/B0058}{\texttt{B0058}}
(commit \texttt{\StrLeft{\revB}{8}}),
\href{https://github.com/clareLab/math/tree/\revC/batches/B0063}{\texttt{B0063}} (commit
\texttt{\StrLeft{\revC}{8}}), \href{https://github.com/clareLab/math/tree/\revE/batches/B0115}{\texttt{B0115}}
(commit \texttt{\StrLeft{\revE}{8}}),
\href{https://github.com/clareLab/math/tree/\revD/batches/B0119}{\texttt{B0119}} (commit
\texttt{\StrLeft{\revD}{8}}), \href{https://github.com/clareLab/math/tree/\revF/batches/B0131}{\texttt{B0131}}
(commit \texttt{\StrLeft{\revF}{8}}) and
\href{https://github.com/clareLab/math/tree/\revG/batches/B0133}{\texttt{B0133}} (commit
\texttt{\StrLeft{\revG}{8}}) of the repository \href{https://github.com/clareLab/math}{\texttt{clareLab/math}}
\cite{clarelab2026math}, published by the author, and of the Lake projects
\texttt{papers/P0018/lean}, \texttt{lean-homogeneous}, \texttt{lean-structure}, \texttt{lean-dimension},
\texttt{lean-twisted}, \texttt{lean-translate} and \texttt{lean-explicit} of the repository
\href{https://github.com/yifen9/math/tree/main/papers/P0018}{\texttt{yifen9/math}} \cite{li2026math}. In the
first repository \cref{thm:field}(a) gives the results \texttt{R0321} and \texttt{R0322}, which imply
\texttt{R0120} and \texttt{R0121} (\path{strongInverseFailsPrimeField_of_invPrime},
\path{strongInverseFailsPrimeSquare_of_invPrime}, in \path{B0131/Main.lean}), \cref{thm:field}(b) gives \texttt{R0325} and \texttt{R0326}
\eqref{eq:original-member}, \cref{thm:dimension} gives \texttt{R0271} and \texttt{R0272},
\cref{prop:random-field} contains \texttt{R0273} and \texttt{R0274}, \cref{thm:weak} is \texttt{R0122} and
\texttt{R0123}, \cref{thm:thresholds} contains \texttt{R0285}, \texttt{R0133} and \texttt{R0134}, and
\cref{thm:twisted} is \texttt{R0284}.

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that contain
them. For \cref{thm:field} they are declarations of batch \texttt{B0133} with the definitions of batch
\texttt{B0057} that its statements use, of the Lake project \texttt{papers/P0018/lean-explicit}, and, for the
sentences after it, of batch \texttt{B0131} and the Lake project \texttt{papers/P0018/lean-translate}; for
\cref{thm:dimension,cor:strong-inverse} they are declarations of the Lake project
\texttt{papers/P0018/lean-explicit}; for \cref{thm:recovery} they are declarations of batch \texttt{B0115} and
of the Lake project \texttt{papers/P0018/lean-dimension}; for \cref{thm:weak} they are declarations of batch
\texttt{B0058} and of the Lake project \texttt{papers/P0018/lean-homogeneous}; for \cref{thm:thresholds} they
are declarations of batches \texttt{B0119} and \texttt{B0063} and of the Lake projects
\texttt{papers/P0018/lean-twisted} and \texttt{papers/P0018/lean-structure}; for \cref{thm:twisted} they are
declarations of batch \texttt{B0119} and of the Lake project \texttt{papers/P0018/lean-twisted}. For every
other numbered statement they are declarations of the batches and Lake projects to which the files named
in its row belong: the definitions are declarations of batches \texttt{B0057}, \texttt{B0058},
\texttt{B0063}, \texttt{B0115} and \texttt{B0119}, the numbered statements of
\cref{sec:calculus,sec:circle,sec:affine} are declarations of batch \texttt{B0057}, with some of batches
\texttt{B0063} and \texttt{B0131} and of the Lake projects \texttt{papers/P0018/lean} and
\texttt{papers/P0018/lean-translate}, those of \cref{sec:correlation,sec:equidistribution,sec:failure} are
declarations of the same batches and Lake projects and of batch \texttt{B0133} and the Lake project
\texttt{papers/P0018/lean-explicit}, those of \cref{sec:dimension} are declarations of batch \texttt{B0115}
and of the Lake project \texttt{papers/P0018/lean-dimension}, with some of batch \texttt{B0133} and of the
Lake project \texttt{papers/P0018/lean-explicit}, those of \cref{sec:recovery} are declarations of batch
\texttt{B0115} and of the Lake projects \texttt{papers/P0018/lean-dimension} and
\texttt{papers/P0018/lean-explicit}, those of \cref{app:explicit} are
declarations of batch \texttt{B0133} and of the Lake project \texttt{papers/P0018/lean-explicit}, those of
\cref{sec:nilspaces,sec:lattice,sec:polymaps,sec:structure,sec:homogeneity} are declarations of batch
\texttt{B0058}, with some of batch \texttt{B0063} and of the Lake projects
\texttt{papers/P0018/lean-homogeneous} and \texttt{papers/P0018/lean-structure}, those of
\cref{sec:filtered,sec:extensions,sec:translations,sec:splitting,sec:abelian,sec:subabelian} are
declarations of batch \texttt{B0063}, with some of batches \texttt{B0057} and \texttt{B0058} and of the Lake
project \texttt{papers/P0018/lean-structure}, and those of \cref{sec:twisted} are declarations of batch
\texttt{B0119} and of the Lake project \texttt{papers/P0018/lean-twisted}.

Each set and group of a statement may be taken from any universe of sets, and the statement holds for
every such choice, with the following exceptions. The sets and groups named in \cref{sec:affine}, in
\cref{def:aif,def:pattern,def:ccb}, in
\cref{lem:prime-multiple,lem:law-translation,prop:equidistribution}, in
\cref{lem:pattern-transfer}(b),(d) and in \cref{prop:field-family}(e),(f) are taken from the smallest
universe, and so are the group $G$ of \path{isNonclassicalPoly_unitDerivative_one} in
\cref{prop:derived-count}, the finite index sets of the definition of degree $<r$ on $\Df G$ in
\cref{def:twisted} (\path{IsFilteredPolynomialLT}), the set of the example in \cref{lem:arrows}, and the group of
\path{cor_twisted_one_subabelian}. The group
$A$ that \cref{thm:thresholds,prop:abelian-step} produce lies in the universe of $X$; in \cref{prop:gluing}
it lies in the larger of the universes of $X$ and $Q$.

The statements without number in \cref{sec:intro} are \path{cor_literal_display_constant}, in the
footnote of \cref{sec:intro-background}, and \path{cor_admissible_threshold}, in \cref{sec:intro-outline},
in \path{P0018/Corollaries.lean}; after \cref{thm:field} \path{failureConstant_pos}, in
\path{B0133/Main.lean}, \path{cor_failureConstant_four}, \path{eventually_threshold},
\path{thm_explicit_field}, \path{thm_explicit_square}, \path{cor_explicit_field_of_joint},
\path{cor_explicit_square_of_joint}, in \path{P0018Explicit/Theorems.lean}, \path{mul_pow_le_iff_logb},
\path{threshold_iff_logb}, \path{thresholdValue}, \path{cor_threshold_least}, \path{rpow_neg_three_halves_le_inv}, in
\path{P0018Explicit/Joint.lean},
\path{R0321}, \path{R0322}, in \path{B0131/Verify.lean}, \path{thm_field}, \path{thm_square}, in
\path{P0018Translate/Theorems.lean}, \path{R0325}, \path{R0326}, in \path{B0133/Verify.lean},
\path{explicitFailure_of_admissible}, in \path{B0133/ExplicitFailure.lean}, and \path{cor_prime_field_zero},
\path{cor_prime_square_zero}, \path{cor_prime_field_large_eta}, \path{cor_prime_square_large_eta}, in
\path{P0018/Corollaries.lean}; after \cref{thm:dimension} \path{exists_gamma},
\path{dimensionPrimeField_exists}, \path{dimensionPrimeSquare_exists}, in \path{P0018Explicit/Dimension.lean},
\path{pow_le_of_logb_le}, in \path{P0018Explicit/Joint.lean}, and \path{cor_dimension_field_weak},
\path{cor_dimension_square_weak}, \path{cor_dimension_field_log}, \path{cor_dimension_square_log}, in
\path{P0018Explicit/Theorems.lean}; after \cref{cor:strong-inverse} \path{cor_strong_inverse_field},
\path{cor_strong_inverse_square}, in \path{P0018Translate/Theorems.lean}, and \path{cor_field_phase},
\path{cor_square_phase}, in \path{P0018Explicit/Theorems.lean}; after \cref{thm:recovery}
\path{card_fun_fun}, \path{card_fun_fun_sq}, in \path{B0115/Transfer.lean}; after \cref{thm:thresholds}
\path{cor_abelian_exponent}, in \path{P0018Structure/Corollaries.lean}, and
\path{cor_subabelian_finite_topology}, in \path{P0018Structure/Supplement.lean}; after \cref{thm:twisted}
\path{cor_not_abelian_exact}, \path{cor_not_subabelian_exact}, in \path{P0018Twisted/Corollaries.lean}, and
\path{cor_twisted_one_subabelian}, in \path{P0018Twisted/Theorems.lean}. Outside \cref{sec:intro}, the one after \cref{prop:ccb} is
\path{exists_cubeCorrelationBound}, in \path{B0057/CorrelationBound.lean}; those before and after
\cref{prop:equidistribution} are \path{AffineInvariantFamily.indicator_pattern_sub_eq},
\path{AffineInvariantFamily.expect_mul_indicator_eq_zero}, \path{AffineInvariantFamily.expect_centeredIndicator},
\path{AffineInvariantFamily.cubeMap_apply}, \path{AffineInvariantFamily.pattern_eq_cubePattern},
\path{AffineInvariantFamily.exists_sum_abs_patternLaw_sub_le}, in \path{B0057/Equidistribution.lean}; the one after
\cref{thm:admissible} is \path{cor_admissible_eventual}, \path{eventually_threshold}, in
\path{P0018Explicit/Theorems.lean}, with \path{threshold_iff_logb}, in \path{P0018Explicit/Joint.lean}; the one after
\cref{thm:admissible-dimension} is \path{exists_gamma}, \path{dimensionAdmissible_exists}, in
\path{P0018Explicit/Dimension.lean}; the one after \cref{prop:random-field} is \path{cor_recovery_field},
\path{cor_recovery_square}, in \path{P0018Dimension/Theorems.lean}; the one after the proof of
\cref{thm:recovery}, with \eqref{eq:barrier-square}, is \path{cor_barrier_square}, in
\path{P0018Dimension/Theorems.lean}; those after \cref{def:gowers} are
\path{norm_gowersInner_le_prod}, \path{gowersNorm_add_le}, \path{gowersNorm_smul}, \path{cor_gowersNorm_isNorm},
in \path{P0018/Norm.lean}; the one after \cref{def:cubestructure} is \path{cor_degree_zero_ergodic_iff}, in
\path{P0018Homogeneous/Corollaries.lean}; the one after \cref{lem:arrows} is \path{arrow_empty_not_symm}, in
\path{P0018Structure/Corollaries.lean}, with \path{Nilspace.arrow_of_forall}, in \path{B0058/Nilspace/Arrow.lean};
and those after the proof of \cref{lem:threshold} are \path{thresholdValue_le_pow}, \path{cor_dimension_least}, in
\path{P0018Explicit/Dimension.lean}, with \path{thresholdValue}, in \path{P0018Explicit/Joint.lean}, and
\path{card_pair_not_approx_le}, in \path{P0018Explicit/Pairs.lean}.

A path such as \texttt{B0057/Statements/Main.lean} denotes the file
\path{batches/B0057/B0057/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0057}, and the names in it are relative to the namespace \texttt{B0057}. A path such as
\texttt{B0058/Statements/Main.lean} denotes the file \path{batches/B0058/B0058/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag
\texttt{B0058}, and the names in it are relative to the namespace \texttt{B0058}. A path such as
\texttt{B0063/Statements/Main.lean} denotes the file \path{batches/B0063/B0063/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}, the commit of the tag
\texttt{B0063}, and the names in it are relative to the namespace \texttt{B0063}. A path such as
\texttt{B0115/Statements/Main.lean} denotes the file \path{batches/B0115/B0115/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revE}{\texttt{\StrLeft{\revE}{8}}}, the commit of the tag
\texttt{B0115}, and the names in it are relative to the namespace \texttt{B0115}. A path such as
\texttt{B0119/Statements/Main.lean} denotes the file \path{batches/B0119/B0119/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}}, the commit of the tag
\texttt{B0119}, and the names in it are relative to the namespace \texttt{B0119}. A path such as
\texttt{B0131/Statements/Main.lean} denotes the file \path{batches/B0131/B0131/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revF}{\texttt{\StrLeft{\revF}{8}}}, the commit of the tag
\texttt{B0131}, and the names in it are relative to the namespace \texttt{B0131}. A path such as
\texttt{B0133/Statements/Main.lean} denotes the file \path{batches/B0133/B0133/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revG}{\texttt{\StrLeft{\revG}{8}}}, the commit of the tag
\texttt{B0133}, and the names in it are relative to the namespace \texttt{B0133}. A path such as
\texttt{P0018/Theorems.lean} denotes the file \path{papers/P0018/lean/P0018/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0018}; a path such as
\texttt{P0018Homogeneous/Theorems.lean} denotes the file
\path{papers/P0018/lean-homogeneous/P0018Homogeneous/Theorems.lean} of \cite{li2026math}, and the
names in it are relative to the namespace \texttt{P0018Homogeneous}; a path such as
\texttt{P0018Structure/Theorems.lean} denotes the file
\path{papers/P0018/lean-structure/P0018Structure/Theorems.lean} of \cite{li2026math}, and the names
in it are relative to the namespace \texttt{P0018Structure}; a path such as
\texttt{P0018Dimension/Theorems.lean} denotes the file
\path{papers/P0018/lean-dimension/P0018Dimension/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0018Dimension}; a path such as
\texttt{P0018Explicit/Theorems.lean} denotes the file
\path{papers/P0018/lean-explicit/P0018Explicit/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0018Explicit}; a path such as
\texttt{P0018Translate/Theorems.lean} denotes the file
\path{papers/P0018/lean-translate/P0018Translate/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0018Translate}; a path such as
\texttt{P0018Twisted/Theorems.lean} denotes the file
\path{papers/P0018/lean-twisted/P0018Twisted/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0018Twisted}.

Batch \texttt{B0063} contains, in its directories \path{batches/B0063/B0057} and
\path{batches/B0063/B0058}, unchanged copies of those files of batches \texttt{B0057} and
\texttt{B0058} that its own files import directly or indirectly, forming libraries named
\texttt{B0057} and \texttt{B0058} of its own. A declaration of batch \texttt{B0057} or \texttt{B0058}
named in the row of \cref{thm:thresholds} for its forward implications or of a numbered statement of
\cref{sec:filtered,sec:extensions,sec:translations,sec:splitting,sec:abelian,sec:subabelian} is used
there through these copies, and the row names it by the path of its original. Batch \texttt{B0119}
likewise contains, in its directories \path{batches/B0119/B0063}, \path{batches/B0119/B0058} and
\path{batches/B0119/B0057}, unchanged copies of the files of batch \texttt{B0063} that its own files
import directly or indirectly and of the files of batches \texttt{B0058} and \texttt{B0057} that those
import directly or indirectly; a declaration of these batches used in \cref{thm:twisted,thm:thresholds}
or in \cref{sec:twisted} is used through these copies and cited by the label of the paper that prints
it. Batch \texttt{B0115} contains, in its directory \path{batches/B0115/B0057}, unchanged copies of the
files of batch \texttt{B0057} that its own files import directly or indirectly; a declaration of batch
\texttt{B0057} used in \cref{thm:dimension,thm:recovery} or in \cref{sec:dimension,sec:recovery} is used
through these copies, and the row names it by the path of its original or cites the label of the paper
that prints it. Batch \texttt{B0131} contains, in its directory \path{batches/B0131/B0057}, unchanged
copies of the files of batch \texttt{B0057} that its own files import directly or indirectly; a
declaration of batch \texttt{B0057} used in the sentences after \cref{thm:field,cor:strong-inverse} that
cite batch \texttt{B0131}, in \cref{prop:correlation}(a) or \cref{lem:law-translation} is used through
these copies, and the row names it by the path of its original or cites the label of the paper that
prints it. Batch \texttt{B0133} contains, in its directory \path{batches/B0133/B0057}, unchanged copies
of the files of batch \texttt{B0057} that its own files import directly or indirectly; a declaration of
batch \texttt{B0057} used in \cref{thm:field,thm:dimension,cor:strong-inverse}, in
\cref{prop:ccb,prop:equidistribution,thm:admissible,thm:admissible-dimension} or in \cref{app:explicit}
is used through these copies, and the row names it by the path of its original or cites the label of
the paper that prints it. Over these copies the Lake project \texttt{papers/P0018/lean-explicit} proves
again the translation and law lemmas of batch \texttt{B0131} (\path{P0018Explicit/Translate.lean},
\path{P0018Explicit/LawInvariance.lean}) and the family of \cref{prop:poly-family} of batch
\texttt{B0115} (\path{P0018Explicit/PolynomialFamily.lean}), with the same proofs, changing the enclosing
namespace and, in the polynomial-family file, the open declarations.
Since the copies and the originals form libraries of the same names, the paper uses seven Lake projects:
\texttt{papers/P0018/lean} requires Mathlib and batch \texttt{B0057},
\texttt{papers/P0018/lean-dimension} requires Mathlib and batch \texttt{B0115},
\texttt{papers/P0018/lean-translate} requires Mathlib and batch \texttt{B0131},
\texttt{papers/P0018/lean-homogeneous} requires Mathlib and batch \texttt{B0058},
\texttt{papers/P0018/lean-structure} requires Mathlib and batch \texttt{B0063},
\texttt{papers/P0018/lean-twisted} requires Mathlib and batch \texttt{B0119},
and \texttt{papers/P0018/lean-explicit} requires Mathlib and batch \texttt{B0133}.

\input{leanmap}

\end{document}